\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{graphicx,booktabs,array,tabularx,xcolor,tikz}
\usepackage{enumitem}
\usepackage{placeins}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}

\newcommand{\twodots}{\mathinner{.\,.}}
\newcommand{\fragmentcc}[2]{[#1\twodots#2]}
\newcommand{\fragmentco}[2]{[#1\twodots#2)}
\newcommand{\fragmentoc}[2]{(#1\twodots#2]}
\newcommand{\fragmentoo}[2]{(#1\twodots#2)}
\DeclareMathOperator{\ed}{\mathsf{ed}}
\DeclareMathOperator{\lce}{\mathsf{LCE}}
\DeclareMathOperator{\Occ}{\mathsf{Occ}}
\DeclareMathOperator{\edp}{\mathsf{edp}}
\newcommand{\softO}{\widetilde O}
\newcommand{\eps}{\varepsilon}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\iv}[1]{[\,#1\,]}

\definecolor{cmain}{HTML}{79619B}
\definecolor{crecall}{HTML}{246891}
\definecolor{cstd}{HTML}{25816D}
\definecolor{caccent}{HTML}{B94D33}
\definecolor{cext}{HTML}{A8721A}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{claim}{Claim}{Claims}
\crefname{fact}{Fact}{Facts}
\crefname{part}{Part}{Parts}
\usepackage{thm-restate}
\numberwithin{equation}{section}
\setlist{topsep=3pt,itemsep=1pt}
\allowdisplaybreaks[1]

\newcommand{\fp}{\mu}

\usetikzlibrary{patterns.meta}
\definecolor{color1}{RGB}{38,97,145}
\definecolor{color2}{RGB}{115,73,155}
\definecolor{color3}{RGB}{177,49,116}
\definecolor{color4}{RGB}{210,91,26}
\definecolor{color5}{RGB}{219,170,41}

\usepackage{amssymb,mathtools,booktabs,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}

\providecommand{\fragmentco}[2]{[\,#1\mathinner{.\,.}#2\,)}
\providecommand{\fragmentcc}[2]{[\,#1\mathinner{.\,.}#2\,]}
\providecommand{\fragmentoc}[2]{(\,#1\mathinner{.\,.}#2\,]}
\providecommand{\ed}{\mathsf{ed}}
\providecommand{\softO}{\widetilde O}
\providecommand{\eps}{\varepsilon}
\providecommand{\poly}{\operatorname{poly}}
\providecommand{\twodots}{\mathinner{.\,.}}
\providecommand{\iv}[1]{[\,#1\,]}

\newcommand{\la}{\mathsf a}
\newcommand{\lb}{\mathsf b}
\newcommand{\wbar}{\bar w}
\newcommand{\pos}[2]{\langle #1,#2\rangle}
\newcommand{\subseq}{\sqsubseteq}
\newcommand{\Tinf}{T^{\infty}}
\newcommand{\core}{P_{\mathrm{core}}}

\makeatletter
\@ifundefined{definition}{\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}}{}
\@ifundefined{remark}{\theoremstyle{remark}}{}
\@ifundefined{hypothesis}{\theoremstyle{plain}\newtheorem{hypothesis}[theorem]{Hypothesis}}{}
\makeatother
\theoremstyle{plain}

\definecolor{lbmain}{HTML}{79619B}
\definecolor{lbrecall}{HTML}{246891}
\definecolor{lbstd}{HTML}{25816D}
\definecolor{lbaccent}{HTML}{B94D33}

\hypersetup{pdftitle={Conditionally Optimal Savings over Landau-Vishkin for Pattern Matching with Edits},
  pdfauthor={Tomasz Kociumaka and Jakob Nogler}}

\title{Conditionally Optimal Savings over Landau--Vishkin\\ for Pattern Matching with Edits}
\author{%
  Tomasz Kociumaka\\[2pt]
  {\normalsize Max Planck Institute for Informatics}\\
  {\normalsize SIC, Saarbr\"ucken, Germany}\\
  {\normalsize\texttt{tomasz.kociumaka@mpi-inf.mpg.de}}
  \and
  Jakob Nogler\\[2pt]
  {\normalsize Massachusetts Institute of Technology}\\
  {\normalsize Cambridge, United States}\\
  {\normalsize\texttt{jnogler@mit.edu}}}
\date{21 December 2026}

\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{empty}

\begin{abstract}
In pattern matching with edits, we are given a pattern \(P\) of length \(m\), a text \(T\) of length \(n\ge m\)
and a threshold \(k\), and we ask for the starting positions of all fragments of \(T\) at edit distance at most
\(k\) from \(P\) (the \(k\)-edit occurrences of \(P\) in \(T\)). For \(k\ge\sqrt m\), the \(O(nk)\) algorithm of
Landau and Vishkin (J.~Algorithms 1989) remains the fastest known: the algorithms designed for small
thresholds, culminating in time \(\softO(n+k^3\cdot n/m)\) by Kociumaka (arXiv 2026), do not beat it
there. This work shows that a polynomial saving over \(O(nk)\) is possible and, conditionally, determines the
optimal saving up to subpolynomial factors.

First, we give a deterministic algorithm that reports all \(k\)-edit occurrences in time
\[
  \softO(nk^{4/3}/m^{1/3})\qquad\text{for }m^{2/5}\le k\le m,
\]
that is, with a saving of \((m/k)^{1/3}\) over \(O(nk)\) up to polylogarithmic factors; for \(k\le m^{2/5}\), the
\(\softO(n+k^3\cdot n/m)\) algorithm is at least as fast. Second, we match this
bound from below: assuming the four-list Orthogonal Vectors Hypothesis, for every rational \(1/2\le\kappa<1\)
and \(k=\Theta(m^\kappa)\), even deciding whether a binary text of length \(n=2m\) contains a \(k\)-edit
occurrence requires time \(nk^{4/3-o(1)}/m^{1/3}\), also for randomized algorithms. For
rational \(3/8<\kappa\le1/2\), the lower bound is \(k^{8/3-o(1)}\); the bounds differ for \(m^{1/3}<k<\sqrt m\).

Independently, an anonymous manuscript proved a conditional lower bound of \(k^{8/3-o(1)}\) for
reporting with \(m=\Theta(k^2)\) and \(n=O(m)\), over an alphabet whose size grows with the input
(anonymath.ai, 18 December 2026).
Our lower bound gives the same exponent even for decision over a binary alphabet, and it extends to all
\(k=\Theta(m^\kappa)\) with \(3/8<\kappa<1\).

\end{abstract}

\paragraph{How this work was produced.}
The results and their proofs were obtained by OpenAI GPT 6.3 Astra, first through
\href{https://nonstopprover.org/}{nonstopprover.org} and then using a local Codex harness, in which some subagents
ran GPT 6.2 Sol. The first polynomial saving over \(O(nk)\), for \(k=\Theta(\sqrt m)\), was obtained on
12 December 2026, and the almost matching upper and lower bounds for \(k\ge\sqrt m\) on 18 December 2026.
The paper was written with Claude Opus 5.5, consulting Claude Fable~5.2. For public release, we then revised
the abstract and the introduction according to our judgement.

We, the human authors (or, perhaps more accurately, prompters and editors), take no credit for the ideas behind the
proofs. We are releasing this work now because a similar lower bound has been released
publicly~\cite{Moo26}. We expressly welcome feedback and improvements, including stronger results (especially for
\(\sqrt[3]{m}<k<\sqrt m\), where our bounds do not match), formalization in Lean, and simplifications of the
algorithm and the proofs. We maintain the stable sources and the PDF of this paper at
\url{https://github.com/tomaszkociumaka/pattern_matching_with_edits}, where AI-generated improvements should be
submitted as pull requests. We will gladly update this manuscript in response, and contributions that lead to
changes will be acknowledged in later versions. We are also open to collaboration with
researchers who have expertise in this problem, whether from earlier work or from studying this paper in
depth. We are willing to take the lead in developing an understanding of the proofs and curating their
presentation.

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

Pattern matching with edits~\cite{Sel80} is among the most basic problems of approximate string matching. Given a pattern
\(P\) of length \(m\), a text \(T\) of length \(n\) and a threshold \(k\), a fragment \(T\fragmentco{s}{e}\)
is a \emph{\(k\)-edit occurrence} if the edit distance between \(P\) and \(T\fragmentco{s}{e}\) is at most \(k\); here the
edit distance counts the insertions, deletions and substitutions of single letters needed to transform one
string into the other. The \emph{reporting} version asks for the starting positions of all \(k\)-edit occurrences, and the
\emph{decision} version asks whether there is at least one \(k\)-edit occurrence. We write \(\Occ_k(P,T)\) for the set
of starting positions of \(k\)-edit occurrences of \(P\) in \(T\).

The classical algorithm of Landau and Vishkin~\cite{LV89} solves the reporting version in \(O(nk)\) time.
Since the text can be cut into \(O(\lceil n/m\rceil)\) overlapping pieces of length \(O(m)\), the natural goal
for small thresholds is a running time of the form \(O(n+f(k)\cdot\lceil n/m\rceil)\), which is linear whenever
\(f(k)\le m\). Cole and Hariharan~\cite{CH02} achieved \(f(k)=O(k^4)\), and Charalampopoulos, Kociumaka and
Wellnitz~\cite{CKW22} improved this to \(f(k)=\softO(k^{3.5})\). Very recently, Kociumaka~\cite{K26} achieved
\(f(k)=\softO(k^3)\). On the lower-bound side, the Orthogonal Vectors Hypothesis~\cite{Wil05}, which underlies the quadratic
hardness of edit distance~\cite{BI15}, excludes \(f(k)=O(k^{2-\eps})\) for every constant \(\eps>0\). As noted
in~\cite{K26}, this holds even when the algorithm is restricted to inputs with \(k=\Theta(m^\kappa)\), for every fixed rational
\(1/2<\kappa\le1\).

These bounds leave the case \(k\ge\sqrt m\) open. There, the cubic bound \(k^3\cdot n/m\) is at least \(nk\),
so the algorithm of Landau and Vishkin remains the fastest known up to subpolynomial factors, while the lower
bounds stay far below \(nk\). In this paper, we ask how large a
polynomial saving over \(O(nk)\) is possible for \(k\ge\sqrt m\), and we answer this question: the optimal
saving is \((m/k)^{1/3}\), up to a factor \(m^{o(1)}\) and assuming the four-list Orthogonal Vectors
Hypothesis~\cite{Wil18}. In particular, for \(k=\Theta(\sqrt m)\) and \(n=\Theta(m)\), the optimal running time is
\(k^{8/3\pm o(1)}\).

\subsection{Our Results}\label{sec:results}

Our first result is an algorithm for all \(k\ge m^{2/5}\). It works on the word RAM with
words of \(\Theta(\lg n)\) bits, and the letters of \(P\) and \(T\) are integers that fit in a machine word.

\begin{restatable}{theorem}{rsthmupperlarge}\label{thm:upper-large}
Given a pattern \(P\) of length \(m\), a text \(T\) of length \(n\ge m\) and a threshold \(k\) with
\(m^{2/5}\le k\le m\), one can compute \(\Occ_k(P,T)\) and, for every \(s\in\Occ_k(P,T)\), the minimum edit
distance between \(P\) and a fragment of \(T\) starting at \(s\), deterministically in time
\(
  \softO(nk^{4/3}/m^{1/3})
\).
\end{restatable}

For \(n=\Theta(m)\) and \(k=\Theta(m^\kappa)\) with \(2/5\le\kappa<1\), this is \(\softO(m^{(2+4\kappa)/3})\),
compared with \(\Theta(m^{1+\kappa})\) for the algorithm of~\cite{LV89} and \(\softO(m^{3\kappa})\) for that
of~\cite{K26}; in particular, \cref{thm:upper-large} is faster than both for \(m^{2/5}\ll k\ll m\), while
below \(m^{2/5}\) the algorithm of~\cite{K26} remains the fastest known. For
\(k=\Theta(\sqrt m)\), the running time is \((n/m)\cdot\softO(k^{8/3})\), compared with \(\Theta((n/m)\cdot k^3)\) for
the algorithms of~\cite{LV89,K26}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=11cm, y=6.4cm, font=\footnotesize, line join=round, line cap=round,
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  lab/.style={inner sep=1.5pt},
  lead/.style={draw=black!45, line width=.35pt}]
\fill[black!8] (1/3,0) -- (2/5,1/5) -- (1/2,1/3) -- (3/8,0) -- cycle;
\draw[black!25, densely dotted] (1/2,0) -- (1/2,1);
\draw[black!18, line width=.25pt] (0,1/5) -- (2/5,1/5) (0,1/3) -- (1/2,1/3) (0,1/2) -- (1/2,1/2) (2/5,0) -- (2/5,1/5);
\draw[black!25, densely dotted] (0,1) -- (1,1) -- (1,0);
\draw[-{Stealth[length=2mm]}, black!70] (0,0) -- (1.07,0) node[right] {\(\kappa=\log_m k\)};
\draw[-{Stealth[length=2mm]}, black!70] (0,0) -- (0,1.1) node[above] {\(\log_m(\text{running time})\)};
\foreach \t/\l in {0/0, .33333/\frac13, .375/\frac38, .5/\frac12, 1/1}
  \draw[black!70] (\t,0) -- (\t,-.02) node[below] {\(\l\)};
\draw[black!70] (.4,0) -- (.4,-.02) node[below=6pt] {\(\frac25\)};
\foreach \t/\l in {0/1, .2/\frac65, .33333/\frac43, .5/\frac32, 1/2}
  \draw[black!70] (0,\t) -- (-.012,\t) node[left] {\(\l\)};
\node[below, black!60] at (1/2,-.1) {\(k=\sqrt m\)};
\draw[black!60, line width=.9pt, dash pattern=on 2.5pt off 2pt] (1/2,0) -- (1,1);
\draw[cext!90!black, line width=.9pt] (0,0) -- (1,1);
\draw[crecall!85!black, line width=.9pt] (0,0) -- (1/3,0) -- (2/3,1);
\draw[cmain, line width=3.2pt, opacity=.5] (2/5,1/5) -- (1,1);
\draw[caccent, line width=1.1pt, dash pattern=on 4pt off 2pt] (3/8,0) -- (1/2,1/3) -- (1,1);
\begin{scope}[every node/.append style={execute at begin node=\NoHyper, execute at end node=\endNoHyper}]
\node[lab, anchor=south, inner ysep=1.5pt, rotate=30.2, text=cext!90!black] at (.8,.8)
  {\(1+\kappa\): Landau and Vishkin~\cite{LV89}};
\node[lab, anchor=south, inner ysep=1.5pt, rotate=60.2, text=crecall!85!black] at (.575,.725)
  {\(3\kappa\): Kociumaka~\cite{K26}};
\node[lab, anchor=south, inner ysep=2.2pt, rotate=37.8, text=cmain!80!black] at (.66,.5467)
  {\((2+4\kappa)/3\): Thm.~\ref{thm:upper-large}};
\node[lab, anchor=north, inner ysep=4pt, rotate=37.8, text=caccent] at (.67,.56)
  {\((2+4\kappa)/3\): Thm.~\ref{thm:lower}, \(4\)-OV};
\node[lab, anchor=north, inner ysep=1.5pt, rotate=49.3, text=black!65] at (.83,.66)
  {\(2\kappa\): \(2\)-OV~\cite{BI15}};
\node[lab, anchor=north, inner ysep=1.5pt, rotate=57.2, text=caccent, font=\scriptsize] at (.4375,.1667)
  {\(8\kappa/3\): Thm.~\ref{thm:lower}};
\node[lab, rotate=58.5, text=black!60, font=\scriptsize] at (.395,.095) {open};
\end{scope}
\end{tikzpicture}
\caption{Selected bounds on the exponent of \(m\) in the running time for \(n=\Theta(m)\) and \(k=\Theta(m^\kappa)\), up to
subpolynomial factors. Upper bounds are solid: the algorithms of Landau and Vishkin~\cite{LV89} (amber) and~\cite{K26} (blue), and \cref{thm:upper-large} (purple). Conditional lower bounds are dashed: \cref{thm:lower} under the \(4\)-OV Hypothesis (orange), and the hardness of edit
distance~\cite{BI15} under the 2-OV Hypothesis (grey). For \(\kappa\ge1/2\), the purple and orange
curves coincide at \((2+4\kappa)/3\), so up to subpolynomial
factors, the optimal complexity is \(O(nk^{4/3}/m^{1/3})\). The shaded region between \(\kappa=1/3\) and \(\kappa=1/2\) is open.}
\label{fig:exponents}
\end{figure}

Our second result is a matching conditional lower bound. In the \(h\)-OV problem, for a fixed integer \(h\ge2\), we are given lists \(L_1,\ldots,L_h\) of \(R\)
vectors in \(\{0,1\}^d\) each, and we ask whether there exist \emph{orthogonal} \(v_1\in L_1,\ldots,v_h\in L_h\),
that is, with \(v_1[j]\cdot v_2[j]\cdots v_h[j]=0\) for every coordinate \(j\in\fragmentcc{1}{d}\). We use the case \(h=4\) of the \(h\)-OV Hypothesis~\cite[Hypothesis~4]{Wil18}.

\begin{hypothesis}[\(4\)-OV Hypothesis]\label{hyp:4ov}
For all constants \(\eta,c>0\), no randomized algorithm decides with probability at least \(2/3\) in time
\(O(R^{4-\eta}d^c)\), given four lists of \(R\) vectors in \(\{0,1\}^d\), whether one can choose one vector from
each list so that the four chosen vectors are orthogonal.
\end{hypothesis}

The lower bound depends on \(\kappa=\log_m k\) through the exponent
\[
  b(\kappa)\coloneqq\min\Bigl(\tfrac{8\kappa}{3},\tfrac{2+4\kappa}{3}\Bigr)=
  \begin{cases}
  8\kappa/3 & \text{if } 3/8<\kappa\le 1/2,\\
  (2+4\kappa)/3 & \text{if } 1/2\le \kappa<1.
  \end{cases}
\]

\begin{restatable}{theorem}{rsthmlower}\label{thm:lower}
Fix a rational number \(3/8 < \kappa < 1\) and assume the \(4\)-OV Hypothesis. For every constant \(\eps>0\), there
exists no randomized algorithm that, given binary strings \(P\) of length \(m\) and \(T\) of length \(n=2m\) and
an integer \(k=\Theta(m^\kappa)\), decides with probability at least \(2/3\) whether \(T\) contains a \(k\)-edit
occurrence of \(P\), in time \(O(m^{b(\kappa)-\eps})\).
\end{restatable}

\begin{restatable}{remark}{rsremvariants}\label{rem:variants}
The reduction behind \cref{thm:lower} is deterministic. Hence the theorem also holds for
deterministic algorithms under the deterministic version of \cref{hyp:4ov}, and, since reporting implies
decision, also for reporting.
Moreover, an algorithm that decides the instances of \cref{thm:lower} with \(\kappa=1/2\) in time \(O(k^\gamma)\), for a constant
\(\gamma\ge0\), yields an algorithm for \(4\)-OV on lists of \(R\) vectors in \(\{0,1\}^d\) that is
deterministic or has bounded error, as the given algorithm does, and runs in time
\(\softO\bigl(R^{4/3+\max(2,\gamma)}\bigr)\cdot d^{O(1)}\).
\end{restatable}

By the split-and-list technique of Williams~\cite{Wil05}, an algorithm that solves \(4\)-OV in time
\(R^{4-\eta}\poly(d)\) yields an algorithm, deterministic or randomized as the given one, that solves CNF-SAT with
\(v\) variables, clauses of arbitrary length and formula length \(\ell\) in time \(2^{(1-\eta/4)v}\poly(\ell)\).
Hence the hypothesis that no randomized algorithm solves CNF-SAT in time \(2^{(1-\delta)v}\poly(\ell)\) for a
constant \(\delta>0\) implies the \(4\)-OV Hypothesis, and our lower bounds also hold under it.

Since reporting implies decision and binary letters are integers, \cref{thm:upper-large,thm:lower}, together
with \cref{rem:variants}, give the following.

\begin{corollary}\label{cor:tight}
Fix a rational number \(\kappa\in\fragmentco{1/2}{1}\) and consider inputs with \(n=\Theta(m)\) and
\(k=\Theta(m^\kappa)\). Under the \(4\)-OV Hypothesis, the infimum of the exponents \(\gamma\) such that pattern
matching with edits can be solved by a randomized algorithm in time \(O(m^\gamma)\) is \((2+4\kappa)/3\); under
its deterministic version, the same holds for deterministic algorithms. This holds for both the decision and
the reporting version, and for every alphabet between binary and polynomial.
\end{corollary}

For \(k<\sqrt m\), the bounds do not
match: for \(3/8<\kappa<1/2\), \cite{K26} and \cref{thm:upper-large} give the exponent \(3\kappa\) for \(\kappa\le2/5\) and \((2+4\kappa)/3\)
above, while \cref{thm:lower} gives \(8\kappa/3\); the gap is largest, \(2/15\), at \(\kappa=2/5\). \Cref{fig:exponents} shows all these bounds. For \(\kappa\le3/8\), we have
\(b(\kappa)\le1\), and \cref{thm:lower} says nothing.

\subsection{Related Work}\label{sec:related}

\paragraph{A related lower bound.}
Independently of this work, an anonymous manuscript~\cite{Moo26} proves, under the deterministic \(h\)-OV
Hypothesis in polylogarithmic dimension, that no deterministic algorithm reports all \(k\)-edit occurrences in
time \(\softO(n+k^{\tau_h-\eps}\cdot n/m)\), even for \(n=O(m)\), where \(\tau_3=5/2\) and \(\tau_h=8/3\) for
\(h\ge4\)~\cite[Theorem~1]{Moo26}. Its hard instances have \(m=\Theta(k^2)\) and an alphabet whose size grows with
the input, and the hardness concerns whether designated starting positions are reported; the manuscript
explicitly makes no claim for the decision version. \Cref{thm:lower} gives the same exponent for the decision
version over a binary alphabet and for randomized algorithms, and it extends to all \(k=\Theta(m^\kappa)\) with
\(3/8<\kappa<1\), where it matches \cref{thm:upper-large} for \(\kappa\ge1/2\). At \(\kappa=1/2\), it also yields the
trade-off of~\cite[Theorem~1]{Moo26}, with decision in place of reporting (\cref{rem:variants}). For
\(h\ge4\), the hypothesis of~\cite{Moo26} implies the deterministic version of \cref{hyp:4ov}, which is all our
bounds for deterministic algorithms need; for \(h=3\), their hypothesis is weaker, but their exponent is only \(5/2\).

The two reductions share their architecture. Both use two long lists and two short lists, of sizes about \(M\)
and \(M^{1/3}\); both force every cheap alignment to change a shift by exactly one, with no slack left by the
threshold during the change; both read the short lists from the number of blocks that a greedy subsequence
embedding saves through a three-state computation; and both bound the extent of the change through a monotone
rescaling of the measure of progress. They differ in the encoding: \cite{Moo26} uses blocks with distinct
internal symbols, writes the long lists as bit streams with one bit per copy and forces the change with parity
markers, whereas we use binary tokens delimited by long runs of one letter, rows that carry the vectors of the
long lists, and guards modulo three. On the algorithmic side, \cite{Moo26} achieves quadratic dependence on \(k\)
under four structural promises and leaves the complexity of the general problem open.

\paragraph{Tools for the algorithm.}
The algorithm builds on the structural dichotomy of Charalampopoulos, Kociumaka and Wellnitz~\cite{CKW20}:
either a pattern fragment has few close matches in a text fragment, or both fragments are close to a common
periodic string. We use their PILLAR operations and periodicity routines (\cref{pre:structure}). Boundary
distances of rectangles of the edit graph come from the exact hierarchical structures of Gorbachev and
Kociumaka~\cite{GK25}, and products of Monge matrices on windows from the core-sparse multiplication of
Gawrychowski, Gorbachev and Kociumaka~\cite{GGK25}.

\subsection{Organization}\label{sec:organization}

\Cref{sec:overview} gives an overview of both results, and
\cref{sec:prelims} fixes the shared notation. In \cref{part:upper}, \cref{outer:windows} reduces the problem to
windows, and \cref{grid:section,grid:clock} maintain a grid of adjusted
scores with a common schedule. Together they reduce verification to one estimate for paths of small cost
(\cref{loc:near}). \Cref{loc:section} splits this estimate into cases: periodic strips
(\cref{strip:section,sec:duration}); short periods (\cref{short:section});
and, for long periods, exceptional intervals (\cref{loc:selection}), portals (\cref{port:transfer}), seams
(\cref{seam:section}) and centers without an opposing pair (\cref{sec:unpaired}). \Cref{wide:common} gives long
comparisons, used by \cref{wide:sparse} for supplied bins (\(k\ge\sqrt m\), or the sparse case below) and by
\cref{wide:primary} for a common primary period. \Cref{sec:completion} completes the proof, at a
slightly larger threshold when \(k\) is close to \(m^{2/5}\). In \cref{part:lower}, \cref{lb:sec:lower} derives
\cref{thm:lower} from a reduction from \(4\)-OV, and \cref{lb:sec:tokens,lb:sec:construction} build its instances.
\Cref{lb:sec:correctness} proves it correct, using two propositions shown in \cref{lb:sec:test,lb:sec:offset}. \Cref{sec:conclusion} lists open problems,
\cref{app:notation} collects the parameters of \cref{part:upper}, and \cref{app:routine} contains the deferred
proofs.

\section{Technical Overview}\label{sec:overview}

\subsection{The Algorithm}\label{sec:overview-upper}

We describe the algorithm for a text of length \(n=\Theta(m)\); a longer text is cut into \(O(n/m)\)
overlapping windows of length \(O(m)\). The algorithm of Landau and Vishkin spends \(\Theta(mk)\) time on such a
window. We aim at time \(\softO(mk/R)\) for
\[
  R\coloneqq(m/k)^{1/3},\qquad\text{so that}\qquad mk/R=k^2R^2=m^{2/3}k^{4/3}.
\]
The reader may keep the case \(m=k^2\) in mind, where \(R=k^{1/3}\) and the time per window is
\(\softO(k^{8/3})\). For \(k\ge\sqrt m\), a window contains \(O(m/k)=O(k)\) bins, defined below. Below the square
root it contains more than \(k\) bins, and the last paragraph of this subsection explains how such windows are
reduced to the same calculation. \Cref{fig:upper-map} shows the structure of the proof.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, line join=round, >={Stealth[length=1.6mm]},
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax
    \hyphenpenalty=10000\exhyphenpenalty=10000}},
  piece/.style={draw=cmain!80!black, fill=cmain!6, rounded corners=2pt, line width=.6pt,
    align=center, inner sep=3pt, minimum height=9mm, text width=#1},
  piece/.default=26mm,
  tool/.style={draw=cext!85!black, fill=cext!7, line width=.6pt, align=center, inner sep=3pt,
    minimum height=9mm, text width=#1},
  root/.style={piece=#1, draw=caccent, line width=1.1pt, fill=caccent!6},
  case/.style={piece=25mm, minimum height=16mm},
  use/.style={->, draw=black!55, line width=.5pt},
  badge/.style={font=\scriptsize\itshape, text=black!60}]
\node[root=62mm] (thm) at (0,0) {\textbf{\cref{thm:upper-large}}: \(\softO(nk^{4/3}/m^{1/3})\), \cref{sec:completion}};
\node[piece=62mm] (bins) at (-3.3,-1.25) {Supplied bins, \cref{wide:sparse}\\[1pt]
  {\scriptsize\color{black!60}\(k\ge\sqrt m\), or \(O(k)\) bins below \(\sqrt m\)}};
\node[piece=62mm] (prim) at (3.3,-1.25) {Common primary period, \cref{wide:primary}\\[1pt]
  {\scriptsize\color{black!60}\(k<\sqrt m\), periodic pattern}};
\node[piece=104mm] (glob) at (-1.3,-2.75) {Window reduction and stored comparisons, \cref{outer:windows};\\
  grid of adjusted scores and its schedule, \cref{grid:section,grid:clock}};
\node[piece=22mm] (long) at (5.4,-2.75) {Long comparisons\\ \cref{wide:common}};
\node[piece=130mm] (near) at (0,-4.1) {Small-cost transfers, \cref{loc:near}: cases by the period \(q\) of the
  compared fragments;\\ \(\softO(D^2\fp^2)\) per group or cell and \(\softO(1+r)\) per call};
\node[case] (strip) at (-5.85,-6.05) {Periodic strips\\ \cref{strip:section}\\[1pt]
  {\scriptsize\color{black!60}\(q>G\)}};
\node[case] (short) at (-2.925,-6.05) {Short periods\\ \cref{short:section}\\[1pt]
  {\scriptsize\color{black!60}\(q\le\min(G,C_0\fp)\)}};
\node[case] (iso) at (0,-6.05) {Exceptional\\ intervals, \cref{loc:selection}\\[1pt]
  {\scriptsize\color{black!60}\(q^2\ge c_*G\)}};
\node[case] (port) at (2.925,-6.05) {Portals\\ \cref{port:transfer}\\[1pt]
  {\scriptsize\color{black!60}other periods}};
\node[case] (unp) at (5.85,-6.05) {No opposing\\ pair, \cref{sec:unpaired}\\[1pt]
  {\scriptsize\color{black!60}no encounter}};
\node[piece=46mm] (env) at (-1.45,-8.3) {Ordered convex envelopes and\\ duration sweeps, \cref{sec:duration}};
\node[piece=30mm] (seam) at (4.4,-8.3) {Shared seams, \cref{seam:section}};
\node[tool=130mm] (tools) at (0,-9.65) {Alignment tools, \cref{sec:pre}: Monge searches; static
  comparisons~\cite{GK25}; products on windows~\cite{GGK25}; periodic alternatives~\cite{CKW20}};
\draw[use] (bins) -- (bins |- thm.south);
\draw[use] (prim) -- (prim |- thm.south);
\draw[use] (glob.north -| bins) -- (bins.south);
\draw[use] (glob.north -| prim) -- (prim.south);
\draw[use] (long.north) -- (long.north |- prim.south);
\draw[use] (near.north -| glob) -- (glob.south);
\foreach \n in {strip,short,iso,port,unp} \draw[use] (\n.north) -- (\n.north |- near.south);
\draw[use] (env.north) -- ++(0,.3) -| (short.south);
\draw[use] (env.north) -- ++(0,.3) -| ([xshift=-3mm]port.south);
\draw[use] (seam.north) -- ++(0,.3) -| ([xshift=3mm]port.south);
\draw[use] (seam.north) -- ++(0,.3) -| (unp.south);
\draw[use] (tools.north -| env) -- (env.south);
\draw[use] (tools.north -| seam) -- (seam.south);
\draw[use] (tools.north -| strip) -- (strip.south);
\end{tikzpicture}
\caption{The structure of \cref{part:upper}. Each box is a section or a statement, and an arrow points
from a result to a result that uses it. The two verification algorithms cover the windows above and below the
square root. Both use the window reduction of \cref{outer:windows} and the grid of adjusted scores of
\cref{grid:section}, which reduce reporting to transfers whose paths have small edit cost, and \cref{loc:near}
handles these transfers by cases on the period \(q\) of the two compared fragments; each case box shows its
condition. The simplest case, few intervals of starts, is not shown. The amber box collects the tools taken from
the literature.}
\label{fig:upper-map}
\end{figure}

\paragraph{Scores on cuts.}
Reverse both strings, so that the starting positions of \(k\)-edit occurrences become ending positions, and group
the candidate endpoints into \emph{bins} of \(k\) consecutive positions. For one bin, we follow the alignment
graph of the pattern and the text from its first row. At a \emph{cut} \(i\) of the pattern, the \emph{score}
\(F_i(v)\) of a diagonal \(v\) in a band \(I\) of \(O(k)\) diagonals is the minimum cost of reaching that diagonal,
capped at \(K=k+1\). Between two cuts, the scores are updated through the distances inside the comparison
(\cref{pre:update}). The vectors \(F_i\) are \(1\)-Lipschitz and nondecreasing along the cuts (\cref{pre:clip}),
and the requested answers are the entries of the last one. Computing every vector would cost \(\Theta(mk)\) per
bin. The algorithm instead keeps a small table at each cut of a balanced binary tree of pattern intervals and
recovers only the scores that the table cannot determine.

\paragraph{A grid of adjusted scores.}
The table uses the two \emph{adjusted coordinates} \(A_i(v)=F_i(v)-v\) and \(B_i(v)=F_i(v)+v\)
(\cref{fig:upper-grid}). Along a cut, \(A_i\) is nonincreasing and \(B_i\) is nondecreasing in \(v\). Along a path,
measured by its input weight plus the cost of the prefix visited so far, both coordinates are nondecreasing,
because an edge costs at least the change of its diagonal. Each coordinate range is divided into cells of \(G\)
levels, for a parameter \(G\le R\) chosen below, and the last level of a cell is a \emph{mark}. For every
\(A\)-mark \(L\), the table at cut \(i\) stores \(\beta_i(L)=\min\{B_i(v):A_i(v)\le L\}\), and symmetrically for the
\(B\)-marks (\cref{grid:entries}). These entries are nondecreasing along the cuts, with total advance \(O(k)\) for
each of the \(O(k/G)\) marks, and hence \(O(k^2/G)\) per bin.

Suppose that an optimal path from cut \(i\) to cut \(j\) crosses an \(A\)-mark, and let \(L\) be the largest such
mark. Then the path ends in the cell just above \(L\), at a \(B\)-level in the interval
\(\fragmentcc{\beta_i(L)}{\beta_j(L)}\), whose length is the advance of the entry. A \emph{crossing list} records
one site per such pair of a mark and a level, so its size is bounded by the advances. The crossing lists are
computed up the tree: a parent copies the list of its right child and propagates the records of its left child
through the right child, requesting only the levels allowed by the tables (\cref{grid:crossings}). A path that
crosses no mark stays in one pair of cells, and its raw cost is \((\Delta A+\Delta B)/2<G\). All the remaining work
is therefore a \emph{small-cost transfer}: a local call that must be exact only for winners of raw cost below
\(G\) (\cref{loc:request}). Scores at a cut that the tables do not determine are read from the completed lists of
earlier nodes, with a rounding rule that bounds the total work of nested requests (\cref{grid:reading}). For short
periods, the weighted calls of many origins are synchronized by a common schedule (\cref{grid:clock}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, line join=round, line cap=round, >={Stealth[length=1.6mm]},
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  lab/.style={inner sep=1.5pt}]
\begin{scope}
\draw[->, black!70] (0,0) -- (6.2,0) node[below left] {diagonal \(v\)};
\draw[->, black!70] (0,0) -- (0,3.3) node[left] {\(F_i(v)\)};
\draw[cmain!80!black, line width=1pt] (0.2,2.6) -- (1.2,1.6) -- (1.6,1.6) -- (2.6,0.6) -- (3.4,0.6)
  -- (4.2,1.4) -- (4.6,1.0) -- (5.8,2.2);
\node[lab, text=cmain!80!black] at (5.4,2.5) {\(1\)-Lipschitz};
\draw[black!45, dashed] (2.6,0.6) -- (2.6,0) node[below, black!70] {\(v_0\)};
\node[font=\small] at (3,-0.9) {(a) Scores on a cut};
\end{scope}
\begin{scope}[xshift=7.6cm]
\fill[cmain!8] (1.5,1.5) rectangle (3.0,3.0);
\foreach \x in {1.5,3.0,4.5} \draw[black!25] (\x,0) -- (\x,4.2);
\foreach \y in {1.5,3.0} \draw[black!25] (0,\y) -- (5.6,\y);
\draw[->, black!70] (0,0) -- (5.8,0) node[below left] {\(A=F-v\)};
\draw[->, black!70] (0,0) -- (0,4.4) node[left] {\(B=F+v\)};
\node[below, black!70] at (1.5,0) {\(L\)};
\draw[crecall!85!black, line width=1pt] (5.2,0.35) -- (4.1,0.6) -- (3.3,1.05) -- (2.2,1.55) -- (1.35,2.1)
  -- (0.6,3.1) -- (0.3,4.0);
\node[lab, text=crecall!85!black, anchor=west] at (4.3,0.95) {cut \(i\)};
\fill[crecall!85!black] (1.35,2.1) circle (1.4pt);
\draw[black!45, dashed] (1.35,2.1) -- (0,2.1) node[left, black!70] {\(\beta_i(L)\)};
\draw[caccent, line width=1.1pt, ->] (0.7,2.3) -- (1.1,2.45) -- (1.9,2.6) -- (2.3,2.85) -- (2.6,2.95);
\fill[caccent] (0.7,2.3) circle (1.4pt);
\node[lab, text=caccent, anchor=south] at (2.0,3.0) {last crossing};
\node[font=\small] at (2.9,-0.9) {(b) Adjusted coordinates and marks};
\end{scope}
\end{tikzpicture}
\caption{The grid of adjusted scores, schematic. (a) The capped scores \(F_i\) on a cut are \(1\)-Lipschitz in the
diagonal \(v\). (b) In the coordinates \(A=F-v\) and \(B=F+v\), a cut is a staircase on which \(A\) decreases and
\(B\) increases with \(v\), and every path moves up and to the right, because an edge costs at least its change
of diagonal. The grid lines are the marks, \(G\) levels apart. For each \(A\)-mark \(L\), the table at cut \(i\)
stores \(\beta_i(L)\), the smallest \(B\) on the cut with \(A\le L\). After its last crossing of a mark, a path
stays in one cell (shaded), so its remaining raw cost is below \(G\).}
\label{fig:upper-grid}
\end{figure}

\paragraph{Filtering and two presentations.}
To evaluate transfers, we need distance matrices of comparisons between pattern fragments and text fragments.
The algorithm verifies a list of \(N\) bins in rounds. A filter in the spirit of Landau and Vishkin keeps only one
furthest reach per group of \(G\) consecutive diagonals. In \(\softO(k^2/G)\) time per bin, it either discards the
bin, which then contains no endpoint of a \(k\)-edit occurrence, or produces a coarse alignment of the pattern
with the text of the bin: exact runs separated by \(O(k)\) explicit \emph{packets} of at most \(G\) columns each
(\cref{outer:filter}). With \(G\asymp N/R^2\) at most \(R\), a round costs \(\softO(Nk^2/G)=\softO(k^2R^2)\)
(\cref{outer:parameters}). If fewer than half of the bins survive, the round restarts with the survivors.
Otherwise, it verifies the middle half of the survivors and keeps the two outer quarters, whose coarse alignments
serve as \emph{anchors}, for the next round. After \(O(\lg k)\) rounds, all bins are processed.

The coarse alignment of a verified bin may have many packets on some part of the pattern, so we never use it
alone. The pattern is cut into \emph{slabs}, and a \emph{slab request} pairs a slab with a verified origin
\(s\). Composing the coarse alignment of \(s\) with those of two anchors along a chain of five alignments
represents the comparison of the request in two ways (\cref{fig:upper-anchors}): the pattern fragment by an image
in the stored comparison of one anchor, and the text fragment by an image in the stored comparison of the other,
each by exact runs with intervening packets (\cref{outer:presentation,outer:anchorchain}). These are the two
\emph{presentations}. The anchors are chosen so that the packet count of the first depends essentially only on
the position in the pattern, and that of the second only on the position in the text; the products of the two
counts then sum to \(\softO(k^2)\) per window for \(k\ge\sqrt m\), and below the square root for the counts
near each \(k\)-block (\cref{wide:anchors}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm, font=\footnotesize, line join=round, >={Stealth[length=1.6mm]},
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  lab/.style={font=\scriptsize, text=black!70},
  frag/.style={draw=black!60, fill=white, line width=.5pt, minimum width=8mm, minimum height=3mm, inner sep=0pt},
  chainstep/.style={->, black!60, line width=.6pt, shorten >=1pt, shorten <=1pt},
  brace/.style={decorate, decoration={brace, amplitude=4pt}, line width=.6pt}]
\node[frag, fill=cmain!20] (n1) at (0,1.9) {};
\node[frag] (n2) at (2.5,0) {};
\node[frag] (n3) at (5.0,1.9) {};
\node[frag] (n4) at (7.5,0) {};
\node[frag, fill=cmain!20] (n5) at (10.0,1.9) {};
\node[frag, fill=crecall!18] (n6) at (12.5,0) {};
\node[lab, above=1pt] at (n1.north) {\(X_0\) at \(x\)};
\node[lab, below=1pt] at (n2.south) {\(Y_0\) at \(x+s_1\)};
\node[lab, above=1pt] at (n3.north) {\(X_0\) at \(x+s_1-s_2\)};
\node[lab, below=1pt] at (n4.south) {\(Y_0\) at \(x+s+s_1-s_2\)};
\node[lab, above=1pt] at (n5.north) {\(X_0\) at \(x+s-s_2\)};
\node[lab, below=1pt] at (n6.south) {\(Y_0\) at \(x+s\)};
\draw[chainstep] (n1.south east) -- node[lab, above right=-1pt, align=left] {1: \(A_{s_1}\)\\[-1pt] \(\approx A_i\) packets} (n2.north west);
\draw[chainstep] (n2.north east) -- node[lab, below right=-1pt] {2: \(A_{s_2}^{-1}\)} (n3.south west);
\draw[chainstep] (n3.south east) -- node[lab, above right=-1pt] {3: \(A_s\)} (n4.north west);
\draw[chainstep] (n4.north east) -- node[lab, below right=-1pt] {4: \(A_{s_1}^{-1}\)} (n5.south west);
\draw[chainstep] (n5.south east) -- node[lab, above right=-1pt, align=left] {5: \(A_{s_2}\)\\[-1pt] \(\approx C_j\) packets} (n6.north west);
\draw[brace, draw=cmain!80!black] (-.4,2.75) -- node[above=5pt, lab, text=cmain!80!black]
  {pattern presentation: steps 1--4 map the pattern fragment to an image at \(x+s-s_2\)} (10.4,2.75);
\draw[brace, draw=crecall!85!black] (12.9,-.85) -- node[below=5pt, lab, text=crecall!85!black]
  {text presentation: steps 2--5, reversed, map the text fragment to an image at \(x+s_1\)} (2.1,-.85);
\end{tikzpicture}
\caption{The chain of five coarse alignments behind the two presentations of a slab request, with the fragments
in the order of the chain rather than of their positions. The request compares the pattern fragment at \(x\)
(first box) with the text fragment at \(x+s\) (last box) for an origin \(s\).
The coarse alignments \(A_{s_1}\) and \(A_{s_2}\) of two anchors and \(A_s\) map fragments between the two
strings; Part~I writes \(r\) and \(q\) for \(s_1\) and \(s_2\). Steps 1--4 map the pattern fragment to an image
at \(x+s-s_2\), which faces the text fragment in the stored comparison of anchor \(s_2\) (step 5). Steps 2--5,
reversed, map the text fragment to an image at \(x+s_1\), which faces the pattern fragment in the stored
comparison of anchor \(s_1\) (step 1). The packets of step 1 depend only on the pattern position, those of step 5
only on the text position, and the middle steps contribute \(O(k/N)\) on average.}
\label{fig:upper-anchors}
\end{figure}

\paragraph{Stored comparisons and opposing pairs.}
For each anchor, the algorithm prepares static comparisons of the pattern with the text around the anchor's
diagonal, with a mesh of cuts of pitch \(p=\lceil R\rceil\) and \(\softO(k/R)\) further prescribed positions in
each neighborhood of length \(O(k)\) (\cref{outer:hierarchy}). They expose the boundary distances of every
canonical rectangle and cost \(\softO(k^2/R)\) per neighborhood, that is \(\softO(mk/R)\) per anchor. This is
affordable because the exact hierarchical structures of~\cite{GK25} are transported along an approximate
self-translation of the pattern instead of being rebuilt for every neighborhood. On each literal axis, the
algorithm also tags \(p\) consecutive positions at every multiple of \(p^2\); whatever the translation of a
presentation, every tagged run contains one position that lands on the mesh. Trimming every exact run to its
extreme such positions leaves \emph{patches} of length \(O(R^2)\) on one axis and pieces of length \(O(R)\) on the
other, the packets and the trimmed ends of runs (\cref{outer:pairs}). Rectangles that contain a clean run are
crops of stored comparisons. Only a patch facing a piece, an \emph{opposing pair}, needs a new rectangle, of size
\(O(R^2)\times O(R)\), at cost \(\softO(R^2)\) (\cref{outer:install}), and the products of the packet counts bound
the number of such pairs.

\paragraph{Where the exponent comes from.}
Two costs fix \(R\) (\cref{fig:upper-balance}). Meshes of pitch \(p\) cost about \(mk/p\) per anchor, and
opposing pairs, with patches of length about \(p^2\), cost about \(p^2\) each, for about \(k^2p^2\) in total.
The two balance at \(p^3=m/k\), that is, at \(p=R\), where both equal \(mk/R=k^2R^2\). The filter agrees with
this choice, since its packets have length \(G\le R\). Transfers use comparisons of two kinds: \emph{groups},
which consist of whole slabs and serve many origins at once through a common text crop, and individual
\emph{cells}, which are pieces of a single slab request (\cref{outer:grids}). Each has a parameter \(\fp\) that
bounds the number of packets on its cheaper axis, and its small-cost transfers may spend \(\softO(D^2\fp^2)\) once,
where \(D=G\) for a group and \(D=R\) for a small cell, and \(\softO(1+r)\) per call at \(r\) adjusted levels
(\cref{loc:near}). Over a window, these budgets sum to \(\softO(k^2R^2)\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=13cm, y=3.6cm, font=\footnotesize, line join=round, >={Stealth[length=1.8mm]},
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  lab/.style={font=\scriptsize, text=black!70}]
\draw[->, black!65] (0,0) -- (.56,0) node[right, lab] {mesh pitch \(p\)};
\draw[->, black!65] (0,0) -- (0,1.15) node[above, lab] {cost per window};
\foreach \t/\l in {0/{1}, .33333/{R=(m/k)^{1/3}}, .5/{(m/k)^{1/2}}} \draw[black!65] (\t,0) -- (\t,-.03) node[below] {\(\l\)};
\foreach \t/\l in {0/{k^2}, .66667/{mk/R}, 1/{mk}} \draw[black!65] (0,\t) -- (-.008,\t) node[left] {\(\l\)};
\draw[black!35, densely dashed] (0,1) -- (.5,1);
\node[lab, anchor=south east] at (.5,1) {Landau and Vishkin: \(mk\)};
\draw[crecall!85!black, line width=.9pt] (0,1) -- (.5,.5);
\draw[cstd!85!black, line width=.9pt] (0,0) -- (.5,1);
\draw[cmain, line width=2.6pt, opacity=.45] (0,1) -- (1/3,2/3) -- (.5,1);
\draw[black!35, densely dotted] (1/3,0) -- (1/3,2/3) -- (0,2/3);
\fill[caccent] (1/3,2/3) circle (2pt);
\node[lab, text=crecall!85!black, anchor=north east, rotate=-15.5] at (.49,.52) {meshes: \(mk/p\)};
\node[lab, text=cstd!85!black, anchor=north west, rotate=29.0] at (.1,.205) {opposing pairs: \(k^2p^2\)};
\node[lab, text=caccent!90!black, anchor=south east] at (.3,.75) {\(p^3=m/k\)};
\end{tikzpicture}
\caption{Where the exponent comes from, on logarithmic axes. Stored comparisons with meshes of pitch \(p\) cost
about \(mk/p\) per window, and opposing pairs, each a patch of length about \(p^2\) against a piece of length
about \(p\), cost about \(p^2\) each, \(k^2p^2\) in total. The larger of the two (purple) is smallest at
\(p=R=(m/k)^{1/3}\), where both equal \(mk/R=k^2R^2\). The filter is consistent with this choice: its packets
have length \(G\lesssim R\).}
\label{fig:upper-balance}
\end{figure}

\paragraph{Small-cost transfers and periodicity.}
A local call asks for the contributions of paths of raw cost below \(t=G\) between a pattern fragment \(X\) of
length \(u\) and a text fragment \(Y\) of length \(O(u)\), at \(1+r\) adjusted levels. The structural dichotomy
of~\cite{CKW20} (\cref{pre:structure}) gives one of two outcomes in \(\softO(t^2)\) time. Either the starting
positions of all fragments of \(Y\) within distance \(t\) of \(X\) lie in \(O(t)\) short intervals, and strips of
width \(O(t)\) through the stored matrices handle them; or there is a primitive string \(Q\) of length \(q\), and
alignments of cost \(O(t)\) of \(X\) and of a crop of \(Y\) to substrings of \(Q^\infty\). We call these
alignments \emph{guides} and their edits \emph{marks}. Through the guides, every vertex of the alignment graph gets
a reference offset. A \emph{contact} is a vertex at which the two guides place both positions at the same phase
of \(Q\), and its \emph{rail} is its reference offset divided by \(q\) (\cref{fig:upper-rails}(a)). A path of cost
\(O(t)\) changes its reference offset by \(O(t)\) in total, so it changes rails \(O(t/q)\) times. The cases depend
on \(q\) (\cref{loc:centers,loc:periods}).
\begin{itemize}
\item If \(q>G\), periodic strips are used (\cref{strip:section}). Away from marks, the scores on a cut form the
lower envelope of unit tents at the in-phase diagonals, one score per rail (\cref{fig:upper-rails}(b)), so a
strip of width \(w\) needs \(O(1+w/q)\) numbers per cut instead of \(w\).
\item If \(q\le\min(G,C_0\fp)\) for a large constant \(C_0\), one structure per pair of words, built once in
\(\softO(t^2q^2)\) time, answers each batch of singleton sources in \(\softO(t^2q)\) time plus the batch size (\cref{short:section}). Along exact periodic pieces it
keeps one score per period, and it represents score vectors by ordered convex envelopes (\cref{sec:duration}).
\item The intermediate periods \(C_0\fp<q\le G\) are the core of the algorithm. If \(r\ge G\fp/q\), an ordinary
strip at each of the constantly many centers of a call is affordable. Otherwise, every required witness has
adjusted cost at most \(G\fp/q\), and so it makes only few unfavorable rail changes.
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, line join=round, >={Stealth[length=1.6mm]},
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  lab/.style={font=\scriptsize, text=black!70},
  rail/.style={draw=black!25, line width=.45pt},
  pan/.style={font=\footnotesize\bfseries, anchor=west},
  gmark/.style={draw=caccent, line width=.8pt}]
\node[pan] at (-.6,.5) {(a)};
\begin{scope}
\clip (0,0) rectangle (6.4,-4.6);
\foreach \i in {-5,...,6} \draw[rail] (.4+1.1*\i,0) -- (.4+1.1*\i+4.6,-4.6);
\end{scope}
\draw[black!55] (0,0) rectangle (6.4,-4.6);
\foreach \i in {0,...,5} \node[lab, above] at (\i*1.1+.4,0) {\(\i\)};
\node[lab, anchor=south west] at (6.4,0) {rail};
\node[lab, anchor=north] at (3.2,-4.65) {text, in reference coordinates};
\node[lab, anchor=south, rotate=90] at (-.15,-2.3) {pattern, in reference coordinates};
\draw[gmark] (-.1,-2.55) -- (.1,-2.35) (-.1,-2.35) -- (.1,-2.55);
\draw[gmark] (4.85,.1) -- (5.05,-.1) (4.85,-.1) -- (5.05,.1);
\node[lab, text=caccent!90!black, anchor=west, fill=white, inner sep=1pt] at (.15,-2.45) {mark};
\draw[cmain!85!black, line width=1.2pt]
  (.4,0) -- (1.6,-1.2) -- (2.7,-1.2) -- (3.45,-1.95) -- (4.55,-1.95) -- (6.4,-3.8);
\foreach \x/\y in {1.0/.6,1.6/1.2,2.7/1.2,3.1/1.6,4.55/1.95,5.5/2.9}
  \fill[cmain!85!black] (\x,-\y) circle (1.3pt);
\node[lab, text=cmain!85!black, align=left, anchor=west, fill=white, inner sep=1pt] at (2.2,-.45) {favorable changes\\ of rail};
\draw[black!45, line width=.35pt] (2.3,-.85) -- (2.2,-1.15);
\node[lab, text=cmain!85!black, anchor=west, fill=white, inner sep=1pt] at (4.3,-3.85) {contacts};
\draw[black!45, line width=.35pt] (4.9,-3.7) -- (5.45,-3.0);
\begin{scope}[xshift=7.6cm, yshift=-4.3cm]
\node[pan] at (-.6,4.8) {(b)};
\draw[->, black!60] (0,0) -- (7.0,0) node[above left, lab] {diagonals};
\draw[->, black!60] (0,0) -- (0,3.8) node[right, lab] {score on a cut};
\foreach \x/\l in {.5/-1,1.7/0,2.9/1,4.1/2,5.3/3,6.5/4} {
  \draw[black!25, densely dotted] (\x,0) -- (\x,3.4);
  \node[lab, below] at (\x,0) {\(\l\)};
}
\fill[caccent!15] (4.6,.45) rectangle (5.9,3.35);
\def\pts{.5/1.9,1.7/1.1,2.9/1.7,4.1/1.2,5.3/2.0,6.5/2.6}
\draw[cmain!85!black, line width=.9pt]
  (.5,1.9) -- (.7,2.1) -- (1.7,1.1) -- (2.6,2.0) -- (2.9,1.7) -- (3.25,2.05) -- (4.1,1.2)
  -- (5.1,2.2) -- (5.3,2.0) -- (6.2,2.9) -- (6.5,2.6);
\foreach \x/\y in \pts \fill[cmain!85!black] (\x,\y) circle (1.5pt);
\draw[gmark] (5.25,-.45) -- (5.45,-.25) (5.25,-.25) -- (5.45,-.45);
\node[lab, text=caccent!90!black, align=center, anchor=south] at (5.25,3.35) {near a mark:\\ error \(O(e)\)};
\node[lab, text=cmain!85!black, align=left, anchor=west] at (.2,3.25) {one score per rail;\\ slopes \(\pm1\) between};
\node[lab, anchor=north] at (3.5,-.4) {in-phase diagonals, one per rail};
\end{scope}
\end{tikzpicture}
\caption{Periodic comparisons, schematic. (a) The guides align the pattern fragment and the text fragment to
\(Q^\infty\), and a path of the alignment graph is drawn in their reference coordinates. Its \emph{contacts}
(dots) lie on \emph{rails}, the diagonals whose reference offset is a multiple of \(q\). A path of cost \(O(t)\)
changes rails \(O(t/q)\) times; across free portions, a change in the favorable direction costs nothing in
adjusted cost. Marks are the edits of the guides. (b) Away from marks, the scores on a cut are determined by one
score per rail: between consecutive in-phase diagonals \(a\) and \(b\), the score at \(j\) equals
\(\min(F(a)+j-a,\,F(b)+b-j)\), up to an error proportional to the number \(e\) of nearby marks.}
\label{fig:upper-rails}
\end{figure}

\paragraph{Intermediate periods.}
The sign \(\sigma\) of the call fixes a \emph{favorable} direction of rail changes. For \(\sigma=1\), a portion of
the pattern is \emph{free} if its guide embeds it into its reference as a subsequence, and a portion of the text
is free if its reference embeds into it; the roles swap for \(\sigma=-1\). Across free portions, a path moves
from a contact to a contact on a later rail at zero adjusted cost. Obstacles to this motion are \emph{heavy}
blocks, which contain many marks, and \emph{failures}, light blocks that are not free; only few failures facing a
pure neighborhood can matter for a witness of small adjusted cost (\cref{loc:failures}), and these are selected
(\cref{loc:select}). If \(q^2\ge c_*G\) for a small constant \(c_*\), the selected exceptions are far apart, and
the centers that bring an exception near an opposing mark are excluded and handled by ordinary strips
(\cref{loc:isolated}). The remaining centers have no opposing pair, and their whole middle is a single stretch,
handled as described below (\cref{sec:unpaired}).

\paragraph{Encounters, seams and portals.}
If \(q^2<c_*G\), the exceptions have scale only \(q^2\), and excluding every center that brings an exception near
an opposing mark would be too expensive. The algorithm keeps the centers with \(O(L)\) such pairs, where
\(L=1+G\fp/q\). Exceptions closer than a constant times \(q^2\) are merged into \emph{joined intervals}, and a path
that traverses a joined interval on one axis while it passes an opposing mark or joined interval is in an
\emph{encounter} (\cref{fig:upper-portals}). The comparison is cut by \(\softO(\fp)\) \emph{seams}, fixed positions
of one guide in free light buffers, facing pure portions of the other guide (\cref{seam:selection}). A
\emph{gate} is a vertex of a seam on a rail, and a \emph{factor} is the comparison between two consecutive seams.
Outside encounters, a path consists of \emph{stretches}.
\begin{itemize}
\item A \emph{good} stretch can be rerouted through gates. The choices of how many periods each side spends in
each piece combine by a \emph{duration sweep}, a dynamic program over the boundaries of the pieces whose states
are convex profiles in ordered convex envelopes. Its penalty \(2q\max(0,A-B)\) for durations \(A\) and \(B\) on
the two sides vanishes in the favorable direction (\cref{lem:duration-sweep}).
\item A \emph{bad} stretch moves back by \(a_-\ge1\) rails in total and cannot be rerouted. Comparing it with the
guide routes on the rails of its two ends shows that the safe prefix scores drop by at least \(a_-q/2\) between two
gates on \emph{every} seam inside the stretch, wherever the path crosses it (\cref{port:drops}). The algorithm
therefore searches each seam only at the levels \(b+iq/2\) below the cap, \(O((1+r)/q)\) of them, and computes
exact distances only inside the marked brackets around the few drops (\cref{port:level-search,pre:bracket}).
\end{itemize}
Encounters are crossed through \emph{portals}, the rail vertices at the ends of a joined interval that lie close
to a possible opposing event. For each entrance portal, the algorithm keeps one attaining input gate with its
weight, which serves every continuation by the triangle inequality, and a single exact weighted search from these
representatives reaches all exit portals of the factor (\cref{port:representative,lem:boundary-sites}). For this
to be efficient, the same seams must serve many centers and many requests. Seams are placed on clean runs of the
stored comparisons, where a presentation is a translation, and canonical guides make all requests agree near a
shared cut. An \(O(k)\) neighborhood then needs only \(\softO(k/R)\) seam and portal lines, so these distances
cost \(\softO(k^2/R)\) per neighborhood (\cref{seam:section,seam:coordinates}). Centers without an opposing pair
have no encounter, and their whole middle is a single stretch: one convex kernel if it is good, and a drop at the
first seam if it is bad (\cref{sec:unpaired}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.92cm, y=.82cm, font=\footnotesize, line join=round, >={Stealth[length=1.6mm]},
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  lab/.style={font=\scriptsize, text=black!70},
  rail/.style={draw=black!22, line width=.45pt},
  seam/.style={draw=cmain!70!black, line width=.9pt},
  portal/.style={circle, fill=caccent, inner sep=0pt, minimum size=4.4pt},
  gate/.style={circle, fill=cmain!70!black, inner sep=0pt, minimum size=3.4pt}]
\begin{scope}
\clip (0,0) rectangle (11,-7.8);
\foreach \i in {-7,...,9} \draw[rail] (1.1*\i,0) -- (1.1*\i+7.8,-7.8);
\end{scope}
\draw[black!50] (0,0) rectangle (11,-7.8);
\fill[black!12, fill opacity=.6] (0,-3.0) rectangle (11,-4.4);
\draw[black!45, densely dashed] (0,-3.0) -- (11,-3.0) (0,-4.4) -- (11,-4.4);
\node[lab, anchor=west, fill=black!9, inner sep=1pt] at (.1,-3.7) {joined interval \(U\)};
\draw[caccent, line width=.8pt] (6.0,0) -- (6.0,-7.8);
\node[lab, text=caccent!90!black, anchor=south] at (6.0,0) {opposing mark \(\nu\)};
\foreach \y in {.9,2.3,5.2,6.7} {
  \draw[seam] (0,-\y) -- (11,-\y);
  \foreach \i in {-5,...,9} {
    \pgfmathsetmacro{\gx}{\y+1.1*\i}
    \ifdim\gx pt>0pt \ifdim\gx pt<11pt \node[gate] at (\gx,-\y) {}; \fi\fi
  }
}
\node[lab, text=cmain!70!black, anchor=east] at (0,-.9) {seams};
\foreach \x in {5.2,6.3} \node[portal] at (\x,-3.0) {};
\foreach \x in {5.5,6.6} \node[portal] at (\x,-4.4) {};
\draw[cstd!75!black, line width=1.2pt]
  (.2,0) -- (1.6,-1.4) -- (2.7,-1.4) -- (4.1,-2.8) -- (4.6,-2.8) -- (4.8,-3.0);
\draw[cstd!75!black, line width=1.2pt]
  (8.3,-6.1) -- (8.3,-6.6) -- (8.4,-7.3) -- (8.9,-7.8);
\draw[caccent, line width=1.2pt]
  (8.3,-6.1) -- (8.3,-6.6) -- (8.4,-7.3);
\draw[cstd!75!black, line width=1.2pt]
  (6.6,-4.4) -- (8.3,-6.1);
\draw[cstd!75!black, line width=1.2pt, rounded corners=2pt]
  (5.2,-3.0) -- (5.45,-3.4) -- (5.8,-3.3) -- (6.05,-3.65) -- (6.35,-3.6) -- (6.45,-4.0) -- (6.6,-4.4);
\draw[cstd!75!black, line width=1.2pt] (4.8,-3.0) -- (5.2,-3.0);
\node[portal] at (5.2,-3.0) {};
\node[portal] at (6.6,-4.4) {};
\node[lab, anchor=west, align=left, fill=white, inner sep=1pt] at (7.3,-3.7) {encounter, entered and\\ left through portals};
\node[lab, anchor=west, text=cstd!75!black, fill=white, inner sep=1pt] at (3.2,-1.4) {good stretch: through gates};
\node[lab, anchor=east, text=caccent!90!black, fill=white, inner sep=1pt] at (8.15,-7.55) {bad stretch};
\fill (8.3,-6.1) circle (1.4pt) node[lab, right, black] {\(A\)};
\fill (8.4,-7.3) circle (1.4pt) node[lab, right, black] {\(B\)};
\draw[black!55, densely dashed] (8.3,-6.1) -- (8.9,-6.7);
\draw[black!55, densely dashed] (7.8,-6.7) -- (8.4,-7.3);
\node[portal, fill=black, minimum size=3.6pt, label={[lab, black]below:{\(v_-\)}}] at (7.8,-6.7) {};
\node[portal, fill=black, minimum size=3.6pt, label={[lab, black]above right:{\(v_+\)}}] at (8.9,-6.7) {};
\node[lab, anchor=west, align=left, fill=white, inner sep=1pt] at (9.2,-7.25) {drop \(\ge a_-q/2\)\\ between \(v_-\) and \(v_+\)};
\end{tikzpicture}
\caption{Seams and portals in reference coordinates, schematic. Rails are grey, seams are horizontal (purple),
and gates are the vertices of seams on rails. A path (green) crosses seams at gates in its good stretches. Where
it traverses the joined interval \(U\) while it passes the opposing mark \(\nu\), it is in an encounter, which it
enters and leaves through portals, the rail vertices at the ends of \(U\) close to \(\nu\). The bad stretch from
\(A\) to \(B\) moves back by \(a_-\) rails and crosses the seam between rails. Comparing it with the guide routes
from \(A\) on its rail and to \(B\) on its rail (dashed) shows that safe prefix scores drop by at least \(a_-q/2\)
between the gates \(v_-\) and \(v_+\) on every seam inside the stretch.}
\label{fig:upper-portals}
\end{figure}

\paragraph{Thresholds below the square root.}
For \(m^{2/5}\le k<\sqrt m\), a window has \(m/k>k\) bins, too many to verify one by one. The dichotomy
of~\cite{CKW20} is applied once to the whole pattern at threshold \(k\) (\cref{sec:completion}). If it supplies
\(O(k)\) bins, these are verified as above; slabs then have length \(\Theta(m/k)\), longer than \(k\), and the
anchors are selected on two grids, a coarse one of slabs and a fine one of \(k\)-blocks, so that the counts that
pay for opposing pairs are those near each block (\cref{wide:sparse}). Otherwise, the pattern and a text crop are
close to a common periodic word \(Q_0\), and the \(O(m/k)\) translations of \(Q_0\) that can carry an
occurrence are verified together: one tree of pattern cuts and one schedule serve all of them, ordinary strips
are shared through runs of consecutive cuts, and the seams are repeated on the primary reference and selected by
one shifted dyadic grid (\cref{wide:primary}). Both cases use products on long comparisons
(\cref{wide:common}). The two cases need \(k\) larger than a constant times \(R^2\), that is, \(k\gtrsim m^{2/5}\);
for \(k\) close to \(m^{2/5}\), the algorithm runs at a slightly larger threshold \(k'=O(k)\) and keeps the scores
at most \(k\).

\FloatBarrier

\subsection{The Lower Bound}\label{sec:overview-lower}

\Cref{part:lower} reduces \(4\)-OV with two \emph{long} lists of \(M\) vectors and two \emph{short} lists of
\(A\approx M^{1/3}\) vectors to the decision version on binary strings with \(n=2m\) and \(k\approx M\approx\sqrt m\);
\cref{part:lower} writes \(R\) and \(D\) for \(M\) and \(A\). In this overview, we ignore factors polynomial in
the dimension \(d\) and logarithmic in \(M\). The construction has two layers. A coarse layer of \emph{rows}
forces every cheap alignment to change its row offset exactly once, by one row, and to do so without
substitutions or deletions. A fine layer of \emph{tokens} turns the question whether this change fits into a
count, which depends on the four lists only through their orthogonality.

\paragraph{Tokens and greedy embeddings.}
Both strings are concatenations of \emph{tokens}. A token consists of a delimiter \(\lb^{2L+1}\) and a body
that starts with \(\la\) and contains at most \(2L\) letters \(\lb\); the body ends with a short
\emph{payload}, which distinguishes the kinds of tokens. Since the delimiter alone has more letters \(\lb\) than
the rest of any token, an alignment maps the fully matched tokens of one string to tokens of the other in
increasing order (\cref{lb:lem:counting}). Every token is a subsequence of any two consecutive tokens, and it
is a subsequence of a single token exactly when its payload is a subsequence of that token's payload
(\cref{lb:lem:onetwo}). Consequently, a string of tokens embeds into another as a subsequence if and only if
the greedy embedding does, which spends one text token on a pattern token that fits into it and two otherwise
(\cref{lb:cor:greedy}). Whether an embedding exists thus becomes a counting question. \emph{Ordinary} tokens,
with an empty payload, always take one text token, and the \emph{heavy} tokens of the pattern always take two.
The payloads of the \emph{rich} tokens are codes chosen so that a rich token fits into a single different
rich token exactly when the two form a prescribed pair, called a \emph{cross}.

\paragraph{Rows and the threshold.}
Both strings consist of \emph{rows}, built from one template of tokens; \cref{fig:lower-rows} shows their
arrangement. A text row has length \(\tau\approx A^3\). It carries a vector \(b\) of the second long list
through the positions of \(d\) omitted tokens. An \emph{active} pattern row carries a vector \(a\) of the
first long list through the positions of \(d\) heavy tokens, and an \emph{inactive} pattern row carries no
vector. Every row ends with the same block of distinct \emph{filler} tokens. Aligning a pattern row with a
text row costs at least a fixed number of edits, the \emph{baseline} of the pattern row, which is attained by
deleting the surplus tokens and letters of the pattern row. The pattern consists of inactive rows, a block of
active rows, one for each vector of the first long list and some for margins, more inactive rows, and padding
rows that copy text rows exactly. The text rows carry the vectors of the second long list cyclically. The
threshold \(k\) is the total baseline of the pattern rows plus slightly less than one row length. There is one
active row per long-list vector, so \(k\ge M\); the construction keeps \(k\approx M\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.1cm, y=1cm, font=\footnotesize, line join=round,
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  rowbox/.style={draw=black!60, line width=.45pt},
  act/.style={rowbox, fill=cmain!12},
  inact/.style={rowbox, fill=white},
  txt/.style={rowbox, fill=white},
  fill block/.style={fill=black!30, draw=none},
  anchor line/.style={draw=crecall!85!black, line width=.7pt},
  brace/.style={decorate, decoration={brace, amplitude=3pt}, draw=black!55, line width=.4pt},
  lab/.style={font=\scriptsize, text=black!70}]
\foreach \i in {0,...,12} {
  \draw[txt] (\i,0) rectangle (\i+1,.42);
  \fill[fill block] (\i+.8,0) rectangle (\i+1,.42);
}
\foreach \i/\s in {0/inact,1/inact,2/act,3/act} {
  \draw[\s] (\i,2.6) rectangle (\i+1,3.02);
  \fill[fill block] (\i+.8,2.6) rectangle (\i+1,3.02);
}
\foreach \j in {0,...,3} {
  \pgfmathsetmacro{\xa}{4+1.25*\j}
  \pgfmathsetmacro{\xb}{4+1.25*(\j+1)}
  \ifnum\j>0 \ifnum\j<3 \draw[rowbox, fill=caccent!22] (\xa,2.6) rectangle (\xb,3.02);
    \else \draw[act] (\xa,2.6) rectangle (\xb,3.02); \fi \else \draw[act] (\xa,2.6) rectangle (\xb,3.02); \fi
  \fill[fill block] (\xb-.25,2.6) rectangle (\xb,3.02);
}
\node[lab, text=caccent!90!black] at (6.375,2.81) {test rows};
\foreach \i/\s in {9/act,10/act,11/inact,12/inact} {
  \draw[\s] (\i,2.6) rectangle (\i+1,3.02);
  \fill[fill block] (\i+.8,2.6) rectangle (\i+1,3.02);
}
\fill[caccent!8] (4,.42) rectangle (9,2.6);
\draw[caccent, line width=.9pt] (4,.42) -- (4,2.6);
\draw[caccent, line width=.9pt] (9,.42) -- (9,2.6);
\node[align=center, text=caccent!90!black] at (6.5,1.51)
  {change of offset:\\ \(J\approx A^2\) pattern rows\\ into \(J+1\) text rows,\\ insertions only};
\foreach \x in {2,3} \draw[anchor line] (\x-.1,.42) -- (\x-.1,2.6);
\foreach \x in {11,12,13} \draw[anchor line] (\x-.1,.42) -- (\x-.1,2.6);
\node[lab, align=center] at (.85,1.51) {offset \(\Delta\)\\ \(\equiv0\pmod 3\)};
\node[lab, align=center] at (10.0,1.51) {offset \(\Delta+1\)\\ \(\equiv1\pmod 3\)};
\draw[brace] (0,3.12) -- (2,3.12) node[midway, above=3pt, lab] {inactive, guard \(\iv{3\mid i}\)};
\draw[brace] (2,3.12) -- (11,3.12) node[midway, above=3pt, lab] {active rows, carrying the vectors of the first long list};
\draw[brace] (11,3.12) -- (13,3.12) node[midway, above=3pt, lab] {inactive, guard \(\iv{3\mid i+1}\)};
\draw[brace] (13,-.1) -- (0,-.1) node[midway, below=3pt, lab]
  {text rows of length \(\tau\approx A^3\) with guard \(\iv{3\mid i'}\), carrying the vectors of the second long list};
\node[lab, anchor=east] at (-.08,2.81) {\(P\)};
\node[lab, anchor=east] at (-.08,.21) {\(T\)};
\end{tikzpicture}
\caption{The shape of a cheap alignment in the reduction, not to scale. Both strings consist of rows, each
ending with the same block of filler tokens (grey). Outside one window, the alignment matches a filler of
every pattern row with the same filler of a text row (blue lines), which fixes the offset, and pays exactly
the baseline of the row. The threshold leaves less than one row length on top of the baselines. The guards
force the offset to be \(0\) modulo \(3\) on the left and \(1\) modulo \(3\) on the right, so it changes once, by
one row, in a window of \(J\approx A^2\) active pattern rows (orange). There the pattern part must be a
subsequence of the text part, and this happens exactly when one of the test rows saves a token.}
\label{fig:lower-rows}
\end{figure}

\paragraph{One change of offset.}
Whenever an alignment matches two consecutive fillers without edits, it matches a filler of a pattern row with
the same filler of a text row; the difference of the two row indices is the \emph{offset} there. Since the
fillers are distinct and the bodies are prefix-free, a block of fillers without such an \emph{anchor} costs
many edits, so the offset is defined at all but a few rows. Between two anchors with offsets differing by
\(\mu\), the alignment stretches pattern rows over text rows whose total length differs by about \(\mu\tau\).
The threshold leaves less than \(\tau\) on top of the baselines, so the offset changes at most once, by one
row. The \emph{guards} are the residues modulo three of the row indices, encoded by omitting one of two
tokens. They force the offset to be \(0\) modulo \(3\) at the beginning and \(1\) modulo \(3\) at the end, so the
change happens, by \(+1\). Inside the change, the pattern rows no longer pay their baselines, while the text
part is about one row longer than the pattern part. Balancing these two shows that the change spans at least
\(J\approx A^2\) pattern rows, and that if it spans exactly \(J\) rows, they are active and the change uses
neither substitutions nor deletions. Its pattern part is then a subsequence of its text part
(\cref{lb:prop:offset}). A potential function of the displacement defined below excludes longer changes
(\cref{lb:lem:length}).

\paragraph{Reading the short lists.}
Consider the greedy embedding of the \(J\) rows of the change into \(J+1\) text rows. Its
\emph{displacement} measures how far the embedding has advanced in the text, relative to the start of the text
row aligned with the current pattern row. Every row advances the displacement by a nominal amount, and the
template is calibrated so that the \(J\) rows end one token too late if every row advances by exactly that
amount: the change fits exactly when one row saves an extra token. The \(A^2\) middle rows of the change are
\emph{test rows}, one for each pair \((u,v)\) of indices of the two short lists. In every row, each of the
\(2d\) \emph{layers} contains \(A\) \emph{source} tokens, spaced \(A\) target clusters apart, and \(A\) clusters
of \emph{target} tokens. The displacement moves by one cluster per test row, so in test row \(t=uA+v\) source
\(u\) of every layer faces target cluster \(v\) of the aligned text row, like the scale of a vernier
(\cref{fig:lower-test}(a)). Within the cluster of coordinate \(z\), a heavy token before the sources (when
\(a[z]=1\)) and an omitted token before the targets (when \(b[z]=1\)) each move the faced slot by one, and the
payloads make the source fit unless it faces the slot reached when both bits are \(1\) and also
\(c_u[z]=e_v[z]=1\) (\cref{fig:lower-test}(b)). A coordinate where all four bits are \(1\) thus makes the source
miss and costs one token. A \emph{reset} layer after each coordinate turns the offset of the faced slot into a
three-state automaton, so that every later coordinate collects exactly one \emph{hit} regardless of its bits
(\cref{fig:lower-test}(c)). Hence a test row collects one hit fewer than the number of coordinates unless
\(a\), \(b\), \(c_u\) and \(e_v\) are orthogonal, and the change fits exactly when some test row tests an
orthogonal quadruple (\cref{lb:prop:test}). The position and the offset of the change select the long-list
vectors that the test rows pair, so every quadruple is tested by some cheap alignment
(\cref{lb:lem:completeness}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, line join=round, >={Stealth[length=1.6mm]},
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  src/.style={draw=cmain!80!black, fill=cmain!15, line width=.5pt, minimum width=3.4mm, minimum height=3mm,
    inner sep=0pt},
  tgt/.style={draw=crecall!85!black, fill=crecall!12, line width=.5pt, minimum width=5mm,
    minimum height=3mm, inner sep=0pt},
  slot/.style={draw=black!55, fill=white, line width=.45pt, minimum width=4.6mm, minimum height=4mm,
    inner sep=0pt},
  state/.style={circle, draw=black!65, line width=.6pt, minimum size=7mm, inner sep=0pt},
  lab/.style={font=\scriptsize, text=black!70},
  pan/.style={font=\footnotesize\bfseries, anchor=west}]
\node[pan] at (-.2,3.3) {(a)};
\draw[black!45, line width=.6pt] (0,2.4) -- (5.3,2.4);
\node[lab, anchor=west] at (.3,3.3) {sources of one layer in a pattern row};
\foreach \x/\u in {.5/2, 2.9/1, 5.0/0} {
  \node[src] (s\u) at (\x,2.4) {};
  \node[lab, above=1pt] at (s\u.north) {\(u=\u\)};
}
\draw[black!45, line width=.6pt] (2.2,0) -- (7.6,0);
\foreach \x/\v in {4.6/0, 5.4/1, 6.2/2} {
  \node[tgt] (t\v) at (\x,0) {};
  \node[lab, below=1pt] at (t\v.south) {\(\v\)};
}
\node[lab, anchor=north, align=center] at (4.9,-.45) {target clusters \(v\) in the aligned text row;\\ {\color{caccent!90!black}test row \(t=uA+v\) with \(u=v=1\)}};
\draw[->, black!50, line width=.5pt, densely dashed] (s2.south) -- (3.0,.15);
\draw[->, black!50, line width=.5pt, densely dashed] (s0.south) -- (7.5,.15);
\draw[->, caccent, line width=1pt] (s1.south) -- (t1.north);
\begin{scope}[xshift=8.4cm]
\node[pan] at (-.2,3.3) {(b)};
\foreach \h [count=\i from 0] in {-1,0,1,2,3} {
  \node[slot] (h\i) at (.52*\i,.9) {};
  \node[lab, below=1pt] at (h\i.south) {\(\h\)};
}
\fill[black!22] ([xshift=.6pt,yshift=.6pt]h3.south west) rectangle ([xshift=-.6pt,yshift=-.6pt]h3.north east);
\draw[->, caccent, line width=1pt] (.52*2,2.4) -- (h2.north);
\node[lab, anchor=south, text=caccent!90!black] at (.52*2,2.4) {\(h=\delta+a[z]+b[z]\)};
\node[lab, anchor=north] at (1.04,.2) {slots \(h\) of one cluster};
\end{scope}
\begin{scope}[xshift=11.9cm]
\node[pan] at (-.2,3.3) {(c)};
\node[state] (m) at (0,1.1) {\(-1\)};
\node[state] (z) at (1.45,1.1) {\(0\)};
\node[state] (o) at (2.9,1.1) {\(1\)};
\draw[->, black!65] (z) to node[lab, below] {bad} (o);
\draw[->, black!65] (m) edge[loop above, looseness=6] node[lab, above] {1 hit} (m);
\draw[->, black!65] (z) edge[loop above, looseness=6] node[lab, above] {1 hit} (z);
\draw[->, black!65] (o) edge[loop above, looseness=6] node[lab, above] {1 hit} (o);
\node[lab, anchor=north] at (1.45,.2) {state \(\delta\) before each coordinate};
\end{scope}
\end{tikzpicture}
\caption{How a test row reads one pair from the short lists (schematic). (a) The sources of a layer are
\(A\) target clusters apart, and the displacement moves by one cluster per test row, so exactly one source
faces a cluster: in test row \(t=uA+v\), source \(u\) faces cluster \(v\). The other sources meet ordinary tokens
and take two text tokens each. (b) Within the cluster of coordinate \(z\), a heavy pattern token before the
sources (if \(a[z]=1\)) and an omitted text token before the targets (if \(b[z]=1\)) each move the faced slot by
one. The source fits into a single token, a \emph{hit}, unless it faces slot \(2\) (grey) while
\(c_u[z]=e_v[z]=1\). (c) A reset layer per coordinate makes the state \(\delta\) a three-state automaton. A
coordinate is \emph{bad} if \(a[z]=b[z]=c_u[z]=e_v[z]=1\): in state \(0\), a bad coordinate collects no hit and
moves to state \(1\), every other coordinate collects one hit. Hence a test row collects one hit per coordinate,
and saves an extra token, exactly when no coordinate is bad, that is, when the four vectors are orthogonal.}
\label{fig:lower-test}
\end{figure}

\paragraph{Where the exponent comes from.}
The change contains one test row per pair \((u,v)\), so \(J\gtrsim A^2\). Every row moves the embedding by at
least the number of its rich tokens, which is about \(A\), because every row carries all sources and targets
of all layers. Over the change, the embedding drifts by exactly one text row, so a text row has about
\(J\cdot A\approx A^3\) tokens (\cref{fig:lower-balance}(a)). The pattern has about \(k\approx M\) rows of this
length, and it fits into length \(m\approx k^2\) only if \(A^3\lesssim M\). With \(A=M^{1/3}\), the reduction
runs on each of the \((M/A)^2=M^{4/3}\) pairs of batches of \(A\) vectors from the two short lists
(\cref{fig:lower-balance}(b)). An algorithm running in time \(O(k^{8/3-\eps})\) on these instances would
solve \(4\)-OV in time \(M^{4/3}\cdot M^{8/3-\eps}=M^{4-\eps}\). In a reduction of the same shape, rows of
length about \(A^c\) would give the exponent \(2+2/c\) for \(k=\Theta(\sqrt m)\)
(\cref{lb:sec:exponent}). For \(k=\Theta(m^\kappa)\) with \(\kappa>1/2\), the same construction with smaller
batches \(A\approx M^{(1-\kappa)/(3\kappa)}\) gives \cref{thm:lower}, and for \(\kappa<1/2\) padding
fills the pattern instead. \Cref{lb:sec:outline} gives a more detailed overview.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, line join=round, >={Stealth[length=1.6mm]},
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  bar/.style={draw=cmain!80!black, fill=cmain!12, line width=.45pt},
  testbar/.style={draw=caccent, fill=caccent!20, line width=.45pt},
  lab/.style={font=\scriptsize, text=black!70},
  brace/.style={decorate, decoration={brace, amplitude=3pt}, draw=black!55, line width=.4pt},
  pan/.style={font=\footnotesize\bfseries, anchor=west}]
\node[pan] at (-1.25,1.05) {(a)};
\def\W{3.2}
\foreach \x in {0,1,2} \draw[black!35, densely dotted] (\x*\W,.25) -- (\x*\W,-4.5);
\node[lab, anchor=south] at (0,.25) {text row \(s+\Delta\)};
\node[lab, anchor=south] at (\W,.25) {row \(s+\Delta+1\)};
\node[lab, anchor=south] at (2*\W,.25) {row \(s+\Delta+2\)};
\foreach \j in {0,...,8} {
  \pgfmathsetmacro{\x}{\W*\j/8}
  \pgfmathsetmacro{\y}{-.5*\j}
  \ifnum\j>2 \ifnum\j<6 \def\st{testbar}\else\def\st{bar}\fi\else\def\st{bar}\fi
  \draw[\st] (\x,\y-.32) rectangle (\x+\W,\y);
}
\node[lab, text=caccent!90!black] at (\W*4/8+\W/2,-2.16) {test rows};
\draw[<->, black!60, line width=.5pt] (0,-4.65) -- node[lab, below] {drift over the change: one text row} (\W,-4.65);
\draw[brace] (-.12,-4.32) -- (-.12,0) node[midway, left=4pt, lab, align=right] {\(J\approx A^2\)\\ rows};
\begin{scope}[xshift=9.1cm]
\node[pan] at (-1.1,1.05) {(b)};
\foreach \i in {0,...,5} \foreach \j in {0,...,5}
  \draw[black!45, fill=white, line width=.4pt] (.5*\i,-.5*\j) rectangle (.5*\i+.42,-.5*\j-.42);
\draw[caccent, fill=caccent!25, line width=.8pt] (1.5,-1) rectangle (1.92,-1.42);
\node[lab, anchor=south] at (1.46,.12) {\(M/A\) batches of one short list};
\node[lab, anchor=south, rotate=90] at (-.25,-1.46) {\(M/A\) batches of the other};
\node[lab, align=left, anchor=west, text=caccent!90!black] at (3.1,-1.2)
  {one instance:\\ \(k\approx M\),\\ \(m\approx M^2\)};
\end{scope}
\end{tikzpicture}
\caption{Where the row length and the exponent come from (schematic). (a) The \(J\) rows of the change,
each drawn at the position where the greedy embedding starts it, relative to its text row. A row moves the
embedding by about the number of its rich tokens, which is about \(A\), and the stack drifts by exactly one
text row over the change, which contains one test row for each of the \(A^2\) pairs \((u,v)\) (orange). Hence
rows have length about \(A^2\cdot A=A^3\). (b) A pattern of about \(k\approx M\) rows of length \(A^3\) fits into
\(m\approx k^2\) only if \(A^3\lesssim M\). With \(A=M^{1/3}\), the reduction runs on each of the
\((M/A)^2=M^{4/3}\) pairs of batches of the short lists, so an \(O(k^{8/3-\eps})\) algorithm would solve
\(4\)-OV in time \(M^{4/3}\cdot M^{8/3-\eps}=M^{4-\eps}\). Factors polynomial in \(d\) and logarithmic in \(M\)
are ignored.}
\label{fig:lower-balance}
\end{figure}

\FloatBarrier

\section{Preliminaries}\label{sec:prelims}

For integers \(i\le j\), we write \(\fragmentcc{i}{j}=\{i,\dots,j\}\) and \(\fragmentco{i}{j}=\{i,\dots,j-1\}\),
and similarly \(\fragmentoc{i}{j}\) and \(\fragmentoo{i}{j}\). Logarithms are binary, and
\(\lg x\coloneqq\log\max(2,x)\). The notation \(\softO(\cdot)\) hides factors polylogarithmic in the
argument, and \(\softO_\eps(\cdot)\) also allows the constant factor and the exponent of the polylogarithmic
factor to depend on the constant \(\eps\). We write
\(\iv{\varphi}\) for the value \(1\) if the condition \(\varphi\) holds and \(0\) otherwise. Each part of the
paper fixes its own parameters (such as \(R\), \(J\) and \(D\)); their meanings in \cref{part:upper} and
\cref{part:lower} are unrelated.

\paragraph{Strings.}
A string \(X\) of length \(|X|\) is a sequence of letters \(X[0],\dots,X[|X|-1]\). For
\(0\le i\le j\le|X|\), the fragment \(X\fragmentco{i}{j}\) consists of \(X[i],\dots,X[j-1]\) together with
its location in \(X\); a position \(i\in\fragmentcc{0}{|X|}\) is the boundary just before \(X[i]\). A
substring of \(X\) is a string that occurs in \(X\) as a fragment. We write \(X^r\) for the concatenation of
\(r\) copies of \(X\), and \(\overline X\) for the reversal \(X[|X|-1]\cdots X[0]\).

\paragraph{Alignments and edit distance.}
An \emph{alignment} of strings \(X\) and \(Y\) is a monotone lattice path from \((0,0)\) to \((|X|,|Y|)\) whose
steps are \((1,0)\), a \emph{deletion} of a letter of \(X\); \((0,1)\), an \emph{insertion} of a letter of
\(Y\); and \((1,1)\), which \emph{aligns} \(X[i]\) with \(Y[i']\) for the step from \((i,i')\) to
\((i+1,i'+1)\). An aligned pair is a \emph{match} if the two letters are equal and a \emph{substitution}
otherwise. The \emph{cost} of an alignment is the number of deletions, insertions and substitutions, which we
call its \emph{edits}, and the edit distance \(\ed(X,Y)\) is the minimum cost of an alignment of \(X\) and
\(Y\). Every alignment of \(X\) and \(Y\) costs at least \(\bigl||Y|-|X|\bigr|\); more precisely, its cost
equals \(|Y|-|X|+E\), where \(E\) is the number of substitutions plus twice the number of deletions.
Restricting an alignment to the rectangle between two of its vertices yields an alignment of the corresponding
fragments, and the costs of the restrictions to consecutive pieces add up to the total cost.

\paragraph{Pattern matching with edits.}
Given a pattern \(P\) of length \(m\), a text \(T\) of length \(n\) and a threshold \(k\), a
\emph{\(k\)-edit occurrence}, from now on simply an \emph{occurrence}, of \(P\) in \(T\) is a fragment \(T\fragmentco{s}{e}\) with \(\ed(P,T\fragmentco{s}{e})\le
k\). The reporting version asks for the set of starting positions
\[
  \Occ_k(P,T)\coloneqq\bigl\{s\in\fragmentcc{0}{n}:\ \ed(P,T\fragmentco{s}{e})\le k
  \text{ for some }e\in\fragmentcc{s}{n}\bigr\},
\]
and the decision version asks whether \(\Occ_k(P,T)\ne\emptyset\). For strings \(X\) and \(Y\), we write
\(\edp(X,Y)\coloneqq\min_{e}\ed(X,Y\fragmentco{0}{e})\) for the edit distance between \(X\) and the closest
prefix of \(Y\), so that \(s\in\Occ_k(P,T)\) if and only if \(\edp(P,T\fragmentco{s}{n})\le k\). Equivalently, an occurrence is given by an
alignment of \(P\) with a fragment of \(T\) of cost at most \(k\).

\part{The Algorithm}\label{part:upper}
\section{Alignment Tools and Scores on Cuts}
\label{sec:pre}

\paragraph{Conventions for this part.}
\Cref{part:upper} proves \cref{thm:upper-large}. For every start \(s\in\fragmentcc{0}{n}\), the algorithm computes
the \emph{capped score}
\[
  \min\Bigl(k+1,\min_{e\in\fragmentcc{s}{n}}\ed\bigl(P,T\fragmentco{s}{e}\bigr)\Bigr);
\]
the end may equal the start, so this includes the empty fragment, and the starts with capped score at most \(k\)
form \(\Occ_k(P,T)\). We use a word RAM with words of \(\Theta(\lg n)\) bits and letters that are word-sized
integers. Within a window of length \(O(m)\), sorting the letters and assigning ranks gives an alphabet of size
\(O(m)\). Throughout this part, \(\softO\) estimates and the times of oracle operations may also hide factors
polylogarithmic in the length of the window being processed (\cref{outer:windows}) and in the sizes of the
input lists. We write \(a\lesssim b\) for \(a=O(b)\), \(a\gtrsim b\) for \(b\lesssim a\), and \(a\asymp b\) when
both hold. A condition \(a\ll b\) requires \(b/a\) to exceed a sufficiently large fixed constant.

We collect the operations on edit grids used throughout the proof.
The boundary computations use all distances of a rectangle. In
particular, no query to the inside of a rectangle is implicit in these
operations.

\begin{definition}[Alignment graphs]
\label{pre:graphs}
For two string fragments \(X,Y\), their \emph{alignment graph} is the
grid whose vertices \((x,y)\) are pairs of positions between letters,
including the ends of the fragments, in their underlying strings.
The first coordinate increases down the page and the second increases
to the right. Edges advancing one coordinate cost one. An edge
advancing both coordinates costs zero if the two letters agree, and
one otherwise. An \emph{alignment} is a path using these forward edges.
Its \emph{inverse} is the alignment obtained by exchanging the two axes.
The \emph{augmented alignment graph} also has the reverse of each
single-coordinate edge, at cost one. Its \emph{boundary distances}
run from vertices on the top or left side to vertices on the bottom
or right side of the rectangle.
\end{definition}

The cost of an alignment is its number of nonzero-cost edges. We refer
to each such edge as an edit. A maximal run of zero-cost diagonal edges
is an \emph{exact run}.

Reverse edges make every boundary entry finite. The next lemma lets us
use a forward-distance oracle even though the row algorithm uses these
reverse edges.

\begin{lemma}[Distances and minima on rectangle sides]
\label{pre:monge}
In the augmented alignment graph, the distance between two vertices
with both coordinates nondecreasing is their forward distance. If
either coordinate decreases, the distance is the sum of the absolute
coordinate differences.

For any input side and any output side of a rectangle, the boundary
distance matrix is Monge when both sides are ordered from southwest to
northeast along the boundary. Precisely, if \(i<i'\) are input indices
and \(j<j'\) are output indices, its entries satisfy
\(D_{ij}+D_{i'j'}\le D_{ij'}+D_{i'j}\).
For lists of \(p\) input vertices with weights and \(q\) output vertices,
all minima of input weight plus boundary distance can be computed
using \(\softO(p+q)\) entry queries and additional time.
Finite weights are integers represented in \(O(1)\) words. A weight
of \(+\infty\) omits its vertex, and the minimum of an empty list
is \(+\infty\).
\end{lemma}

\begin{proof}
We first eliminate backtracking. Project a path onto one coordinate
and take two consecutive moves in the projection with opposite signs.
Between the two moves only the other coordinate changes. Cancel the
pair and translate the intervening edges by one unit in the projected
coordinate. If the forward edge of the pair was diagonal, retain its
advance in the other coordinate as a single-coordinate edge. The
removed reverse edge pays for this edge. The intervening edges stay
in the rectangle and keep their costs. After making the projection
monotone, do the same for the other coordinate. This leaves the order
and signs of the moves in the already monotone projection unchanged.
A monotone path between forward-comparable vertices uses only forward
edges. If a coordinate decreases, a monotone path uses no diagonal
edges and its cost is the stated sum.

For the Monge inequality, the paths for entries \(ij'\) and \(i'j\)
meet because their endpoints alternate on the boundary. This also
holds when the two sides share a corner, with a shared endpoint itself
counting as a meeting. Switching their suffixes gives paths for
\(ij\) and \(i'j'\) of the same total cost. Adding a weight to a row
or a column preserves the inequality. The smallest minimizing input
index is therefore nondecreasing with the output index. Find a
minimum for the middle output by scanning its candidate input range,
then recurse on the outputs on either side using the corresponding
input subranges. The input ranges at each depth overlap only at
their endpoints, counted with multiplicity at most the number of
subproblems. This takes \(O((p+q)\log(q+2))\) queries and operations.
Empty input lists give \(+\infty\) directly.
\end{proof}

We will also need forward distances when the starts form an interval
and only small edit costs matter. Longest common extension queries, denoted
\(\lce\), return the length of the common prefix of two suffixes
with specified starts, truncated to the fragments being compared.
Suffix sorting and range minima on adjacent longest common prefix
lengths give such queries after \(\softO(N)\) deterministic
preprocessing of strings of total length \(N\). For example, suffixes
can be ranked by doubling the length of their compared prefixes, with
each doubling implemented by sorting pairs of ranks.

\begin{restatable}[An interval of starts]{lemma}{rsprecompare}\label{pre:compare}
After longest common extension preprocessing, given strings \(X,Y\),
an interval of starts \(\fragmentcc{0}{a}\subseteq\fragmentcc{0}{|Y|}\),
and a positive integer \(d\), one can report every endpoint whose
minimum distance from \(X\) to a fragment with an allowed start
is at most \(d\), together with that distance, in \(\softO((1+a+d)d)\)
time. This takes \(\softO(d^2)\) time for a single start.
\end{restatable}
We prove \cref{pre:compare} in \cref{app:routine}.

For the construction of the rectangles, we need to restrict an
alignment to a given interval.
A fixed choice of vertex at a cut makes consecutive restrictions
use each edit at most once.

\begin{definition}[Restrictions and images]
\label{pre:restrict}
Given an alignment and a cut on either axis, its \emph{lift} is the
earliest vertex of the alignment with that coordinate. The
restriction to an interval on that axis is the subpath between the two
lifts. Its \emph{image} is the fragment on the other axis between
their coordinates.
\end{definition}

A path stored by its edits and the exact runs between them supports
searches and edit counts at such cuts in logarithmic time. In
particular, the two axis coordinates and the number of preceding
edits can be recorded at each stored vertex.

\subsection{Representing Distances}

A \emph{boundary matrix} will be used in two ways. A persistent
structure for a pair of words allows arbitrary new cuts at a cost
proportional to the total word length, up to logarithms. A table
of matrices at selected cuts avoids this cost when the cuts are known
in advance. We distinguish these objects because a matrix alone
does not support the first operation.

\begin{restatable}[Static comparisons]{lemma}{rsprehierarchy}\label{pre:hierarchy}
For two words of total length \(H\), an exact hierarchical alignment
structure can be built in \(\softO(H^2)\) time.
An edit of one letter, removal of an interval, or copying of a
fragment within its word yields a new structure in \(\softO(H)\)
time, using the larger total length before and after the operation.
All old versions remain available. The structure gives a boundary
matrix with polylogarithmic entry queries. Two boundary matrices for
rectangles sharing a full side can be joined in time
\(\softO(H)\) for \(H\) the sum of dimensions of their union.

Given the structure for a pair of words of length \(O(k)\) each
and integer pitch \(1\le R\le k\), one can prepare, in
\(\softO(k^2/R)\) time, all pairs of canonical intervals of two
balanced interval trees on grids of pitch \(\Theta(R)\).
The grids can include \(O(k/R)\) additional prescribed cuts per axis.
A rectangle between grid cuts is a union of polylogarithmically many
stored rectangles. The boundary matrix of an arbitrary rectangle
of dimensions \(O(h)\), \(h\ge R\), can be obtained in \(\softO(h)\)
time.
\end{restatable}
We prove \cref{pre:hierarchy} in \cref{app:routine}.

We sometimes prescribe just a window of consecutive positions on a
cut. Products through these windows use a second matrix operation.
For matrices \(A,B\) with matching inner dimensions put
\((A\otimes B)_{ij}=\min_s(A_{is}+B_{sj})\).

\begin{restatable}[Products on windows]{lemma}{rspreproduct}\label{pre:product}
Suppose two integer Monge matrices have polylogarithmic entry queries,
dimensions \(O(h)\), and horizontally and vertically adjacent entries
differing by \(O(1)\). A structure for their min-plus product with
polylogarithmic entry queries can be built in \(\softO(h)\) time.
The product is Monge and inherits the bounds on the outer differences.
\end{restatable}
We prove \cref{pre:product} in \cref{app:routine}.

\subsection{Raw and Adjusted Scores}

In a portion of the computation we keep the same set of diagonals
at all pattern cuts. We only require a path to stay in this set
at the designated cuts. Between consecutive cuts it can use the
full rectangle under consideration.

\begin{definition}[Row update]\label{pre:update}
Let \(I\) be an interval of integers. At pattern cut \(x\), diagonal
\(v\in I\) denotes the vertex \((x,x+s+v)\) for a fixed origin \(s\).
A row goes from one cut to the next. Let \(D(v,z)\) be the augmented
distance in the row rectangle from its top vertex of diagonal \(v\)
to its bottom vertex of diagonal \(z\). For a finite score vector \(f\)
and a fixed cap \(K\), the new score and its increase are
\[
  h(z)=\min\bigl(K(z),\min_{v\in I}(f(v)+D(v,z))\bigr),
  \qquad \Delta(z)=h(z)-f(z).
\]
A \emph{winner} at a score below the cap is an attaining source with
a shortest path to the target. Its \emph{raw cost} is the length of
that path in the edit metric. For a sign \(\sigma\in\{-1,1\}\) put
\(F(v)=f(v)-\sigma v\). We call \(F\) the \emph{adjusted score}.
The adjusted cost of a path from \(v\) to \(z\) is its raw cost
minus \(\sigma(z-v)\).
\end{definition}

The next lemma explains why one can cap adjusted scores even inside
a computation that ultimately asks for raw scores. To extend weights
\(f(v)\) at a nonempty set of input sites \(V\), take their
\emph{unit cones}, that is, use the function
\(\min_{v\in V}(f(v)+|y-v|)\) at position \(y\).

\begin{lemma}[Clipped scores]\label{pre:clip}
Suppose \(K\) is constant or affine of slope \(\sigma\), and \(f\le K\)
is integer and \(1\)-Lipschitz. A row update preserves these properties,
has \(\Delta\ge0\), and every subcap value has a forward winner.
Contributions from an input at its cap cannot give a subcap output.
On an interval of \(W\) diagonals with the same cap across several
updates, the sum of all increases is at most
\(\sum_{z\in I}(K(z)-f_{\rm initial}(z))\).

In order of increasing \(\sigma v\), the adjusted score is nonincreasing.
If its initial values lie in \(\fragmentcc{a}{a+r+1}\) and
\(K(v)=a+r+1+\sigma v\), all subsequent adjusted scores lie in the
same interval. There are \(O(1+r)\) constant runs per cut and
\(O(W(1+r))\) total increase. Extending sources by unit cones and
taking the minimum with the affine cap preserves the lower bound \(a\)
on adjusted scores.
\end{lemma}

\begin{proof}
Every edge costs at least the absolute change of diagonal. Hence
\(D(v,z)\ge|z-v|\), which gives \(h(z)\ge f(z)\) and makes every
adjusted edge cost nonnegative. It also gives
\(K(v)+D(v,z)\ge K(z)\).
Horizontal moves on the bottom side show that \(h\) is \(1\)-Lipschitz.
For a row of height \(b\), an input whose column is beyond the output
has \(v>b+z\). The source \(b+z\) lies between \(z\) and \(v\), and
deleting the whole row from that source costs in total
\[
 f(b+z)+b\le f(v)+(v-b-z)+b=f(v)+D(v,z).
\]
For every other input use \cref{pre:monge}. The increases telescope
at each diagonal. All remaining assertions follow from
\(1\)-Lipschitz continuity, integrality, and
\(|y-v|-\sigma(y-v)\ge0\).
\end{proof}

When a computation uses only some input sites, an extension by cones
adds a feasible horizontal move on the original boundary. Any
concatenation remains an upper bound on the true unrestricted minimum
from those sites by \cref{pre:monge}. An attaining forward path through
the retained sites gives the reverse inequality. We use this principle
also when trimming a computation to a band. The band will include all
the vertices needed for the particular winners being preserved.
A cap used only inside a subproblem is discarded before restoring
the outer scores.

\subsection{Periodic Guides}

\begin{definition}[Periodic guides]\label{pre:guide}
A nonempty word \(Q\) is \emph{primitive} if it is not a power of
a shorter word. Write \(q=|Q|\) and \(Q^\infty[i]=Q[i\bmod q]\)
on the integer line. A \emph{guide} for \(X\) is an alignment from
\(X\) to a fragment of \(Q^\infty\). The latter coordinate is the
\emph{reference coordinate}, with phase given by its residue
modulo \(q\). Write \(d_Q(X)\) for the minimum guide cost. A
\emph{mark} records a guide edit with both its coordinates, including
an edit that advances only one axis. A portion of a guide
without edits is \emph{pure}.
\end{definition}

Two equal length-\(q\) fragments of a primitive periodic word start
in the same phase, since a nontrivial cyclic symmetry gives a shorter
root. We will also use the following consequence of periodicity.
If two periodic words with primitive roots of lengths \(p,q\) agree
over \(p+q\) consecutive letters, then their roots agree up to rotation.
Indeed, a length-\(p\) piece in the overlap agrees with its shift
by \(q\), so \(p\) divides \(q\). Interchanging the roles gives equality.

\subsection{Scores across a Period}

A periodic guard lets us describe raw scores inside a period using
the two endpoint scores and a number of breaks controlled by the
guide edits.

\begin{restatable}[Scores within a periodic bracket]{lemma}{rsprebracket}\label{pre:bracket}
Let \(Q\) be primitive of length \(q\). In an edit rectangle of
height \(L\), the \emph{bracket} runs from \((L,a)\) to \((L,a+q)\)
along one pure period. Suppose the fixed word and the moving prefix
before the bracket have guides of total cost \(e\) to fragments
of \(Q^\infty\) ending in the phase of the bracket start. If \(e<q\), both images
have length at least \(q^2\).

Let \(F(y)\) be the raw weighted minimum at \((L,y)\) from a
nonempty list of sites with finite weights on the top and left,
using augmented distances. For \(h\in\fragmentcc{0}{q}\) let
\(C(h)=\min(F(a)+h,F(a+q)+q-h)\). Then
\(0\le C(h)-F(a+h)\le 2e\).
The bracket profile consists of \(O(1+e)\) integer-affine runs of
slope \(+1\) or \(-1\) and singleton sites. A value oracle for
\(F\) recovers them with \(\softO(1+e)\) queries and additional time.
\end{restatable}
We prove \cref{pre:bracket} in \cref{app:routine}.

\subsection{Locating Short Alignments}

We will often ask where a long word can occur with a small number
of edits. Many nearby occurrences give useful periodic structure.
We recall precisely what we need from the algorithms of
Charalampopoulos, Kociumaka and Wellnitz \cite{CKW20} and include the
marking argument for the required time bound.

\begin{restatable}[Local alternatives]{lemma}{rsprestructure}\label{pre:structure}
Let \(X\) have length \(u\), let \(Y\) have length \(O(u)\), and let
\(1\le t\le u\). After \(\softO(m)\) preprocessing of a window of
total length \(O(m)\), the following calculation on fragments of the
window takes \(\softO(t^2)\) time. It covers the possible starts by
constantly many overlapping windows of \(Y\) and gives one of two
outcomes.
\begin{enumerate}
\item It lists \(O(t)\) intervals of length \(O(t)\) containing all
starts of fragments of \(Y\) at distance at most \(t\) from \(X\).
\item It finds a primitive word \(Q\) of length \(q\le u/(128t)\)
depending only on \(X,t\), and a guide for \(X\) of cost \(O(t)\).
For each window it gives a text fragment, called a \emph{crop},
with a guide of cost \(O(t)\), and \(O(t)\) consecutive residues
modulo \(q\) containing all possible starts in crop coordinates.
Every fragment witnessing a match of cost at most \(t\) is contained
in at least one such crop.
\end{enumerate}
The guides are represented by endpoints and lists of edits. The word
\(Q\) can be returned as a fragment without writing all its letters.
\end{restatable}
We prove \cref{pre:structure} in \cref{app:routine}.

\section{Window Reduction and Stored Comparisons}
\label{outer:windows}

We reduce reporting to computing scores on selected rows of the edit graph.
A coarse search supplies approximate alignments for those parts of the text
that still need verification. We use these alignments to prepare two ways to
represent each comparison. \Cref{grid:section} uses the representations to
transfer scores, with \cref{loc:near} handling paths of small cost.

Write $X_0,Y_0$ for the reversals of $P,T$, respectively. An occurrence
start $a$ in $T$ corresponds to an end $n-a$ in $Y_0$. We seek the minimum
distance to a fragment ending there, capped at $k+1$.
The following quantities set the scales in one window.
\[
 M=m/k,\qquad R=M^{1/3},\qquad \ell=R^2,\qquad T_*=k^2R^2=mk/R .
\]
When \(R\) is bounded by a fixed constant, use the ordinary edit
recurrence on the reversed words, with zero top row. It takes
\(O(nm)=O(nk/R)\) time and includes the empty fragment when
\(k=m\). We may therefore take \(R\) larger than any required
fixed constant, in particular \(m>k\). Round lengths and pitches
to integers within constant factors.

It suffices to consider endpoints at least $m-k$, by the length bound for
edit distance. We partition these endpoints into bins on a grid of pitch
$k$. A bin of origin $s$ consists of the endpoints $m+s+v$ for
$v\in\fragmentco{0}{k}$, intersected with $\fragmentcc{m-k}{n}$.
Consecutive bins are grouped in windows so that the origins in a window
have span at most $m/20$. This gives $O(1+n/m)$ windows. The fragment of
$Y_0$ used in a window extends from the smallest origin minus $Ck$ to the
largest origin plus $m+Ck$, for a sufficiently large fixed $C$. We use
real text letters where available and a fresh letter at positions outside
the text. All the extensions of this window below have length $O(k)$.

For one bin, a diagonal coordinate $v$ at pattern row $x$ denotes the
vertex $(x,x+s+v)$. The interval
$\mathcal D=\fragmentcc{-3k}{4k}$ suffices for the filter and for
verification. Every path of cost at most $k$ ending in the bin
stays within $k$ of its terminal diagonal. Its start therefore
lies in $\fragmentcc{-k}{2k}$, where we give it weight zero.
We use extra guards outside that interval in \cref{grid:section}.
If the path starts in the padding, removing the padding from its text
fragment cannot increase its cost. Indeed, a padding letter can only
be inserted or substituted for a pattern letter. Omit the insertion
or delete the pattern letter, respectively. The resulting fragment is
nonempty since $m>k$. The terminal coordinate is unchanged. This gives
sound estimates at each real endpoint, and preserving all the paths of
cost at most $k$ gives the exact capped scores.
A bin handled directly uses interval verification from
\cref{pre:compare} on its $O(k)$ allowed start positions, with cost
$\softO(k^2)$. We keep only the endpoints of that bin.

\subsection{Filtering the Bins}
\label{outer:filtering}

The filter keeps one furthest exact extension for a group of consecutive
diagonals. This weakens the search enough to find a trace quickly. We
turn the trace into an alignment with few explicit portions and with
displacement bounded in terms of the width of the bin.

\begin{restatable}[Coarse alignment in a bin]{lemma}{rsouterfilter}\label{outer:filter}
Given an integer $G\in\fragmentcc{1}{\lceil R\rceil}$, in
$\softO(k^2/G)$ time a bin can be discarded or given an alignment $A_s$
from $X_0$ to $Y_0\fragmentco{s}{s+m}$. No bin containing an endpoint at
distance at most $k$ is discarded. Every vertex of $A_s$ has diagonal
$s+O(k)$ in physical coordinates. The alignment consists of exact runs
separated by $O(k)$ portions of at most $G$ alignment columns each.
\end{restatable}
We prove \cref{outer:filter} in \cref{app:routine}.

We keep the explicit portions when counting changes in a fragment of
an alignment. This lets the counts include changes that occupy no
letters on one axis.

\begin{definition}[Packets]
\label{outer:packets}
A \emph{packet} is an explicit portion of an alignment of at most
$G$ alignment columns, as in \cref{outer:filter}. A packet counts
as one unit, including a partial packet at a restriction endpoint.
When counting packets on a positional range we count their closed
projections, including projections of length zero.
\end{definition}

A packet can contain paired letters that happen to agree. They
remain part of the explicit portion. We fix a monotone choice
of lift at each cut in a script, so adjacent restrictions use
disjoint lists of edges. Enlarged grid intervals with a pitch
larger than $G$ count a packet only constantly often at a fixed scale.

The bin algorithm processes \(O(k)\) supplied bins in a window.
Let \(N\) be the number under consideration in a round. This is
also \(O(M)\) by their spacing and the span of the window. Verify
directly if \(N\le C\ell\), for a sufficiently large fixed \(C\).
Otherwise take \(G\) to be the largest power of two at most
\(\min(R,N/\ell,k/\ell)\). Put
\[
  U=\max(k,M),\qquad \Lambda=U/k,\qquad S=U/N .
\]
Here \(U\) sets the slab length and \(S\) is the corresponding
allowance in the anchor choices. Since \(m\le k^{5/2}\),
\(1\le\Lambda\le R\) and \(R^2\le k\). We have
\begin{equation}\label{outer:parameters}
 G\asymp N/\ell,\qquad
 S\gtrsim R/G,\qquad \Lambda G\le R,\qquad
 R^2G\le k,\qquad Nk^2/G=O(T_*).
\end{equation}
The direct case fits \(T_*\) and ensures \(k/R^2\) is large enough
for the fixed minimum lengths in the remaining verification.

Run \cref{outer:filter} on the current list. If fewer than half
survive, restart on the survivors. Otherwise verify the middle half
of the surviving bins in order of origin. Keep the two outer
quarters together for the next round. The two anchor pools for the
middle half consist of the outermost eighths of the survivors, one
at each end. This leaves at least $\Omega(Nk)$ between a verified
origin and either pool. Integer rounding is harmless as the direct
case covers small lists. There are $O(\log k)$ rounds, with
filter cost $\softO(T_*)$ per round.

\subsection{Anchors and Neighborhood Matrices}
\label{outer:static}

A script of low cost on one short interval may be expensive on an
adjacent interval. We choose anchors separately for intervals of length
$\Theta(U)$ and use a shared table for every occurrence of an anchor.

\begin{definition}[Slabs and presentations]
\label{outer:presentation}
Divide the pattern at a \(k\)-grid cut within \(O(k)\) of \(m/2\).
In each half use slabs of pitch \(z\), for a sufficiently large
constant multiple \(z\) of \(k\lceil U/k\rceil\).
Merge short tails. Each interior cut has an allowance of
\(\Theta(k)\) positions for the physical comparisons.
A slab request specifies a slab and an origin $s$ in the middle half
processed in the current round. Its pattern and text neighborhoods
are constant enlargements of the slab and its translate by $s$.
A \emph{presentation} represents one of these two actual fragments by
exact runs in a static image, with intervening packets. The comparison
pairs that image with the opposite actual fragment, its \emph{literal}
side.
\end{definition}

The enlargements include the path drift, the slack intervals, and the
margins for indices used in matrix queries. Index the two enlarged
slab neighborhoods by the pitch-\(z\) cells containing their nominal
beginnings. We may choose a cut in its slack interval
when it is internal to a row transfer. The resulting endpoint is on a
prescribed literal mesh when a stored matrix requires it.

For a slab in the left part choose $r$ from the rightmost eighth of the
survivors and $q$ from the leftmost eighth. For a slab in the right part
interchange these pools. For a pattern coordinate $x$ the nominal chain
of positions is
\begin{equation}
 \begin{aligned}
   (X_0,x) &\to (Y_0,x+r)\to (X_0,x+r-q)\\
           &\to (Y_0,x+s+r-q)\to (X_0,x+s-q)\to (Y_0,x+s).
 \end{aligned}
 \label{outer:anchorchain}
\end{equation}
The steps use $A_r,A_q^{-1},A_s,A_r^{-1},A_q$, respectively.
The actual positions can differ by $O(k)$ from their nominal values.
Both intermediate pattern positions lie toward the other part
of the pattern, at distance at least $\Omega(Nk)$ from the nearer
endpoint for an outermost slab. The largest displacement is at most
$m/20$. Thus all interior restrictions are available. At an outer end
we extend the scripts and static strings by the required $O(k)$
positions, using literal columns in the extensions of the scripts.
This adds $O(k)$ packets per script and preserves the drift bounds.

The first four steps send the actual pattern interval to a pattern
image whose nominal translation is $s-q$. This image lies
opposite the actual text in the static comparison for anchor $q$.
The last four steps in reverse send the actual text interval to a
text image opposite the actual pattern in the comparison for anchor
$r$. The compositions can be taken by intersecting the ordered exact
matches on the shared axes. The number of run boundaries and the total
length of gaps are bounded by the sums of those quantities in the
restricted scripts. Fill and packetize the resulting gaps as in
\cref{outer:filter}. The count on either presentation is at most a
constant times one plus the total number of packets in its four steps.
Ordered intersections also give fixed, monotone cut maps for further
restrictions, even at zero-width edits.

The static comparisons have length-$O(k)$ neighborhoods on a grid of
pitch $k$. We next give a construction that does not pay for an exact
matrix on the full pattern and text window.

\begin{restatable}[Static neighborhood preparation]{lemma}{rsouterhierarchy}\label{outer:hierarchy}
In $\softO(T_*)$ time in a filter round, we can prepare the static
comparisons for the chosen anchor pairs. In each $O(k)$ neighborhood,
on each axis use a uniform mesh of pitch $p=\lceil R\rceil$
and any $\softO(k/R)$ additional prescribed positions.
The structures give boundary entries between the sides of each
canonical rectangle in a rank-balanced tree on these positions. Moreover, a rectangle of side lengths $O(h)$
inside a neighborhood can be cropped exactly in $\softO(h)$ time
for $h\ge R$, with arbitrary positions as its endpoints.
\end{restatable}
We prove \cref{outer:hierarchy} in \cref{app:routine}.

\subsection{Groups and Individual Cells}
\label{outer:groups}

The dimensions of a transfer determine which comparisons can share
the analysis of their actual pattern fragment and text crop. We use
the same grids for each width and keep the two packet counts, since
the smaller count bounds the number of transfers while the product
can pay for pairs of patches.

\begin{definition}[Groups and individual cells]
\label{outer:grids}
A row transfer specifies two pattern cuts and an origin $s$.
It computes scores at the second cut from sites at the first.
The \emph{length} $u$ of a transfer is the distance between its cuts. A \emph{group} has one pattern interval made of whole
slabs. Its origins have nominal text starts in one cell of a grid
of pitch a small fixed fraction of $u$. Its comparison uses a common
text crop of length $O(u)$. We write $A,C$ for the sums of outer
means $A_i,C_j$ on the two enlarged intervals of the group.

On a single slab request a shorter comparison uses a pattern piece
of length $u$ from the common balanced bisection and a text cell
from a grid of pitch a small fixed fraction of $u$. A cell contains
the fragment of length $u$ starting at its grid position and has a
fixed slack of a small constant times $u$ at each end. We use a
common text grid for every pattern piece of the scale in that slab
request. The \emph{actual counts} $a,b$ of an individual cell are
the packet counts on its enlarged pattern and text intervals.
An individual cell is \emph{small} if $u\le C_{\mathrm{cell}}k$,
where $C_{\mathrm{cell}}$ is a fixed constant large enough to include
every slab when $U=k$.
\end{definition}

The comparison data include disjoint text cells for sweeps through a
range of columns and enlarged cells for transfers close to a given
diagonal. These are a constant number of grid variants. For long
groups the slack in the slabs leaves a margin of order $k$ at an
internal switch of presentation. One can choose fixed cuts in these
overlaps on either transport axis. The other coordinates at those
cuts remain within the enlarged neighborhoods by the drift bound.
For short cells one may use origins rounded to pitch $u/1000$ with
margin $u/16$ on each end, adding fixed variants for rounding and
tails. Choose a large constant $C_*$.
We need only $O(G)$ diagonal margin in comparisons at lengths
$\Omega(C_*R^2)$ and $G\le R$.
The choices make the text crop
short enough for the comparable-length classification of
\cref{pre:structure}, after splitting an origin interval into a
constant number of subintervals if needed. Extend the crop on the
right to allow every relevant endpoint. The bounds allow this
extension because the cost in a local comparison is $o(k)$ in a
group and a sufficiently small fraction of $u$ in an individual cell.

Use one balanced bisection of the slab sequence. In a group, let
\(P_i\) be the sum of \(1+A_l+S\) over the enlarged pattern
interval \(i\), and define \(T_j\) with \(1+C_l+S\) on the
enlarged text interval \(j\). The arrays are supplied by
\cref{wide:anchors}. Take \(\mu\) to be the next power of two
at least \(\min(P_i,T_j)\). In an individual cell use
\(1+\min(a,b)\) in place of this minimum for a small cell. For
longer cells add \(u/k\) before rounding to pay for the static
neighborhoods crossed by the comparison. Include intervals of one
slab at the bottom of the group tree. Scales and endpoint roundings use constantly many
variants at any one length scale.

\subsection{Paired Patches and Exact Small Cells}
\label{outer:patches}

Consider a comparison with literal fragments $X,Y$ and images
$X',Y'$ from \cref{outer:presentation}. We can compare an exact
run of $X$ using $(X',Y)$ and an exact run of $Y$ using $(X,Y')$.
Using both presentations makes the portions requiring new rectangles
short on both axes.

There is a simple way to put an endpoint on both meshes without
knowing the translation when preparing the tables. On \emph{each}
literal axis tag the $p$ consecutive positions beginning at every
multiple of $p^2$, where $p=\lceil R\rceil$. Use the uniform submesh
of multiples of $p$ on the image axis. Given a translation $\xi$,
a tagged run contains exactly one position $x$ for which
$x+\xi$ is on this submesh. Such positions have pitch $p^2$.
All the tags together add $O(k/p+p)=O(k/R)$ points per neighborhood.

\begin{definition}[Patches and opposing pairs]\label{outer:pairs}
Choose the axis to be transported. After fixing the external cuts,
clip its exact runs to the interval in use. In each resulting run
retain the gap between its extreme strictly interior tagged positions
whose translates are multiples of $p$. If fewer than two exist,
retain no gap. Subdivide the remaining parts, called \emph{patches},
into lengths $O(R^2)$ at literal mesh positions, keeping prescribed
external cuts. On the other axis retain each exact run trimmed to
the image mesh of pitch $p$. Its remaining pieces are the packets
and trimmed ends, of length $O(R)$ each. An \emph{opposing pair}
consists of a patch and one such piece on the other axis.
Count breaks of zero width as well.
\end{definition}

The simultaneous positions have pitch $p^2$, even if the translation
is negative. Hence trimming leaves portions of length $O(R^2)$.
These portions and the packets yield $O(1+a)$ patches
when the pattern is transported. The
other axis has $O(1+b)$ explicit pieces. A break of length zero
can use one adjacent nonempty mesh interval as a patch. The
same construction with the axes interchanged gives the other
orientation. Clean rectangles use mesh entries from
\cref{outer:hierarchy}. A long clean stretch may use more than
one neighborhood, with one constant-width overlap at each slab
boundary. Within a slab or individual cell, canonical subdivision
costs at most polylogarithmic factors.

\begin{restatable}[Preparing paired patches]{lemma}{rsouterinstall}\label{outer:install}
Within an enlarged slab or cell, matrices for the opposing pairs
can be prepared in $\softO(R^2(1+a)(1+b))$ time, with $a,b$
the actual counts there. In an individual cell of length
$u\le 8C_*\lceil R\rceil^2(1+\min(a,b))$ this time also suffices to install its
full exact matrix. If $b=0$, a stored matrix already exposes
the boundary distances between its top and bottom positions.
\end{restatable}
We prove \cref{outer:install} in \cref{app:routine}.

\subsection{Ordinary Matrix Transfers}\label{outer:ordinary-subsection}

A narrow strip can carry all its positions. In a signed calculation
one can instead keep the first attainable position of each level.

\begin{lemma}[Ordinary strip transfers]
\label{outer:ordinary}
Consider a comparison of \cref{outer:grids} with the representations
of \cref{outer:pairs,outer:install}. The union of the relevant sources
and targets spans a strip of width $O(w)$, where $1\le w=O(G)$.
The strip includes all
diagonals of the desired forward paths. Write $V$ for one plus the
number of packets and slab cuts on the chosen transported axis,
counting an installed matrix as one factor. There are two operations.
\begin{enumerate}
 \item With dense boundary vectors, the base cost is
 $\softO(V(1+w))$.
 \item For a sign $\sigma$, adjusted lower bound $a$ at every input
 and adjusted cap $a+r+1$, the base cost is $\softO(V(1+r))$.
 Each finite adjusted estimate is at most $a+r$. The operation
 preserves all forward paths whose final adjusted score is at most
 $a+r$, including the source weight.
\end{enumerate}
In both cases add the input and probe work and
$\softO(\min(1+w,R^2))$ for each opposing pair encountered by the
strip. Every finite estimate is the weighted cost of a feasible
augmented walk. At one scale, with centers at pitch $\Omega(w)$ and
bounded multiplicity, the extra charge summed over all strips for
one fixed opposing pair is $\softO(R^2)$.
\end{lemma}

\begin{proof}
\emph{Using one matrix.}
For the dense operation retain the portions of the input and
output sides in the strip. Queries on each pair of sides cost
$\softO(1+w)$ by \cref{pre:monge}. For the signed operation adjust
each edge by the potential difference for $\sigma(y-x)$ in
physical coordinates, absorbing the constant origin into the cap.
Adjusted edges have nonnegative costs. One direction on each axis
is free, so on each side the adjusted scores are nonincreasing
in its free direction after closure on that side. Each run of equal
values takes one input representative, namely its earliest vertex
in the free direction after restricting the run to the used portion
of the side. Binary search in parallel for the earliest vertex
at most each of the $1+r$ levels on each outgoing side. Each batch queries
the Monge matrices on the sorted lists of these probes and the
input representatives, and restores the original boundary order
before taking minima. Across the $O(\log k)$ batches this costs
$\softO(1+r)$. The closure and the potential work with either
sign and on vertical as well as horizontal sides.

Split a forward path at the boundaries of the rectangles it
visits, using top and left as incoming sides and bottom and right
as outgoing sides. Process rectangles in this order. A vertical
slice can receive original sources on its top side and earlier
scores on its left side. For horizontal slices interchange the
roles of the axes. At the ends of an overlap pass the intersection
with the next side. When several outputs make up one side, concatenate
them, take minima at common endpoints, and close them along that side
by unit edges or by the free moves for adjusted levels. In the signed
operation no prefix of a path under the final budget exceeds the budget.
Thus these transfers preserve the specified paths. Each extra walk is
sound by \cref{pre:monge}. Between comparable endpoints a forward
shortest path stays inside their bounding rectangle. This permits
using full stored rectangles while keeping only the relevant vertices
on their interfaces.

\emph{Extra work in a patch.}
In a patch with at least one incident opposing piece use dense
interfaces at the intervening exact runs and explicit pieces.
Each of these sides has only $O(w)$ positions in the strip.
Each dense interface can be assigned to an adjacent incidence.
With no incidence the whole patch uses the ordinary factor transfer.
In particular a signed calculation does not expand all of its
interfaces merely because one pair occurs.

\emph{Counting incidences.}
Each pair occupies $O(R^2)$ positions on the two axes. The
diagonal offsets of its possible intersections with a strip belong
to an interval of length $O(R^2+w)$. It can therefore be met by
$O(1+R^2/w)$ strips at a fixed scale. Multiplying by the charge
$\min(1+w,R^2)$ proves the bound, including breaks with
zero projection length. The corresponding charge for a selected
subset of strips is bounded by the same count.
\end{proof}

\section{A Grid of Adjusted Scores}
\label{grid:section}

The verification uses a binary tree of physical pattern intervals. At a cut
we keep a small table of minima in two adjusted coordinates. When an optimal
path crosses a line of the grid in these coordinates, we can store its arrival
using a level between two successive table entries. The total advance of the
entries pays for these records. Paths that stay in one cell have cost less
than \(G\). They use the local transfers described below and scheduled in
\cref{grid:clock}.

\subsection{Scores at the Cuts}
\label{grid:scores}

Work on the reversed pattern and text, as in \cref{outer:windows}.
In a bin of origin \(s\), diagonal \(v\) at pattern position \(x\) means
text column \(x+s+v\). The requested columns are \(m+s+v\) for
\(v\in\fragmentco{0}{k}\), restricted to real endpoints. Use the same
integer interval \(I=\fragmentcc{-3k}{4k}\) and cap \(K=k+1\) at every cut.
The initial vector is
\[
  F_0(v)=\min\bigl(K,\operatorname{dist}(v,\fragmentcc{-k}{2k})\bigr).
\]
Here the distance is the minimum absolute difference from a point in the
indicated interval. Enlarge the padded neighborhoods in \cref{outer:grids}
by a fixed constant to include these vertices and the margins for the
comparisons.

For any cut \(i\) of the tree, let \(F_i\) be the result of the consecutive
row updates of \cref{pre:update} up to \(i\), with one update per leaf.
By \cref{pre:clip}, these vectors are integer and \(1\)-Lipschitz and are
pointwise nondecreasing along the cuts. In particular, both ends of \(I\)
keep score \(K\). An attaining subcap path can be chosen forward in
each leaf and has an attaining prefix at each cut it visits.
Every path of cost at most \(k\) to a requested endpoint stays within
\(k\) diagonals of that endpoint. It starts at a site with zero initial
score and fits inside \(I\). Conversely, a subcap path gives a valid
upper estimate at a real endpoint. Its initial score is nonnegative,
and removing any starting padding from its text fragment cannot increase
its cost, by the insertion and substitution argument of
\cref{outer:windows}. Thus the requested entries of \(F_m\) are the exact
capped answers.

We will transfer across intervals containing several leaves. The same scores
result from a single update across such an interval when the incoming vector
is exact. To see this, take a forward winner of the single update below \(K\).
Its cost, plus the input weight, at any vertex on an end diagonal \(v_*\)
of \(I\) is at least \(F_i(v)+|v_*-v|\ge F_i(v_*)=K\).
The winner therefore stays inside \(I\) and splits at all intervening
leaf cuts. Conversely, concatenating consecutive row winners gives a
path in the enlarged comparison. The same argument applies when a path
from a weighted source of weight at least \(F_i(v)\) gives a subcap
candidate. An augmented distance can use reverse edges. Soundness
still follows by comparison with the single update on the exact vector
and its forward-winner guarantee in \cref{pre:clip}.

\begin{definition}[Grid entries and crossing intervals]
\label{grid:entries}
At cut \(i\) write
\[
  A_i(v)=F_i(v)-v,\qquad B_i(v)=F_i(v)+v,\qquad
  \beta_i(L)=\min_{v\in I:\,A_i(v)\le L} B_i(v).
\]
Define \(\alpha_i(L)\) by exchanging \(A_i\) and \(B_i\). Use
\(6k+1\) for an empty minimum. In each coordinate partition
\(\fragmentcc{-6k}{6k}\) into consecutive cells of \(G\) integer
levels, allowing a shorter final cell. An internal mark is the
largest level of a cell other than the final one. The two tables at
\(i\) contain \(\beta_i(L)\) for the \(A\)-marks and \(\alpha_i(L)\)
for the \(B\)-marks. For cuts \(i\) and \(j\) in order, put
\[
  J_{ij}(L)=\fragmentcc{\beta_i(L)}{\beta_j(L)}
           \cap\fragmentcc{-6k}{6k}.
\]
An \(A\)-crossing of \(L\) on a path from \(i\) to \(j\) means that
its adjusted \(A\)-coordinate changes from at most \(L\) to above \(L\).
The \(B\)-crossing interval and \(B\)-crossings exchange the coordinates.
\end{definition}

The definition includes the capped values. As \(v\) increases,
\(A_i(v)\) is nonincreasing and \(B_i(v)\) is nondecreasing.
At a fixed \(v\) both coordinates are nondecreasing with the cut.
It follows that \(\beta_i(L)\) and \(\alpha_i(L)\) are nondecreasing with
the cut. Each has total advance \(O(k)\). There are \(O(k/G)\) marks, so
the sum of the advances over consecutive intervals is \(O(k^2/G)\)
per bin. The same bound holds for the sum over all nodes at any one
depth, since their interiors are disjoint.

To follow a path, use its input weight plus the cost of the prefix
visited so far as the score at each vertex. Both adjusted coordinates
are then nondecreasing along every edge, since an edge costs at least
the absolute change of diagonal. Suppose a subcap winner from cut \(i\)
to cut \(j\) crosses an \(A\)-mark and \(L\) is the largest mark it crosses.
Its terminal \(A\) lies in the cell immediately above \(L\).
The path's entire range of \(B\)-levels lies in \(J_{ij}(L)\).
The input proves the lower bound. Every point at cut \(j\) with \(A\le L\)
is strictly to the right of the terminal point, so its \(B\) is at least
the terminal \(B\). This proves the upper bound, including equality.
The corresponding statement holds for \(B\)-crossings. A path with
neither kind of crossing stays in the same pair of coordinate cells
throughout, and its raw cost is \((\Delta A+\Delta B)/2<G\).

\subsection{Weighted Sites and Local Transfers}
\label{grid:sites}

At cut \(i\) a \emph{site} is a diagonal \(v\in I\) and a weight
\(w\ge F_i(v)\). Its two coordinates are \(w-v\) and \(w+v\).
A site's unit cone \(w+|y-v|\) is an upper estimate at every \(y\in I\).
If both coordinates of the site are at most the coordinates of a true
vertex, its cone gives that vertex's exact score. We then say the site
covers the vertex. We keep the cap separately and discard sites of
weight at least \(K\). Such sites cannot cover a subcap vertex.

Some lists index sites by a prescribed \(B\)-level. For a fixed cell
whose \(A\)-levels are \(\fragmentcc{a_0}{a_1}\), suppose a site with
coordinates \(A_*,B_*\) covers a vertex in the cell with \(B=b\).
We can replace it by a site in the cell at level \(b\). Require \(B_*\le b\)
and take the smallest integer \(a\equiv b\pmod 2\) such that
\[
  a\ge\max(A_*,a_0,b-2\max I).
\]
Skip the candidate if \(a>a_1\) or \(a>b-2\min I\). Otherwise the new
diagonal is \((b-a)/2\) and the weight is \((a+b)/2\). Both coordinates
weakly increase, so the new weight is at least the old cone at the new
diagonal. The new \(A\) is at most that of any covered vertex in the cell
with level \(b\), since that vertex satisfies these constraints.
This gives a single representative of all vertices covered at this level.
The reflected convention exchanges \(A,B\) and uses the order of \(-v\).
For a list of sites, it suffices to take the smallest \(A_*\) among those
with \(B_*\le b\), and then apply this rule.

A \emph{local transfer} specifies a pair of coordinate cells, an interval
\(J\) of \(B\)-levels within the \(B\)-cell, and a list of input sites in
this pair of cells with \(B\in J\). It returns at most one sound site for
each \(b\in J\), covering every subcap arrival at that level in the pair
of cells that the input sites can attain. The same operation is used
with the coordinates exchanged. A site covering a desired entrance can
follow a horizontal move to it and then the original suffix. The
augmented distances allow this move in either direction.

For each requested level \(b\), use the probe interval
\[
  I_b= I\cap\{z:a_0\le b-2z\le a_1\}.
\]
Let \(W(z)=\min_v(w_v+d_+(v,z))\) be the minimum over the submitted
sites before clipping, where \(d_+\) is the augmented distance.
A probe succeeds if \(W(z)+z\le b\). For any winning site \((v,w_v)\),
displacement gives \(W(z)\pm z\ge w_v\pm v\). The upper bounds are
\(W(z)+z\le b\) and \(W(z)-z\le b-2z\le a_1\). Each coordinate therefore
increases by at most \(G-1\) within its cell. Their average increase
is the raw cost \(d_+(v,z)<G\). Hence it suffices
to return feasible estimates that preserve every successful probe
whose winner has raw cost less than \(G\). Use the adjusted lower
bound \(\min J\) and strict adjusted cap \(\max J+1\). All sources have
\(B\ge\min J\). Cone extension and the signed cap preserve this lower
bound by \cref{pre:clip}. The long comparisons have length greater than
the \(O(G)\) span in this cell, so their contributing source and target
vertices are forward-comparable. A fixed enlargement by \(O(G)\) contains
all forward paths of raw cost less than \(G\). For installed matrices
one can use the augmented entries directly.

The exact successful probes form a prefix of \(I_b\) in increasing
diagonal order by the unit-cone inequality. Thus the same predicate
can be searched using the feasible estimates. At the rightmost success
\(z\), store the site \((z,b-z)\) in diagonal and weight coordinates
if its weight is below \(K\). Its adjusted coordinates are \(b-2z,b\).
This covers every desired vertex at level \(b\) in the pair of cells.
In particular, its weight is subcap whenever it covers such a vertex.
Use simultaneous binary searches across the levels. Each search uses
only its interval \(I_b\), which enforces the cell boundary and the
parity of attainable coordinates. For the other orientation use the
reflected order. The matrices of \cref{grid:leafmatrices}, the batch of
\cref{short:transfer}, and the signed operation of \cref{loc:near}
supply the weighted probes. \Cref{grid:clock} accounts for the preparations
that depend on the weights.

\subsection{Crossing Lists}
\label{grid:crossings}

For a node \([i,j]\), a crossing list covers every subcap optimal arrival
at \(j\) whose chosen optimal path from \(i\) crosses a mark inside the
node. Coverage uses a site in the arrival's pair of cells. An \(A\)-record
has a key \((L,b)\) for the cell immediately above the \(A\)-mark \(L\)
and the terminal level \(B=b\in J_{ij}(L)\). It covers arrivals whose
path begins with \(A_i\le L\) and ends in this cell at level \(b\).
For \(B\)-records exchange the roles. A path crossing both kinds of marks
needs coverage by one of the records. The site's path may differ from
the one being covered. We retain at most one site per key, keeping the
minimum other coordinate after restoration to the key level. The list
size is at most the sum of mark advances through the node plus one per
mark in each coordinate.

The leaf construction is given in \cref{grid:leafupdates}. Suppose the
children of \([i,j]\) meet at \(c\). Copy the right child's records.
Their level intervals are contained in the parent's by monotonicity of the
tables. Consider an uncovered path with a crossing in the left child and
no crossing in the right child. An \(A\)-record covering its arrival at
\(c\) has mark \(L\), and both that arrival and the terminal point belong
to the same pair of cells. Run a local transfer over \([c,j]\) on the
left records in this pair of cells, with requested interval equal to
\(J_{ij}(L)\) intersected with the \(B\)-cell. This interval includes the
sources and also includes the terminal \(B\) by the crossing bound from
\(i\) to \(j\). It can extend above \(\beta_c(L)\). The cone of the
representative at \(c\) gives the needed entrance score, so the transfer
covers the arrival at \(j\). Do the same for \(B\)-records and combine
by key. This proves the union guarantee inductively. There is at most
one interval of requested levels per cell and mark in either sign.

There is a useful spacing property at the input to these transfers.
For any \(A\)-record at cut \(c\) in an \(A\)-cell \((L,M]\)
and at \(B=b\), soundness of the site gives \(\beta_c(M)\le b\), and
its key gives \(b\le\beta_c(L)\). For the final \(A\)-cell the lower
bound can be replaced by \(-6k\). The resulting ranges of \(b\) for
successive \(A\)-cells decrease, meeting at most at an endpoint.
If \(j_A,j_B\) are the two cell indices, the differences
\(j_B-j_A\) are distinct across the occupied pairs of cells.
Since \(v=(B-A)/2\), the projection of only constantly many such pairs
can meet any interval of \(O(G)\) diagonals. The reflected lists have
the same property. In propagation the requested levels may grow
within the cell, and every such cell still contains a site from the
left list.

At the root, add the paths with no crossing by a local transfer
from the exact initial sites in each occupied pair of cells, with all
levels of that \(B\)-cell requested. There are \(O(k/G)\) occupied pairs
by the two monotonicities. At most \(O(k)\) levels are requested in
total. Their sites and the root crossing list cover every subcap
terminal score. The minimum of their unit cones and \(K\) gives the
full terminal vector. An array of minimum weights per diagonal and
two linear scans evaluate these cones.

\subsection{Reading an Implicit Cut}
\label{grid:reading}

An input request at cut \(c\) asks for a representative that covers all
true subcap positions at a specified \(B=b\). The rightmost position of
that level suffices, by the monotonicity of \(A\). At an unrealized level
any sound candidate, or an empty answer, is allowed. All direct requests
in this orientation ask for prefixes starting at \(\beta_c(L)\) for
internal \(A\)-marks \(L\). The root input is explicit. Any other cut
\(c\) is the split of one node \([p,e]\). Requests at \(c\) arise in
the calculation on \([c,e]\). At that time the crossing list of
\([p,c]\) is complete.

For a requested \(b\), let \(M\) be the smallest mark with
\(\beta_c(M)\le b\). If \(M^-\) is the preceding mark, the levels
assigned to \(M\) form the interval
\[
  \fragmentcc{\beta_c(M)}{\beta_c(M^-)-1},
\]
with \(\beta_c(M^-)=6k+1\) before the smallest mark.
Whenever \(B=b\) occurs, its rightmost position has \(A\) in the cell
ending at \(M\). Indeed, some position with \(A\le M\) has \(B\le b\),
and no position with \(A\le M^-\) does. The rightmost position at
\(B=b\) also minimizes the weight \(b-v\) at that level.

\paragraph{One prefix per mark.}
A request for mark \(L\) gives only the upper endpoint of a prefix
starting at \(\beta_c(L)\). For each \(M\), take the largest endpoint
sent for any \(L\ge M\) and clip it to the interval assigned to \(M\),
skipping empty intersections. This gives the exact union of requests
by a single right-to-left scan. Indeed, a level assigned to \(M\)
lies at or above \(\beta_c(L)\) exactly when \(L\ge M\).

Let \(h\ge1\) be the height of the physical tree, or one for a single
leaf. Cache one prefix of each assigned interval. If the requested
endpoint \(x\) exceeds the cache for \(M\), rebuild through
\[
 y=\min\left(\beta_c(M^-)-1,
       x+\left\lfloor\frac{x+1-\beta_c(M)}{h}\right\rfloor\right).
\]
Send just the endpoint \(y\) for mark \(M\) to \(p\), requesting
\(\fragmentcc{\beta_p(M)}{y}\).
If the requested length was \(d=x+1-\beta_c(M)\), the next rebuild
requires length at least \(d+\lfloor d/h\rfloor+1>(1+1/h)d\).
Clipping to the end precludes any further rebuild.
Thus each mark needs \(O(h\log(2k))\) builds.

\paragraph{Rebuilding a prefix.}
Index the completed crossing list of \([p,c]\) once in order of \(B\).
Prefix minima of \(A\) over both types of records give the best
crossing candidate at each output level \(b\).
For a path without a crossing, the entrance to \([p,c]\) lies in
the same pair of cells as its arrival. For the rightmost subcap
position at \(B=b\), its entrance level is therefore between
\(\beta_p(M)\) and \(b\).

For each \(B\)-cell meeting the output prefix
\(\fragmentcc{\beta_c(M)}{y}\), intersect the input prefix
\(\fragmentcc{\beta_p(M)}{y}\) with that cell. Restore the input
representatives to their levels in the pair of cells by
\cref{grid:sites} and run one local transfer on the intersection.
At each output level take the better candidate from the transfer and
the crossing list, restoring it to that level in the pair of cells.
This covers every required position by induction, since \(p\) is
the root start or a split at strictly smaller depth with horizon at
least \(e\). The assigned intervals decrease with \(M\), so the
output cells satisfy the spacing property of \cref{grid:crossings}
even for unrealized levels. Each build uses only these cell pairs.

\paragraph{Volume across predecessors.}
The small extension at each rebuild keeps the total extension bounded
even along a whole chain. Fix the split \(c\) of \([p,e]\).
For a direct request of mark \(L\) in a leaf \([i,j]\) inside
\([c,e]\), put \(s_L=\beta_p(L)\). The upper endpoint \(x\) satisfies
\[
 x+1-s_L\le 3(1+\beta_e(L)-s_L).
\]
Indeed, \cref{grid:leafupdates} requests at most
\(2(1+\beta_j(L)-\beta_i(L))\) levels starting at \(\beta_i(L)\).

Trace each request back to \(c\), retaining its original mark \(L\).
When merging requests, keep the mark attached to the largest
endpoint before clipping. At a split \(z\) the assigned mark
\(M\) is at most \(L\), since a request for a mark can only pass to
a smaller or equal mark. Thus \(\beta_z(M)\ge\beta_z(L)\ge s_L\).
All predecessors down to this split are at or after \(p\).
The new endpoint satisfies
\(y+1-s_L\le(1+1/h)(x+1-s_L)\), and the input to its predecessor
starts at or above \(s_L\). There are at most \(h\) extensions,
including the one at \(c\), and \((1+1/h)^h<3\).

The final cached prefixes at \(c\) are disjoint. Each lies within
the first \(9(1+\beta_e(L)-s_L)\) levels starting at some \(s_L\).
A build for \(M\) reads only \(\beta_c(M)-\beta_p(M)\) levels in
addition to its output length. Even counting all rebuilds, the total
input and output volume at \(c\) is therefore
\[
  \softO\left(\sum_L (1+\beta_e(L)-\beta_p(L))\right).
\]
The reflected bound holds for the other coordinate. At any depth
the nodes \([p,e]\) have disjoint interiors, so the advances telescope.

\paragraph{Order of computation.}
Compute the tables at the root start and process the leaves in pattern
order. Compute the tables and the crossing list at the leaf's end
together. Complete newly finished internal nodes in children-first
order using \cref{grid:crossings}. For each prefix length tried at a leaf,
follow the chain of predecessor cuts once in reverse pattern order.
Merge all requested endpoints at each cut, determine which prefixes
grow, and send their rounded endpoints to its predecessor. Then
visit the same cuts in forward pattern order, rebuilding only those
prefixes and using only completed crossing lists. Each local transfer
in a rebuild batches its level searches. Thus each length tried at a
leaf entails one backward and one forward pass of length at most the
height of the tree, with polylogarithmically many parallel stages.
The bound on stages holds independently of the earlier requests.

\subsection{The Physical Tree and the Matrices at Its Leaves}
\label{grid:leafmatrices}

Use a common balanced tree of whole slabs down to single slabs, with
the cuts fixed independently of the anchors. Within a slab request,
use nominal integer midpoint bisections. The decisions to stop depend
only on the presentations. At a length \(u\) inside a slab, a local
call uses one of the enlarged text cells of \cref{outer:grids}
of pitch a small fixed fraction of \(u\), chosen to contain its sources,
targets and margin. Calls at different diagonals can choose different
text cells. All comparisons at a node use the same physical pattern
cuts.

Let \(H_0=C_*\lceil R\rceil^2\) for a sufficiently large fixed \(C_*\).
For each small individual cell of length
\(u\le 8H_0(1+\min(a,b))\) with \(b>0\), install the full matrix by
\cref{outer:install}, increasing its fixed installation constant to
cover this cutoff. Here \(a,b\) are the actual packet counts on the
enlarged intervals, including endpoints. An installation can serve
every subsequent local probe at that comparison. These installations
leave the physical tree unchanged. Their total cost per scale is
\(\softO(R^2\sum_{b>0}(1+a)(1+b))\), charged by \cref{wide:dirty}.
When \(b=0\), the stored comparison with the text image supplies the
top-to-bottom entries by clean translation. An uninstalled small cell
with \(b>0\) has \(u=\Omega(R^2\mu)\) for \(\mu\asymp 1+\min(a,b)\).

Stop a nominal bisection at \(u\le 8H_0\). At greater lengths split
whenever the pattern interval has \(a>0\). If its pattern is exact
in the presentation, use three leaves instead. In the image use
one fixed mesh of pitch \(\lceil R\rceil\). Trim inward at each end
to the unique mesh point at distance in
\(\fragmentco{H_0}{H_0+\lceil R\rceil}\) from that end. Use a three-leaf binary tree with the middle and two ends as its
leaves in pattern order. Use the same three leaves for every text cell of the slab
request. The short leaves have length \(\Theta(R^2)\), since a nominal
short leaf is reached by midpoint bisection from above \(8H_0\)
and a trimmed end has length at least \(H_0\).
Since \(U\ge k\) and an active round has \(k\) larger than a
sufficiently large multiple of \(R^2\), each slab starts above the
stopping length. The resulting tree has logarithmic height.
The middle leaf uses the comparison against literal text, with the
endpoint windows of \cref{wide:windows} for a long middle.
Each trimmed end uses its own installed matrix
or the matrix translated to that end. At a join of these pieces, a local call uses
\cref{outer:ordinary} in a strip of width \(O(G)\), passing the signed
scores through constantly many matrices. A forward witness of raw
cost less than \(G\) stays in the strip by the displacement bound.
The matrices are already available at these cuts.

The prescribed matrices fit the static allowance of
\cref{outer:hierarchy}. At any nominal scale there are constantly many
nominal lengths because the original slabs have constantly many tail
shapes and cuts within them are integer midpoints. The middle leaf
has \(O(k/R)\) possible image starts in a neighborhood. Its length
is a multiple of the image mesh pitch within \(2\lceil R\rceil\) of
the nominal length minus \(2H_0\), giving constantly many choices
per scale. For a trimmed end one endpoint is nominal and the second
has at most \(\lceil R\rceil\) possible positions. There are
\(O(k/H_0)\) nominal endpoints per scale in the literal neighborhood.
The untrimmed short pieces also have only \(O(k/H_0)\) choices per scale.
The two counts are on separate comparisons, the pattern image against
literal text for the middles and literal pattern against the text image
for the short pieces. Use \cref{outer:hierarchy} for short windows and \cref{wide:windows}
for long clean middles, with \(\softO(k)\) preparation per choice.
The image mesh is fixed before classifying comparisons.

\paragraph{One weighted batch on a full-width leaf.}
At a leaf the inputs for many grid queries share a single row update.
All supplied sites are sound for the same incoming vector.
Taking their union preserves soundness and retains every attaining
source already present in an individual list. The long middle leaves use
one matrix for the union. A short leaf \(X\) has length
\(u=\Theta(R^2)\), but the batch can span \(\Theta(k)\) columns.
We use its matrices against a sequence of clean text runs and explicit
text packets, as follows.

For each possible short literal leaf in a neighborhood, bisect the
static text image to blocks of length \(\Theta(u)\). Obtain the full
matrix of \(X\) against each canonical node \(Z\) by cropping from
\cref{outer:hierarchy} with size parameter \(\max(u,|Z|)\).
At each depth the sum of widths and heights is \(O(k)\).
The cost is \(\softO(k)\) per possible leaf, hence
\(\softO(k^2/R)\) per neighborhood. A clean run in the actual text
is represented by canonical nodes and at most two partial end blocks.
Obtain each partial block directly from the original neighborhood
structure in \(\softO(u)\) time. For an explicit text packet install the
full matrix against \(X\). Split \(X\) into the exact runs and packets
of its presentation. Compare an exact run in its image against the
literal text packet, cropping in size \(u\) in the other presentation.
The enlarged neighborhood contains both axes, even when their image
translations differ by \(\Theta(k)\). Compare opposing explicit packets
directly in \(\softO(G^2)\) time each. Balanced full-side joins in the
original matrix convention give the matrix against the text packet
in \(\softO(R^2(1+a))\) time. Zero-width packets still count as breaks
of runs. The rectangles of zero width can be omitted from the sweep.

For this sequence of rectangles, sweep from left to right. At each
rectangle take its top sites and the arriving vector on the left,
compute its bottom probes and all \(u+1\) entries of its right side,
and pass that side to the next rectangle. Each weighted operation
on a pair of sides is a batched Monge search by \cref{pre:monge}.
Use augmented entries, converting incomparable entries to Manhattan
distance as in that lemma. Every forward-comparable source and probe
have a forward shortest path, which splits at the traversed interfaces.
Any additional augmented walk is a sound contribution. A source at
a column \(y>z\) and a bottom probe at column \(z\) have augmented
distance \(u+y-z\). Include the additional estimate
\[
  u-z+\min_{(y,w):\,y>z}(w+y)
\]
by a suffix scan over the top sites, written here as column-weight pairs
\((y,w)\). This also handles sources in rectangles to the right of
the probe. The sweep and scan give the exact augmented minimum over
the supplied list at every probe, including incomparable pairs.
Its overhead aside from sites and probes is
\(\softO(u(1+b))\) per short leaf per batch, where \(b\) is the number of text packets in the \(O(k)\) text
neighborhood of the leaf.

At each nominal bisection scale the tree has \(O(1+a_0)\) pieces
within a slab request. Only intervals meeting a pattern packet are
bisected, and their enlargements have bounded overlap. Charge all three
leaves of a trim to the scale of their clean parent, even if the ends
are much shorter. The pattern packet counts sum to \(O(a_0)\) per nominal
scale, where \(a_0\) is the packet count of the slab request. The crops, packet matrices and the interface work
of polylogarithmically many full-width batches on a short leaf cost \(\softO(R^2(1+a)(1+b))\), where \(a\)
counts the pattern packets of the leaf and \(b\) the text packets in its \(O(k)\) text neighborhood. We do
not bound this by the packet count of the whole slab, which can exceed the neighborhood count by the factor
\((m/k)/k\) below the square root. Instead, the sum over leaves with \(b>0\) is bounded by \cref{wide:dirty}
with this neighborhood count, and leaves with empty neighborhoods cost \(\softO(R^2)\) per pattern packet and
per unit term, as in \cref{wide:sparse}. The full-width sweep
is used only to update the two tables and freeze the leaf crossing list.
If another node needs a local call on a leaf, it uses the appropriate
cell matrices of span \(O(G)\).

\subsection{Computing the Leaf Tables and Lists}
\label{grid:leafupdates}

The same searches give both tables and the crossing list.
At a leaf \([i,j]\), try lengths \(d=1,2,4,\ldots\). For each
unfinished \(A\)-mark \(L\) request the input levels
\[
  \fragmentcc{\beta_i(L)}{\min(6k,\beta_i(L)+d-1)} .
\]
An empty input entry stays empty. Read the representatives by
\cref{grid:reading} and take their union over both orientations.
Let \(\bar W\) be the weighted minimum from these sites clipped at
\(K\). Soundness gives \(\bar W\ge F_j\).

For each requested \(b\) find the rightmost \(z\in I\) satisfying
\(\bar W(z)+z\le b\), if any. Since \(\bar W\) is \(1\)-Lipschitz,
successes form a prefix and the rightmost minimizes \(\bar W(z)-z\)
on it. Use one full-width batch of \cref{grid:leafmatrices} per
binary search depth. The searches range over all of \(I\).
Only the predecessor reads need \cref{loc:request}, separately in
each pair of cells. On a long clean middle, \cref{wide:windows}
preserves \(\bar W\) because site weights are nonnegative, so any
contribution below \(K\) has raw cost at most \(k\). All pairs are
forward-comparable when the length exceeds the diagonal span.
For shorter comparisons use an exact crop including incomparable pairs.

Stop \(L\) at the smallest \(b\) whose rightmost success satisfies
\(\bar W(z)-z\le L\). This gives \(\beta_j(L)\). Indeed, soundness
rules out a smaller level. At \(b=\beta_j(L)\), a vertex of score \(K\) has
\(\bar W=K\) by clipping and soundness. For a subcap score the two monotone
coordinates force its entrance level into the requested prefix,
so its representative preserves the score. If the level range is
exhausted without success, use the empty sentinel.

Use this final batch for \(L\) also for the records at
\(b\in J_{ij}(L)\). At a required arrival \(z'\) with last
\(A\)-crossing at \(L\), the entrance level lies between
\(\beta_i(L)\) and \(b\), so \(\bar W(z')=F_j(z')\).
The rightmost success \(z\ge z'\) has
\(\bar W(z)\le b-z\le F_j(z')<K\) and \(\bar W(z)-z\le A_j(z')\).
Restore \((z,\bar W(z))\) to level \(b\) in the cell above \(L\)
by \cref{grid:sites}. Skip failed searches and invalid or capped
sites. Reflect the calculation for \(B\)-marks.

The final prefix has length at most \(2(1+\beta_j(L)-\beta_i(L))\),
since the preceding length, if any, did not reach the entry.
This also covers the sentinel. Both the number of lengths and the
search depths are logarithmic. Apart from the shared sweeps, the
lists and probes cost \(\softO(1+\beta_j(L)-\beta_i(L))\) per mark.

\section{A Common Schedule for Short Periods}
\label{grid:clock}

For \(q\le \min(G,C_0\mu)\), the local transfer uses the batched singleton
operation of \cref{short:transfer}. Its tables for the strings persist,
while the weighted calculation uses the sites and probes of the current
batch. We synchronize those batches across the origins in a group.
A comparison can then charge its weighted preparations to the number
of leaves in its sibling.

\subsection{Sequencing the Batches}
\label{grid:clockstages}

Build the physical trees before computing the scores. For each slab,
reserve as many time slots as the largest leaf count of the slab among
the origins. For each origin place its leaves in order, with idle slots
immediately before its last leaf. All origins finish the slab in the same
slot. Within each slot the computations proceed in parallel stages.
Synchronize the prefix lengths and the binary search depths within
each length, then the newly completed nodes in children-first order.
At each new length use successive stages for the predecessor chain
and its rebuilds in \cref{grid:reading}. Each rebuild or
propagation synchronizes its local binary searches by depth. The chains,
the searches and the queue of newly completed nodes each have
logarithmic length. Thus each slot uses at most a fixed power of
\(\log k\) stages. There are no dependencies between different origins.
Requests for the same literal comparison in the same stage are
collected before executing a weighted batch.

A subtree used as a left child can receive a request from its completion
through the completion of its right sibling. A right child is used once
to propagate left records at the parent's completion. A root needs one
terminal phase. Hence a comparison pays for one weighted phase plus the
slots of its sibling, up to logarithmic factors. For a comparison of
whole slabs all these sibling slots are bounded by the sum of maximum
leaf counts of the sibling slabs. For an individual cell within a slab
request only its own origin participates, so count the actual leaves
of its sibling. No phase is needed for an idle slot in this case.
The synchronized slab completions also ensure that no idle gap from
a preceding slab belongs to a later sibling.

\subsection{Sharing Work in One Stage}
\label{grid:clocksharing}

A local call uses source and probe diagonals in an interval of
length \(O(G)\). In physical coordinates these are the diagonals
\(s+v\), where \(s\) is the bin origin. Fix one comparison and one
orientation. By \cref{grid:crossings,grid:reading}, only constantly
many cell pairs at a cut project within \(O(G)\) of any center.
A prefix build uses each such pair at most once, even when its input
starts below the output prefix. There are \(O(h\log(2k))\) builds
per mark for tree height \(h=O(\log m)\), one propagation per
relevant child, and at most one terminal phase. The origins are
at least \(k\) apart, so the ranges \(s+I\) have bounded overlap.
Thus any center sees only polylogarithmically many calls across the
schedule, including the searches within each operation.

Group the requests in a stage by their literal pattern piece and
text crop, using the guides of \cref{loc:near} with \(t=G\).
Restrict the sites and probes to each of the constantly many crops
and take the minimum over crops. Every forward witness of cost less
than \(G\) fits in some crop by \cref{pre:structure}, and entries of
a crop remain sound in the original comparison.

To prevent a source of one request from affecting another, fix
\(D_0=O(G)\) bounding the input weight spread of each request.
Such a bound follows from \(w=(A+B)/2\) and the two cell widths.
Color the diagonal intervals greedily in start order, leaving gaps
greater than \(2D_0+t\) within each color. The spacing bound gives
polylogarithmically many colors. Subtract the smallest input weight
in each nonempty request and use \cref{short:transfer} once per color
on the union of sites and probes. A wanted path of raw cost below
\(t\) now costs at most \(D_0+t\) including its weight. Every source
of another request costs more by the displacement bound, even for
augmented distances. Discard values greater than \(D_0+t\), restore
the subtracted weight and apply the strict adjusted cap. This gives
the success predicate of \cref{grid:sites} in both orientations.
Sorting costs only logarithmic factors on the sites and probes.

At each comparison the cost of the guide-dependent string tables for
\cref{short:transfer} is \(\softO(G^2q^2)\) once. A weighted stage costs
\(\softO(G^2q)\) plus its submitted records and probes. The orientations
and the finitely many crops or grid variants can be charged separately.

\subsection{One Product for Both Charges}
\label{grid:clockproduct}

Fix a length scale, a side of the tree and grid variants. For a
comparison indexed by a pattern interval \(i\) and text interval \(j\),
use packet bounds \(P_i,T_j\) on the two enlarged intervals, including
the switch counts if there are slab switches. Let \(P'_i\) be the
corresponding pattern bound for the sibling, large enough to pay for
its slots up to logarithms, and put \(P'_i=1\) at a root. Use the
factor bound \(\mu\asymp\min(P_i,T_j)\), rounded up to a power of two,
and \(D=R\) for small individual cells or \(D=G\) for groups and
long individual cells. The one-time allowance
\(\softO(D^2\mu^2)\) includes the string tables for
\(q\le\min(G,C_0\mu)\). One product covers these tables and all
weighted preparations for the pair of indices up to logarithms.
\begin{equation}
  D^2\mu^2+G^2q(1+P'_i)
   \ \lesssim\ D^2 T_j(P_i+P'_i).
  \label{grid:clockcharge}
\end{equation}
Here \(\mu^2\lesssim P_iT_j\), \(q\lesssim T_j\), \(G\le D\),
and \(P'_i\ge1\). If the comparison has no short-period call,
omit the weighted term. The product also bounds the one-time
comparison allowance in the other cases of \cref{loc:near}.

\Cref{wide:sparse} sums the products for the whole-slab groups and
the comparisons within slabs. The prefix and crossing-list
counts pay separately for the records and probes, including their
repeated submission in the searches. All comparisons use the same
threshold \(G\). The scheduling multiplies the number of parallel
search depths by the chain length, and the volume argument of
\cref{grid:reading} applies across all these stages.

\section{Transfers at Small Edit Cost}\label{loc:section}

The searches in \cref{grid:section} require exact answers only for
winners of raw cost below \(G\). We classify the strings of a
comparison once. We can then answer the successive requests without
repeating this classification. For the shortest periods we use the
common schedule of \cref{grid:clock}. In the other cases we bound the
number of times a narrow strip is visited.

\subsection{Which Scores to Compute}

Use a comparison of \cref{outer:grids} with actual pattern interval
\(X\) of length \(u\) and actual text fragment \(Y\) of length \(O(u)\).
The comparison is shared by the origins of a group or belongs to one
individual cell. Take \(\mu\) as in \cref{outer:grids} and put
\(D=R\) in small cells and \(D=G\) in groups and long cells.
For groups of slabs of length \(\Theta(k)\), the cost estimates here
use \(G\mu\gtrsim R\) and \(O(\mu G/R)\) origins per comparison,
by \cref{outer:parameters,wide:anchors}. \Cref{wide:sparse,wide:primary}
reuse the local constructions and give the charges for longer slabs.
In this section an \emph{origin request} uses a range of diagonals of
length \(O(k)\) in a group or \(O(u)\) in a cell. It may make several
local calls. We omit comparisons for which the full matrix already
serves the probes of \cref{grid:sites}.

\begin{definition}[Local call]\label{loc:request}
A call has a sign \(\sigma\in\{-1,1\}\), integer parameters \(b,r\)
with \(0\le r\le G\), a list of input sites \(v\) with raw weights
\(f(v)\), and a list of output diagonals \(z\), called probes.
The sites and probes belong to one diagonal interval of diameter
\(O(G)\). Write \(F(v)=f(v)-\sigma v\) and \(K=b+r+1\).
Assume \(b\le F(v)<K\). For each probe define
\[
 h(z)=\min\left(K,\min_v
  \bigl(F(v)+d_+(v,z)-\sigma(z-v)\bigr)\right),
\]
where \(d_+(v,z)\) is the augmented distance across the comparison.
The answer must lie between \(h(z)\) and \(K\), inclusive.
It must equal \(h(z)\) if \(h(z)<K\) and some attaining path
has raw cost below \(G\).
\end{definition}

Every adjusted edge cost is nonnegative. Every strict winner therefore
uses adjusted cost at most \(r\). Set \(t=G\) for the entire round.
The interval length \(u\) exceeds the diagonal span of a call, so by
\cref{pre:monge} every required pair has a forward shortest path.
The reflected call at an \(A\)-level uses sign \(+1\), and the call at
a \(B\)-level uses sign \(-1\). These are the only orientations needed.

We use the following spacing property throughout. Fix a comparison,
an origin and a sign. Up to logarithmic multiplicity, any interval of
\(O(G)\) diagonals meets only constantly many calls. Indeed the
occupied cells at a fixed input or output cut are ordered as in
\cref{grid:crossings,grid:reading}. The argument there also counts
empty levels and repeated builds. Count different search depths and
the two children separately. Translating to physical diagonals gives
the same statement across origins since origins are \(k\)-spaced
and their entire ranges have width \(O(k)\).
Consequently one can color intersecting enlarged calls with
polylogarithmically many colors. This is just an accounting device
except when batching simultaneous inputs in \cref{grid:clock}.

\begin{theorem}[Small-cost transfers]\label{loc:near}
At a fixed length scale the calls of \cref{loc:request} satisfying
this spacing condition can be answered with the following time bounds.
\begin{enumerate}
\item Allow \(\softO(D^2\mu^2)\) once per comparison and
\(\softO(1+r)\) plus the input and probe work per call.
For a period \(q\le\min(G,C_0\mu)\) allow also
\(\softO(G^2q)\) for each nonempty batch of \cref{grid:clock},
where \(C_0\) is a sufficiently large absolute constant.
\item In a group charge each origin request \(\softO((G+k/G)V)\),
where \(V\) counts the ordinary factors over its constituent slabs
before opposing pairs. In an individual cell with counts \(a,b'\)
on pattern and text charge \(\softO((G+u/G)(1+a))\).
\item For choosing cuts and handling marks, allow
\(\softO(R^2(1+a_0+b_0))\) per constituent slab request of a group
and \(\softO(R^2(1+a+b'))\) per individual cell with \(b'>0\).
These bounds apply to the sum over all uses of shared cuts.
\item Charge \(\softO(R^2)\) per opposing pair and
\(\softO(k^2/R)\) per static neighborhood.
\end{enumerate}
\end{theorem}

\subsection{Classifying the Starts}\label{loc:centers}

We prove the theorem by the following cases. Use \cref{pre:structure}
on \(X,Y\) with threshold \(t\), at cost \(\softO(t^2)\).
This is done before the scores arrive. Work separately on the
constantly many resulting windows, always taking the best answer.
The crop in the periodic case preserves the ends as well as the
starts of all witnesses of interest. Intersect the actual inputs
and probes with the crop before applying an operation.

\paragraph{Few intervals of starts.}
Merge the listed intervals onto a grid of pitch \(t\).
Each of the \(O(t)\) resulting bins needs a strip of width \(O(t)\)
by the drift of a required path. In each relevant call restrict the
sources to the bin and evaluate the weighted minima on that strip by
\cref{outer:ordinary}. The spacing property bounds the visits to a bin
by a polylogarithm. The cost apart from opposing pairs and the lists
is \(\softO(t^2\mu)\), within \(D^2\mu^2\) up to logarithms.
The same reasoning applies whenever we have \(O(t)\) such strips
in the whole comparison.

\paragraph{Periodic starts.}
Write \(Q\) for the primitive word in the periodic outcome and \(q=|Q|\). Use the guides of
total cost \(O(t)\) from \cref{pre:structure}. A reference offset
is the text coordinate minus the pattern coordinate on the two
guides, using the same phase origin. A witness has both physical and
reference drift \(O(t)\), as each offset change costs a path edit
or a guide edit. For \(q\le C t\) with a large fixed \(C\), use cores
of starts at pitch
\[
                  \rho=q\lceil t/q\rceil=\Theta(t).
\]
Use as center a multiple of \(q\) in reference offset. A fixed
translation of this grid to physical starts suffices for assignment
because of the \(O(t)\) guide drift. At \(q>Ct\), when \(u\) exceeds
a sufficiently large multiple of \(qt\), every required witness has
a common run of \(q\) exact matches with the two guides. Indeed
the edits of the three alignments split the advances into \(O(t)\)
exact runs. Equality of rotations forces equal phases on the long
run. The whole path is within \(O(t)\) of the corresponding unique
multiple of \(q\) in reference offset. Use these centers at pitch
\(\rho=q\), with cores of width \(O(t)\). For shorter \(u\) use the
interval of \(O(t)\) consecutive residues given by \cref{pre:structure}.
There are only \(O(1+u/q)=O(t)\) copies of this interval in the crop,
so the dense argument above applies.

Assign a probe to each center whose enlarged terminal window contains
it. A call needs only constantly many centers since its diameter is
\(O(t)\) and \(\rho=\Omega(t)\). Use binary search in the sorted
lists of starts and probes. A required witness stays in the enlarged
strip of its source core. If a necessary margin does not fit at the
crop edge, use a dense transfer against the actual crop.
There are constantly many such centers per request, at cost
\(\softO(tV)\) in groups or \(\softO(t(1+a))\) in cells.
In all these counts include visits from both orientations.

\paragraph{Arbitrary input weights.}
The core weights vary by \(O(t)\), since
\(\lvert f(v)-f(v')\rvert\le r+\lvert v-v'\rvert\).
Where a Lipschitz input is needed, extend just the surviving core
sites by their unit cones on the actual top edge. A cone is a feasible
boundary walk, so the triangle inequality for \(d_+\) prevents a
strict improvement at a probe. Conversely a strict decrease at an
attaining site would improve its probe. Thus this extension preserves
a required winner. Prefix and suffix minima of \(f(v)\mp v\)
give the extension on an ordered list. When using adjusted scores
one can also clip at the affine raw cap \(K+\sigma v\). Each artificial contribution has adjusted cost at least \(K\)
at every probe. Empty input lists give the cap everywhere.

\paragraph{Periods longer than \(G\).}
At \(G<q\le tR\) apply \cref{strip:ordinary}. Its base cost is
\(\softO((1+t/q)V)\) per center. For an origin request of span \(B\),
the total is \(\softO((t+B/G)V)\), since \((1+t/q)/\rho=O(1/q)\).
At \(q>tR\) there are \(O(1+B/q)\) possible strips of cost
\(\softO(tV)\) by the dense operation. This fits the same bound as
\(G\le R\). Use \(B=O(k)\) in a group and \(B=O(u)\),
\(V=O(1+a)\) in a cell. The dense calculations use the
opposing-pair charge of \cref{outer:ordinary}. The ordinary periodic
calculation has the separate mark and matrix charges stated in the
theorem. In particular its mark radius is \(O(R+G^2R)=O(k)\)
by \(G\le R\) and \(R^2G\le k\).

\subsection{Periods Up to the Grid Width}\label{loc:periods}

For \(q\le\min(G,C_0\mu)\), use the common schedule of
\cref{grid:clock} with \cref{short:transfer}. Its one-time cost
\(\softO(t^2q^2)\) fits \(\softO(D^2\mu^2)\). The schedule accounts
for each new batch of weights, including those created by successive
probe searches.

It remains to consider \(C_0\mu<q\le G\). In particular
\(\mu=O(R)\) here even when the previous cases used much larger
factor counts. Also \(u\gtrsim R^2\mu\) in individual cells by
\cref{grid:leafmatrices}, and in groups by \(u\gtrsim k\gtrsim R^2G\).
The group charge uses \(G\mu\gtrsim R\).
Use minimum guides to the same period word. The canonical choice
of \cref{seam:canonical} takes \(\softO(qt+q+t)\) time per comparison.
When assigning cores use these guides, with the same \(O(t)\)
uncertainty. Any restriction of such a guide remains minimum even
if the length of its reference can change by a whole number of
periods. Otherwise a cheaper replacement and a whole-period
translation of the remaining guide would improve the guide.

For \(r\ge G\mu/q\), the base cost
\(\softO((1+t/q)\mu)=\softO(1+r)\) pays for an ordinary strip
at each of the constantly many centers of a call. At smaller \(r\)
every required witness already has adjusted cost at most \(G\mu/q\).
This is the only further condition on the scores needed for
\cref{loc:selection}. Fix a sufficiently small constant \(c_*>0\).

\begin{proof}[Conclusion of the proof of \cref{loc:near}]
When \(q^2\ge c_*G\), use the isolated intervals of
\cref{loc:isolated} with \cref{unpaired:transfer}. Otherwise
\cref{loc:select,seam:selection,seam:coordinates,lem:static-seams}
supply the cuts and static comparisons. At centers with a possible
interaction use \cref{port:local}. Its shared gate work is
\(\softO(\mu qLt+t^2)\) for \(L=1+G\mu/q\), within
\(\softO(G^2\mu^2)\). At the other centers use
\cref{unpaired:transfer}. The remaining work is
\(\softO(1+r)\) per call in addition to the stated list and
geometric charges. The selection, seam positions, and tables use
only the physical comparison and the fixed threshold. Repeating
a list of \(O(t^2)\) mark pairs for the \(O(\mu G/R)=O(\mu)\)
origins of a group is also within the allowance.

Every finite contribution comes from an augmented comparison with
an actual site, or is capped. Hence taking the minimum with \(K\)
is safe. A strict minimum with an attaining path of raw cost below
\(G\) is represented in some crop and assigned center. Its branch
preserves the value. This proves both inequalities required in
\cref{loc:request} and all the time bounds.
\end{proof}

\section{Ordinary Transfers in Periodic Strips}
\label{strip:section}

The ordinary transfer of \cref{outer:ordinary} can read all entries
of a narrow boundary. A periodic comparison usually needs fewer
entries. We describe the scores between consecutive in-phase columns,
then choose the stored cuts so that few guide edits affect them.
This gives the ordinary calculation for the periodic centers in
\cref{loc:centers}.

Fix $t=G$ and guides of total cost $O(t)$ to a common primitive
word of length $q$. Start with $w=G$ and use a strip of width $O(w)$.
A center uses the assigned sources in its core, as in \cref{loc:centers}, and
probes in its enlarged terminal interval. If $q$ is within a fixed
multiple of the proposed width, increase $w$ to $\max(w,q)$ and
use pitch $d\asymp q\lceil w/q\rceil$ or a physical grid of comparable
pitch. The source core has width at most twice this widened width.
We can therefore fix the cap constant $C_2$ below before choosing
the fixed ratio that separates the two cases. At larger ratios use
the eligible centers of \cref{loc:centers} at pitch $d=q$ and guides
of cost $O(w)$. Such a strip has width $O(w)$ and a single eligible
reference offset. Let
\begin{equation}
 \lambda=1+w/q,\qquad
 U=C_1\bigl(R+w+q\min(q,w)\bigr).
 \label{strip:parameters}
\end{equation}
The constant $C_1$ is sufficiently large, and enlargements by
fixed factors in this section are included in its choice. In
particular,
\begin{equation}
 \lambda(1+U/d)=O(t+R/q).
 \label{strip:coefficient}
\end{equation}
Indeed, $d=\Omega(\max(w,q))$ and $\lambda/d=O(1/q)$ in both ranges.
For the calls with $q>G$, we use this routine only when $q\le tR$.
Thus $d=O(k)$ and $t=G\le R$ throughout.
In both cases $w=\Theta(G)$ and the local phases come from the guides.

\subsection{Scores at an Internal Cut}
\label{strip:profiles}

Subtract the smallest input weight of the core. Extend the supplied
scores by unit cones and cap them at $H=C_2w$, using a sufficiently
large fixed $C_2$. The supplied weights in the core have spread $O(w)$. In the grid
this follows from the width of the adjusted cells used for the strip.
The cap keeps every required forward witness. Every subcap path
is within $O(w)$ of the center by the length bound, including any
initial unit-cone move. Use a strip larger than this support, with
enough margin for the brackets below. As in \cref{pre:clip}, a
score obtained by a cone extension or an augmented boundary
matrix remains a feasible estimate. In this calculation each
strip has a constant cap. At its ends use the prescribed input
lists and the requested probes only, and restore the subtracted
weight after discarding capped values.

Record the guide edits at their physical coordinates, counting
zero-width edits as well. Also mark the endpoints of guide intervals
used in the comparison. Coincident endpoint and edit occurrences
are counted with multiplicity. At a horizontal cut at row $i$, define
$e_i$ to count marks within $O(U)$ of $i$ on the pattern and of
$i+\delta$ on the text, where $\delta$ is the physical center.
Include $\min(q,w)$ dummy marks at a string's beginning if a
backward neighborhood might pass that beginning. These are one
fixed set of dummy marks at the ends of the words, counted in
the same $O(U)$ proximity test as the guide edits. All marks
have total multiplicity $O(t)$ on each axis. A strip lacking
room at a crop boundary may instead use a dense transfer. The
centers within its necessary $O(w)$ side margin have bounded
multiplicity per nominal request.

\begin{lemma}[Describing Scores Through a Periodic Strip]
\label{strip:profile}
On a horizontal cut with both guide neighborhoods available, the
capped score vector on its strip has a description of
$O(\lambda(1+e_i))$ affine pieces of slopes $-1,1$ and
singletons, omitting intervals at the cap. The same bound holds
when missing backward neighborhoods are charged by the dummy marks.
Given boundary queries for the new row, it can be recovered in
time linear up to logarithms in its input description size and this
bound. If just selected output positions are needed, their count
can replace the size of the new description.
\end{lemma}

\begin{proof}
\emph{The local periodic words.}
For a relevant cut, take the preceding $C_3q^2$ positions on
each axis when $q=O(w)$, allowing $O(w+q)$ extra positions at
the ends. For larger $q$ take the preceding $C_3qw$ positions
and the $O(w)$ strip margin. In both cases the neighborhood
fits the radius $U$. Choose $C_3$ sufficiently large. On
each axis compare its neighborhood with an ideal interval of the
same length, of period $q$, whose phase is fixed at the right
endpoint by a chosen lift of the guide. The difference between
the guide coordinate and the corresponding ideal coordinate at
any earlier position in this neighborhood is $O(e_i)$. This
follows by counting the edits between the two positions. A
subfragment of the neighborhood is within $O(e_i)$ edits of its
corresponding ideal interval, by restricting the guide and
adjusting its reference endpoints by the two coordinate errors.
If the backward neighborhoods are missing, the dense
description of size $O(w)$ fits the bound by the dummy marks.
The bound also permits using a dense description for
$q=O(w)$ if $e_i\ge c q$ for a fixed sufficiently small $c>0$.

\emph{Brackets when $q=O(w)$.}
Write $F(j)$ for the capped score at column $j$ of this cut.
Bracket each relevant column by consecutive columns $a,b$
whose ideal ending phases agree with the phase on the
pattern cut. Include whole brackets, using the strip margins.
Known capped values outside the support are allowed as endpoints.
There are $O(\lambda)$ brackets. We prove that, for
$j\in\fragmentcc{a}{b}$,
\begin{equation}
  \min(H,g(j)-C_4 e_i)\le F(j)\le\min(H,g(j)),
  \qquad
  g(j)=\min(F(a)+j-a,F(b)+b-j).
  \label{strip:cones}
\end{equation}
Unit boundary moves give the upper bound. For the lower bound,
use a rectangle ending at this bracket with \(q^2\) preceding
rows and \(q^2\) columns before \(a\). Take the induced uncapped
raw weights on its top and left. Measure the backward margin
from the input or the last restriction, whichever is later. Intervening
ordinary cuts do not exclude any subcap walk, by the strip
padding. By \cref{pre:monge} and the initial cones, a subcap
winner can be taken forward. A site to the right of the target
can first move back to its column and then advance vertically.
Such a path enters through the top or left, and every augmented
continuation is feasible. Thus clipping this local minimum
at \(H\) gives the true capped profile. If there are no finite
sources, the profile is identically capped.

Replace both words in the rectangle by the equal-length ideal
words, keeping all weights and positions. Every ordered distance
changes by \(O(e_i)\) by the subfragment estimate. Manhattan
distances are unchanged. The ideal rectangle satisfies
\cref{pre:bracket} with zero edits, so its raw profile equals
its two endpoint cones. Both the minimum and the smaller cone
change by \(O(e_i)\) on returning to the physical words. Clipping
commutes with extending the endpoint cones and clipping again.
This proves \cref{strip:cones}.

\emph{One column when \(q\) is large.}
Now the drift of the two guides and the width of the support
leave just one relevant in-phase column \(z\) within \(O(w)\)
of the center. Trace back \(C_3qw\) positions on one axis.
The \(O(w)\) edits of the subcap path and the two guides must
leave \(q\) consecutive common matches. Primitivity forces equal
phases there. At such a vertex with column \(y\) and \(h\) rows
left, \(y+h=z+O(e_i)\) by the ideal-coordinate estimate.
Its suffix costs at least \(|j-y-h|\), whereas reaching \(z\)
costs \(O(e_i)\) by aligning the two ideal fragments in phase
and paying for their endpoint errors. If \(z\le y\), the Manhattan
cost \(h+y-z\) already suffices. This proves \cref{strip:cones}
with the single cone \(F(z)+|j-z|\). For both period ranges
dummy marks pay the dense cost near an initial boundary.

\emph{Recovery from the bounds.}
On either side of the peak of $g$ in \cref{strip:cones}, the
function $g$ has unit slope. Where $g\le H$, its integer
deficit from $F$ is monotone and has range $O(e_i)$, by the
Lipschitz bound for $F$. Thus only $O(1+e_i)$ pieces are
needed there. Where $g>H+C_4e_i$ the score is capped.
The remaining intervals have total length $O(1+e_i)$ per
bracket. This proves the description bound. Query the bracket
endpoints, then bisect on the linear parts until the values at
the endpoints force unit slope or the interval is a single
step. Each continuing interval contains a break. Read the
short transition intervals densely. In one batch of the
search use the cheapest raw endpoint of every input piece as
a representative, after restricting it to the relevant side
interval. The unit bound on endpoint distances makes that
endpoint sufficient. Apply \cref{pre:monge} to the sorted lists.
There are only logarithmically many batches. With prescribed
output probes we query just those positions.
\end{proof}

We will also use a version that keeps only prescribed in-phase
positions at certain cuts. A cut is eligible for this restriction
when its $O(w)$ strip has a clean two-sided buffer of length
a sufficiently large multiple of $q^2+w$ in both words.
This version is used only for $q\le w$, so the mark test of
\cref{strip:parameters}, with suitable constants, detects eligibility.
At a restricted cut retain its specified in-phase positions and
take the unit-cone extension of their scores before continuing.
It suffices that at each such cut the restarted profile retains
the winning prefix score at its crossing, possibly by a horizontal
move from a retained position. Induction over the cuts then preserves
the witness value. Every finite candidate follows a feasible
augmented walk.

Suppose a subsequent ordinary cut is close enough to the last
restricted cut that the backwards proof of \cref{strip:profile}
would pass it. The entire intervening strip is then inside
the clean buffer. From each retained rail position, match on its
rail to the next cut and move horizontally to the target.
The length bound gives equality with the unit cone centered
at that rail's new column. The output is the minimum of these
cones and the cap. It has $O(\lambda)$ pieces, since the
retained positions are spaced by $q$. For farther cuts use
\cref{strip:profile} starting at the last restriction. The application in
\cref{sec:unpaired} will verify the prefix condition.

\subsection{Using the Static Matrices at Horizontal Cuts}
\label{strip:partition}

Consider one slab in one nominal request, or one individual cell.
Use the pattern patches and explicit text pieces of \cref{outer:pairs}
in the pattern-transported orientation. We describe a partition into
horizontal strips whose boundary queries use one or two stored
rectangles, except for opposing pairs. The factor count is bounded
by the shorter list of patches or text pieces, even though all
cuts are horizontal.

Project an explicit text piece onto the pattern axis by subtracting
the center's physical offset and enlarging it by the strip radius
$O(w)$. Include the projection of a zero-width break. Both
sequences of endpoints are sorted. Process a pattern patch densely
if it meets a projected piece. Use the paired matrices at its
explicit intersections and the stored factors elsewhere in the
patch. Consider next an exact gap of the pattern between patches.
If it meets any projected pieces, let $l,h$ be the extreme
coordinates of their union inside the gap. Use $(X',Y)$ on a
subinterval containing $\fragmentcc{l}{h}$. Extend it on each
side into the corresponding clearance, the distance from that
extreme point to the end of the gap. If the clearance is large
enough to contain many simultaneous mesh points, choose the
endpoint from its middle third. If the clearance is
$O(R^2)$, use the gap endpoint and charge its dense profile
to the adjacent patch and the projected piece. Finally merge
the remaining intervals into maximal stretches. On each, the
whole strip lies in one exact run of the text presentation.
Use $(X,Y')$ there. Pattern external cuts stay at their literal
positions on the prescribed grids. \Cref{strip:figure} shows
the switches around two projected pieces.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.05cm,y=.72cm,font=\small]
 \draw[color1,thick] (0,1.9)--(9.4,1.9);
 \fill[color4!42] (1.45,1.72) rectangle (2.05,2.08);
 \fill[color4!42] (7.4,1.72) rectangle (7.98,2.08);
 \node[anchor=base west] at (.03,2.17) {Pattern};
 \draw[color3,thick] (0,.8)--(9.4,.8);
 \fill[color3!37] (4.38,.62) rectangle (5.06,.98);
 \fill[color3!37] (5.68,.62) rectangle (6.36,.98);
 \node[anchor=base west] at (.03,1.08) {Projected text};
 \draw[color2,very thick] (3.15,-.2)--(6.88,-.2);
 \draw[color2] (3.15,-.4)--(3.15,1.9) (6.88,-.4)--(6.88,1.9);
 \draw[densely dashed,black!55] (4.38,.6)--(4.38,.05) (6.36,.6)--(6.36,.05);
 \node[anchor=base] at (5.02,-.58) {Compare the pattern image with literal text};
\end{tikzpicture}
\caption{Between the two pattern patches, the image of the pattern covers
the span of the projected text pieces. Each switch can move within its
clearance. On either side of the switches the text is transported.}
\label{strip:figure}
\end{figure}

Each dense charge at this step is due to an opposing pair within
$O(R^2+w)$ along its projected axes. At a fixed strip it costs
$O(w)$ per pair up to logarithms, since the dense strip through one
patch is split against the explicit text pieces, with at most
one more exact run for each such piece. A charged endpoint may
also pay for one extra dense cut in an adjacent segment. The
pair and its endpoints arise at $O(1+R^2/d)$ centers, giving
$O(R^2)$ total by $w\le O(R^2)$ and $d=\Omega(w)$.
This rule applies also to the short-clearance switches.
A comparison with fewer than constantly many usable columns or
with no margin at a crop end can use the dense bound of
\cref{outer:ordinary}.

For each used center, the partition takes
$\softO(1+\min(a,b)+b_{\rm hit})$ time if the actual counts
are $a,b$, where $b_{\rm hit}$ counts the charged incidences.
If the patch list is shorter, search the projected text list
for the hits in each patch and the extreme hits in each gap.
If the text list is shorter, search the pattern list for the
beginning of each projected piece and walk through intersected
intervals. Each piece after the first gap requires crossing a
patch, which is an incidence. Merge the remaining portions
by their index ranges. This also bounds the number of segments
before charged incidences. In a group, summing over the
constituent slabs of one nominal request gives the actual
ordinary factor count $V$, including slab interfaces.

Within a remaining segment, one extra horizontal cut gives two
matrix queries in the same static comparison. On the transported
axis the translation is exact throughout the used strip, so its
static distances are valid between the physical cuts. We prepare
these middle cuts together with the switches.

\subsection{Choosing the Cut Positions Before the Scores}
\label{strip:cuts}

We first fix the mandatory slab cuts, then trim the clean runs
inside the resulting comparisons. Optional switches and middle
cuts are chosen last. The guide marks and endpoint marks used
in the following averages are fixed before any of these choices.
In particular, multiple edits at the same coordinate contribute
with their multiplicity.

\paragraph{The meshes and the mandatory cuts.}
Write $p_0=\lceil R\rceil$. Use the multiples of $p_0$ on each image
axis. On each literal axis also store the tagged runs
\[
             \{jp_0^2,jp_0^2+1,\ldots,jp_0^2+p_0-1\},
             \qquad j\in\mathbb Z .
\]
Keep the multiples of $p_0$ on the literal axes as well. If a
literal exact run maps to its image by translation by $\xi$,
exactly one position of each tagged run translates to an image
multiple of $p_0$. For fixed $\xi$ the simultaneous points have
pitch $p_0^2$. The tags on both axes allow either axis to be
transported in \cref{outer:pairs}. On the opposite side in that
definition use the uniform image submesh for the shorter trims.

A mandatory slab switch is a literal multiple of $p_0$ in its
slack interval of length $\Theta(k)$. Each use gives its pattern
mark an interval of nearby candidate cuts, with weight
$\lceil\lambda\rceil(1+\lceil k/d\rceil)$ for that use. The
rounding changes the bound by at most a factor of two and keeps
all sums integral. Minimize the total
weighted count on the literal mesh by sweeping the interval
endpoints, summing over all uses of the same cut. The weight pays
for the $O(1+k/d)$ nominal centers of a use. A mark affects an
$O(\min(1,U/k))$ fraction of the candidates, since $U\gtrsim p_0$.
Its average contribution is therefore $O(\lambda(1+U/d))$.
For a text mark the chosen position is fixed, and at most
$O(1+U/d)$ centers put it near that position. Keep one
physical cut across the two presentations. The images use their
own translations from this cut. The exterior endpoints are fixed
and use the input and probe work or the dummy marks.

Now clip the two presentation scripts to the actual comparisons
at the chosen mandatory cuts. On the opposite axis use the fixed
nominal range enlarged to cover all centers of this request.
The same list of pieces then serves every center, including when a
projected endpoint moves. Keep the guide marks used in the
proximity tests, including any marks near a clipped end. On the
transported axis trim each clean run to its first and last simultaneous points
\emph{strictly inside} the clipped run, using only the tagged
runs for these trims. If it has fewer than two such points,
include the whole run in the adjacent patches. Its length is then
$O(p_0^2)$, so the patch size and count from \cref{outer:pairs} are
unchanged. Keep the end patches at the mandatory and exterior
cuts. Trim on the opposite axis in its uniform image mesh and
keep the resulting short pieces. Count the endpoints, including
zero-width breaks, in the opposing-pair calculation. The
additional positions selected below do not change these trims
or the order of the pieces.

\paragraph{Candidates for optional cuts.}
For each dyadic scale $z\ge 100p_0$, partition the relevant
pattern axis into buckets of length $\lfloor z/24\rfloor$.
Choose a run of $p_0$ consecutive integers wholly inside the
central half of each bucket. Every interval of length in
$[z,2z)$ contains a complete bucket in its middle third. Indeed
the first bucket boundary at or after the start of the middle
third is less than one bucket length away, and the complete
bucket ends within two such lengths. Use this first bucket.
The central half permits $\Theta(z)$ integer run starts,
since the bucket length is at least $4p_0$.

For a clearance at scale $z\ge100p_0^2$, put its switch at the
unique cut of the selected literal run that translates to the
uniform image mesh. Include all $p_0$ positions of these runs
among the prescribed positions on the literal pattern axis.
If a clearance is shorter, take its end on the exact gap
and charge the resulting dense profile to its opposing pair
as in \cref{strip:partition}. For a middle cut use the unique
multiple of $p_0$ in the selected run on the active static axis.
For $z<100p_0$ use a split of the balanced tree on mesh positions
or an elementary interval. A dense charge at an endpoint also
allows one dense middle cut.

In a neighborhood the prescribed switches contribute
$O(p_0\sum_z(1+k/z))=O(k/R)$ positions, with the sum over switch
scales, since $z=O(k)$ and $p_0^3=O(k)$. The tagged runs and
the uniform meshes have the same size bound. At each scale
a segment endpoint has only constantly many candidate middle
buckets at distance $O(z)$. Prepare its matrix to each such
middle against the opposite neighborhood by \cref{outer:hierarchy}.
Keep also the matrices to the ancestor splits at the smallest
scales. Each of these crops costs $\softO(k)$.
The total is $\softO(k^2/R)$ per neighborhood. The hierarchy
is balanced by rank, so clustered prescribed cuts do not change
this bound.

\paragraph{Choosing the runs.}
For one constituent slab request or individual cell let $a,b$
be its actual packet counts. Include the two end pieces in the
counts below. Associate a switch at scale $z$ with the pattern
boundary and the opposing text endpoint at the two ends of its
clearance. At physical center offset $c$, a cut $v$ and its
opposite projection $v+c$ lie within $O(z+w)$ of those
respective ends. The same association works at a middle cut
incident to a switch, because its segment contains a constant
fraction of the clearance. At a fixed scale a whole unswitched
comparison uses its own endpoints and its centers span $O(z)$
on the moving axis. An endpoint determines only constantly many
cuts of a given kind at one center.

For $z=O(U)$ charge a nearby mark directly to the opposing
endpoint. The possible centers are within an interval of
length $O(U)$ on their grid, so their number is
$O(1+U/d)$. Including the factor $\lambda$, this gives
\begin{equation}
                 O\bigl(\lambda(1+U/d)\bigr)
 \label{strip:mark-one}
\end{equation}
per mark and opposing endpoint.

For larger $z$, put each pattern mark at its literal coordinate,
or also at its image coordinate for an image middle. A mark that
can be near such a middle lies strictly within the incident
clean run, since the middle is $\Omega(z)$ from both segment
ends. Its translation is therefore fixed. At most constantly
many buckets are close to each coordinate. In each, a mark
at $x$ gives weight
\[
                         (1+b)\lceil z/U\rceil
\]
to the interval of run starts placing the run within $O(U)$ of
$x$. Take a minimum total weight over the starts by sweeping
these intervals, including all requests that can use the bucket.
A fraction $O((U+p_0)/z)=O(U/z)$ of the candidate starts is
affected by each mark, so the minimum is at most the sum of
the corresponding average weights. The common conversion factor is $O(R)$ because each
opposing endpoint gives
$O(1+z/d)$ centers, and $\lambda(1+z/d)=O(Rz/U)$ by
\cref{strip:coefficient}.

For a text mark instead fix the pattern boundary and the scale.
There are constantly many possible buckets near that boundary
or its translate. The incident run fixes the translation, so
after selection each relevant cut lies in a fixed physical
interval of diameter $p_0=O(U)$. That interval is close to the
text mark at only $O(1+U/d)$ centers. This gives
\cref{strip:mark-one} without using the pattern-mark average.

There are $O(t)$ marks on each axis with the dummy ends included.
The total over the shared choices is therefore at most the sum
of $\softO(Rt(1+a+b))$ per use, including both presentations when
needed. The weighted sweeps use $O(t)$ interval records per use
and scale and the lists of occupied buckets. For a group sum
the per-slab charges, even when its length exceeds $NR$.
Writing $a_0,b_0$ for the enlarged slab counts, this is
$\softO(Rt(1+a_0+b_0))$ per constituent slab request.
At a fixed tree depth each slab belongs to only one group per
origin up to the fixed crop variants. In particular this
account does not require the group factor count to be $O(R)$.

\subsection{Cost of the Ordinary Periodic Operation}
\label{strip:cost}

The sparse boundary descriptions and the selected cuts now
give the ordinary transfer at each needed center. Keeping
fewer sites at eligible cuts uses the same preparations.

\begin{lemma}[Ordinary Periodic Strip Transfer]
\label{strip:ordinary}
Use the periodic guides and the centers of \cref{loc:centers}
with the width $w=\Theta(G)$ specified above.
For any selected subset of the prepared centers,
the ordinary transfer is sound and preserves every required
forward path of raw cost at most $w$ from the assigned
core to its probes. Its base time is $\softO(\lambda V)$
per center, where $V$ is the ordinary factor count before
opposing pairs. In a retained group or individual cell
we may use $O(\fp)$ for $V$ when its factor allowance is $\fp$.
In addition it takes the input
and probe work and the mark, matrix, and opposing-pair
charges above.

At an eligible clean cut one may require the path to visit
a supplied list of retained in-phase positions, allowing a boundary
move back to the crossing. This preserves a winner whenever the
restarted cones retain its prefix at each such cut. Apart from
the same separate charges, the base cost at that center
is then $\softO(V)$ plus the total number of retained
positions over its cuts. At any other ordinary internal cut
use the full profile and charge its base term to the
nearby mark or endpoint that prevented restriction.
\end{lemma}

\begin{proof}
Restrict the source pieces to their assigned core and use
unit cones, as above. At one scale the cores are disjoint,
and each probe uses only constantly many centers. Splitting
the pieces by the core boundaries costs their original size
plus the number of used centers up to logarithms. A piece
of the cone extension can use either unit slope, and the
center normalizations ensure that every required path fits
inside the strip and below its constant cap.

Use the partition of \cref{strip:partition} and the extra cuts
of \cref{strip:cuts}. The dense operations cost
$\softO(R^2)$ per opposing pair summed over centers, as
shown in \cref{strip:partition}. At any other cut use
\cref{strip:profile}. Each contributes the base
$O(\lambda)$ and $O(\lambda)$ per nearby mark. The choice
of cuts bounds the total mark contribution even for the
selected subset. Batched Monge searches on the matrices
take time proportional to the descriptions and the
desired probes, up to logarithms. The constantly many
centers with insufficient strip margins at a crop end can
use the dense exception of \cref{outer:ordinary}, charged
$\softO(wV)$ apart from opposing pairs. This costs
$\softO(tV)$ and is charged to the separate boundary work.

With rail restrictions, evaluate only the prescribed
positions at each eligible cut, using the same matrices.
The cone rule after that cut preserves the indicated prefix scores
by the preceding induction.
At a subsequent ordinary cut either \cref{strip:profile}
applies from this new boundary or the intervening
comparison is pure by the clean buffer, as established
after that lemma. The cost of querying the restricted
sites is linear in their number up to logarithms. An
unrestricted nondense cut that fails the clean-buffer test
has a nearby mark, including an endpoint of a guide
interval if needed. Its whole description then fits its
mark charge. Partition enumeration costs $\softO(V)$,
and dense incidence charges remain the same. A center
with no retained site where one is required can be
omitted in this restricted calculation.
\end{proof}

\section{Ordered Convex Envelopes and Duration Sweeps}
\label{sec:duration}

Periodic comparisons repeatedly transfer scores by convex kernels. We
first give an envelope representation that allows these transfers and
supports bulk reads. The same representation then lets a duration sweep
combine two lists of periodic comparisons without expanding the long
free intervals. The short-period and portal calculations use these
operations on their boundary scores.

\subsection{Ordered Convex Envelopes}

Fix an integer slope interval $\mathcal S=\fragmentcc{\alpha}{\beta}$
and write $B=\beta-\alpha+1$. Every array has a finite integer domain.
The slopes of an array are its successive differences. It is
\emph{discrete convex} if those differences are nondecreasing. All
values and slopes in this section are integers.

For a convex row $f$ on $\fragmentcc{a}{b}$ with slopes in
$\mathcal S$, define the intercept $I_f(s)$ and the breakpoint
$p_f(s)$ by
\begin{align*}
 I_f(s)&=\min_{x\in\fragmentcc{a}{b}}(f(x)-sx)
       &&\text{for }s\in\mathcal S,\\
 p_f(s)&=I_f(s-1)-I_f(s)
       &&\text{for }s\in\fragmentcc{\alpha+1}{\beta}.
\end{align*}
The first minimum is attained at the position just after all
the differences strictly smaller than $s$. That position also
minimizes the expression with slope $s-1$, by integrality.
Thus $p_f(s)$ is $a$ plus the number of differences strictly
smaller than $s$. These breakpoints are ordered in $s$. For
$x\in\fragmentcc{a}{b}$,
\begin{equation}
 f(x)=\max_{s\in\mathcal S}(sx+I_f(s)).
 \label{dur:row}
\end{equation}
At an internal position a slope between the adjacent differences
gives equality. At an endpoint use the extreme slope on that
side. The same formula extends the row by the rays of slopes
$\alpha$ on the left and $\beta$ on the right.

The representation exploits a second order, across the rows.
That order allows point queries and avoids enumerating the
slopes of each row during a bulk read.

\begin{definition}[Ordered convex envelope]
\label{dur:envelope}
An ordered convex envelope on an interval is the pointwise minimum
of an ordered list of convex rows on that interval with slopes in
$\mathcal S$. For each $s\in\fragmentcc{\alpha+1}{\beta}$
the breakpoints $p_{f_j}(s)$ are nondecreasing with the row
index $j$. A row can carry a label.
\end{definition}

The largest maximizing slope in \cref{dur:row} is at least $s$
exactly when $p_{f_j}(s)\le x$. At an integer $x$ before the
right endpoint the largest maximizing slope equals the forward
difference. Indeed all breakpoints are integral. Consequently
the forward differences are nonincreasing down the rows. The
matrix of values $f_j(x)$ is Monge in increasing row and
column order, by summing these difference inequalities. The
smallest minimizing row index is nondecreasing with $x$.

\begin{restatable}[Envelope operations]{lemma}{rslemenvelope}\label{lem:envelope}
An ordered convex envelope supports point queries with a
minimizing row, full convolution with a convex kernel having
slopes in $\mathcal S$, translation of positions and values,
reflection, clipping, splitting, and joining in $\softO(B)$
time per operation. A join requires adjacent domains and that
the joined array have slopes in $\mathcal S$. Reflection changes
the slope interval to $\fragmentcc{-\beta}{-\alpha}$. A single
row entry is available in polylogarithmic time.

A consecutive list of $l$ explicit samples of an array with
slopes in $\mathcal S$ can be installed in $\softO(B+l)$ time.
An affine interval can be installed in $\softO(B)$ time.
A supplied ordered list of $l$ convex rows with polylogarithmic
entry queries can be installed in $\softO(B+l)$ time as well.
Bulk reading or replacing $l$ consecutive values takes
$\softO(B+l)$ amortized time over a destructive sequence of
operations. A bulk read may also return the label of an
attaining row at each position. The representation can keep
read-only versions for row retrieval.
\end{restatable}
We prove \cref{lem:envelope} in \cref{app:routine}.

\subsection{The Common-Duration Calculation}

Suppose two axis lists are partitioned into consecutive pieces.
We measure nominal lengths and chosen durations in whole periods of
a word of length $q\ge1$. Choosing a duration still incurs edit
cost in letters. Free pieces have just their nominal duration,
with cost zero. Other pieces supply a convex cost on an integer
interval of durations. The directions of their slopes determine
the sign convention in the sweep.

\begin{definition}[Common-duration cost]
\label{dur:objective}
On the $X$ axis the duration costs have slopes in
$\fragmentcc{-2q}{0}$, and on the $Y$ axis they have slopes
in $\fragmentcc{0}{2q}$. A source or a target can be a
corner of the resulting grid of piece boundaries, or an
interior point of an edge in a free piece. A partially
used free piece contributes only its traversed length.
For a source $u$ of weight $w(u)$ and a target $v$
following it coordinatewise, the common-duration cost is the
minimum over choices of durations between these points of
\begin{equation}
 w(u)+\sum\text{piece costs}+h(A-B),
 \qquad h(z)=2q\max(0,z).
 \label{dur:cost}
\end{equation}
Here $A$ and $B$ are the respective sums of chosen
durations on $X$ and $Y$, including partial free pieces.
\end{definition}

For the periodic application, a piece $U$ of physical length $l$
with duration $a$ on $X$ has cost
$\ed(U,Q^a)-(qa-l)$, using its fixed starting phase in
the periodic word. A piece $V$ of length $l$ on $Y$
has cost $\ed(V,Q^a)-(l-qa)$. The raw cost as a function
of duration is convex by Monge and periodic translation.
Its differences lie in $\fragmentcc{-q}{q}$ by endpoint
Lipschitz continuity. Therefore the adjusted costs have the
required slopes. To see the cost of the imbalance, join
the respective periodic fragments on each axis. They start
in the same phase and their lengths differ by $q|A-B|$.
Align them by paying this length difference. Adding the
two adjustments and subtracting the physical diagonal
change leaves the term $q|A-B|+q(A-B)=h(A-B)$.
For portions with aligned phases this proves that
\cref{dur:cost} is an upper bound on the actual adjusted
distance. Free pieces realize their nominal cost by the
appropriate one-sided guide. We will show in \cref{port:transfer} which choices of
durations preserve a required witness.

When the endpoints move along two fixed free edges, the intervening
nonfree pieces stay the same. We can then evaluate the cost directly.
Let $i,j$ be the source and target offsets, each the nominal $Y$
coordinate minus the nominal $X$ coordinate in periods. For a piece
of nominal length $\ell$ and duration $a$, write $D$ for its cost as
a function of $x=a-\ell$ on $X$ or $x=\ell-a$ on $Y$. Both kinds of
costs have slopes in $\mathcal S=\fragmentcc{-2q}{0}$.

\begin{lemma}[Fixed duration lists]\label{dur:fixed}
Assume all sources precede all targets coordinatewise and the
same two contiguous sublists of nonfree pieces intervene for
every pair. The unweighted cost in \cref{dur:cost} is the
discrete convex function $\mathcal K(j-i)$ given by
\[
  \mathcal K(z)=\max_{s\in\mathcal S}
       \bigl(sz+J(s)\bigr),\qquad J(s)=\sum_D I_D(s),
\]
summing over the two sublists. With polylogarithmic piece queries,
preparation takes $\softO(q)$ time per nonfree piece. One entry
takes polylogarithmic time. Applying the kernel to an ordered
convex envelope with slopes in $\mathcal S$ on a source interval
and retaining a target interval takes $\softO(q)$ time.
\end{lemma}

\begin{proof}
Let $E$ be the convolution of the signed error costs $D$, using
zero on $\{0\}$ for empty lists. Free pieces, even partial ones,
have zero error and zero cost. For $z=j-i$ the imbalance is
$A-B=\sum x-z$, so the minimum is $\min_d(E(d)+h(d-z))$.
Since $E$ has slopes in $\mathcal S$, the closest point of its
domain to $z$ attains this minimum. This extends $E$ by its
extreme rays. Now apply \cref{dur:row} and add intercepts as
in \cref{lem:envelope}.

Compute each $I_D(s)$ by convex binary search. Store prefix sums
at each slope on each axis, giving $J(s)$ by subtraction for any
two sublists. The expression maximized over $s$ is concave since
each intercept is a minimum of affine functions. Binary search
therefore gives one entry, even with ties.

Including an incoming row $f$ in the convolution gives intercepts
$I_f(s)+J(s)$. Add $J(s)$ to each column $s$, preserving row order
and labels as in \cref{lem:envelope}. Extend the product domain
by its extreme rays to include the target interval, then clip to
that interval. These extensions leave the intercepts unchanged.
\end{proof}

\paragraph{Sweeping the grid.}
The sweep computes \cref{dur:cost} simultaneously over
weighted sources and prescribed targets. Its state tracks
the difference in accumulated durations. The sign of this
difference determines which piece can be processed next.

\begin{lemma}[Duration sweep]
\label{lem:duration-sweep}
Assume all sources precede all requested targets coordinatewise.
The minimum common-duration cost over the sources, with an
attaining source, can be computed by a sweep through the
grid of piece boundaries. For a visited state with preceding
duration intervals $\fragmentcc{a_i}{A_i}$ and
$\fragmentcc{b_j}{B_j}$ the state costs
$\softO(q+(A_i-a_i)+(B_j-b_j))$, counting a missing
interval as having spread zero.

Source and target lists on consecutive parts of free edges
cost additionally their total explicit lengths plus
$\softO(q)$ per list, with the amortization of
\cref{lem:envelope}. A single full free edge may supply the initial
envelope before any other contribution reaches its far state, and a
terminal free edge may return an envelope after the last update,
provided the common slope interval after orientation, including
$\fragmentcc{-2q}{0}$, has size $O(q)$.
For an input envelope, attainment can be recorded by an
incoming row and recovered as a site by a convex minimum
query on that row. Restricting the grid or its transitions
gives safe upper estimates and preserves a minimum whenever
a greedy ordering of some attaining duration choice is retained.
\end{lemma}

\begin{proof}
Write $x_i,y_j$ for the nominal coordinates of two
piece ends and set $A_0=B_0=0$. At state $(i,j)$, after
whole pieces $i,j$, use residual indices in
$\fragmentcc{-B_j}{A_i}$. A correction from index $z$ to
$z'$ at the same state costs $h(z-z')$. Close the state
under these corrections. Its closed profile is
nonincreasing with slopes in $\fragmentcc{-2q}{0}$.
For $z\le0$ one may advance through the next $X$ piece
of duration $a$ at its piece cost and move to $z+a$.
For $z\ge0$ one may advance through the next $Y$ piece
of duration $b$ and move to $z-b$. Both are permitted
at zero. Discard advances outside the grid.

At a corner inject a source at residual zero. For a
source point $(u,y_j)$ in a free $X$ piece with far
coordinate $x_i$, inject at state $(i,j)$ and residual
$x_i-u$. For a source point $(x_i,v)$ in a free $Y$
piece use residual $v-y_j$ at this same state. At a
target use the identical convention to read the residual.
The residual accounts for the suffix of the free piece
between a point and the far corner. At the near corner
use that corner's true state, or route its value through
the full free piece before using the far state. This
also covers the case when both endpoints are in the same
free piece.

\paragraph{Correctness of the recurrence.}
Along any route let $z_{\mathrm{in}},z_{\mathrm{out}}$ be the
injected and extracted residuals. The signed sum of the
corrections is
$z_{\mathrm{in}}+\sum a-\sum b-z_{\mathrm{out}}$.
The contributions of both incomplete free pieces in this
expression cancel the full-piece convention, so the sum is
$A-B$. Subadditivity of $h$ implies that the route costs
at least \cref{dur:cost} for its chosen durations.
This proves safety even if some states are omitted.

Conversely fix a choice of durations and two endpoints.
While both sides have pieces left, follow the sign rule,
breaking ties arbitrarily. When a single side remains and
the sign blocks its next advance, correct to zero.
At the target state correct to the target residual. The
indices stay in range. Adding $a$ to a nonpositive index
cannot exceed the current upper bound $A_i$, and
subtracting $b$ from a nonnegative index cannot go below
$-B_j$. The corrections also stay in the domains.
All corrections have the same direction. Indeed if
only $X$ remains and a correction is needed, it decreases
the residual to zero. Later such corrections also
decrease it. The final residual after the last advance
is at least the required target index. A positive target
index belongs to a final free $X$ piece of at least that
duration. The case with
only $Y$ left is the reverse inequality. If there are
no corrections until the end there is only one correction.
Thus the sum of their costs is exactly $h(A-B)$.
This constructs an attaining route for the given choice.

\paragraph{Size of a state update.}
Pass the nonpositive or nonnegative half of each
predecessor profile to the appropriate neighbor, duplicating
only its value at zero. A received half undergoes a full
convex convolution, by the $X$ cost on
$\fragmentcc{a_i}{A_i}$ or by the reflected $Y$ cost
on $\fragmentcc{-B_j}{-b_j}$. Both have slopes in
$\fragmentcc{-2q}{0}$. The resulting vectors have domains
\[
 \fragmentcc{a_i-B_j}{A_i}
 \qquad\text{and}\qquad
 \fragmentcc{-B_j}{A_i-b_j}.
\]
Their overlap has
$1+(A_i-a_i)+(B_j-b_j)$ indices. Compute its pointwise
minimum by bulk reading those indices and reinstall it.
Outside the overlap, the contribution from across it
extends from the nearest overlap endpoint by the
corresponding extreme ray. For example, on the left,
the best value at the leftmost overlap position extends
with slope $-2q$. It improves precisely a suffix of the
left part, since the existing slopes there are at least
$-2q$. Binary search for the change and install the
affine interval. The right part uses the ray of slope
zero and an improving prefix. Any ray based on a
position farther in the overlap is dominated by the ray
from its nearest endpoint by the slope bound. Thus the
merged profile is the exact closure of both contributions.
If there is one contribution, use its exterior rays
directly. A state with none can be left empty.

An explicit source list is first closed internally.
Scan its prefix minima and the suffix minima after
adding $2qz$ to the entry at index $z$, then subtract
$2qz$ from the latter. The minimum of the two scans
gives the closure, including attaining labels. Merge
this interval with the state profile by the same
overlap operation, installing the two exterior rays
where they improve old scores. A closed source
envelope can be supplied directly. If its orientation
or original slopes differ, first reflect if needed
and close it by convolving with $z\mapsto h(-z)$ on
the finite range containing every difference between
a retained output index and an input index. Use the
common slope range for the two inputs if needed.
Enlarging the range adds columns copied from an old
extreme column with one common shift, since beyond an old
extreme slope the intercept minimum is at the
corresponding domain endpoint. On the retained output
domain each convolved row has slopes in
$\fragmentcc{-2q}{0}$, since there it is a
minimum over translates of the full correction function.
After restricting the domains of the rows, keep just
these slope columns. The initial full input edge, which no other contribution
precedes at its far state, can simply be extended by its rays.
The terminal output edge can be extracted after the last update
by splitting its state, without
enumerating the whole edge. These operations have the
costs of \cref{lem:envelope}. The bulk bound applies
because the two outgoing profiles use disjoint
portions of the state envelope except at the single
value zero.

\paragraph{Attaining input rows.}
Label each input row by its index in the original
envelope. A convolution keeps the label of the
contributing row. Splitting, clipping, and joining
keep the corresponding labels, and when merging an
overlap record an attaining label at each sampled
value. The extreme rays used for an extension are
allowed index corrections, so they keep the label
of their base value. When a bulk operation
reinitializes from explicit samples, each new cone
carries the label of its source sample. Its extended
values can be realized by index corrections from
that sample. Thus every finite score with a row
label is realized using the corresponding original
row, even if at an input position that row's value
is larger than the original envelope value.

For an explicit list, label a source by its site. For an input
envelope, keep a read-only copy of its rows. Fix a target of
nominal offset $j$ and let $f$ be the original row named by
its label, indexed by source offset $i$. The intervening
nonfree pieces are fixed along the free source edge. Minimize
$f(i)+\mathcal K(j-i)$ by convex binary search using
\cref{dur:fixed}. If needed, prepare its prefix tables on
the distinct pieces crossed by the sweep, charging each to
a visited state. Every route carrying the label crosses all
the intervening nonfree pieces.

The recovered site and row value have cost at most the labeled
score by the route bound. If the sweep retained an optimum,
equality holds, and $f(i)$ must equal the original envelope
value there since a cheaper row at $i$ would improve the optimum.
Any minimizing label and any minimizing $i$ suffice in a tie.
\end{proof}

\paragraph{Truncating the duration ranges.}
The running time depends on spreads of duration intervals.
For a piece with nominal length $\ell$ in periods and guide
cost $c$, it suffices to keep durations in
$\fragmentcc{\max(0,\ell-C_0(c+1))}{\ell+C_0(c+1)}$
for a sufficiently large absolute constant $C_0$.
Here is the saturation argument. With at most $c$ edits a
guide consists of exact runs separated by its edits. A pure
word shorter than the reference by a sufficiently large
multiple of $(c+1)q$ embeds into the physical word.
Greedy matching along the exact runs loses fewer than $q$
letters per restart. Conversely a pure word longer than
the reference by that margin can contain the exact runs and
all present edited letters in order, spending fewer than
$q$ letters per restart, and substituting for each letter
absent from the period. Every absent letter requires a
substitution or a deletion. Thus the ordinary distance on
the short tail is the length difference, and on the long
tail it is the length difference plus the count of absent
letters. In the $X$ adjusted cost the two tail slopes in
period units are $-2q$ and zero. In the $Y$ adjusted cost
they are zero and $2q$. Clamping a duration toward nominal
cannot increase \cref{dur:cost} because a zero-cost tail moves
the imbalance in the favorable direction, and a tail of
magnitude $2q$ pays for any increase of $h$ caused by that
move. This proves the claimed truncation, including when a
lower tail is absent. It also shows that a visited cell
meeting two such pieces of guide costs $c,c'$ contributes
only $\softO(q+c+c')$ to the sweep.

\section{Transfers for Short Periods}
\label{short:section}

The grid supplies weighted sites and a list of probes for each batch.
When the guides have a short common period, we can prepare the
comparisons between their pieces once and then carry just the needed
boundary scores through the rectangles. The clock of
\cref{grid:clock} charges the weighted batches.

\begin{lemma}[Short-Period Transfer]
\label{short:transfer}
Let $X,Y$ have guides of total cost $O(t)$ to a common primitive word
$Q$ of length $q$, where $1\le q\le t$. Given access to the letters of $X,Y,Q$
and to the guide endpoints and edits, we can prepare the comparison
in $\softO(t^2q^2)$ time. A batch supplies $r$ top sites with
word-sized integer weights and $p$ bottom probes. At each probe the
operation returns the minimum weight plus augmented distance from a
supplied site, in total time $\softO(t^2q+r+p)$. An empty source list
returns infinity.
\end{lemma}

\subsection{Scores and Side Descriptions}
\label{short:setup}

Let $F_0(y)$ be the unit-cone extension of the sites supplied to this
batch. On the left column the value at row $i$ is $F_0(0)+i$.
The minimum of the weighted augmented distances is $1$-Lipschitz
along either axis. From the cone-extended top, every value has a
forward winner. Indeed, a top source to the right of a target can
first move to the target column and then delete the pattern prefix.
The triangle inequality makes the cone extension exact. Consequently
the entering weights on the top and left of any rectangle determine
its bottom and right scores. A forward winner supplies equality at
one of the entering sides, and no augmented continuation can
improve the true value. This also handles the empty-axis cases.

Put $D=q^2+q$. From the phase-zero copies in each exact guide run
of length at least $4D$, remove $D$ letters on either side, retaining
a pure piece. Here the length test is on the complete phase-zero
copies. The intervening intervals, including both ends of a word,
are dirty pieces. There are $O(t+1)$ pieces and $O(tD)$ dirty letters
on each axis. Immediately before every internal piece boundary
there are $D$ pure letters ending in phase zero.

\paragraph{Scores between gates.}
\label{short:cones}
On a side parallel to a moving word, consider a complete phase-zero
copy at $[x,x+q]$, with $x\ge D$, where the fixed axis has the preceding
pure guard. For the raw scores $F$ let
\[
  C(h)=\min(F(x)+h,F(x+q)+q-h),\qquad 0\le h\le q.
\]
Write $e_x$ for the number of guide edits in the preceding $D$ moving
letters, measured from the last lift at $x-D$ to the beginning lift
of this copy. Count zero-width edits between the two lifts. In the
rectangle of the preceding $D$ fixed letters against $[x-D,x+q]$,
the entering weights give the true raw profile by
\cref{short:setup}. When $e_x<q$, the moving guide image has
length at least $D-e_x\ge q^2$. The fixed guide is pure.
Apply \cref{pre:bracket} to get
\[
             0\le C(h)-F(x+h)\le 2e_x .
\]

\paragraph{Storing a side.}
\label{short:profile}
On a pure piece $e_x=0$ at every bracket, so it suffices to keep the
phase-zero samples. On a dirty piece use the unit-slope runs and
singletons of \cref{pre:bracket}. A guide edit affects only $O(q)$
brackets, since complete copies have disjoint interiors. The first
$D+q$ letters can be explicit once per axis and all other uncovered
letters number $O(tq)$ by trimming the exact runs. Thus if $c_U$
bounds the description on dirty piece $U$ at an internal boundary
of the other axis, then
\[
                  \sum_U c_U=O(tq)
\]
on either axis. Use the subdivision in \cref{pre:bracket} and batch
the probes at each depth. On an input unit-slope run only its cheaper endpoint
is needed, since the distances are $1$-Lipschitz in the source.

\subsection{Static Preparation}
\label{short:pieces}

For a dirty piece $U$ let $L_U=|U|$ and let $a_U$ be its restricted
guide cost. Split its exact runs into whole powers and end fragments
of length at most $q$, keeping unmatched or substituted letters
separately. There are $d_U=O(1+a_U)$ parts. Use disjoint cut lifts in
the guides, so $\sum_U d_U=O(t)$ and $\sum_U L_U=O(tq^2)$ on either
axis. Start the comparison of two parts of lengths $l,l'$ with a
matrix on at most $q$ letters per side. Double and concatenate
copies on either axis to obtain its rectangle in
$\softO(q^2+l+l')$ time by \cref{pre:hierarchy}. Join the parts along
both axes in balanced order. A dirty pair $U,V$ costs
\[
       \softO(d_Ud_Vq^2+d_VL_U+d_UL_V).
\]
Their sum is $\softO(t^2q^2)$. Keep the original convention for
matrix joins, and use \cref{pre:monge} to answer incomparable
entries.

\paragraph{A dirty piece and a power.}
\label{short:dyadic}
Take $B_U$ to be the least multiple of $q$ at least
$L_U+(2a_U+1)q$. For any fragment $V$ of $U$ write $h(V)$ for the
number of its letters absent from $Q$. For any periodic fragment
$W$ with $|W|\ge B_U$,
\begin{equation}
 \ed(V,W)=|W|-|V|+h(V).
 \label{short:long}
\end{equation}
Indeed, embed each exact run at its next phase and each other
present letter at its next occurrence, substituting for absent
letters. There are at most $a_U+1$ runs and $a_U$ other letters,
so at most $|V|+(2a_U+1)q$ positions suffice. The unused positions
are insertions. The length bound plus the cost of each absent
letter proves the reverse inequality. Store prefix counts for $h$.

Prepare $U$ against $Q$ as above. Double and concatenate this whole
matrix to make widths $B_U$, $2B_U$ and the widths $N\le B_U$ of its
pure partners. Each width costs $\softO(L_U+B_U)$, and there are
$O(t)$ partners. Since $\sum_U B_U=O(tq^2)$, this is in the static
budget. In particular every required width is prepared from whole
matrices before the batch.

\subsection{A Weighted Batch}
\label{short:pure}

Process the piece rectangles in row order. On a restriction of the
original top retain the supplied sites inside and the cone values
$F_0$ at both ends. An outside cone reaches the interval through
an end. Sorted sites give these two values by prefix and suffix
minima. The original left column takes just the first point on
each restriction, since its slope is one. Read exterior sides
parallel to dirty pieces explicitly, for total length $O(tq^2)$
on either axis. For two dirty pieces use their prepared matrix,
\cref{pre:monge} and the boundary searches above.

On an internal pure side keep the samples as an ordered convex
envelope with slopes in $[-q,q]$, using \cref{lem:envelope}.
For two pure pieces, each in-phase diagonal propagates its incoming
sample by exact matches. The Lipschitz bound supplies the reverse
inequality. In a rectangle of height $L$ and width $N$, the sampled
left and top diagonals occupy the consecutive ranges $[-L,0]$ and
$[0,N]$ at step $q$. Reverse the left list to order its offsets, join
the two lists and count the corner once. The bottom and right lists
are the restrictions to $[-L,N-L]$ and $[N-L,N]$, respectively.
These splits and joins take $\softO(q)$ time.

\subsubsection{One Dirty Piece Against a Power}
\label{short:mixed}

Transpose if necessary. Let the row word be dirty $U$ of length
$L$, let the pure column word have length $N$, and abbreviate
$B=B_U$. Write $F$ for the top scores.

\paragraph{Right column.}
Read the final $\min(N,B)$ letters of the top side, including
the first position of this suffix. When $N>B$ the top contribution
from $z\le N-B$ at row $i$ is
$F(z)+N-z-i+h(U\fragmentco{0}{i})$. The last such $z$ dominates
since $F(z)-z$ is nonincreasing. At an original boundary include
its value at the cutoff even when there is no supplied site
there. Use the cone rule for the original top and the affine
rule for the original left. Query the matrix of width $\min(N,B)$
with its top shifted to the suffix. This translation preserves
the phase because $N$ and $B$ are multiples of $q$. Left-to-right
entries use the same width, adding $(N-B)_+$ by
\cref{short:long} or the Manhattan formula. Use a batched Monge search to recover the
right description. The internal top read contains at most
$1+B/q$ samples. Reinstall that suffix and join it to the untouched
prefix before using the top envelope for the bottom calculation.

\paragraph{Internal bottom.}
The top-to-bottom entries are
\begin{equation}
 E(z,y)=
 \begin{cases}
 L+z-y & \text{if }z>y,\\
 \ed(U,Q^\infty\fragmentco{z}{y}) & \text{if }z\le y .
 \end{cases}
 \label{short:matrix}
\end{equation}
For $y-z>B$ use \cref{short:long}. For $0\le y-z\le B$,
translate both positions by a multiple of $q$ so that $y$
becomes $B+(y\bmod q)$ in the matrix of width $2B$.
For an internal top convolve the samples with $K(d)=E(0,dq)$ on
$[-N/q,N/q]$ and restrict to the output samples. For an exterior top
install one row $F(z)+E(z,iq)$ for each retained site. Each row and
the kernel are convex by applying Monge to starts $z,z+q$ and
targets $y,y+q$. Translating both coordinates by $q$ rewrites
the inequality as
$2E(z,y)\le E(z,y-q)+E(z,y+q)$. Monge in the source order orders
the breakpoints of these rows, and their slopes lie in $[-q,q]$
by the endpoint Lipschitz bound. Thus \cref{lem:envelope} applies. Unit cones and the
source Lipschitz bound justify retaining just the samples or sites.

Call the top contribution $g(i)$. For $iq\le B$ obtain the left
contribution by batched search in the matrix of width $\min(N,B)$
and take its minimum with $g$. Split off this prefix first, without
joining to the uncorrected suffix. If the suffix exists, its left
contribution has slope $q$ by \cref{short:long}. Prepend to the
untouched suffix the convex row
\[
                         F_{\mathrm{out}}(B)+iq-B,
\]
where $F_{\mathrm{out}}(B)$ is the corrected value at $B$. Its
breakpoints are all at the left endpoint. In the column tree at
slope $s$ insert the intercept
$F_{\mathrm{out}}(B)-B+(q-s)(B/q+1)$. This takes $\softO(q)$.
If $g$ attained the value at $B$, the new line cannot improve $g$
by Lipschitz continuity. Otherwise the line gives the left
contribution exactly. Join the two corrected pieces.

\paragraph{Terminal bottom.}
\label{short:terminal}
For each probe $y$ query the left contribution at $\min(y,B)$ and
add $(y-B)_+$. For an internal top with surviving convex rows
$f_j$, the top contribution uses the matrix
\[
                      M(j,y)=\min_i(f_j(i)+E(iq,y)).
\]
For a fixed $j,y$ the sum inside the minimum is convex in $i$.
For $E$ this follows by applying Monge at starts one period apart
and targets $y,y+q$, then translating. A binary search evaluates
one entry of $M$. Min-plus composition preserves Monge by
\cref{pre:product}, so a batched search over rows and probes
suffices. Retire the rows after the
read. For an exterior top use a direct Monge search on its
retained sites. If the bottom is the original final text column
after transposition, obtain its corner from the right computation.

\subsection{Total Work}

A mixed pair costs $\softO(q+c_U+B_U/q)$ amortized plus supplied
records and probes. A dirty pair costs $\softO(c_U+c_V)$ apart from
exterior reads. Each exterior record participates in constantly
many restrictions, since the whole pieces are disjoint and each
adds at most one suffix. Each envelope split duplicates at most one
row, and prepending the suffix line inserts one row per mixed
rectangle. Charge destroyed rows, including those retired by a
terminal read, to their installation or duplication. Reinstalling
the samples read for a right column costs only its suffix size.
There are $O(t)$ opposing pieces and
$\sum_U(c_U+B_U/q)=O(tq)$ on either axis. The total is
\[
  \softO\bigl(t^2q+t\sum_U(c_U+B_U/q)+tq^2+r+p\bigr)
    =\softO(t^2q+r+p).
\]
Here the third term reads the dirty exterior sides and the sum
includes both axes. Each rectangle used
its true entering weights and exact weighted minima, so the final
probes have the asserted values.

\section{Selecting the Exceptional Intervals}\label{loc:selection}

For the signed transfer of \cref{loc:near}, put \(t=G\).
We consider the range \(C_0\fp<q\le G\) and
\(r\le C_1 G\fp/q\), where \(C_0\) is sufficiently large and
\(C_1\) is fixed. The remaining comparisons in \cref{loc:near}
use the ordinary or short-period calculations. We examine the
directions of the guide edits and select the intervals where the
simple connections through their common periodic word may fail.
For sufficiently separated exceptions we obtain a comparison
without encounters. We treat it in \cref{sec:unpaired} together
with the other centers of that kind.

\subsection{Blocks on a Single Reference Axis}\label{loc:blocks}

For this section keep the names pattern and text for the two physical
words, even if the favorable direction is negative. Use the signed
reference offset, namely the text reference coordinate minus the
pattern reference coordinate, multiplied by \(\sigma\). Coordinates
on the two guides are synchronized with a path by advancing
past a letter on its guide when the path advances past it.
Guide steps advancing only the reference are inserted in their
own order before the next physical step, with a fixed precedence
between the guides. Include the final steps at the end. At a
\emph{contact} the phases agree. Its \emph{rail index} is the signed
reference offset divided by \(q\), measured from the center if
specified. A positive change of index is favorable. The total
variation of the offset along a witness is \(O(t)\). Indeed a
change costs either an edit of the witness or a guide edit.
We use the precise contact bound proved in \cref{port:contacts},
whose proof uses only optimality and projection.

\begin{definition}[Free blocks and failures]\label{loc:failure}
For positive sign a pattern portion is \emph{free} if its guide
embeds it as a subsequence of its reference, and a text portion
is free if its guide embeds the reference as a subsequence of the
text. For negative sign interchange the roles. Choose a scale \(H\)
divisible by \(q\) and partition each reference into blocks of
length between \(H\) and \(2H\), allowing internal boundaries to
move by \(H/10\). Merge short end pieces. A block is \emph{heavy}
if the number of marks on it and its two neighbors before these
motions, including boundary marks, is larger than \(\alpha q\)
for a sufficiently small fixed \(\alpha>0\). Other blocks are
\emph{light}. A light block that is not free between the prescribed
lifts of its final boundaries is a \emph{failure}.
\end{definition}

The free test is a test of the actual guide, since any embedding
with the prescribed endpoints attains the length difference.
Optimality forces every edit of any optimal guide with these endpoints
to have the right direction. On two free portions, contacts at
indices \(i\le j\) can be joined at zero adjusted cost. The shorter
reference fragment is a prefix of the longer by equality of the
starting phases, and the two embeddings compose. The raw cost is
the sum of the guide costs on the portions plus \(q(j-i)\).

Fix a sufficiently small positive constant \(c_*\). Round the following block scales up to multiples of \(q\).
\[
 H=
 \begin{cases}
  C_2(t+q^2) & \text{if }q^2\ge c_*t,\\
  C_2q^2 & \text{if }q^2<c_*t.
 \end{cases}
\]
Choose \(C_2\) large with respect to the contact bounds.
Take \(\alpha\) small enough that every interval of length \(20q^2\)
in light portions has fewer than \(q/100\) marks. We can include
a fixed number of neighbors in each reservation below. For later
use put \(L=1+G\fp/q\) and \(\lambda=1+t/q\). A required witness
has raw cost below \(t\) and adjusted path cost at most \(r\).

\begin{lemma}[Failures facing a pure word]\label{loc:failures}
We can prescribe the block boundaries on each guide independently
in \(\softO(t^2)\) time. For a required witness of adjusted cost at
most \(r\), at most \(O(t/q+\min(t,r))\) interior failures
face a pure opposite neighborhood. Here the neighborhood extends
by a sufficiently large multiple of \(H+t\) on both sides of the
translated block. An interior block has that margin inside the
comparison.
\end{lemma}

\begin{proof}
We choose the boundaries so that a path missing a contact at one
must change rails. Choose a boundary of a light block outside
every short interval that concentrates marks on its own axis.
Take the marks within \(H/2\) of the nominal boundary. For each
set of \(a\ge1\) consecutive such marks of span at most \(4qa\),
exclude the interval from \(4qa\) before the first to \(4qa\)
after the last. Round the excluded intervals out to the phase-zero
grid. Their union has length \(O(q)\) times the number of marks
there. To see this, greedily take disjoint intervals in order
of decreasing length. Their triples cover the union and the
chosen intervals use disjoint sets of marks. This leaves an
unmarked phase-zero cut in the allowed range by lightness.
Other boundaries can use fixed lifts. The local
mark lists have bounded overlap, so all consecutive sets cost
\(\softO(t^2)\) to examine. Only marked blocks and constantly
many neighbors need to be listed. The rest of the partition is
specified by a regular grid.

At a cut facing a pure neighborhood, a witness missing a contact
there has a contact on each side within \(H/4\) on its own axis.
Apply \cref{port:contacts} first to a truncated portion in the
light neighborhood. The opposing word stays pure by its
additional \(O(t)\) margin. The two advances in a portion without
a contact differ by at most \(q\), so the truncation cannot reach
the edge of the neighborhood. If the two flanking contacts are on the
same rail and the path leaves it, their advances are at most \(3qa\)
by \cref{port:contacts}. The \(a\ge1\) edits must be on the axis
of the cut, contradicting its choice. Thus every miss requires a
rail change. Such a change uses \(q\) variation and can affect only
constantly many of these cuts.

On a failed block with both contacts present, fix the same contact
for the two blocks at a shared boundary. If the contacts have
different indices, charge a rail change between them. Otherwise
zero adjusted cost would give the required embedding against the
pure opposite fragment, which is impossible. The charged subpaths
on one axis have disjoint interiors, so the remaining failures cost
at most \(r\) in number. There are also only \(O(t)\) marked
blocks in total. This proves the claim.
\end{proof}

Since \(C_0\fp<q\le G=t\), we have \(1+t/q+r=O(L)\)
and \(L=O(t)\).
Separate the centers into constantly many ranges whose translated
pattern spans have a common interior point on the text axis.
For instance use ranges of span at most one quarter of the pattern
length. Work only with centers whose translated pattern fits
in the text up to the \(O(t)\) drift. For the isolated case
below, if \(u=O(H+t)\), run the usual strips at the
\(O(1+(H+t)/\rho)\) possible centers. Otherwise handle centers
within a large constant times \(H+t\) of the crop boundary the
same way, so there is room for the common point. When \(q^2<c_*t\), \(u\gg H+t\) already follows from \(u\gtrsim R^2\fp\).
The larger end reserves there will also cover these boundary
centers.

Select all heavy blocks. There are \(O(t/q)\), by bounded overlap.
On the pattern select \(\lceil C_3L\rceil\) failures outside the end
regions of length \(O(H+t)\), or all if fewer exist. On the text
select this many nearest failures on each side of the common point,
including a block containing the point.
Reserve the two pattern end regions separately. Their marks
remain available in every proximity test.

We call the selected blocks, with any fixed additional neighbors,
\emph{exceptions}. A center is \emph{excluded} if we run an ordinary
strip there whenever it is needed. A center can instead be
\emph{discarded} only if it cannot support a required witness
that remains to be handled. To list the exclusions, a pair of
positions to be compared within radius \(H'\) gives an interval
of \(O(1+H'/\rho)\) centers. Sort its endpoints with all the
other interval endpoints. We can intersect the resulting lists
with the requested windows before doing any work per center.

\subsection{Isolated Exceptions}\label{loc:isolated}

First suppose \(q^2\ge c_*t\). Here \(H\) dominates the drift.
Exclude every center bringing an exception within \(200H\) of an
opposing mark. Also exclude a center if a pattern end is that
close to a text mark. Increase the numerical factor if any of the
fixed enlargements in the block or end rules require it. These
operations use \(O(Lt)\) pairs. After excluding them, discard
a center if its comparison contains an unselected interior failure.
Indeed an unselected pattern failure forces the selected pattern
failures to be present, and a text failure forces all selected
ones closer to the common point on its side to be present. The
end and proximity tests put them in the interior opposite pure
neighborhoods. Taking \(C_3\) sufficiently large contradicts
\cref{loc:failures}. One additional failure per ordered list
suffices for this test.

Join consecutive exceptions at distance less than \(20H\), including
the pattern end regions as exceptions. The intervals in a join must
come from the same axis. In fact each selected block is within
\(O(H)\) of a mark or an endpoint, and the intervening gaps are
short. The opposite word is pure throughout each resulting interval
and for at least \(5H\) on either side in the interior of the
comparison. The two exterior intervals are on the pattern.
One can join on each axis before translating. A joined text interval
is either used whole or absent, since a pattern endpoint cannot
lie within it or its margins. The intervals and their margins have
total length \(O(LH)\).

The exclusions affect \(O(LH)\) centers by pitch \(\Theta(t)\).
Their ordinary base costs, including the short-length exit above, fit since
\[
 LH\lambda\fp
 =O\bigl((G\fp/q)(t+q^2)(t/q)\fp\bigr)
 =O(G^2\fp^2)
\]
by \(q^2\ge c_*t\). If the end intervals join, the opposite word
is pure throughout. Use \cref{seam:pure,pre:monge} directly with
the actual sources and probes. The pattern interval then has length
\(O(LH)\).

Otherwise prepare the two exteriors and one kernel per interior
joined interval. On its own reference axis extend each interval
by \(3H\) into each adjacent gap and use phase-zero ends with
fixed lifts, rounding within \(q\) positions in reference coordinates. Each exterior fixes
a pattern cut facing pure text. At each extended end, take a path
contact between \(H\) and \(2H\) into the same gap from the
original end. Such a contact exists by \cref{port:contacts} on
the light buffer facing a pure opposite, stopping the search
within that buffer as in \cref{loc:failures}. The \(20H\)
spacing and \(O(t)\) drift keep these choices in path order.
In particular the two exterior contacts lie outside their cuts
with more than the working width to spare.

Between the exterior contacts the comparison is one stretch
without encounters in the terminology of \cref{port:encounters}.
Each interior interval between its chosen contacts faces a pure
word. To evaluate its kernel we may extend this unary comparison
to the fixed ends with the free guides, as in \cref{port:portal-lists}.
The fixed intervals have total length \(O(LH)\) and total
guide cost \(O(t)\). Prepare \cref{seam:pure,dur:fixed} once on
both axes in time
\[
  \softO\bigl(t^2+LH+L(q+t/q)\bigr)=\softO(G^2\fp^2).
\]
Only nonnegative durations within \(O(t)\) letters of the nominal
length are needed, by total variation. Use \(W=t\ge q\) in
\cref{seam:pure} and sum over \(O(L)\) intervals. The text kernels used
at a center form one consecutive sublist. \Cref{sec:unpaired}
will use its intercept sums and the ordinary strip cuts.

\subsection{Allowing Encounters on Both Sides}\label{loc:encounter-prep}

We are left with \(C_0\fp<q\le G\), \(q^2<c_*t\), and
\(r\le C_1G\fp/q\).
For a group \(G\fp\gtrsim R\). For a small cell \(D=R\).
Both have \(u\gtrsim R^2\fp\). For longer cells
\cref{wide:sparse} charges the term \(RG\fp^2/q\) in the
end exclusions below per request.
A test of every exceptional block against every nearby opposite
mark would exclude too many centers. We keep centers with a few
such pairs and handle their interactions explicitly.

\begin{lemma}[Selection for the portal calculation]\label{loc:select}
For these groups and small cells, after exclusions and discards of cost
\(\softO(D^2\fp^2)\) apart from the charges in \cref{loc:near}, the
following properties hold.
\begin{enumerate}
\item Near each translated pattern end the opposite word is pure
with margins a sufficiently large constant times
\(E=C_E\fp(R+Gq)\), for a sufficiently large constant \(C_E\).
Use the upper endpoint of the dyadic class of \(\fp\) here
when the literal exterior cut is fixed for the pattern interval. The pattern end regions of length \(O(t)\)
are treated as parts of the exterior comparisons.
\item Outside these regions every relevant failure or heavy block
is among \(O(L)\) selected exceptions of scale \(\Theta(q^2)\).
Intervals joined across nearby exceptions can use free light buffers
of any prescribed fixed multiple of \(q^2\).
\item Let \(b_*\) count pairs of a selected exception with an opposing
mark within a sufficiently large constant times \(t\), and \(w_*\)
all pairs of opposing marks at this distance. At a retained center
\(b_*=O(L)\). Over all centers
\(\sum b_*=O(Lt)\) and \(\sum w_*=O(t^2)\).
Every joined interval that can interact with an opposing mark has
length \(O(t)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Use \(H=\Theta(q^2)\) and the lists in \cref{loc:blocks}.
First exclude the centers bringing a text mark or crop boundary
within a large multiple of \(E\) of either pattern end. There
are \(O(E+t)\) of them, since the pitch is \(\Theta(t)\) and there
are \(O(t)\) marks. Their base cost
\(O(E\lambda\fp)=O(\fp^2(RG/q+G^2))=O(D^2\fp^2)\).
For a group use \(R\lesssim G\fp\le Gq\). For a small cell use
\(G\le R\) and \(q\ge1\). By \(u\gtrsim R^2\fp\) and
\(q^2<c_*G\le c_*R\), the reserve fits well inside \(u\),
after increasing the constant in the minimum installed length
to cover bounded \(R\). Only the \(O(t)\) pattern end regions are reserved as exterior
parts for purposes of the failure lists. The larger end margin
allows choices of seams with a pure opposite word.

Generate the close pairs by their offsets. Each pair affects
constantly many centers and even the full list of opposing mark
pairs has size \(O(t^2)\). The stated sums follow. Exclude centers
with \(b_*>C_5 L\) for a fixed sufficiently large \(C_5\). There are
\(O(t)\) such centers at cost \(O(t\lambda \fp)\) before the separate
charges. At a surviving center, \cref{loc:failures} bounds failures
with a pure opposite neighborhood by \(O(t/q+r)=O(L)\).
Other selected failures each contribute to \(b_*\). Choose the
selection constant \(C_3\) above the sum of these two bounds in
units of \(L\). An unselected interior failure forces the full
selected list to be present as before. Discard its center.
These tests can be made from intervals of centers, using the
first omitted failure in each text direction.

Join exceptions across gaps smaller than a sufficiently large
constant times \(q^2\). Use free buffers of length \(\Theta(q^2)\)
and reserve in each buffer an interval of possible end cuts, large
enough for \cref{seam:coordinates}. Choose the joining distance
after fixing the buffer constants. Use the outermost possible span
in all tests, including any fixed extra margins. When a cluster
continues into the reserved exterior, keep its continuation with
the exterior until the next free buffer, using the same exclusions
on the full span. Each interior point of a joined interval is
within \(O(q^2)\) of a selected mark or a mark responsible for a
neighboring heavy block. The total length of the joined portions
outside the reserved end regions is \(O(Lq^2)\).
Exclude centers that bring any interval of length greater than
\(t\) within a large multiple of \(t\) of an opposing mark anywhere
along its span. Indeed, an interval of length \(l>t\) contributes
\(O(l/t)\) centers per opposing mark. In total these exclusions cost
\[
             O(Lq^2\lambda \fp)
                =O(Lqt\fp)\lesssim G \fp^2t .
\]
This test includes the margins used later for the lists of possible
interactions. A joined interval reaching an exterior is treated
with the same guard. At a retained center any part absorbed at the
exterior faces a pure word there. The shared seams below are chosen
outside all the reserved portions. The cost of the tests and of
generating the pairs is within the stated bound.
\end{proof}

\section{Portals for Periodic Comparisons}
\label{port:transfer}

A shortest path can cross a long stretch of a periodic comparison by using a
common periodic word. This section identifies the stretches for which that
calculation suffices and locates physical crossings in the others. It then
shows how to combine these two kinds of crossings using one weighted site per
possible entrance into an encounter. The resulting transfer uses the duration
sweep of \cref{lem:duration-sweep} and the static comparisons supplied by
\cref{lem:static-seams}.

\subsection{Local Geometry}

Fix one local transfer of \cref{loc:near} with \(t=G\).
Write \(X,Y\) for its two strings, interchanging their roles if
necessary so that \(\delta(x,y)=y-x\) is the signed physical diagonal. For vertices $u,v$ let
$d_+(u,v)$ be the unit edit distance in the grid with reverse axis edges of
unit cost. The adjusted distance is
$d_+(u,v)-\delta(v)+\delta(u)$. We denote it by $d_{\mathrm a}(u,v)$.
Every adjusted edge cost is nonnegative. Forward steps on $Y$
and reverse steps on $X$ cost zero. By \cref{pre:monge}, ordered endpoints have ordinary edit
distance and other pairs have Manhattan distance. We use augmented
distances internally and forward witnesses for required minima.

The sources are weighted singleton sites. Their adjusted
weights \(F(v)=f(v)-\sigma v\) lie in \([b,b+r]\), and the
adjusted cap is \(K=b+r+1\), in the same diagonal coordinates
as \cref{loc:near}. A witness is a forward path of raw cost
below \(G\) attaining a required strict subcap minimum at a real
probe, including its source score. Its subpaths are shortest
for their endpoints and spend at most \(r\) in adjusted cost.
We are in the range
\[
 t=G,\qquad C_0\fp<q\le G,\qquad
 r\le C_1 G\fp/q,\qquad L=1+G\fp/q .
\]
The construction with encounters assumes \(q^2<c_*G\).
The contact bounds, the decomposition into unary comparisons
and free gaps, and the drop argument use only the indicated local
geometry. We will apply these also to \cref{loc:isolated}, where
there are no encounters and \(H=\Theta(q^2)\).
Here \(Q\) is the common primitive word of length \(q\).
The two guides align $X,Y$ to fragments of $Q^\infty$ at total cost $O(t)$.
Each guide minimizes the cost to any fragment of this periodic word.
In particular, its restriction between specified guide vertices still
minimizes the cost if the reference length can vary by whole periods. An
improvement would replace the restriction and translate the remaining
reference by a whole number of periods.

Project a path through these guides by pairing each step that advances
past a physical letter with the corresponding guide step. At a guide step that
advances the reference alone, advance that reference coordinate before
proceeding. Fix an order when both guides have steps at the same physical
vertex. This gives an ordered projection which can repeat a physical or
reference vertex. Each projected step advances either reference coordinate by
at most one. For a portion of the path, the projected edit cost is at most
its raw cost plus the encountered guide costs. This follows by composing each
of its two restricted guides with the alignment of the path portion.
A projected vertex is a \emph{contact} if its reference offset, the $Y$
reference position minus the $X$ reference position, is a multiple of $q$.
The corresponding rail index is that multiple divided by $q$. We retain
the projected vertices in their path order, including all guide steps of zero
physical width. In any witness the total variation of the reference offset
is $O(t)$, since each unit of variation costs a projected edit. Thus the
reference offsets of a witness assigned to a center lie in an $O(t)$
interval about it. The centers have pitch $q\lceil t/q\rceil$.

A contact cannot be avoided for long in a region with few guide edits. We
will use both a bound for an arbitrary portion between contacts and a
stronger bound when the two contacts are on the same rail.

\begin{lemma}[Distance to a contact]
\label{port:contacts}
Let a portion of a shortest path have no internal contact and encounter
$a$ guide edits. Each reference advance is at most $q(3q+2a+1)$.
If the end contacts are on the same rail and the portion leaves that rail,
then $a\ge1$ and each advance is at most $3qa$.
\end{lemma}

\begin{proof}
Outside the single-step case, a portion without an internal contact has no
run of $q$ projected matching diagonals. Equality of two length-$q$
rotations of the primitive word forces equal phases. Splitting the
projection at its paid steps therefore bounds each advance by
$q(c'+a+1)$, where $c'$ is the raw cost of the physical portion.
The projected offset stays between adjacent rail offsets on the portion,
so the reference lengths differ by at most $q$. Align the two reference
fragments by correcting the starting phase with fewer than $q$ axis steps,
then matching and correcting the remaining length difference. This costs
at most $3q$. The guides give $c'\le 3q+a$. If the end contacts are on
the same rail, the two reference fragments agree, which gives $c'\le a$.
Here $a=0$ forces the whole portion to stay on the rail. The stated bounds
also cover one step.
\end{proof}

We group guide edits into short intervals so that the regions between them
admit connections in the favorable direction. A larger cut in such a region
will serve as an interface between exact static comparisons.

\begin{definition}[Free portions, joined intervals, and seams]
\label{port:geometry}
A portion of the $X$ guide is \emph{free} if the physical string embeds
into its reference by that guide. A portion of the $Y$ guide is free if
the reference embeds into the physical string by that guide. A portion is
\emph{pure} if the guide matches throughout it. A \emph{mark} is a guide
edit, with multiplicity and with its order when positions coincide.

On each reference axis, small blocks have length $\Theta(q^2)$.
Exceptions are the selected heavy blocks and one-sided failures, including
the fixed number of neighboring blocks reserved as buffers. Join adjacent
exceptions on the same axis across gaps below a sufficiently large
constant times $q^2$. Give the resulting interval $U$ free buffers at both
ends, with room on both sides of each chosen end, and place the ends at
phase zero. Let $e_U$ be the number of exceptions it contains, $\ell_U$
its reference length, and $a_U$ the guide cost in it with its margin.

A \emph{seam} fixes a phase-zero position of one guide in a free light
buffer and faces a pure portion on the other axis throughout the retained
offset window with margins. This window consists of the signed offsets within a sufficiently large multiple
of $t$ of the translated center, as in \cref{sec:unpaired}. A \emph{gate} on a seam is its vertex on a
retained rail, using the prescribed guide lifts. A \emph{factor} is a
comparison between consecutive seams.
\end{definition}

The geometric preparation supplies the following conditions. Outside the
exceptions the guides are free and every reference interval of length
$20q^2$ has fewer than $q/100$ marks, with fixed slack in the choices of
buffers. Each joined interval has $\ell_U=O(e_Uq^2)$ and
$\sum_U e_U=O(L)$. The total guide cost $\sum_U a_U$ is $O(t)$.
The sums are over both axes. The seams are separated in both coordinates
throughout the strip by a sufficiently large multiple of $t$. They avoid
the joined intervals. A joined interval that can encounter the opposite
axis's edits is separated from both neighboring seams by more than the
working width on both axes. The first and last seams fix the pattern and
face pure text throughout the exterior comparisons. These conditions and
the required boundary distances are supplied by \cref{lem:static-seams}.

The bound on the number of exceptions follows from
\cref{loc:failures,loc:select}. The latter also gives the
pair bounds used to charge visits to centers with encounters.

\subsection{Encounters and the Common Periodic Word}

Within a factor, we isolate the part in which neither side can always be
treated as pure. The portions before and after it have a simple
description in terms of unary comparisons.

\begin{definition}[Encounters and stretches]
\label{port:encounters}
An \emph{encounter} occurs when the witness traverses a joined interval
on one axis and passes an opposing mark or overlaps a joined interval on
the other axis. Simultaneous boundary events count. In an overlap, count
the later entry and earlier exit as events.
The entrance of the encounter part of a factor is the beginning of the
earlier-entered joined interval involved in its earliest event. The exit
is the end of the later-leaving joined interval involved in its latest
event. A \emph{stretch} is a portion between consecutive encounter
parts, or between an exterior comparison and an encounter part.
\end{definition}

\Cref{fig:encounter-order} illustrates why the two ends of an
encounter part need not be the ends of the same interval.
The order here is the order of the witness. The algorithm will
locate candidate entrances and exits without knowing this order.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \fill[color2!7] (2.6,-.42) rectangle (9.5,1.26);
  \fill[color1!22] (2.6,.62) rectangle (6.8,1.08);
  \fill[color3!22] (5.1,-.22) rectangle (9.5,.24);
  \draw[color1,thick] (.6,.85) -- (11.5,.85);
  \draw[color3,thick] (.6,.01) -- (11.5,.01);
  \node[anchor=base east,text=color1] at (.43,.77) {$X$};
  \node[anchor=base east,text=color3] at (.43,-.07) {$Y$};
  \draw[color1,line width=1.5pt] (2.6,.85) -- (6.8,.85);
  \draw[color3,line width=1.5pt] (5.1,.01) -- (9.5,.01);
  \node[anchor=base,text=color1,fill=color1!22,inner sep=1pt]
       at (3.85,.77) {$U$};
  \node[anchor=base,text=color3,fill=color3!22,inner sep=1pt]
       at (8.2,-.07) {$V$};
  \foreach \x in {2.6,9.5}{
    \draw[color4,very thick] (\x,-.42)--(\x,1.26);
  }
  \foreach \x in {5.1,6.8}{
    \draw[color2,densely dashed] (\x,-.34)--(\x,1.26);
  }
  \draw[color2,{Bar[width=4pt]}-{Bar[width=4pt]}] (5.1,1.30)--(6.8,1.30);
  \node[anchor=base,text=color2] at (5.95,1.48) {overlap};
  \node[anchor=base,text=color4] at (2.6,1.48) {entrance};
  \node[anchor=base,text=color4] at (9.5,1.48) {exit};
  \draw[black!65,-{Stealth[length=2mm]}] (.6,-.63)--(11.5,-.63);
  \node[anchor=base] at (6.05,-1.06) {order along the path};
\end{tikzpicture}
\caption{One encounter caused by overlapping joined intervals.
The path enters \(U\) before entering \(V\), and leaves \(V\) last.
The shaded part includes both intervals. Only their overlap is
needed to create the encounter.}
\label{fig:encounter-order}
\end{figure}

At the entrance of an encounter part the other coordinate is outside the
interior of all joined intervals. Otherwise an overlap started earlier
or the other interval was entered earlier and supplies the entrance.
The same holds at the exit with reversed order. The two boundaries
are separated by at least one whole joined interval on one axis. Otherwise
the initially entered interval would still be open at the asserted exit,
and the definition would use its later exit. Take the nearest flanking
contacts of the witness at both boundaries. When the crossing itself is
a contact, take it twice. In a free light square, stop the search as soon
as it reaches the edge of a square of side $20q^2$. By
\cref{port:contacts} it finds the contact within $7q^2$ of the crossing
on either axis, up to a single step. The buffers make the flanking
portions disjoint. Make the same choice at each seam crossed by the
witness. At the first exterior seam take the last contact at
or before the crossing, and at the last take the first contact at
or after it, in projected order at the prescribed lifts. The same
square argument puts each contact in the free light guard of its
own seam, facing pure text. These are the outside contacts at
the two ends. For \cref{loc:isolated} use the outside contacts
already chosen in the same free gaps as their cuts.

Include in a stretch both boundary flanking portions. Around each joined
interval traversed alone, take contacts \emph{inside} its free buffers,
farther in than the boundary flanks just described. Between these
contacts the opposite reference fragment is pure. We call the part
between such contacts a \emph{unary comparison}. Split the remaining
free gaps at their successive contacts. Between consecutive contacts
a jump in the rail index is at most one unit in absolute value.
Denote the signed jump of any of these pieces by $z$.

For a unary comparison let $x,y$ be the advances of the two references
in letters. If the piece is on $X$, compare it to its own reference
with duration changed from $x$ to $x+qz=y$, and keep the pure $Y$ word.
If the piece is on $Y$, change its duration from $y$ to $y-qz=x$.
The exact raw cost is a discrete convex function of $z$ with a minimum
at zero. Indeed, the distance from a fixed physical word to a periodic
fragment is invariant when both fragment endpoints move by $q$.
Planar uncrossing gives the Monge inequality on their ordered lists.
This inequality for two consecutive endpoint positions on each list gives
discrete convexity. The optimality of the guide under whole-period
length changes gives the minimum at zero. In particular bringing a jump
closer to zero cannot increase this raw cost.

On a free portion with a favorable jump $z\ge0$, the raw cost equals
the sum of the guide costs plus $qz$. The embeddings into and out of
the two references give this upper bound, and the physical length
difference gives the lower bound. For a negative free jump, truncate the portion if either reference
advance first reaches $7q^2$. Lightness on this square gives guide
sum $a\le q/4$. By \cref{port:contacts} each advance is at most
$q(3q+2a+1)<7q^2$, so the whole portion satisfies the same bound. The length lower bound
then exceeds the guide sum by at least $q/2$.

The two lists of periodic fragments in these comparisons concatenate
on their respective axes, with consistent phases. Changing a duration
by a whole period preserves the starting phase of the subsequent
piece. If proposed jumps preserve the total jump, the two resulting
periodic strings have equal lengths and the same starting phase.
Composing the two alignments to this word gives an alignment costing
at most their sum. The cost comparison therefore remains valid when
it changes the contacts visited.

A negative free step has a strict cost saving when canceled. For a
negative unary jump the last unit toward its actual value can also
have a strict cost saving when canceled. We distinguish stretches
according to the presence of either type of strict step.

\begin{definition}[Good and bad stretches]
\label{port:stretch-types}
A stretch is \emph{bad} if it has a negative free step or a negative
unary jump whose magnitude can be decreased by one for a strict raw
cost saving. A stretch is \emph{good} otherwise.
\end{definition}

\begin{lemma}[Net jump of a bad stretch]
\label{port:bad-jump}
In a bad stretch, let $a_-,a_+$ be the sums of the magnitudes of its
negative and positive jumps, respectively, and let $c_-$ count its
negative free steps. Then $a_->a_+$ and $a_-\ge1$. If $c_->0$,
then $a_+<c_-$.
\end{lemma}

\begin{proof}
If $0<c_-\le a_+$, set all $c_-$ negative free steps to zero and
reduce positive jumps by $c_-$ units in total. This preserves the
net jump. Each canceled negative free step saves at least $q/2$.
Positive free and unary costs cannot increase. The composed alignment
strictly improves a subpath of the witness, a contradiction.
If $c_-=0$, a negative unary jump supplies a strict saving by definition.
If there were any positive unit, canceling it and one negative unit
of this unary jump would give the same contradiction. Thus $a_+=0$.
\end{proof}

\subsection{Gate Lists for Encounters}

Only the entrances and exits that can adjoin a good stretch need gates.
We describe how to limit the number of candidate rail indices at these
positions.

\begin{definition}[Portal lists]
\label{port:portal-lists}
Let $U$ be a joined interval and let $\nu$ be a possible opposing mark or
opposing interval boundary in the earliest or latest encounter involving
$U$. At the beginning of $U$, include the gates whose opposite reference
positions are within $C_1(\ell_U+q(a_U+q))$ of $\nu$. Use the same rule
at the end of $U$. Intersect these lists with the center's retained
offset window and the free pieces of the opposite axis. We call these
entrance and exit gates \emph{portals}.
\end{definition}

We show that a required good stretch can connect to a portal in its list.
Consider an entrance, with the exit case obtained by reversing path order.
The flanking jump is either zero or one favorable unit. Use the rail
of the second flank for the entrance gate. For instance, if the
reference advances between the flanks are $x,y$ and their jump is
$z\in\fragmentcc{0}{1}$, then $y-x=qz$. Relative to the first
flank, the gate is $(h,h+qz)$ if its fixed coordinate is the position
$h$ on $X$, and $(h-qz,h)$ if its fixed coordinate is $h$ on $Y$.
The advances from that gate to the second flank are equal and
nonnegative. A shortfall of up to one period on the common-word side
can be placed in its surrounding free portion, which has sufficient
length by the buffer choice. Thus the favorable change is accounted
for on the common-word side. At an exit take the first flank's rail.
Fixed positions are unmarked phase-zero positions in the free
buffers. On the moving $Y$ axis take the earliest lift at an entrance
and the latest at an exit, keeping the static endpoints ordered
even at a zero reference advance. The free comparison can omit
the corresponding extra $Y$ letters at no adjusted cost. On a free
$X$ axis the physical lift is unique.

This initial gate is within $O(q)$ of the original crossing in
reference coordinates. If it is too far from $\nu$, take the latest
contact before $\nu$. In this case it lies beyond the entrance flanks.
In fact, the opposite guide is pure up to the earliest event, and
\cref{port:contacts} bounds a portion with no internal contact by
$q(3q+2a_U+1)$ along either axis. Attach the comparison between
the second flank and this contact to the preceding stretch as an
extra unary comparison before classifying it. At a far exit apply
the reverse rule. These attachments are disjoint because they end
before the earliest event or begin after the latest event. They
involve no intermediate seam.

If the moving axis at the far entrance is $X$, the extra unary
jump is negative with magnitude times $q$ greater than $2a_U+q$,
by the definition of the far case and the bound on the fixed
advance. Its raw cost is strictly greater than at zero by the
length lower bound. By convexity its outermost unit has a strict
saving toward zero, so the incoming stretch is bad. If the moving
axis is $Y$, slide the entrance gate on $Y$ by whole periods toward
$\nu$, leaving between them a sufficiently large constant times
$\ell_U+q(a_U+q)$ letters. The common-word side gains free $Y$
duration, which can only reduce its imbalance penalty. The remaining
static part can reach the same latest contact before $\nu$ at no
greater adjusted cost. In both comparisons the pure $Y$ word has
surplus at least a sufficiently large constant times $(a_U+1)q$.
With that surplus the adjusted distance is the number of fixed
letters absent from $Q$. Embed the exact runs and every edited
letter present in $Q$ greedily, using fewer than $q$ surplus letters
at each restart, and substitute for the absent letters. Each absent
letter separately costs at least one after adjustment. This proves
the claim. In the reverse construction slide the exit backward on
$Y$. The new endpoints are within the portal bounds and are in the
guarded offset window. The static middle still contains the original
earliest through latest events in their path order.

At an ordinary seam of a good stretch use either flanking rail.
The sole favorable unit, if any, is assigned to one side of the seam.
Changing the rail there can shorten the moving-axis free part by
at most one period. The separation of the successive gates and portals
leaves that free part nonnegative. The first exterior seam keeps
the incoming rail and the last keeps the outgoing rail. The two pure
exterior comparisons can then follow equal reference fragments.

We now translate the resulting good portions into the input of the
duration sweep. Fix, inside each $U$, a kernel interval with phase-zero
ends about $50q^2$ inside its free buffers. The unary contacts are
inside these ends. A unary comparison can be padded to these ends
with free guide material at zero adjusted cost. On any side, the
remaining pieces have nominal durations. For a piece of physical
length $l$ and duration $a$ in periods, its adjusted cost as a piece
of $X$ is $\ed(U,Q^a)-(qa-l)$, and as a piece of $Y$ it is
$\ed(U,Q^a)-(l-qa)$. The initial phases are the fixed phases of the
piece. The duration sweep sums these costs and adds
$2q\max(0,A-B)$ for total durations $A,B$ on $X,Y$. For endpoint
rails $i,j$, keeping the unary jumps gives residual
$A-B=i-j+\sum z_{\mathrm{unary}}$. This is the negative of the
sum of the favorable free jumps assigned to the portion, possibly
further decreased by the portal slide. Thus the penalty is zero
for the choices needed by the witness. Every choice in the common-word
calculation is a safe upper estimate. The two adjusted guide costs
combine by aligning their intermediate periodic words, paying the
length difference, and subtracting the physical diagonal change.
This is exactly the displayed penalty. These observations apply
to a complete factor without an encounter as well as to a portion
ending or starting at a portal.

\subsection{Physical Sites for Bad Stretches}

For a bad stretch we keep the actual crossings at the seams. The
raw-cost saving from canceling its adverse steps forces a visible
drop in the adjusted prefix scores.

\begin{lemma}[Drop at a bad crossing]
\label{port:drops}
Consider a bad stretch and a seam within it. Let $A,B$ be the outside
contacts of the stretch, including any extra unary comparisons, and
let $a_-,a_+,c_-$ be as in \cref{port:bad-jump}. There exist two
gates $v_-$ and $v_+$ at this seam, in increasing signed order,
within distance $O(a_-q)$ of the witness crossing. Any prefix scores
that are safe at $v_-$ and retain the prefix through $A$ followed
by the two guides to $v_+$ have a drop of at least $a_-q/2$
between $v_-$ and $v_+$.
\end{lemma}

\begin{proof}
Choose $v_-,v_+$ on the rails of $B,A$ respectively. These rails
differ by $a_--a_+>0$ units. Follow the guides from $A$ to
$v_+$ and from $v_-$ to $B$ on equal reference fragments.
At an interior seam the outside contacts have the required
margin on both axes. At an exterior seam the fixed coordinates
are ordered by construction, including their lifts. The moving
reference advance is the same nonnegative length on each
connection as its fixed reference advance. The pure moving
margin therefore gives the required physical order even at
a contact on the cut. The sum of the two raw costs is at most the combined
guide cost $c_{\mathrm{g}}$ of the stretch, since the overlapping
or omitted moving-side portion is pure. By optimality on the unary
pieces and the free-step bounds, the raw witness portion costs at
least $c_{\mathrm{g}}+c_-q/2$. Adjusting the costs gives a further
difference of $(a_--a_+)q$ because the two guide paths together advance
by $\delta(B)-\delta(A)+\delta(v_+)-\delta(v_-)$ in signed
diagonal. The moving side is pure, so the last difference is exactly
$(a_--a_+)q$.

A safe score at $v_-$ can be followed by the guide completion
to $B$ and by the witness suffix. It cannot yield a strict improvement
of the witness. The same lower inequality holds for the cap because
the witness is strictly subcap and all adjusted costs are nonnegative.
At $v_+$ use the witness prefix to $A$ and the new guide path.
Together these inequalities force a drop of at least
$(a_--a_+)q+c_-q/2$. This is at least $a_-q/2$ by
\cref{port:bad-jump}. At the endpoints of the counted jumps, including
the contacts of the free gaps, partial sums put the rail indices
between $a_-$ units below and $a_+$ units above the initial rail.
A seam lies outside all joined intervals. Its crossing is between
consecutive contacts of a free gap and can be at most one unit
farther. No estimate inside a unary comparison is required.
Purity of the moving side around the seam converts this
bound into physical distance $O(a_-q)$ from $v_-$ and $v_+$.
\end{proof}

\subsection{Locating the Physical Crossings}\label{port:level-search}

At seam \(j\), let \(U_j\) be the uncapped adjusted weighted
minimum from the sites supplied to the preceding exact comparison.
At the first seam these are the real sources. At subsequent seams
the input includes the physical sites from the previous seam and
one representative for each of the factor's reachable entrances,
as described below. Write \(H_j=\min(K,U_j)\).
Motion in increasing signed order along a seam is free after
adjustment. Hence \(H_j\) is nonincreasing with values in \([b,K]\).
If the input list is empty, the capped profile is identically \(K\)
and there are no physical sites to recover.

Follow a witness attaining a strict subcap minimum. Use the extra
unary comparisons of \cref{port:portal-lists} before classifying its
stretches. At each seam in a bad stretch we retain a continuation
both from the actual crossing and from the gate \(v_+\) on the rail
of its first outside contact \(A\). At the first such seam, the
exterior or the preceding encounter can reach \(A\) at no greater
adjusted cost than the witness. For a bad incoming stretch this
uses its retained physical crossing. For a good one it uses an
entrance representative as in \cref{port:representative}, followed
by the static comparison.

To see that the connection to \(A\) is available, denote the
entrance and exit of the encounter by \(E_1,E_2\) and its first
and last events by \(\nu_1,\nu_2\). In projected path order,
\(E_1\le\nu_1\le\nu_2\le E_2\), including the order of the
guides' steps of zero physical width. The entrance rejoins at the
first contact at or after \(E_1\), or at the last contact before
\(\nu_1\) after a slide. The contact \(A\) is the last contact at
or before \(E_2\), or the first after \(\nu_2\) in the far-exit
case. The ordinary flanks are disjoint. With one far choice the
extremality of the ordinary contact gives the order, and with two
far choices the event order gives it. The surplus calculation in
\cref{port:portal-lists} pays for a slide. Thus the entrance
route rejoins by \(A\) and can follow the witness or the two
equal-reference guides.

Let \(W_*\) be the full adjusted optimum, \(S_*\) its suffix cost
from the last outside contact \(B\), and \(g_-\) the adjusted guide
cost from \(v_-\) to \(B\). The saving in \cref{port:drops} gives
\begin{align*}
 H_j(v_-) &\ge W_*-S_*-g_- ,\\
 b\le U_j(v_+) &\le W_*-S_*-g_--a_-q/2
                   \le b+r-a_-q/2 .
\end{align*}
For the lower inequality any feasible prefix at \(v_-\) can
be followed to \(B\) and to the actual probe, and the inequality
also holds if the cap wins. At subsequent seams the preceding
physical crossing supplies the witness prefix and the preceding
\(v_+\) supplies the continuation on its rail. The ordered cuts
partition the relevant guide portions, so the upper inequality
continues to hold. The \(v_+\) prefix and the witness crossing
are strictly below the cap. A bad crossing needs \(2r\ge a_-q\),
in particular \(2r\ge q\).

If \(2r<q\), skip the physical recovery. Otherwise, work with the
consecutive complete brackets between retained gates. The margins
of \cref{port:geometry,sec:unpaired} include the two gates of
\cref{port:drops} and a complete bracket containing the crossing.
For each integer \(i\ge0\) with \(\ell=b+iq/2<K\), binary search
for the first gate with \(H_j\le\ell\). Put an event in the bracket
immediately before that gate, ignoring a missing gate or a first
gate with no preceding bracket. The tests use doubled integers.
Keep multiplicities when several levels give the same event.

The interval \([H_j(v_+),H_j(v_-))\) contains at least \(a_-\)
tested levels. Each of their events lies between these gates,
including when a score jumps past several levels. By
\cref{port:drops}, the two gates and the crossing fit in an
interval of at most \(C_b a_-\) complete brackets, for an absolute
integer \(C_b\). To find all such brackets, scan from each end,
starting with an empty counter. At each bracket add \(C_b\) for
each event there. If the counter is positive, mark the bracket
and subtract one. Skip a gap when the counter is zero.

If both scans missed a bracket of the required interval, all
the additions from events on its left inside the interval would
have been spent before reaching it. The right scan has the
analogous property on its right. There would be no event at the
missed bracket. The two scans would therefore have spent at
least \(C_ba_-\) units at strictly fewer than \(C_ba_-\) brackets
inside the interval, which is impossible. Each scan marks at most
\(C_b\) brackets per event, so the number marked is
\(O((1+r)/q)\).

Now recover the uncapped raw profile on the marked brackets by
\cref{port:bracket-profile}. Discard positions where \(U_j\ge K\).
On each raw unit-slope piece the remaining positions form an
interval by monotonicity of the adjusted profile. Its cheaper
raw endpoint supplies every continuation from that piece by
Lipschitz continuity of the augmented distance. This retains
the claimed continuations from the physical crossing and from
\(v_+\), even if the stored sites use different positions.

We give the profile calculation in detail because a bracket can
contain \(q\) positions. The two endpoint cones determine its
scores up to the number of nearby guide edits.

\begin{lemma}[Physical profile of a bracket]
\label{port:bracket-profile}
Let a complete bracket between consecutive gates lie in the
moving-side pure margin of a seam. Suppose the fixed guide has
\(e\) marks in the preceding \(10q^2\) positions with margins,
counting the prescribed lifts. Suppose there is a site of finite weight and each such site precedes
the bracket by more than \(10q^2\) in both coordinates.
The uncapped raw profile is a union of \(O(1+e)\) integer-affine
pieces of slope \(+1\) or \(-1\) and singleton sites.
\end{lemma}

\begin{proof}
Transpose if necessary so the bracket is horizontal, with endpoints
at columns $a,a+q$. Take the rectangle of the preceding $q^2+q$
fixed letters against the moving word from $a-q^2$ to $a+q$.
Use the exact raw weights induced on its top and left by the supplied
sites. These weights give the same bracket profile. A forward winner
enters through one of these sides, and every augmented continuation
from a side weight is feasible.

The moving guide is pure throughout this rectangle. The fixed
guide has cost at most $e$ and ends in the phase of the bracket.
If $e<q$ its image has length at least $q^2+q-e\ge q^2$.
Writing $F$ for the raw weighted profile, \cref{pre:bracket} gives
\begin{equation}
 0\le \min(F(a)+h,F(a+q)+q-h)-F(a+h)\le 2e
   \qquad \text{for }h\in\fragmentcc{0}{q}.
 \label{port:two-cones}
\end{equation}
The claimed piece count follows from the same lemma.
\end{proof}

The static construction gives \(e=O(1+q/\fp)\).
Seam separation, including the first exterior, puts every site
more than \(10q^2\) before the bracket on both axes because
\(q^2<c_*G\). Use the subdivision in \cref{pre:bracket} with a single
weighted query batch at each bisection depth and the same input
list as for the level searches. The weighted queries are supplied
by \cref{lem:static-seams} in a factor and by the ordered Monge
search of \cref{pre:monge} in an exterior comparison. Query raw
values without clipping and restore the adjustment in physical
coordinates before discarding capped positions.

\subsection{Combining the Gate Contributions}\label{port:sweep}

At the first exterior, initialize one row per real source \(v\).
Its entry at gate \(g\) is \(F(v)+d_{\mathrm a}(v,g)\), where
\(F(v)=f(v)-\sigma v\) uses the source diagonal relative to
the origin. The row is convex by Monge
and whole-period translation on the pure opposite word. Compare a
source and its translate by \(q\) at two consecutive gates.
Endpoint Lipschitz continuity puts the adjusted row slopes in
\(\fragmentcc{-2q}{0}\). The rows are ordered and Monge.
Apply \cref{lem:envelope} to initialize their lower envelope.
Also compute the physical sites at the first seam by
\cref{port:level-search}.

At the last exterior, each true probe gives a convex function of
the input rail by the same translation argument. Add this function
to an envelope row and minimize by a convex binary search. The
resulting row-to-probe matrix is Monge by min-plus composition
as in \cref{pre:product}, and adding the signed potentials
preserves the inequality. The ordered minimization costs time
linear up to logarithms in the row count and probe count.
The physical sites instead use one direct weighted comparison
with the exterior matrix.

Put the factors in a balanced binary tree of leaves, in order
between an initialization leaf and a terminal leaf. The first
leaf supplies the exterior gate scores and the first physical
profile. The last requests gate scores at the actual probes.
At an ordinary factor leaf, the available information is the
previous physical profile and one weighted site for each reachable
entrance. The leaf uses these sites together to compute the
uncapped adjusted exit scores by \cref{lem:static-seams}. It uses
the same input list for the level tests and the physical profile
of \cref{port:level-search}. Store all finite scores of an exit
list, even above \(K\), so that the lists remain consecutive.
An empty input produces no list. Nonnegative adjusted costs
prevent a score above \(K\) from improving a strict subcap
minimum.

Solve a subtree as follows. A leaf performs its physical
calculation and returns. At an internal node first solve the left
child, then start a sweep with an empty gate vector and traverse
that node's factors in order. In the left child inject the already
computed exit lists, or the exterior vector at the initialization
leaf. At each factor propagate the current gates to the next
seam and take the pointwise minimum with the contribution of
the injected exits. In the right child propagate the gates and
read entrances, together with the actual probes if the terminal
leaf belongs to this child. Make no injections there. Then solve
the right child with these additional query results available.
Keep every nonempty gate vector on the full retained window.
Values on that window can be entered in the next factor as
one envelope.

At an entrance \(p\), compare the uncapped scores from all sweeps
that query it. Save an attaining gate \(u_p\) at the immediately
preceding seam and its weight \(w_p\) before reaching \(p\).
Here every earlier leaf belongs to a unique left sibling on the
path from the root to the leaf for \(p\). The sweep for that
sibling propagates the minimum over its known sources because
min-plus transfer distributes over minimum. Taking the best over
these siblings is therefore equivalent to using the pointwise
minimum \(V\) of all incoming gate contributions. The analogous
argument applies to the scores at the terminal leaf.

Let \(K_p(u)\) be the common-duration cost from a gate \(u\)
on the preceding seam to the entrance \(p\). For any physical
site \(z\) in the continuation through this factor, the
representative gives
\begin{equation}
 w_p+d_{\mathrm a}(u_p,z)
 \le w_p+d_{\mathrm a}(u_p,p)+d_{\mathrm a}(p,z)
 \le \min_u\bigl(V(u)+K_p(u)\bigr)+d_{\mathrm a}(p,z).
 \label{port:representative}
\end{equation}
The first inequality is the triangle inequality. The second uses
the duration bound for the recovered gate and row, with the
feasibility of the duration route. Both the charged weight and
the coordinate supplied to the exact comparison come from the
preceding seam, before the move to \(p\). Ties may use any
attaining row.

To recover $u_p,w_p$, keep a read-only copy of the input rows
of this factor. Carry their labels through the sweep, including
the artificial junctions below. Use \cref{lem:duration-sweep}
with the two sublists from the preceding seam to $p$. This
takes one convex search on the original labeled row, using
\cref{dur:fixed} for its kernel entries. Release the copy and
reset the labels at the next physical seam.

The input, updates and reads use the following order in
\cref{lem:duration-sweep}. The full incoming envelope initializes
an empty state at the entrance free edge. All explicit exit
injections of this factor lie downstream, by the separation from
the two seam windows. Any injected list is merged into a state
as explicit consecutive samples. Extract a full output envelope
only after all arrivals at its state, including the advance from
its near corner. At an artificial junction extract the terminal
envelope of the previous leg and initialize the empty incoming
state of the next. The live envelope is updated in place.
The temporary read-only copy for attainment has no destructive
continuations. The final gate search retires the rows it reads.
This use of the bulk bounds never merges two implicitly supplied
input envelopes.

The leaves are solved in physical order, so each static comparison
uses the previous exact weighted physical profile on its stored
sites. For a required witness, a good stretch crosses a factor
through the gate vector by \cref{port:portal-lists}. A bad stretch
uses the physical crossing by \cref{port:level-search}. Through an
encounter factor a good incoming stretch supplies its entrance
site by \cref{port:representative}, and a bad one already supplies
a physical site. The same combined static comparison reaches the
physical crossing needed by a bad outgoing stretch or the exit
required by a good one. This includes coincident earliest and
latest events. At the final leaf take the minimum of the gate
answers, the direct exterior comparison from the last physical
profile, and \(K\). All intermediate contributions are safe and
the potentials telescope. The terminal comparison is to the
actual probe and thus retains every required strict subcap minimum.

\subsection{Restricted Duration Sweeps}

The two lists of kernel intervals can be long. Most of their pairs
are irrelevant even at a center with an encounter. We retain only
the regions near the portal lists and combine the gaps between
them by convolution.

For one center let $b_*$ count pairs of a selected small exception
and an opposing mark within a sufficiently large constant times
$t$ after translating by the center. Let $w_*$ count pairs of
opposite guide marks within the same distance. Include the
prescribed margins and count marks with multiplicity. Each fixed
pair affects constantly many centers since their pitch is
$\Theta(t)$. The selections and guide budgets give
\begin{equation}
 \sum b_*=O(Lt),\qquad \sum w_*=O(t^2).
 \label{port:pair-counts}
\end{equation}
The sums are over the relevant centers of the fixed comparison. A candidate interval in
\cref{port:portal-lists} uses $O(qe_U+a_U+q)$ positions, since
the gate spacing is $q$ and $\ell_U=O(e_Uq^2)$. Charge
the $qe_U+q$ contribution to the exceptions and the $a_U$
contribution to the marks of $U$, paired with the opposing
event. A boundary of an opposing joined interval gives the
same charge by using a mark in its cluster. The prior
exclusion makes every such cluster length $O(t)$. Thus the
lists have $O(qb_*+w_*)$ total size. At a fixed entrance or exit
take their unions before splitting them at free-piece
boundaries. Each additional split charges a nearby boundary
of an opposing cluster, which can again use a mark in the
cluster. There are $O(b_*)$ remaining consecutive lists. These
constructions use sorted offsets and interval searches.

The incoming and outgoing gate vectors are contiguous windows
on free edges of the duration grid. Cut the free pieces at the
window ends. Use the far state for a complete incoming free
edge, since its targets follow the edge. At an
outgoing edge include the transition from its near corner, or
read that corner at the true state separately. An interior
portal at a corner is inserted or read at that state. A portal
in the interior of a free edge uses its corresponding partial
duration. Closure in the signed residual coordinate gives
slopes in $\fragmentcc{-2q}{0}$. These insertions and reads
use the envelope operations of \cref{lem:duration-sweep}.

In a factor with no portal of the needed type, the two gate
windows use fixed lists of nonfree pieces. Transfer the entire
incoming envelope by \cref{dur:fixed} in $\softO(q)$ time.
The nominal offsets include both partial free pieces.

In the other factors surround every portal neighborhood by
a translated reference interval of radius a large multiple of
$t$. Move the ends outward on each axis to phase-zero boundaries
outside kernels and merge touching or overlapping regions. This
requires only $O(t)$ displacement because a cluster longer than $t$
meeting an enlarged neighborhood would be close to an
opposing mark of the pair defining that neighborhood and
would already have been excluded. Keep the kernel and free
pieces in these regions, enumerating them from the sorted
kernel lists. Use \cref{dur:fixed} for one transfer per intervening
gap. Only fixed portal coordinates split free pieces. The moving
samples remain in consecutive lists on free edges. Each explicit nonfree
piece or split has a nearby opposing mark or cluster boundary.
Consequently their number is $O(b_*)$ and the sum of their
guide costs is $O(w_*)$. The same bounds hold after allowing
the fixed margins on both sides.

The transfer may separate active regions without prescribing an
extra crossing of the actual edit path. The following
construction gives intermediate interfaces solely in the
duration calculation. At a junction insert the same number
of free periods on both axes, with length a sufficiently
large constant times $t$ in letters. Cut at the middle on
one axis and keep an edge of $O(t)$ offsets on the other.
Equal dummy lengths cancel for real endpoints, so subadditivity
of $z\mapsto2q\max(0,z)$ implies that concatenating the
subcalculations cannot lower the full duration minimum.

For the other direction, fix two real endpoints and choose
optimal durations in the full duration calculation. If $A,B$
are the two total durations in periods, add the physical
diagonal change to its objective and omit the input weight.
The result is the sum of the raw costs of the chosen
comparisons plus $q|A-B|$. To check this, sum the piecewise
adjustments to obtain $q(B-A)$ after adding back the
physical diagonal change, then use
$q(B-A)+2q\max(0,A-B)=q|A-B|$.
Nominal choices give raw value $O(t)$ by the guides and
the endpoint offset bound. Each absolute difference between
a chosen duration in letters and its nominal length is
at most its raw cost plus its nominal guide cost. Indeed
each of the two differences from the physical length is
bounded by the corresponding length lower bound. Thus the
sum of these errors is $O(t)$. We can intersect the domains
with a sufficiently large $O(t)$ window in letters. The
extremal-slope truncation in \cref{lem:duration-sweep} moves
durations toward nominal and keeps a minimizing tuple.
Measure nominal coordinates after the center translation in
periods. At a junction let \(\Delta\) be the nominal difference
of its two cuts. For a leg with source
\(s=(s_X,s_Y)\), let \(\varepsilon_X,\varepsilon_Y\) be the
cumulative differences of chosen and nominal durations at the
junction. The nominal center translation is the same at the
source and the junction. The chosen prefix discrepancy on
entering the dummy pieces equals
\(D'=\Delta-(s_X-s_Y)+\varepsilon_X-\varepsilon_Y\).
Take the middle point on the added \(X\) piece and its
counterpart shifted by \(D'\) on \(Y\). The two partial
durations then cancel the discrepancy. Their interface offset is
\(\Delta-D'=O(t/q)\), independent of the number of previous
junctions. The dummy margins contain these points. Only the
final leg pays the original imbalance, so this construction
preserves the full duration minimum.

Inside an active region, retain a duration state if the distance
between its two latest closed nominal intervals is at most
\(C_3t/q\) periods for a sufficiently large fixed \(C_3\).
Treat an initial boundary as a point and include the source
and target states with their actual partial free pieces.
Keep the full residual domain at each retained state.
To prove that this restriction preserves an optimum, fix real
endpoints \(s,e\) and a minimizing duration tuple. Let
\(T_0=O(t/q)\) denote the sum of absolute duration errors
relative to nominal in periods, as bounded above. At a free edge
point \(p\) inject or extract at
\((x_i-p_X)-(y_j-p_Y)\), where \(x_i,y_j\) are the current
nominal far coordinates. Before any residual correction the
residual is
\[
 x_i-y_j-(s_X-s_Y)+\varepsilon_X-\varepsilon_Y .
\]
Initially the two intervals contain the source. When both axes
remain active, an advance on \(X\) requires a nonpositive
residual. Only the difference \(x_i-y_j\) before that advance
could create a new larger interval separation in that direction.
The displayed residual bounds it by \(|s_X-s_Y|+T_0\).
If \(Y\) has finished, then \(x_i\le e_X\) before the advance
and \(y_j\ge e_Y\), including at a partial edge. This gives
the bound \(|e_X-e_Y|\). Interchanging the axes proves the
other inequality. The latest two intervals thus stay at distance
at most
\(\max(|s_X-s_Y|+T_0,|e_X-e_Y|)\), within \(C_3t/q\).
This gives a retained greedy route through the actual endpoint
states, including the final advance from a near corner if its
read is at the far state. Removing the other states or
their transmissions preserves safety independently of this
greedy argument.

List these cells by ordered interval searches. For each short
nonfree cluster \(U\), let \(d_U\) be its number of nearby
opposite clusters, using a larger fixed distance for this charge
than for generating active regions. Let \(a_U\) be its guide cost.
The nonfree cluster has \(O(1+d_U)\) retained neighbors.
Indeed, apart from the free pieces straddling its two ends,
each additional free neighbor has a nearby endpoint at a
kernel, portal or region boundary. A kernel or portal endpoint
is attached to a nearby opposing cluster. A region endpoint
uses the pair that generated its end neighborhood. Increasing
the counting radius covers these pairs after snapping the
ends. Region ends and dummy junctions add linear work in their
adjacent lists. Free pieces have no duration spread, regardless
of length. For two overlapping free pieces, count a cell at
the later left endpoint. It belongs to at most two opposite
pieces. For two disjoint free pieces, charge their facing ends,
using the marks associated with those ends. Consecutive free
pieces have already been merged except at kernel, portal and
region boundaries.

Every nearby cluster pair uses a selected exception and an
opposing mark. Every individual cluster in an active region
has an opposing mark from the pair or boundary that included
it. This gives
\[
 \sum_U(1+d_U)=O(b_*),\qquad
 \sum_U a_U(1+d_U)=O(w_*).
\]
For the second bound pair each edit of \(U\) with one mark
from each neighboring opposite cluster or boundary, and with
a generating opposing mark for the single-cluster term.
The disjoint pieces and their constant margins give bounded
multiplicity. Thus, by \cref{lem:duration-sweep}, a pass over
\(s_0\) factors costs \(\softO(qs_0+qb_*+w_*)\), for the
pairs in those factors. This includes the explicit samples
on consecutive portal lists and the one convolution of the
whole kernel lists when a factor has no portal work. A pair
is charged in only constantly many factors after including
their fixed margins.

\subsection{Cost and Conclusion}

Only centers with a potential opposing pair need the combined
gate and physical calculation. The separate calculation in
\cref{sec:unpaired} handles the other centers.

\begin{lemma}[Transfer at centers with potential encounters]
\label{port:local}
Under the local bounds and geometric preparation above, the
factor algorithm gives safe scores and retains every required
strict subcap minimum at the centers with \(b_*>0\).
Beyond the static preparation it takes
\(\softO(1+r+\#\text{sources}+\#\text{probes})\) per local
interval and a shared \(\softO(G^2\fp^2)\) per comparison,
provided each center is visited only polylogarithmically often.
\end{lemma}

\begin{proof}
Safety and preservation follow from
\cref{port:portal-lists,port:drops,port:level-search,port:representative}
and the leaf order of \cref{port:sweep}. List potential centers
by sorting the pairs by their translated offsets. Each selected
exception contains or neighbors a mark, with bounded multiplicity,
so generating these pairs costs at most \(\softO(t^2)\).

At each depth of the balanced tree its sweeps traverse disjoint
factor lists. Thus the restricted pass bound gives total gate
work \(\softO(qs+qb_*+w_*)\) at a center with \(s\) factors.
The initialization and terminal searches read the sources and
probes only polylogarithmically often. The rows read at
termination were created by the charged envelope operations
or by the initialization, so retiring them is included.

When \(2r\ge q\), a seam has \(O((1+r)/q)\) level searches
and retained brackets. For each bracket the number of raw
profile pieces is \(O(1+q/\fp)\). Across \(s=\softO(\fp)\)
seams the additional query work is
\[
 \softO\bigl(s(1+r)(1+q/\fp)/q\bigr)=\softO(1+r),
\]
since \(q>C_0\fp\). A local interval meets constantly many
centers by the pitch. The representative list is fixed before
testing a seam. Batch the union of the level queries at each
search depth and then all profile queries at each bisection
depth. This reads each weighted site list only polylogarithmically
often. For \(2r<q\) there is no physical profile search.

Finally \(b_*\ge1\) at every paired center, so the gate bound
pays for the factor visits even when no physical bracket is
marked. By \cref{port:pair-counts} and the hypothesis on
visits per center the sum is
\[
 \softO\bigl(\fp qLt+t^2\bigr)
       =\softO(G^2\fp^2),
\]
using \(L=1+G\fp/q\), \(q\le G\) and \(t=G\).
\end{proof}

\section{Sharing Seams and Distances Across Requests}\label{seam:section}

We supply the cuts and the distance queries used in
\cref{port:transfer}. A seam fixed on the physical strings
lets all centers of a comparison use the same cuts. We choose
their images in a stored string so several comparisons can share
a distance matrix. We then show how a small collection of matrices
exposes distances to portals inside a factor.

Fix a length scale, a dyadic factor class and a sign. After
\cref{loc:select} we have
\[
 1\le t=G\le R,\qquad R^2G\lesssim k,\qquad
 C_0\fp<q\le G,\qquad q^2<c_*G.
\]
Use \(D=R\) for a small cell and \(D=G\) for groups and long cells. The
pattern interval has length \(u\gtrsim R^2\fp\). A group has
\(u\gtrsim k\), \(G\fp\gtrsim R\), and \(O(\fp G/R)\) origins.
A cell has one origin. For the work local to a group or cell we
use the allowance \(D^2\fp^2\).
The guides to the same primitive word $Q$ of length $q$ have total
cost $O(t)$.  We have $O(L)$ selected exceptions, where
$L=1+G\fp/q$, and the end exclusions use
$E=C_E\fp(R+Gq)$.  The centers have pitch $q\lceil t/q\rceil$.
Excluding a center means using an ordinary strip there if needed.
Its base cost is $\softO(\lambda \fp)$, where $\lambda=1+t/q$.
The separate charges for marks, opposing packets, inputs and probes
continue to apply.

We use the seams, gates, joined intervals $U$ and factors of
\cref{port:geometry}.  All choices below precede the score computations.
The constants can be fixed in the following order.  First, fix the
local bounds on light portions and on paths between contacts.  Choose
the width of a bin for a portal cut, the buffers on either side of a
cut, and then the distance for joining exceptions.  Make the guard
tested at a seam wider than all these distances.  In units of $t$,
allow for the path drift, the portal lists and the auxiliary windows
in the duration calculation before fixing the proximity tests of
\cref{loc:select}.  Choose the seam spacing and the exclusions at
packets wider still.  Finally, increase the constant in the end
exclusions and the minimum length if necessary.  Take \(c_*\) sufficiently small for the
required guards and choose the minimum installed length sufficiently
large that the two end reserves are disjoint.

\subsection{Consistent Choices of Optimal Guides}\label{seam:guides}

Two requests can use the same letters of a stored string through
different translations.  We want their guides to agree near a cut,
even when the two guides start at unrelated positions.

\begin{definition}[Canonical guide]\label{seam:canonical-def}
Represent a primitive word by its lexicographically least rotation.
Among minimum-cost guides from the given physical string to fragments
of $Q^\infty$, choose the smallest starting phase, then the
lexicographically least sequence of steps in a fixed order with a
match first.  Call this the \emph{canonical guide}.
\end{definition}

Use this choice when obtaining the guides for \cref{loc:select}.
For a fixed \(Q\), the pattern guide depends only on the pattern
interval. In the portal range, two candidate words for the same
literal pattern interval agree on a common exact run of length
at least twice the larger period. Indeed, the \(O(G)\) guide
edits remove \(O(G)\) physical letters and split the rest into
\(O(G)\) runs, while \(u\gtrsim R^2\fp\) and \(q^2<c_*G\).
Take the installed length constant large enough for bounded
\(R\). On the common run the shorter period acts as a cyclic
shift preserving the longer word, so primitivity forces the same
normalized word. The literal pattern guide is therefore shared
across these comparisons. A common exact run of one period
determines a common phase. Two such runs determine the whole
canonical guide between them.

\begin{restatable}[Local agreement of guides]{lemma}{rsseamcanonical}\label{seam:canonical}
Given a cost bound $O(t)$ and longest common extension queries, one
can compute a canonical guide in $\softO(qt+q+t)$ time.
Suppose two canonical guides to the same primitive word cover two
copies of the same physical fragment.  If one has at most $q/100$
edits on the fragment, the guides agree in steps and phases after
trimming $10q^2$ physical letters from both ends of the fragment.
\end{restatable}
We prove \cref{seam:canonical} in \cref{app:routine}.

\subsection{One Family of Seams per Request}\label{seam:family}

Fix the cheaper side of a request across its slabs.  Its script
maps it to an image in a stored comparison.  The opposite side of
that comparison is literal.  We call the side mapped by the script
the \emph{transported side}.  The script has $O(\fp)$ packets of
width $O(G)$ on each axis.  Divide the transported side into clean
runs at the packets, including packets of zero width, and at changes
of slab presentation.  Use fixed changes inside the slab overlaps,
with the prescribed margins on both sides.  A clean run maps by a
translation.  For a transported text, cover the whole nominal range
of the request with its usual margins, clipped to the actual crop.
There are $O(\fp)$ clean runs.

The following construction uses a tree on the image of the
transported side.  A gap around a packet can then be compared
against a pure periodic word.  We pay for the exceptions to this
rule by excluding a small set of centers.

\begin{lemma}[Choice of seams]\label{seam:selection}
Within $\softO(D^2\fp^2)$ time per group or cell, including the base
cost of further exclusions, and $\softO(k/R)$ time per static
neighborhood, one can choose $\softO(\fp)$ physical seams per request.
Every remaining center uses a subsequence satisfying
\cref{port:geometry}.  Both exterior seams fix pattern positions
independent of the center.  The seams avoid the joined intervals,
have $O(1+q/\fp)$ marks within $10q^2$ positions on the fixed side,
and are separated on both axes by a sufficiently large multiple of
$t$.  Each joined interval that can be involved in an encounter is
farther than the working width from either adjacent seam.
Each factor uses a single clean run of a stored comparison or
belongs to a gap with pure opposite.  The chosen gaps and the
two exteriors have total length $O(\fp(R+t)+E)$ per request.
\end{lemma}
\begin{proof}
We first identify places where a seam may fail on its own axis.
Bounding their length on the original strings lets us charge a long
failed region once across many translations.

\emph{Step 1. Unsuitable positions.}
Use the same physical crop and guides for the origins of a group.
Work on the two physical guides common to the group or cell.
On the text side use the span of the comparisons still viable after
\cref{loc:select}, including a margin of several times
\[
                          Z=C_0(R+t)
\]
at both ends, with $C_0$ a sufficiently large constant.  Work
separately on each of the constantly many ranges with a common
interior point.  The viable comparisons cover their span and the
additional margins are pure by the endpoint exclusions.  An empty
range requires no work.

Call a position unsuitable if any of the following tests holds.
Use a sufficiently large constant $C$ and a sufficiently small
constant $\delta_0>0$.
\begin{enumerate}
\item The position is in an end reserve of length $O(t)$, or within
  $Cq^2$ of a joined interval, allowing every permitted motion of its
  endpoints.  Also forbid the $Cq^2$ neighborhood of every edit of
  the wrong direction for a free portion, including substitutions.
\item The physical neighborhood of radius $Cq^2$ contains at least
  $\delta_0 q/\fp$ edits.
\item The position is within $Cq$ of an edit.
\end{enumerate}
Include guide steps of zero width in all three tests.  Use a further
margin of $q$ for rounding.  In the first test check \emph{all}
wrong-direction edits, even for an interval used only to choose a
representative for other requests.  Within the above span each such
edit lies in a selected failure or a heavy block, apart from the
reserved ends.  This follows from \cref{loc:select} and optimality
of the guide on a passing block.

The total unsuitable length on the two axes is
\begin{equation}\label{seam:bad-length}
  O(t+Lq^2+t\fp q+tq)=O((G+t)\fp q).
\end{equation}
Indeed, enlarging the selected exceptions and joining across short
gaps takes $O(Lq^2)$ reference positions.  Conversion to physical
positions adds $O(t)$ on disjoint intervals.  For the second test
divide each physical axis into bins of length $q^2$.  A bin meeting
the test has $\Omega(q/\fp)$ edits in its constant enlargement.  These
enlargements have bounded overlap.  The last test costs $O(tq)$
positions directly.

\emph{Step 2. Shared choices on the image.}
Use separate trees for each static neighborhood, transported side,
sign, dyadic class of $\fp$, and dyadic class of $q$.
Take cells of length $Z$ on the image.  A use of a cell requires
the entire cell with several cells of margin inside one clean run.
It passes if at least nine tenths of the positions in the middle
third are suitable in its physical preimage.

Two passing uses have the same normalized primitive word.  Indeed,
they share a suitable position.  The third test gives a common exact
run of length at least twice the larger period, since the periods
belong to one dyadic class.  Two primitive periodic strings agreeing
on this run are rotations of the same word.  For example, the
shorter period acts as a cyclic shift preserving the whole longer
word, which by primitivity forces equality of the lengths.

In each passing cell choose one passing use and one suitable position,
then round forward by fewer than $q$ letters to phase zero.  Use
this image cut for \emph{every} use of the same word covering the
cell cleanly with margins.  Such a use need not itself have passed
the fraction test.  By \cref{seam:canonical}, its guide agrees with
the chosen one throughout a smaller guard around the cut.  Choose
the tested radius so that this smaller guard still contains the
joining distance and the enlarged neighborhoods for testing heavy
blocks.  With $\delta_0$ small enough, no such block can be heavy
near the cut.  No failure is possible there either, since the
chosen guard contains no wrong-direction edit.  This rules out
joined intervals even when different uses place block boundaries
differently.  The cut is unmarked and has $O(1+q/\fp)$ edits within
$10q^2$ positions on either side.

For each word build a binary tree balanced by rank on the elementary
intervals between consecutive chosen cuts.  The cuts of that word
available in a clean run form a consecutive sublist.  Retain the
interval between its extreme cuts if it has positive length.  Split
it into $O(\log k)$ maximal tree nodes, using their endpoints as
seams.  We specify the exterior truncation below.  The spacing
between distinct seams on this side is $\Omega(Z)$, also across
run boundaries.  Each image cell supplies at most one cut over
all the words of this class.  Thus, all trees in the neighborhood
have $O(1+k/Z)=O(k/R)$ cuts and nodes in total.

\emph{Step 3. Accounting for missing cuts.}
Use a grid of bins of length $Z$ on each original physical axis.
Retain a bin and a fixed number of neighbors if its constant
enlargement contains at least $Z/100$ unsuitable positions.
Bounded overlap and \cref{seam:bad-length} give total retained
length $O((G+t)\fp q)$, also after further constant enlargement.
An interior cell with no available cut failed the fraction test.
Its preimage and a margin of several cells therefore lie in the
retained bins.  This conclusion holds for every translation.

Any gap between the retained intervals of clean runs lies in these
bins or within $O(Z)$ of a packet or a slab boundary.  Indeed, away
from run ends, consecutive missing cells are covered by the bins.
A single available cut in a discarded run has either a missing
neighbor or a nearby run end.  This proves the claimed covering
also for a sequence of discarded runs.  It bounds the total gap
length by $O((G+t)\fp q+\fp Z)$.

Exclude centers that bring any opposing guide mark within a large
multiple of $t$ of the retained bins.  When the text is transported,
include the pattern ends and the two literal exterior seams
as opposing marks in this and the next test.  For a physical
interval of length $v\ge t$, one mark excludes $O(v/t)$ centers
by their pitch and the $O(t)$ guide drift.  There are $O(t)$ marks.
The bins are common to the group or cell, so this test costs
\[
 \softO\bigl((G+t)\fp q\lambda \fp\bigr)
       =\softO\bigl((G+t)t\fp^2\bigr)
\]
in all, by bounded overlap of request windows at a center.

For each request separately exclude the centers that bring an
opposing mark within a sufficiently large multiple of $Z$ of a
packet, run end or chosen seam on the transported side.  This
removes $\softO(\fp Z)$ centers per request.  The base cost over the origins of a group is
\[
 \softO\left(\frac{\fp G}{R}\,\fp^2(R+t)\frac{t}{q}\right)
   =\softO(G^2\fp^3/q)=\softO(G^2\fp^2),
\]
since \(t=G\le R\) and \(q>C_0\fp\). For a cell the
cost is \(\softO(\fp^2RG/q)\), within \(R^2\fp^2\).

Every surviving gap now faces a pure opposite on the entire working
strip with margins.  The same is true near each seam.  A joined
interval on the opposite side cannot meet a seam, since every point
of the interval lies within $O(q^2)$ of a mark.  A short interval
involved in an encounter must be farther than the full working
width from both adjacent seams, by the same exclusions.  Long
intervals involved in encounters were ruled out in \cref{loc:select}.

\emph{Step 4. Exterior seams.}
Each pattern end faces pure text over a sufficiently large multiple
of \(E\). In both groups and cells \(\fp Z=O(E)\), directly
from the definition of the reserve.
In each end reserve take a subinterval of length a large
multiple of \(E\), farther than the working width from the end.
Increase the constant in the end exclusions to allow this. The
unsuitable bins and packet and boundary margins take only
\(O((G+t)\fp q+\fp Z)\) positions. Allowing an isolated cut
per run costs another \(O(\fp Z)\). Hence we can choose an
exterior seam with a free light guard there. Its own guard
will supply the exterior contact in \cref{port:encounters}.

If the pattern is transported, choose the exterior seams among
available image cuts.  Truncate the retained ranges at those cuts
\emph{before} decomposing into tree nodes.  Use the resulting fixed
seam list in the proximity tests.  If the text is transported, choose the two
exterior seams by the pattern guide alone, applying the guard tests
on the literal pattern. Use the upper endpoint of the dyadic
class of \(\fp\) in the reserve and guard tests to obtain one
choice per pattern interval, sign and factor class.  The proximity tests force the
entire opposing window of each such seam to lie inside one retained
text node, far from its ends.  Use the suffix or prefix of that
node ending or starting on the pattern seam.  If both windows are
in one node, use the portion between them.  This operation only
omits seams outside the comparison.  In particular, it introduces
no moving cut on the text image.  The exteriors add $O(E)$ to
the length bound.

\emph{Step 5. Implementation.}
Sweep the sorted edits and exception endpoints on each axis to
obtain the unsuitable intervals.  The density test changes only
when a window edge crosses a mark.  Merge overlapping intervals
and count their lengths by prefix sums.  Intersect with the clean
runs and translate.  Fully covered cells occur in ranges, and
only the cells containing interval endpoints need individual
fraction tests.  Sweep the resulting ranges of passing cells in
each static neighborhood, keeping one representative per covered
cell.  For a prescribed range, test its leftmost position by
predecessor search in the representative's merged intervals.
If it is unsuitable, jump to the position following the interval
that contains it.  This gives the leftmost suitable position
whenever one exists.  The reverse search gives the rightmost one.
Recover its phase and the local mark count by predecessor searches
in the guide.  The sweep visits
each image cell once, apart from the range endpoints.

There are $O(t+\fp)$ interval records per request before the tree
decompositions, since every selected interior exception contains
or neighbors a mark.  For the exclusions, sort the intervals of
centers contributed by pairs of marks and retained ranges or run
boundaries.  This costs $\softO(t(t+\fp))$ per request before
processing the excluded centers.  These costs fit \(\softO(D^2\fp^2)\)
because \(t=G\), \(\fp=O(G)\), and a group has \(O(\fp G/R)\) origins.
All tree construction and representative choices beyond these
records cost $\softO(k/R)$ per static neighborhood.
\end{proof}

\subsection{Comparisons with a Pure Opposite}\label{seam:exteriors}

When one side is pure, translating it by whole periods preserves
all raw distances.  We can therefore prepare the exterior matrices,
the gaps around packets and the individual duration costs once.
The next bound also applies when one interval is much longer than
the windows of offsets.

\begin{restatable}[Distances against a periodic word]{lemma}{rsseampure}\label{seam:pure}
Let $W\ge q$.  For a fixed $Q$ one can spend $\softO(W^2)$ time,
then $\softO(h+W(1+e))$ time for each physical fragment $F$ of
length $h$ with a given guide of cost $e=O(W)$ to
$Q^\infty\fragmentco{a}{a+\ell}$.
For $z,z'$ within $O(W)$ of $a,a+\ell$, respectively, the resulting
structure returns
$\ed(F,Q^\infty\fragmentco{z}{z'})$ in $\softO(1)$ time whenever
$z\le z'$.  It also returns the augmented grid distance between
the corresponding boundary vertices for arbitrary $z,z'$.
\end{restatable}
We prove \cref{seam:pure} in \cref{app:routine}.

Apply \cref{seam:pure} with $W=t$ to the retained comparison.
The moving endpoints of a seam in a pure opposite word are determined
by their phases and the offset window.  Subtract the center shift,
a whole number of periods, to obtain the two windows of the lemma.
For a physical endpoint, recover its reference position from the
ordered guide edits by a predecessor query.  In the initial and
terminal comparisons the text is pure throughout the enlarged
window.  Thus, the same entries cover the true sources and probes,
including positions off the rails.  Use the actual physical
coordinates when applying the adjustment.

For a kernel inside a joined interval, query the pure distances at
each nonnegative whole-period duration within $O(t)$ letters of the
nominal length.  The raw bound on the duration choices in
\cref{port:transfer} permits this restriction.  There are
$O(1+t/q)$ entries per kernel. Preparing these entries and
the prefix sums of intercepts in \cref{dur:fixed} costs
$\softO(L(t/q+q))$.
The total length of the kernels is $O(Lq^2)$ and the sum of their
guide costs is $O(t)$.  Together with the gaps and exteriors in
\cref{seam:selection}, preparation per request takes
\[
          \softO\bigl(t^2+Lt+\fp Z+E+Lq^2\bigr).
\]
With \(t=G\), \(q>C_0\fp\), and \(q\le G\), this is
\(\softO(G^2+\fp R+G\fp q)\). For a cell it fits
\(R^2\fp^2\). Multiplying by \(O(\fp G/R)\) in a group
gives \(\softO(G^2\fp^2)\), since \(G\le R\).
The lists of endpoint guards, exceptional centers, and static
distances depend only on the comparison, not on the local weights.

\subsection{How Many Lines Must Expose Portals?}\label{seam:lines}

We now turn to a factor in a stored comparison.  Each portal in
\cref{port:portal-lists} fixes a cut on one side at an endpoint
of some $U$.  Its other coordinate can take many values.  We will
expose a whole row or column at each such fixed cut.  We count
these lines on the literal axis in physical coordinates, and on
the transported axis after translation to the image.

Choose the two ends of $U$ on their own axis in the wide free
buffers of \cref{port:geometry}.  Use a fixed grid of pitch
$C_3q^2$ on the corresponding \emph{stored} string.  Take a
complete bin in the allowed buffer and choose the leftmost
unmarked phase-zero position in its middle third.  The bin
constant and the buffers leave room for the contact estimates on
both sides.  A position exists since a light portion contains
exact runs of a full period with room to spare.  In particular,
in $20q^2$ free reference letters, fewer than $q/100$ edits
leave a run of more than $2q$ exact matches.

Use the local agreement of \cref{seam:canonical} throughout the
middle third.  For example, apply it on overlapping neighborhoods
with $10q^2$ of physical margin on both sides, using the slack
in the lightness threshold and the buffer width to allow for
conversion between reference and physical length.  The same
bin and normalized word therefore give the same cut.  One can
find the cut by inspecting the exact runs and their phases in
the bin.  On each axis the end buffers have bounded overlap,
so this costs $\softO(t+L)$ per request.

On the image side these choices may depend on the request.  They
are fixed before choosing a center.  If a packet or a change of
presentation prevents a clean neighborhood of a sufficiently large
constant times $q^2$ about the cut, the exclusions of
\cref{seam:selection} prevent any encounter involving that end.
In fact, a short $U$ then lies close to the packet or change,
and a long $U$ cannot have an encounter.  Use any admissible
local end there.  These choices lie within the outer intervals
used by \cref{loc:select}.  Every portal cut which is needed has
a guide mark within $O(q^2)$ reference letters.

Merely counting the bins would lose a factor of order $R/q^2$
for small $q$.  Instead, we use a longer interval containing
each cut to limit how many bins can ever be requested.

\begin{lemma}[Number of prescribed lines]\label{seam:coordinates}
At fixed length, factor and period classes and sign, an $O(k)$ static neighborhood
requires $\softO(k/R)$ distinct portal and seam coordinates
on each axis, counting each coordinate together with its
normalized primitive word.
\end{lemma}
\begin{proof}
Use tiles of length $cR^2\fp$ for a sufficiently small positive
constant $c$.  We may consider whole tiles and their neighbors
on the underlying string, including the ends of the string in
the partition.  We show that each use of a portal cut extends
to a comparison with the same periodic word on a stored interval
containing the cut, of length at least four tiles and cost
$O(t+G\fp)$.

On the literal side use the given guide.  For the image of an
individual cell use the script on the entire relevant restriction,
including the packets.  Align the image back to the physical
string by this script and then to the periodic word by the guide.
This costs $O(G\fp+t)$, since the transported side has $O(\fp)$
packets with $O(G)$ changes each.  The length assertion follows
from $u\gtrsim R^2\fp$ and $G\fp+t=o(R^2\fp)$.  For a group use the
slab presentation with its overlaps.  Even if the cut is close
to an end, the part of the guide in the enlarged slab extends
$\Omega(k)$ on at least one side.  Indeed, the comparison has
length $\Omega(k)$ and the slab overlaps allow $\Omega(k)$
letters before a change of presentation.  Use the actual end
of the string for an exterior slab.  As $R^2\fp=O(k)$, this also
suffices.  This use of a long comparison only bounds the number
of cuts.  The cut and its guard are still on a clean run.

Fix a tile.  Split the uses into those whose comparison covers
the whole neighboring tile on the left and those covering the one
on the right.  Assign ties arbitrarily.  In each class all the
primitive words agree.  Indeed, two comparisons on the common
neighbor have $O(t+G\fp)$ edits, leaving a common exact run of length
at least twice the larger period, since the ratios satisfy
\[
       \frac{(t+G\fp)q}{R^2\fp}
            =O(Gq/R^2)=O(R^{-1/2}).
\]
Here \(q\) can denote the larger period since the class is fixed.
For the bounded scales use the constant in the installed length
bound to ensure the same margin.  Primitivity gives the
claim as in the choice of shared image cuts.

In the left class take a comparison extending farthest to the
right into the tile, and symmetrically in the right class.
This representative covers all cut positions of its class in
the tile. The comparison on the chosen neighbor may be restricted
to the portion covered by the two guides without increasing their
combined edit bound.  Include the endpoints of its exact runs, its two
ends and the tile ends in a list of $O(1+t+G\fp)$ positions.
Every required cut is within $O(q^2)$ of this list.  Otherwise,
the stored string is pure in a sufficiently large $q^2$
neighborhood of the cut.  The physical string agrees there by
the clean translation.  Apply \cref{seam:canonical} with the
exact guide on this pure fragment.  The guide of the request
must be exact throughout the middle, including farther than the
distance to the required mark.  This is impossible.  In particular,
a mark of zero physical width cannot remain in this middle
portion.

Each listed position accounts for constantly many bins, with
one cut per bin for this word.  The total count of portal cuts is
\[
      O\bigl((1+k/(R^2\fp))(1+t+G\fp)\bigr)=O(k/R),
\]
using $t\lesssim G\fp$, $\fp=O(G)$, $G\le R$ and $R^2G\lesssim k$.
The image seams were counted in \cref{seam:selection}.  When
the text is transported the literal exterior pattern cuts have
one fixed choice per pattern interval and end at this scale.
There are $O(1+k/u)$ such intervals by the common pattern grids.
This suffices since $u\gtrsim R^2\fp$.
\end{proof}

We need no search for the representatives in this counting
argument.  Collect the proposed coordinates, discard those
unavailable for a static comparison, and remove duplicates by
sorting.  The word can be named by sorting the normalized
rotations, reading $O(q)$ letters per original guide up to
logarithmic factors.

\subsection{Searching from Weighted Sites on a Boundary}
\label{seam:search}

Fix a rectangle of the augmented edit grid.  Interchange the axes
if necessary so that the incoming seam
is on its top row.  The next lemma uses the distance $d_+$ before
adjustment.  The diagonal potential $\delta$ from \cref{port:transfer}
can be added to the site weights and subtracted at the targets.
The main point is that we need distance queries on only a few
complete lines of the rectangle.

\begin{restatable}[Weighted boundary sites]{lemma}{rslemboundarysites}\label{lem:boundary-sites}
Let $s$ sites on the top row have finite additive weights $w$.
Let $p$ targets be on specified rows or specified columns, where
every specified column lies strictly to the right of all sites.
Suppose that, for each such row or column, one can query $d_+$
from any site to any vertex of the whole line in time $\tau$.
One can find
\[
                  \min_v\bigl(w(v)+d_+(v,z)\bigr)
\]
and an attaining site $v$ for each target $z$ in
$\softO((1+s+p)(1+\tau))$ time.  The minimum of an empty site
list is infinite.
\end{restatable}
We prove \cref{lem:boundary-sites} in \cref{app:routine}.

\subsection{Preparing the Static Matrices}\label{seam:matrices}

A boundary matrix directly supplies a query to the outgoing seam.
To query an interior portal we crop a rectangle so the portal lies
on its bottom row or right side.  In the former case we charge
the rectangle to a cut in a tree node.  In the latter we charge
its cost to the length of the node.  The distinction is important
when many short nodes need the same column.

\begin{lemma}[Static distances for the seam calculation]
\label{lem:static-seams}
For the remaining centers one can supply the geometry of
\cref{port:geometry}, with $\softO(\fp)$ fixed physical seams per
request, and prepare the following queries.  A distance between
the two seam windows of a factor or across an exterior comparison
takes $\softO(1)$ time.  In a factor, given $s$ weighted sites on
the incoming seam and $p$ targets from the portal lists or the
outgoing seam, one can compute all minimum weighted distances
and attaining sites in $\softO(1+s+p)$ time.  The bounds hold for
raw and adjusted distances.  Preparation costs $\softO(D^2\fp^2)$ per
group or cell and $\softO(k^2/R)$ per static neighborhood.
\end{lemma}
\begin{proof}
Use \cref{seam:selection,seam:pure} for the cuts, the exteriors
and the gaps with pure opposite.  No portal involved in an
encounter lies in such a gap.  The remaining factors use intervals
in the stored strings, since the transport along a clean run is a
translation.  Use all prescribed lines from \cref{seam:coordinates},
including the seam lines.

For $h\ge R$, a crop of dimensions $O(h)$ by $O(h)$ costs
$\softO(h)$ by \cref{pre:hierarchy}.  In detail, cover each
interval by logarithmically many canonical pieces on the ordinary
mesh, of lengths $O(h)$, including the two elementary pieces at
its ends.  Crop each required pair of pieces separately before
joining the resulting matrices by \cite[Lemma~5.8 and
Theorem~5.10]{GK25}.  This works also for endpoints less than $R$
apart.  Keep the original boundary-matrix convention for all
operations.  On a final query use the ordinary entry for ordered
endpoints and the explicit Manhattan formula otherwise.

Write $A$ for the axis fixed at the incoming seam and $B$ for
the other one.  Draw $A$ vertically and $B$ horizontally.
The two types of rectangle in \cref{seam:fig-crops} put the sites
on the top row and a complete target line on an output side.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \foreach \shift in {0,7} {
    \begin{scope}[xshift=\shift cm]
      \draw[black!45] (0,0) rectangle (5.4,-2.35);
      \node[anchor=mid east] at (-.08,0) {$a_0$};
      \node[anchor=mid east] at (-.08,-2.35) {$a_1$};
    \end{scope}
  }
  \fill[color1!8] (0,0) rectangle (5.4,-1.47);
  \draw[color1] (0,0) rectangle (5.4,-1.47);
  \draw[color4,very thick] (0,-1.47) -- (5.4,-1.47);
  \node[anchor=mid east] at (-.08,-1.47) {$a$};
  \node[anchor=base] at (2.7,-2.95) {Row $A=a$};
  \begin{scope}[xshift=7cm]
    \fill[color1!8] (.33,0) rectangle (4.38,-2.35);
    \draw[color1] (.33,0) rectangle (4.38,-2.35);
    \draw[color4,very thick] (4.38,0) -- (4.38,-2.35);
    \node[anchor=base] at (4.38,.22) {$b$};
    \node[anchor=base] at (2.7,-2.95) {Column $B=b$};
  \end{scope}
  \foreach \shift in {0,7} {
    \begin{scope}[xshift=\shift cm]
      \draw[color2,very thick] (.75,0) -- (2.18,0);
      \foreach \j in {.88,1.14,1.68,1.99} {
        \fill[color2] (\j,0) circle (1.7pt);
      }
      \node[anchor=base,text=color2] at (1.47,.22) {sites};
    \end{scope}
  }
\end{tikzpicture}
\caption{Two crops of a node with ends $a_0,a_1$.  Each shaded
rectangle exposes the distances from the sites to the orange line.
The row crop can use the full opposite neighborhood.  The column
crop needs only a suffix ending at $b$ of length $O(a_1-a_0)$.}
\label{seam:fig-crops}
\end{figure}

\emph{Step 1. Incoming cut on the transported side.}
Consider a tree node $\fragmentco{a_0}{a_1}$ on that side and put
$h=a_1-a_0$.  Distinct cuts are separated by $\Omega(R+t)$, so
$h\gtrsim R+t$.  For a portal fixing $A=a$ in this node, store
the prefix $\fragmentco{a_0}{a}$ against the full opposite
neighborhood.  Include $a=a_1$ for an outgoing seam on the same
axis.  The cost is $\softO(k)$ per prefix.  For a fixed word
and tree level a prescribed cut belongs to at most two nodes,
including ties at endpoints.  Hence, \cref{seam:coordinates}
bounds this preparation by $\softO(k^2/R)$.

For a portal fixing $B=b$, store the node against an interval on
$B$ of length $C_4h$ \emph{ending} at $b$, clipped at the left
edge of the neighborhood.  This includes all relevant site
columns.  Indeed, the change in either physical coordinate is at
most $h+O(t)$ since both endpoints lie in the same working strip.
Translations to the stored strings preserve coordinate differences.
The matrix gives the whole column from row $a_0$ to row $a_1$.
For an outgoing literal pattern seam inside the node include
its fixed coordinate among the choices of $b$.  Such a seam uses
just a prefix of the node, with a different end for each position
in the outgoing window.

The cost for a node and column is $\softO(h)$.  For a fixed
prescribed $b$ with its word, the node lengths for that word sum
to $O(k)$ on each tree level, because their interiors are disjoint.
Summing over the $\softO(k/R)$ choices of $b$ with their words gives
another $\softO(k^2/R)$.  In both constructions enumerate only
cuts of the required word, using sorted lists for the prefix ranges.

\emph{Step 2. Incoming literal pattern seam.}
When the text is transported the left exterior seam may enter a
text node in its interior.  Now $A$ is the literal pattern axis.
Put $h_0=\min(u,k)$.  The portion used has both dimensions
$O(h_0)$, since it is in one static neighborhood and in one
comparison of length $O(u)$.  Each possible initial pattern cut
requires two preparations.

For prescribed pattern lines within $O(h_0)$ of the cut store
the prefixes from the cut to those lines against the full opposite
neighborhood.  This includes the final pattern seam if both
exterior seams are in one node.  By the pattern grids there
are $O(1+k/h_0)$ initial cuts, and the intervals of radius
$O(h_0)$ about them have bounded overlap.  Each prescribed
pattern line costs $\softO(k)$ over all these cuts.  For each
prescribed text line store a rectangle starting at the pattern
cut and ending at the text line, of height and width a sufficiently
large multiple of $h_0$, clipped at the neighborhood boundaries.
This includes the outgoing text seam if there is one.  Their
total cost is
\[
            \softO\bigl((1+k/h_0)(k/R)h_0\bigr)
                        =\softO(k^2/R).
\]
In these preparations the unused part of a rectangle may extend
beyond the actual clean restriction.  For any ordered pair in
the restriction a forward path stays between its endpoint
coordinates.  The larger rectangle therefore gives exactly the
required distance.  For incomparable endpoints use the explicit
formula as before.

\emph{Step 3. Complete lines for the searches.}
In a factor take the bounding rectangle of its site window and
the required part of the clean comparison.  For a partially used
node restrict the rectangle to that part.  All target rows on
axis $A$ are available across this rectangle.  All target columns
on axis $B$ are available at every row of the rectangle and lie
strictly beyond the site columns, by the separation from possible
encounters and from the outgoing seam.  Thus, \cref{lem:boundary-sites}
applies even when only a few positions of each line are targets.
For a pure gap apply the usual Monge search to the two ordered
boundary lists using \cref{seam:pure}.  Apply the adjustment in
physical coordinates.  This proves both query bounds and
completes the preparation.
\end{proof}

There are $O(m/k)$ static neighborhoods for a fixed choice of
anchors. With the logarithmic families of anchors, length, factor
and period classes, the static part of \cref{lem:static-seams} therefore
costs $\softO(mk/R)$ per comparable window.

\section{Centers without an Opposing Pair}
\label{sec:unpaired}

Two constructions leave one stretch without encounters. For
\(q^2\ge c_*t\) this follows from \cref{loc:isolated}. When
\(q^2<c_*t\) and \(b_*=0\) in \cref{port:pair-counts}, a mark
passed during a short joined interval would give an opposing
pair, as would overlapping short intervals. The exclusion of
\cref{loc:select} covers longer intervals.

Use the two exterior pattern cuts from \cref{loc:isolated}
or \cref{seam:selection}, respectively. The outside contacts
\(A,B\) of a witness lie at or before the first and at or after
the last cut, respectively. Each contact lies in the same free
buffer as its cut, facing pure text. At both cuts take the
same signed rail indices within \(C\lceil t/q\rceil\) of the center, with \(C\) sufficiently
large to include the witness rails, the tests below and their
neighbors, by the \(O(t)\) total variation and drift. Take
the exclusion margins larger still. Assign sources to their cores
and probes to their enlarged output windows by \cref{loc:centers}.
A local interval meets constantly many centers. Write
\(p_{\mathrm{in}},p_{\mathrm{out}}\) for its numbers of
sources and probes. Skip a center with no assigned source.

\subsection{The Good Case}

Use the fixed pattern kernels between the two exterior cuts.
Find the intervening text sublist by predecessor searches on the
translated ends. The end exclusions keep its joined intervals
away from the exterior cuts, so only free pieces can be partial.
All gate pairs therefore use the same sublists in \cref{dur:fixed}.

Let $A_u(i)$ and $B_v(j)$ be the adjusted exterior distances from
physical input $u$ to entrance rail $i$ and from exit rail $j$ to
physical probe $v$, respectively. The unweighted entry is
\begin{equation}
 \min_{i,j}\bigl(A_u(i)+\mathcal K(j-i)+B_v(j)\bigr)
   =\max_{s\in\mathcal S}
     \bigl(I_{A_u}(s)+J(s)+I_{B_v}(-s)\bigr).
 \label{unpaired:entry}
\end{equation}
Indeed, for the raw distance \(D\) across either fixed exterior
against pure text, \(D(x+q,y+q)=D(x,y)\). Monge on the two pairs
of endpoints spaced by \(q\) gives
\(2D(x,y)\le D(x,y-q)+D(x,y+q)\), and likewise in \(x\).
Thus the exterior costs are convex, also after adjustment.
Increasing a rail index by one increases its signed diagonal
by $q$ and changes the raw cost by at most $q$. Hence both $A_u$ and
$j\mapsto B_v(-j)$ have slopes in $\mathcal S=\fragmentcc{-2q}{0}$.
Include both in the convolution of \cref{dur:fixed} at zero,
since $i+(j-i)-j=0$. In the last term \(I_{B_v}(-s)=\min_j(B_v(j)+sj)\)
is the intercept of the reflected row at \(s\).

Use the prefix sums in \cref{seam:exteriors} for $J(s)$ and
convex searches on the retained windows for the exterior
intercepts, using \cref{seam:pure} at the actual endpoints.
The maximum over slopes takes a binary search by concavity. The matrix
in signed source and probe order is Monge. The exterior factors
are Monge by \cref{pre:monge} (reverse both orders for negative
sign), the middle by convexity, and the product by the
uncrossing argument in the proof of \cref{pre:product}.
Add $F(u)=f(u)-\sigma u$ to each input row before minimizing.
The batch takes time linear in the sources and probes up to
logarithms.

Each cost in \cref{unpaired:entry} is safe by the
common-duration interpretation and the two exact exterior
comparisons. For a required good stretch, keep the incoming
and outgoing rails of \(A,B\) at the exterior cuts. Extend
the exterior paths along the free guides from \(A\) to the
first cut and from the last cut to \(B\) at zero adjusted cost.
Keep each unary jump, padding to the fixed kernel ends as in
\cref{port:portal-lists}. The residual is minus the sum of the
favorable free jumps. Hence the penalty vanishes. No intermediate
rail choices are needed, since the common word directly witnesses
the upper estimate.

\subsection{The Bad Case}

One search at the first exterior cut suffices for all the
clean cuts of an ordinary strip. We need the rail indices of
all brackets containing witness crossings in free gaps.

\paragraph{One list of indices.}
A bad winner needs \(b\le U_1(v_+)\le b+r-a_-q/2\) by
\cref{port:level-search}. Skip this case if \(2r<q\). Otherwise use
\cref{seam:pure,pre:monge} at the first exterior cut with the
actual sources. Clip the exact adjusted minima at \(K\). The
test gates \(v_-,v_+\) on the rails of \(B,A\) satisfy
\cref{port:drops}. Indeed the comparison includes the prefix via
\(A\) to \(v_+\), and the equal-reference connection from
\(v_-\) to \(B\) gives the lower bound even after clipping.
The drop is at least \((a_--a_+)q+c_-q/2\ge a_-q/2\).
Perform the level searches and scans of \cref{port:level-search}.
Query only the gates used in the searches, batching by depth.

In fact the resulting list can cover every crossing of a free
gap between \(A\) and \(B\). If \(i_A\) is the rail of \(A\),
the contact indices in those gaps lie between \(i_A-a_-\) and
\(i_A+a_+\), by partial sums of the jumps, counting each free
change individually. Between successive contacts allow one
further rail on either side. Since \(a_+<a_-\), one interval
of \(O(a_-)\) consecutive brackets contains all these indices,
the rails of \(A,B\), and all events between the two test gates.
There are at least \(a_-\) such events, counting multiplicity. Choose the scan constant for this enlarged
interval. The same two-scan proof covers it. Retain both ends
of every marked bracket, in total \(O((1+r)/q)\) rail indices.
This argument uses no bound on offsets inside unary comparisons.

\paragraph{Keeping the prefix scores.}
Run \cref{strip:ordinary} from the original sites, using the
signed indices just found at every eligible clean cut. Restore
the absolute signed index \(i\) before translating it. At row
\(x\), for any column \(y_0\) in the pure margin, its gate is
\(y_0+\widehat x-\widehat y_0+\sigma iq\), where the hats
denote reference positions at the prescribed lifts. Enlarge the
strip to include the tested gates. Keep dense
incidences unrestricted and use the full compressed profile
near marks.

Before choosing ordinary cuts, add dummy pattern marks at pitch
\(\Theta(U)\), including both ends, over the maximum exterior
ranges across requests. Cover both cuts and outside contacts.
These ranges have length \(O(\fp(R+Gq))\) by \cref{loc:select}
or by \(LH=O(G\fp q)\) in \cref{loc:isolated}. The radius
\(U=\Theta(R+t+q^2)\) of \cref{strip:parameters} therefore
requires \(O(1+\fp+G\fp/q)=O(t)\) marks. Each point of every
unary comparison, including the flanks between its contacts
and fixed ends, lies within \(O(H+t)\) of a mark on its
own axis. This follows from the joining distance and buffer
lengths, with \(H=\Theta(q^2)\) in both cases. Allowing also
for \(O(t)\) drift, a sufficiently large proximity constant
ensures that every restricted cut crosses a free gap inside
the stretch with a pure buffer on both axes.

Induct through these cuts. Suppose the witness prefix score
is still attained at its crossing before restriction. With no
nearby edit, \cref{strip:cones} is exact on its bracket. One
endpoint and a horizontal move therefore attain that same score.
A strict improvement would contradict optimality by appending
the suffix. If the preceding restriction is too close for the backward trace,
the pure-buffer rule following \cref{strip:profile} gives the
same conclusion, since the cones there are centered on rails.
Both bracket endpoints are retained. The restart preserves the
crossing score, so the witness suffix is still available.
This induction allows augmented boundary moves. The raw cap is
above the initial spread plus the witness cost, and the search
using \(K\) was separate. Thus no clipping loses the required
prefix. The strip discards scores at its raw cap and restores
the normalization. Subtract the physical potential and clip at
\(K\). All finite uncapped contributions remain feasible.

Apart from the ordinary mark, matrix and incidence charges, the
cost per call beyond its lists is
\(\softO((1+\fp)(1+r)/q)=\softO(1+r)\), since there are
\(O(\fp)\) ordinary factors before incidences and we visit
them only when \(2r\ge q>C_0\fp\).

\begin{lemma}[Transfer for centers without opposing pairs]
\label{unpaired:transfer}
For the isolated centers requiring two exteriors and the
retained centers with \(b_*=0\), the good and bad
calculations together give safe scores and preserve all
required subcap probe values in
$\softO(1+r+p_{\mathrm{in}}+p_{\mathrm{out}})$ time per
local interval beyond shared preparations and the geometric
charges of \cref{loc:near}.
\end{lemma}

\begin{proof}
Take the minimum of the two branches at each assigned
probe, and then the minimum over its assigned centers.
Every candidate is safe. Every required witness is assigned
to one of these centers and is either good or bad throughout
its middle stretch. The corresponding branch preserves
its value. Summing the two costs proves the time bound.
\end{proof}

\section{Long Comparisons}
\label{wide:common}

\Cref{wide:sparse,wide:primary} perform the verification. Both need products on long comparisons, which we
prepare here. Use the window parameters of \cref{outer:windows}. Throughout \cref{wide:common,wide:sparse,wide:primary}
we assume \(k>CR^2\) for a sufficiently large fixed constant \(C\); \cref{sec:completion} reduces
the remaining thresholds to this case. Then all intervals of length \(O(R^2)\) used inside a comparison fit in an
\(O(k)\) neighborhood.

\subsection{Matrices for Long Comparisons}

Each static comparison below has a fixed diagonal about which
we need a width \(O(k)\) of positions. Stored neighborhood
matrices support crops of side length \(O(k)\) in \(\softO(k)\)
time, as in \cref{outer:hierarchy}. The following construction
extends the crops to longer intervals.

\begin{lemma}[Products on long windows]\label{wide:windows}
Consider a static comparison along a fixed diagonal, with the
neighborhood crop operation above. At a specified incoming and
outgoing row, retain windows of width \(O(k)\) around the diagonal,
clipped to the real columns. For any fixed constant \(C_1\), an
\(\softO(k)\)-size Monge product between them can be prepared
in \(\softO(k)\) time after \(\softO(m)\) preprocessing.
It never underestimates an augmented distance. It preserves
the minimum whenever a forward path of cost at most \(C_1 k\)
joins the requested endpoints. The transposed statement holds
for columns.
\end{lemma}

\begin{proof}
Take absolute checkpoint rows at pitch \(\Theta(k)\). Retain a
window of radius \(C_2 k\) about the diagonal at each checkpoint,
for a sufficiently large constant \(C_2\). Join consecutive rows
by a rectangle containing both windows and the strip between them.
Clip the windows and rectangles at the physical boundaries.

Use the distances in a chain of these rectangles. A walk passes
from one rectangle to the next through a retained checkpoint
vertex, with the rectangles visited in order. Within a rectangle
the walk can be chosen nondecreasing in the row coordinate by
\cref{pre:monge}. Store the matrices between checkpoint windows
and their products in a balanced binary tree using \cref{pre:product}.
There are \(O(1+m/k)\) elementary matrices and as many joins.
For specified endpoints, crop the two end chunks and join their
matrices with logarithmically many canonical products. One crop
suffices if both rows are in the same chunk.

Each entry is the cost of an augmented walk in the static graph.
A forward witness changes its diagonal by at most its cost. It
therefore stays in the rectangles and meets each checkpoint in the
retained window. In a clean transported interval the static windows
may extend past its image. For ordered endpoints a shortest path
uses only letters between its endpoints by \cref{pre:monge}. For
incomparable endpoints the distance is the Manhattan distance.
Thus the unrestricted static distance equals the corresponding
physical augmented distance, so any estimate from the rectangles
is safe. A translated forward witness inside the clean run still
attains its cost in this chain.
\end{proof}

When many cuts on a mesh of pitch \(\Theta(R)\) need to join
to the middle of a bucket in \cref{strip:ordinary}, use the
same products. At a fixed scale only constantly many such
middles are at the required distance from a mesh position.
Store these products in \(\softO(mk/R)\) time across the scales,
for each static presentation.

For the site deletions in \cref{lem:boundary-sites}, the
product must support a search on an entire layer. A search
on only the endpoint windows could discard a useful site.

\begin{lemma}[Complete search layers in a long interval]
\label{wide:layers}
Fix an incoming row and a window of possible site columns.
The two sweeps of \cref{lem:boundary-sites} can use long-window
products, with \(\softO(k)\) preparation for a specified target
line and the same polylogarithmic entry-query and search costs.
The returned distances are safe. They are exact at ordered
target positions joined to their sites by forward paths of cost
\(O(k)\) within the prescribed drift, and at incomparable target
positions inside the initial local chunk.
\end{lemma}

\begin{proof}
Use the chain of rectangles from \cref{wide:windows} in the
chosen sweep direction. For a row sweep, skip the checkpoints
within a sufficiently large fixed multiple of \(k\) of the incoming
row so that every local incomparable target lies in the first chunk.
For a column sweep, place the first checkpoint beyond the whole
possible site window, separated from it by \(\Theta(k)\).
Before that checkpoint, start with a top-to-right crop, using rows
at or below the incoming row. The site order on top and the
bottom-to-top order on each target column agree with
\cref{lem:boundary-sites}. Use the same submitted sites throughout
the sweep, all strictly left of every column searched. A stored
crop exposes the eligible columns of the initial site window, so
restricting it to the submitted sites does not require a new crop.
Clip the last chunk at the physical boundary if necessary. The
extended first chunks in both sweeps still have dimensions \(O(k)\).

Fix the full transverse extent of each chunk before the sweep.
A layer inside a chunk is the entire row or column of its rectangle.
At a checkpoint it is the entire retained window on the outgoing
side of the preceding rectangle. Each matrix from the sites to a
layer uses a prefix of the same chain of checkpoint products,
followed, inside a chunk, by one crop. These matrices
are Monge in the sweep order by \cref{pre:monge,pre:product}.
Every walk in the chain can be chosen nondecreasing in the sweep
coordinate within each rectangle by \cref{pre:monge}. A shortest
such walk to a later layer passes through an earlier layer, either
inside its fixed rectangle or in the checkpoint window. At the
crossing, a site with smaller weighted distance can use the same
suffix, as can a site winning by the fixed tie priority. Thus the
order and deletion properties in the proof of
\cref{lem:boundary-sites} hold on these layers, including for any
fixed subset of sites. Run its neighbor tests and binary searches
on the complete layers so defined.

The ranks and entry queries on a prepared layer cost
polylogarithmic time. Preparing its crop and the product from the
initial line costs \(\softO(k)\), as in \cref{wide:windows}.
The chain contains every forward witness of the prescribed drift,
and the initial local crop also gives the exact Manhattan distances.
\end{proof}

\section{Verification on Supplied Bins}\label{wide:sparse}

We verify the bins selected by the filter, using the same calculation
on either side of the square-root threshold. When \(k\ge\sqrt m\),
all bins in a window form a list of size \(O(k)\). Below that
threshold this section is used when \cref{pre:structure} supplies
such a list. A slab of length \(\Theta(U)\) may span many \(k\)-blocks.
We choose presentations using counts on the \(k\)-grid.
Their sums over slabs control shared preparations, and the
individual block counts control nearby pairs.

\subsection{Selection on the Two Grids}

Use the rounds and parameters of \cref{outer:filtering} and the
slabs of \cref{outer:presentation}. Put \(H=k/N\), the allowance
for a \(k\)-block, and recall that \(S=U/N\). For a slab
request with left endpoint \(x\) and origin \(s\), use coarse
indices \(l=\lfloor x/z\rfloor\) and \(h=\lfloor(x+s)/z\rfloor\).
On the fine grid let \(i,j\) index blocks beginning at \(ik,jk\)
on the pattern and text axes. Write \(i\sim_s j\) if
\(\lvert jk-ik-s\rvert\le C_1 k\), with \(C_1\) a sufficiently
large fixed constant covering the margins used below.

Let \(a_0,b_0\) be the actual packet counts of a slab request.
Let \(a_{s,i},b_{s,j}\) count actual packets in fixed constant
enlargements of the fine blocks, summing over the presentations
of all slabs at this origin that meet the respective enlargements.
Use closed projections as in \cref{outer:packets}, so a point
change is included. Physical ends are counted separately.

\begin{lemma}[Selection on two grids]\label{wide:anchors}
In \(\softO(T_*)\) time per round we can choose the two
presentations once per slab request, using \(O(\log k)\) anchor
pairs for each orientation. The static comparison for each
presentation stays within \(O(k)\) of the corresponding anchor
diagonal. There are nonnegative arrays
\(A_l,C_h\), each of sum \(O(k)\), such that
\[
  a_0=O(A_l+S),\qquad b_0=O(C_h+S).
\]
The following sums are over all slab requests or all indicated
fine blocks in the round.
\begin{align}
  \sum(1+a_0+b_0)&=\softO(Nk),&
  \sum(1+a_0)(1+b_0)&=\softO(\Lambda k^2),\label{wide:coarse}\\
  \sum_{s,i,j:\,i\sim_s j} a_{s,i} b_{s,j}
      &=\softO(k^2).&&\label{wide:fine}
\end{align}
\end{lemma}

\begin{proof}
Use the anchor chain of \cref{outer:anchorchain}. Write \(r,q\)
for its two anchors. We may choose a different pair for each
of the two images. The first four steps give the pattern image
and the last four in reverse give the text image. All interior
lifts exist since the separation from either pool is
\(\Omega(Nk)\), \(Nk/U\gtrsim R\), and the shifts have span
at most \(m/20\). Extend the scripts by \(O(k)\) literal columns
at the outer ends as in that proof. The drift remains \(O(k)\).

For a nominal pattern position \(v\), count original packets at
the following positions in the five steps, respectively,
\[
   v,\quad v+r,\quad v+s+r-q,\quad v+s+r-q,\quad v+s .
\]
Use the pattern axis of \(A_r\) in step one and the text axes
of \(A_q,A_s,A_r,A_q\) in steps two through five. Use
\(v=ik\) for a pattern block and \(v=jk-s\) for a text
block. A fixed radius \(O(k)\) absorbs the fine block enlargement
and the drift of the chain.

The sum of the four relevant counts bounds the number of packets
of an image there up to a constant, even if the sum is zero.
Indeed, intersect the ordered exact matches at each composition.
An interruption comes from an original explicit portion, and
the unmatched positions on either final axis charge to positions
of these portions by following the exact matches until they stop.
The charges are injective on each side for each step. Fill gaps
in order and split the filler into packets of at most \(G\) columns.
The length charge divided by \(G\) and the rounding charge per
interruption are both bounded by the original packet counts.
For a restriction one can count the contributing columns and
breaks in the enlarged range. Even a partially counted filler
packet has an original interruption or an uncovered position
within \(O(k)\), by the drift and \(G\le k\).
A restriction of an uninterrupted exact run creates no packet.

\emph{Mean counts.}
For each half take the fine-grid means of steps one and five
over their respective pools. Sum the two halves' arrays to obtain
\(\bar A_i,\bar C_j\), each of sum \(O(k)\).
Each middle count has mean \(O(H)\). For step two fix \(q\) and
vary \(r\). For steps three and four fix \(r\) and vary \(q\).
In each case an original packet meets the radius for only
constantly many of the \(\Theta(N)\) choices.

For a coarse grid index \(l\), use the fine blocks centered
within a sufficiently large fixed multiple of \(U\) of \(lz\).
These blocks cover the enlarged pattern neighborhoods for index
\(l\). Define \(A_l\) as the sum of their \(\bar A_i\).
Use the same rule for \(C_h\) on the text grid. Each set has
\(\Theta(\Lambda)\) fine blocks and the sets have bounded overlap,
so each coarse array sums to \(O(k)\). Any packet on the slab
is counted in at least one of its covering blocks, including
packets with a zero-width projection. Thus the sum of the four-step
counts over those blocks bounds the slab packet count.

\emph{Choosing anchors.}
For one image and one half, give each fine block in each slab
request a nonnegative weight \(w\), zero on extra covering blocks.
For the unresolved requests \(\mathcal U\), put \(L=|\mathcal U|\).
Set the fine allowance \(F=\bar A_i+H\) on the pattern and
\(F=\bar C_j+H\) on the text. Let \(D\) for a slab request be
the sum of \(F\) on its covering blocks, rounded up to a power of
two. Thus \(D\asymp A_l+S\) or \(D\asymp C_h+S\).
Put \(B=\sum wF\) over the fine blocks of \(\mathcal U\).
Give each fine count weight
\[
                  1/D+Lw/B,
\]
omitting the second term if \(B=0\).
Write \(W_e\) for the weighted sum in step \(e\), setting the
unused outer step to zero.

Each \(W_e\) has mean \(O(L)\) over the pools, since the
terms with \(1/D\) contribute \(O(1)\) per request and
the terms with \(Lw/B\) contribute \(O(L)\) in total. Choose
\(r\) minimizing \(W_1(r)+\mathop{\rm mean}_q W_2(r,q)\).
For this fixed \(r\), each of \(W_3,W_4,W_5\) still has
mean \(O(L)\) over \(q\). Choosing \(q\) to minimize
\(\sum_{e=2}^5 W_e(r,q)\) therefore gives
\(\sum_{e=1}^5 W_e=O(L)\).
Assign this pair to the \(\lceil L/2\rceil\) requests with
smallest contributions from the \(1/D\) terms. Each has count
\(O(D)\), and together they have fine count \(O(B)\) with
the original weights \(w\). Repeating on the rest takes
\(O(\log k)\) pairs since there are \(O(Nk)\) requests.
As \(B\) never increases, the total weighted fine count is at
most \(O(\log k)\) times the initial \(B\).

For a fixed origin and a fixed chosen pair, the restrictions at
one step have bounded overlap over all slabs. Hence the actual
packet totals per origin are \(\softO(k)\), on both grids.
There are \(O(k)\) slabs. This proves the linear bound in
\cref{wide:coarse}. A coarse pair \(l,h\) permits \(O(\Lambda)\)
origins. Subtract a sufficiently large multiple of \(S\) from
each of \(a_0,b_0\), truncating at zero. The remaining product
is \(O(A_lC_h)\) and the removed part including the two unit
terms is \(O(S(1+a_0+b_0))\), since \(S=\Omega(1)\).
Summing gives \(\softO(\Lambda k^2+SNk)=\softO(\Lambda k^2)\).

Choose the pattern images first with weight
\(\sum_{j:\,i\sim_s j}\bar C_j\) on block \(i\).
The initial \(B\) is \(O(k^2+HN k)=O(k^2)\). Indeed a fine
pair permits only constantly many origins, a fixed origin gives
constantly many neighbors per block, and each block occurs in
constantly many slab enlargements. For the text images now use
weight \(\sum_{i:\,i\sim_s j}a_{s,i}\) on \(j\).
The contribution of \(\bar C_j\) is bounded by the first
selection. The contribution of \(H\) is \(\softO(HNk)\) by
the actual totals. This proves \cref{wide:fine}, including
pairs from adjacent slabs.

\emph{Finding both minima.}
There are \(O(MN)\) block entries including overlapping margins.
Tabulate the fine counts on the \(k\)-grid for each script by
range counting. All centers and shifts lie on this grid.
Sum the weights by \(v\). For each \(r\) take
the dot product with step one at \(v\) and the mean array of
step two at \(v+r\). With \(r\) fixed, sum the weights by
\(v+r\) and \(v+s\) for steps two and five, respectively.
These dot products cost \(O(M)\) per candidate. For steps
three and four, group the weights by \(v\) separately for each
origin \(s\) and correlate with the text counts of \(A_s,A_r\).
Read the result at shift \(s+r-q\) for every \(q\).
Integer convolution takes \(\softO(M)\) time per origin.
For the weights used above, clearing denominators needs only
\(O(\log m)\) bits. The reciprocals \(1/D\) are dyadic, the
means and \(H\) use constantly many common denominators, and
\(L/B\) is shared by all fine blocks.
Sum the \(1/D\) contributions directly for the chosen pair.
Extracting the assigned restrictions takes
\(\softO(NkG+Nk)\) time by the bounded overlap for each pair.
In all, \(\softO(MN+NkG)\) fits \(\softO(T_*)\).
\end{proof}

\subsection{Static Comparisons and the Physical Tree}

Apply \cref{outer:hierarchy} to the chosen anchors and use
\cref{wide:windows} on their static diagonals for longer intervals.
Each preparation costs \(\softO(T_*)\) over its static
neighborhoods. All requested endpoints are within \(O(k)\)
of these diagonals by \cref{outer:anchorchain}. Keep enough
additional width for every path of cost at most a sufficiently
large fixed multiple of \(k\). For instance, every contribution below the cap in
\cref{grid:leafupdates} has raw cost at most \(k\).
Only the two retained endpoints need to be on the translated
exact run. The unrestricted augmented distance between them is
already a lower bound for any walk in the larger static comparison,
and is attainable on the physical strings by \cref{pre:monge}.
For intervals of length at most a sufficiently large multiple of
\(k\) use the local exact crop, including all incomparable pairs.
On longer intervals the requested endpoints are forward-comparable
because their diagonal difference is \(O(k)\).

Use the physical trees, stopping length \(8H_0\), and trims of
\cref{grid:leafmatrices}. Keep each slab request's two presentations
for all its descendants. Use the same enlargements for all split
tests and pattern counts. A slab request has \(\softO(1+a_0)\)
leaves, since each split requires a packet in its parent.

We record two consequences for comparisons inside a slab.
As in \cref{outer:grids}, use a common text grid of pitch
\(\Theta(u)\) at each nominal scale \(u\) and a constant number
of enlarged variants. Write \(a,b\) for the packet counts and
\(a'\) for the count on the pattern sibling. Call an individual cell
small if \(u\le C_{\mathrm{cell}}k\), for the fixed cutoff of
\cref{outer:grids}.
\begin{itemize}
\item For longer comparisons only constantly many text cells meet the
\(O(k)\) band per pattern piece. At a fixed scale the counts
\(1+a+a'+b\) sum to \(O(1+a_0+b_0)\) per slab request by
bounded overlap. Include the ends of the pieces in the unit terms.
\item For small cells, group pattern pieces by the fine block \(i\)
of their left endpoint. For fixed \(s,i\) at this scale,
\(\sum(1+a+a')=O(1+a_{s,i})\). Each noninitial piece has a
parent meeting a packet, and the parents have bounded overlap.
The same holds for trimmed ends charged at the nominal parent's
scale, since a block meets only constantly many ends of longer parents. The possible text cells with \(b>0\) have
\(\sum(1+b)=O(\sum_{j:\,i\sim_s j}b_{s,j})\) on their common
grid. Indeed each such cell contributes at most \(2b\), and
each packet meets only constantly many cells on this grid.
Multiplying the two bounds and using \cref{wide:fine} gives
\begin{equation}\label{wide:dirty}
  \sum_{b>0}(1+a+a')(1+b)=\softO(k^2).
\end{equation}
The same bound holds for short leaves and roots of length
\(O(k)\) if \(b\) counts the whole \(O(k)\) text neighborhood.
Indeed, one such block neighborhood meets only constantly many
fine blocks, and the same pattern count applies. Empty
neighborhoods cost \(\softO(Nk)\) in total.
\end{itemize}

\paragraph{Which matrices to install.}
For a small cell with \(b>0\) install the full matrix whenever
\(u\le 8H_0(1+\min(a,b))\), even at internal nodes.
The cost \(\softO(R^2(1+a)(1+b))\) of \cref{outer:install}
fits by \cref{wide:dirty}. Omit these installations for longer comparisons.
Clean text cells at either scale use the literal pattern
interval against one static text image window, covering every
possible translation for that anchor. For the middle of a
trimmed interval use the opposite orientation. At a given
scale there are \(O(m/R)\) possible image starts on the mesh,
each with constantly many possible middle lengths. For the
literal short pieces there are \(O(m/H_0)\) nominal endpoints
and \(O(R)\) possible trim offsets per endpoint. Thus the
\(\softO(k)\) preparations of \cref{grid:leafmatrices,wide:windows}
per choice fit, including the final product for a long clean middle.

For each short leaf of length \(\Theta(R^2)\) use the full-width
sweep of \cref{grid:leafmatrices} only to update the tables and
freeze the records. Its text interval has width \(O(k)\) even in
a wide slab. Each clean run uses canonical blocks and at most
two partial end blocks. Against a text packet split the pattern
into its runs and packets, using \(G^2\le R^2\) for an explicit
pair. Computing the complete right sides and the suffix minimum
for incomparable entries gives the exact batch in
\(\softO(R^2(1+a)(1+b))\) time apart from lists and probes,
where \(b\) counts the whole text neighborhood. For later local
calls use the installed cell matrices. A join of trimmed pieces
uses the signed operation of \cref{outer:ordinary} through at
most three matrices on an \(O(G)\) strip, with cost
\(\softO(1+r)\) apart from lists and probes for \(1+r\) levels.
This avoids repeating a full-width sweep at an ancestor.

\subsection{Sharing the Weighted Preparations}

Use one threshold \(t=G\) throughout the round. For whole-slab
groups use the clock of \cref{grid:clockstages,grid:clocksharing},
including the synchronized final slot of every slab. In
\cref{grid:clockcharge} use sums of \(1+A_l+S\) and \(1+C_h+S\)
over the enlarged coarse intervals and the corresponding
pattern sibling sum. These pay for the maximum leaf count in
each sibling slab up to logarithms by \cref{wide:anchors}.
Let \(\mu\) be the smaller of the two interval sums, rounded
up to a power of two. Both sums dominate \((u/U)S=u/N\)
up to a constant. Each array sums to \(O(k+m/N)\) per scale.
The common preparations and all short-period stages therefore
cost \(\softO(G^2(k+m/N)^2)=\softO(T_*)\).
Scanning all origin flags in \(\softO(k+m/N)\) slots costs
\(\softO(Nk+m)\).

Inside a slab each comparison has one origin. For small cells take \(\mu\asymp 1+\min(a,b)\), rounding up as above.
The individual allowance in \cref{grid:clockcharge}, including
the sibling stages, is paid by \(R^2\) times \cref{wide:dirty}.
Skip cells already served by matrices. For longer cells, apply the same product with
\(P_i=1+a+u/k\), \(T_j=1+b+u/k\) and \(P'_i=1+a'\).
At one scale in one slab request the sum of products is bounded by
\[
  O\big((1+a_0)(1+b_0)+\Lambda(1+a_0+b_0)+\Lambda^2\big).
\]
The terms without length follow by bounded overlap. The terms linear
in length use \(u/k=O(\Lambda)\), and the quadratic terms use
\(\sum u/k=O(\Lambda)\). There are \(O(Nk)\) requests and
\cref{wide:coarse} bounds the first two sums. Multiplying by
\(G^2\) gives \(\softO(G^2\Lambda^2 k^2)=\softO(T_*)\).

\subsection{Ordinary and Periodic Transfers}

We check the remaining uses of \cref{loc:near}. In every case
use the physical positions and the original grid levels.
The spacing of \cref{grid:crossings,grid:reading} applies at
each cut. Across origins the physical diagonal ranges overlap
only constantly often, since they have width \(O(k)\) and the
origins are \(k\)-spaced.

\paragraph{Ordinary strips.}
For long comparisons use the true runs in a slab throughout
the ordinary calculation, including the horizontal partition
of \cref{strip:partition} for dense strips. The number of factors
before opposing pairs is bounded by the cheaper count plus the
cuts and end pieces. Its sum at a scale is \(\softO(Nk)\) by
\cref{wide:coarse} and bounded overlap over slabs and their
restrictions. In \cref{loc:centers} take span \(O(\min(k,u))\)
per origin. Thus the length charge above \(k\) sums to
\(\softO((G+k/G)Nk)\). For a piece at small-cell scales the
\(O(1+k/u)\) cells per piece cost
\(\softO((k/G)(1+a))\) together since \(u\gtrsim G^2\).
This also pays for listing clean cells. Both totals fit
\(\softO(T_*)\). The case of few intervals and the short
residue exit cost \(\softO(G^2\mu)\) per comparison before
opposing pairs and lists, as in \cref{loc:centers}.

For periodic strips with \(q\le GR\) the pitch \(d=O(GR)\)
and the mark radius \(U_{\mathrm{mark}}=O(R+G^2R)\) of \cref{strip:parameters}
are \(O(k)\) by \cref{outer:parameters}. Include the \(O(t)\) exterior
marks of \cref{sec:unpaired}. Keep the mandatory switch
slack \(\Theta(k)\), so the average in \cref{strip:cuts}
still costs \(O(\lambda(1+U_{\mathrm{mark}}/d))\) per mark there.
For a clearance or middle bucket of scale \(v>k\), the same
proof uses at most \(O(1+v/d)\) centers per opposing endpoint.
For \(v\) much larger than \(U_{\mathrm{mark}}\), a pattern mark affects an
\(O(U_{\mathrm{mark}}/v)\) fraction of the selectable runs. For a text mark
there are constantly many buckets per incident pattern boundary
and \(O(1+U_{\mathrm{mark}}/d)\) centers after selection. For \(v=O(U_{\mathrm{mark}})\)
the direct count in \cref{strip:mark-one} applies. A whole
unswitched segment has center span \(O(v)\). Hence the weighted
choice still costs \(\softO(RG(1+a+b))\) per use in aggregate,
by \cref{strip:coefficient}. For long comparisons sum over constituent
slabs and restrictions, and for small cells use \cref{wide:dirty}.
The switch runs on one neighborhood require only
\(\softO(R+k/R)=\softO(k/R)\) positions, summing
\(O(R(1+k/v))\) at dyadic scales \(v\gtrsim R^2\).
Use the selected common middles of \cref{strip:cuts} also
for the products of \cref{wide:windows}.

Prepare only opposing pairs within \(O(k)\) after translation,
by merging the ordered lists of pieces with the enlarged band.
The trimming in \cref{outer:pairs} moves a piece by \(O(R^2)\).
Every part used to build a patch matrix in \cref{outer:install}
therefore charges a nearby packet or end. By \cref{wide:fine}
there are \(\softO(k^2)\) packet pairs per scale. For longer comparisons
the constantly many ends per constituent add \(O(1+a+b)\)
pairs per use. For small cells use \cref{wide:dirty},
skipping clean cells. The \(\softO(R^2)\) charge per pair of
\cref{outer:ordinary,strip:partition} covers all its visits.

\paragraph{Intermediate periods.}
Now suppose \(C_0\mu<q\le G\). In an uninstalled small cell
\(u\gtrsim R^2\mu\) by the installation rule.
For longer comparisons this follows from \(R^2G\le k\).
The isolated case \(q^2\ge c_*G\) uses
\cref{loc:isolated,unpaired:transfer} directly.
Its block length is \(O(G+q^2)=O(R^2)\), with the short
length exit of \cref{loc:blocks} available. Its shared
exclusion cost is \(\softO(G^2\mu^2)\).

For \(q^2<c_*G\) split the presentations into overlapping
\(O(k)\) neighborhoods \emph{only for the seam calculation}.
Treat a change of neighborhood just like a change of slab in
\cref{seam:family}. The number of added boundaries per request
is \(O(1+u/k)=O(\mu)\), since \(u=O(N\mu)\) in groups and
\(N=O(k)\). Keep the same cheaper axis for the whole request.
Each factor is now local, so the complete lines required in
\cref{lem:static-seams} are available in the original rectangles.
In \cref{seam:coordinates} tiles of length \(cR^2\mu\) fit
inside the overlaps for small enough \(c\). On the enlarged
restriction the composed guide costs \(O(G+G\mu)\) and
\((G+G\mu)q/(R^2\mu)=O(R^{-1/2})\). The proof there gives
\[
    O\bigl((1+k/(R^2\mu))(1+G+G\mu)\bigr)=O(k/R)
\]
prescribed lines per neighborhood, since \(R^2\mu=O(k)\).
The end reserve \(E=O(\mu(R+Gq))\) is \(o(R^2\mu)\), so
the margins of \cref{loc:select,seam:selection} fit.

For small cells use the individual \(R^2\mu^2\) allowance.
For longer comparisons the number of origins may exceed the
earlier bound \(O(\mu G/R)\). We account separately for work
depending on a presentation. The end exclusions of
\cref{loc:select} cost \(O(G^2\mu^2+RG\mu^2/q)\).
The retained bins in Step~3 of \cref{seam:selection} and the
paired visits of \cref{port:local} still cost
\(\softO(G^2\mu^2)\) once by bounded overlap at a physical
center. Charge the second end term and the separate exclusions
around packets, seams and switches at
\(\softO(RG\mu^2/q)=\softO(RG\mu)\) per actual request.
The interval records of Step~5 and the pure preparations of
\cref{seam:exteriors} cost
\(\softO(G(G+\mu)+\mu R+G\mu q)\) per request, also within
this bound. The unpaired calls use \cref{unpaired:transfer}.

At each whole-slab scale an origin contributes \(O(k+m/N)\)
to the sum of \(\mu\) by bounded overlap. Inside a slab at the longer scales, the \(u/k\) terms sum to \(O(\Lambda)\) per request
at a scale and the other terms sum to \(O(1+a_0+b_0)\).
The total over actual requests is therefore
\(\softO(m+Nk)\). Multiplying by \(RG\) gives \(\softO(T_*)\)
since \(\Lambda G\le R\).

\begin{proposition}[Supplied bins]\label{wide:bins}
For \(k\le m\le k^{5/2}\), in a text window of length \(O(m)\)
one can compute the exact capped scores at all endpoints of
\(O(k)\) supplied bins deterministically in \(\softO(T_*)\) time.
\end{proposition}
\begin{proof}
Split the window into constantly many ranges of origin span
at most \(m/20\), keeping the full margins for each.
The filter discards only bins with no subcap endpoint.
The preceding constructions supply the leaf operations of
\cref{grid:leafupdates} and the successful probes of
\cref{grid:sites} in both orientations. Hence the induction of
\cref{grid:crossings,grid:reading} yields the exact terminal
minimum, including the initial sites for paths with no crossing.
The total advances are \(O(Nk^2/G)\) per depth. Scanning the
marks and paying the additive list terms costs
\(\softO(k/G)\) per leaf over \(\softO(Nk)\) leaves.
Together with the preparations and the logarithmic number of
rounds this gives \(\softO(T_*)\) by \cref{outer:parameters}.
\end{proof}

\section{A Common Primary Period}\label{wide:primary}

One pair of guides can serve many more than \(k\) nominal translations.
We keep one tree on the pattern and share the comparisons at its nodes.
The two places where a translation changes the cuts are the switches
between ordinary strips and the subdivision at seams. We count the
switches by choosing runs of consecutive cuts. For the seams we repeat the available cuts on the primary
reference and use one shifted dyadic grid to select shared nodes.

\begin{restatable}[Primary guides]{proposition}{rswideprimary}\label{wide:primary-result}
Let \(k^2\le m\le k^{5/2}\) and \(k>CR^2\), for the constant \(C\) of \cref{wide:common}. Suppose the pattern and a text crop of
length \(O(m)\) have guides of costs less than \(8k\) and at most
\(26k\), respectively, to a common primitive word \(Q_0\) of length
\(q_0\le m/(128k)\). Given these guides, one can deterministically
report the scores capped at \(k+1\) at all starts in the crop, with
ends restricted to the crop, in \(\softO(T_*)\) time.
\end{restatable}

\subsection{Translations and Static Comparisons}

Reverse both words and their guides, using the reversed period.
Write \(X_0,Y_0\) for the resulting physical words. We use
\(M=m/k=R^3\), \(R^2\le k\le M\), and
\(T_*=k^2R^2=mk/R\). Take \(G=t=\lceil R\rceil\).
We may assume \(R\) sufficiently large, since bounded \(R\) here
also bounds \(k\) and \(m\).

Write the primary reference coordinates at physical cuts \(x,y\) as
\(x+\gamma_X+\varepsilon_X(x)\) and \(y+\gamma_Y+\varepsilon_Y(y)\),
where \(\gamma_X,\gamma_Y\) are the initial reference positions and
the two errors have absolute values at most \(8k,26k\), respectively.
Use the lifts of \cref{pre:restrict}. Put
\[
 b_0=q_0\lceil k/q_0\rceil,\qquad
 \tau\in b_0\mathbb Z,\qquad s=\tau+\gamma_X-\gamma_Y .
\]
Here \(\tau\) translates the pattern reference to the text reference
and \(s\) is the corresponding physical origin. Use a fixed common
phase origin and initial coordinates in one period.

Every witness of cost at most \(k\) ends on a diagonal within
\(O(k)\) of one such \(s\). For \(q_0\le k\) this follows by rounding,
since \(b_0\le 2k\). Otherwise compose the reversed witness with both
guides restricted at its endpoints. The resulting comparison of
reference fragments has cost at most \(35k\) and pattern reference
length at least \(m-8k\). Its exact runs include one of length
at least \(q_0\), since \(m-8k-35k>(35k+1)(q_0-1)\).
Primitivity identifies a multiple of \(q_0=b_0\) on this run.
The reference offset at the end differs by at most \(35k\) from
that multiple. Allow also the two primary errors. This proves
the claim even with zero-width edits at the ends.

For each origin request all real endpoints \(m+s+v\) with
\(|v|\le Ck\), for a sufficiently large fixed \(C\).
Ignore origins whose range misses all endpoints of length at least
\(m-k\). There are \(O(1+m/b_0)=O(M)\) remaining origins, with
bounded overlap. In \cref{grid:scores} enlarge the zero interval to
\(|v|\le (C+1)k\), the guarded interval to \(|v|\le(C+3)k\), and
the two level ranges and empty sentinel accordingly. The displacement
and clipping proofs are unchanged. Origins without the required
additional \(O(k)\) physical margins at a crop end number \(O(1)\)
by spacing. For these use \cref{pre:compare} on the interval of
possible real starts, taking \(\softO(k^2)\) time per origin.
Keep the minimum answer at each real endpoint, initialized to \(k+1\).

Use two static comparisons. In one, compare the image of \(X_0\)
in the periodic reference with the literal \(Y_0\). In the other,
compare the literal \(X_0\) with the image of \(Y_0\). Index the
reference axes relative to \(\gamma_Y\) and \(\gamma_X\),
respectively. The two maps on clean portions are
\[
 x\longmapsto x+s+\varepsilon_X(x),\qquad
 y\longmapsto y-s+\varepsilon_Y(y).
\]
They preserve letters because \(\tau\) is a multiple of \(q_0\).
All uses are within \(O(k)\) of the corresponding static diagonal.
Each primary edit is one packet, including an edit of zero width.
There is no change of presentation at a multiple of \(k\).

To build the static hierarchies, partition a length \(b_0\) into
\(\Theta(1+b_0/k)\) intervals of length \(\Theta(k)\) and repeat
this partition. Use a sufficiently large constant enlargement
at each interval. Before installing literal edits, all neighborhoods
of one residue use the same pair of periodic words up to cropping.
Indeed, their origins differ by multiples of \(b_0\) and the two
reference errors are \(O(k)\). Start with these larger periodic
words, crop to the needed lifts, and install the literal edits
by \cref{pre:hierarchy}. End truncations use the same operation.
Each edit occurs in constantly many enlargements. The cost is
\[
 \softO\big((1+b_0/k)k^2+m+k^2\big)=\softO(m+k^2),
\]
since \(b_0\le k+q_0=O(M)\). The mesh tables of
\cref{pre:hierarchy} and the window products of \cref{wide:windows}
use \(\softO(k^2/R)\) per neighborhood, hence \(\softO(T_*)\)
in total. We specify the additional cuts below.

\subsection{One Pattern Tree and One Schedule}

Use the midpoint bisections, stopping length \(8H_0\) and
three-leaf trim of \cref{grid:leafmatrices}, with
\(H_0=C_*\lceil R\rceil^2\). Start at the whole pattern.
Above the stopping length bisect precisely the intervals with
a primary pattern packet. For a clean interval round its image
after adding the translation. Its two trimmed ends may vary by
less than \(\lceil R\rceil\), but its three leaf slots and the
two joins stay in the same order. Count them at the nominal
scale of the clean interval. At any scale there are \(O(k)\)
nominal nodes, since every noninitial node has a parent meeting
a packet. The charge includes boundary packets by bounded overlap.
There are \(\softO(k)\) leaves per origin. The proof of
\cref{grid:crossings,grid:reading,grid:leafupdates} charges the
records, probes, level allowances, scans and repeated submissions
to \(\softO(k^2/G)\) per origin. This gives
\(\softO(Mk^2/G)=\softO(T_*)\) in all.

\paragraph{Clean intervals and leaf sweeps.}
A clean text neighborhood lifts to a single exact run. After
subtracting \(\tau\) all its columns lie in the same enlarged
static windows for the given literal pattern interval, for every
translation. Use one matrix for that interval. When the whole
neighborhood of a short leaf is clean, this one matrix also serves
the entire weighted batch, with no intermediate vertical sides.
A long clean pattern middle uses the opposite presentation
against literal text. At each nominal scale there are \(O(m/R)\)
possible image starts of middles and constantly many lengths at
each start by the rounding rule. For short literal leaves there
are \(O(m/R^2)\) nominal endpoints and \(O(R)\) choices at each.
The same count covers the untrimmed literal intervals.
Each preparation costs \(\softO(k)\), including the canonical
text subdivisions for short leaves from \cref{grid:leafmatrices}.
For lengths above \(k\), use \cref{wide:windows} with both end
windows enlarged for the full band. Every required path below
the outer cap is preserved by its drift. The total is
\(\softO(mk/R)\).

For a nominal short piece \(i\) let \(a\) count its pattern
packets, and let \(c\) count text packets in the entire enlarged
\(O(k)\) neighborhood for one translation. A given text packet
belongs to this neighborhood for only \(O(1)\) translations,
including the motion of the trim. At a fixed nominal scale
\(\sum_i(1+a)=O(k)\). For \(c>0\), the full-width sweep,
its packet matrices and the installations for subsequent short
local calls cost in total
\[
 \softO\left(R^2\sum_{i,s:\,c>0}(1+a)(1+c)\right)
       =\softO(T_*).
\]
Indeed, use the canonical clean runs and crop their two partial
ends as in \cref{grid:leafmatrices}. The local text cells of
length \(\Theta(R^2)\) have bounded overlap and only dirty ones
need the additional installations of \cref{outer:install}.
At a trim join use the signed strip operation of
\cref{outer:ordinary} through the constantly many available matrices.
We do not install full dirty matrices at larger nominal lengths.

\paragraph{Which requests share a comparison.}
At a remaining pattern node \(i\) of length \(u\), use the
enlarged physical text grid of pitch \(\Theta(u)\) from
\cref{outer:grids}, with its constant number of variants.
Let \(a_i,c_j\) count the primary packets in the two enlarged
intervals at indices \(i,j\), and let \(a'_i\) count those on
the pattern sibling, using one at a root. Only \(c_j>0\) needs a
new comparison. Each of the three arrays sums to \(O(k)\) by
bounded overlap and there are \(O(k)\) indices on either side
after omitting clean text. A request specifies also the origin.
For \(u\ge k\) scan the origins for each pattern node, with
constantly many text indices per placement. For \(u<k\) each
dirty pair admits constantly many origins, found by division
on the translation grid. Clean cells are located at query time.

Round \(1+\min(a_i,c_j)\) up to a power of two \(\mu\), and fix
the cheaper primary side for the whole comparison. Classify the
two physical words once by \cref{pre:structure} at \(t=G\).
Its constant number of crops and the two signs are treated
separately. A local period \(q\) and its guides below are those
of this new classification. They can differ from the primary
period and guides. The calls at any one center have polylogarithmic
multiplicity by \cref{loc:request,grid:clocksharing}, since the
physical origins are at least \(k\) apart and their windows have
width \(O(k)\).

Use \cref{grid:clockstages} with one slot per leaf in the
common order. A sibling has \(\softO(1+a'_i)\) slots, even
when some trim endpoints move. For \(q\le\min(G,C_0\mu)\),
\cref{grid:clocksharing,short:transfer} therefore need only
\(\softO(1+a'_i)\) fresh weighted preparations across all origins.
In particular, the weights are recomputed at each stage.
The following sum pays for these preparations and for the common
work in the other cases, at each scale.
\begin{align}
 \sum_{i,j:\,c_j>0} R^2\big(\mu^2+\mu(1+a'_i)\big)
 &\lesssim R^2\sum_{i,j:\,c_j>0}(1+c_j)(2+a_i+a'_i)
   =O(T_*). \label{wide:primary-product}
\end{align}
Scanning all activity flags costs \(\softO(Mk)\).

\subsection{Ordinary Strips Across Translations}\label{wide:primary-strips}

Use the horizontal partition of \cref{strip:partition} on
the entire comparison. It has \(O(1+\min(a_i,c_j))\) factors
before the separate opposing-pair charge. For a dense transfer
one may use this same partition with dense profiles throughout.
A long factor between horizontal cuts uses the products of
\cref{wide:windows}. The enlarged windows preserve the forward
paths of the strip, including the prefixes needed for the
constant-cap profiles of \cref{strip:profile}. In particular
one need not read a new profile at each static neighborhood.

\paragraph{Patches.}
Put \(p=\lceil R\rceil\). Use the tags of \cref{outer:pairs}
on the literal pattern axis. In each clean run take the extreme
\emph{whole} tagged runs strictly inside it. In each such run
choose the unique position translating to the uniform image
mesh of pitch \(p\). If there are fewer than two whole tagged
runs, discard the gap. This leaves \(O(p^2)\) letters at each
end, as before. Subdivide long patches at fixed literal mesh
points of pitch \(p^2\) inside them. On the text side use the
uniform image trims, of length \(O(p)\). Continue the primary
text runs through the margins of the required strips, even if a
local crop ends earlier. Only the sites and probes of the crop
are submitted. A forward path between ordered endpoints stays
between those endpoints, so the additional margins are safe.
Use the dense boundary rule of \cref{loc:centers} where a local
guide margin is missing. This creates no artificial opposing
packet at a moving text window boundary.

Every patch part to be installed is within \(O(R^2)\) of
a pattern edit or a nominal pattern endpoint. Every explicit
text part is within \(O(R)\) of a text edit. The proof of
\cref{outer:install} charges each exact subrun or packet of a
patch against a text piece at cost \(\softO(R^2)\).
For a fixed pattern edit or endpoint, a fixed text edit can
be this close after projection in only \(O(1)\) origins, since
the nominal band has width \(O(k)\) and \(R^2\le k\).
Each edit belongs to constantly many enlarged cells on its
own axis at a scale. This bounds the number of charged pairs
by \(O(k^2)\), also with zero-width edits. Generate them by
ordered range searches with the \(O(k)\) radius, keeping only
the portions inside the comparison. For each such pair
\cref{strip:partition} charges at most \(O(1+R^2/G)\) strips
of width \(O(G)\), up to logarithmic multiplicity. Dense cuts
at short clearances and an adjacent extra middle cut fit the
same allowance. All these charges sum to \(\softO(T_*)\).

\paragraph{Common choices of switches and middle cuts.}
The mark bound needs a different argument because one comparison
may have many origins. Use \(w,d,\lambda,U\) from
\cref{strip:parameters,strip:coefficient} in the ordinary range
\(q\le tR\). In particular,
\[
 w=\Theta(R),\qquad d=O(k),\qquad
 \lambda(1+U/d)=O(R).
\]
We allow \(U>k\). Include the dummy marks for missing backward
neighborhoods of \cref{strip:profile} and the exterior marks
of \cref{sec:unpaired}.
There are \(O(t)\) local guide marks on either axis with these
multiplicities.

At dyadic length \(z\) choose a run of \(p\) consecutive integers
in the central half of each bucket of length \(\lfloor z/24\rfloor\)
as in \cref{strip:cuts}. Use literal runs for switches at
\(z\ge100p^2\) and runs on the active static axis for middle
cuts at \(z\ge100p\). Use the smaller-scale rules there as well.
All positions of a switch run are prescribed, since its selected
residue can depend on the translation. A middle cut uses the
unique multiple of \(p\) in its run. At any scale the extra
switch positions in an \(O(k)\) neighborhood number
\(O(p(1+k/z))=O(k/R)\), even for \(z>k\).
The tagged runs, uniform meshes and nominal endpoints satisfy
the same bound. At each scale each segment endpoint has
constantly many possible middle buckets. Prepare the endpoint
to middle matrices by \cref{pre:hierarchy,wide:windows}, at
\(\softO(k)\) apiece. The total is \(\softO(mk/R)\).

We prove a total mark charge bounded, up to logarithms, by the
sum of \(R^2(1+a_i+c_j)\) over dirty comparisons. This fits
\cref{wide:primary-product}. Fix one comparison and scale.
Use the following fixed representatives of endpoints.
A pattern gap endpoint lies in a fixed tagged run and moves
by at most \(p\). A text trim endpoint is within \(p\) of
its primary run end. Include the literal endpoints and any
fixed subdivision points. This gives \(O(1+a_i)\) and
\(O(1+c_j)\) representatives. Keep the incident gap with a
pattern endpoint, so its translation on that gap is fixed
once \(s\) is given.

As in \cref{strip:cuts}, associate a switch with the pattern
and text endpoints defining its clearance. Associate a middle
cut with the endpoints at an incident switch. This works since
the segment contains a constant fraction of that clearance.
For a whole unswitched comparison use the ends of the common
physical pattern interval and text crop, since then \(z\asymp u\).
These representatives stay fixed across all requests. Cuts paid
densely above can be omitted. For a
physical center \(c\), the cut \(v\) and its projection \(v+c\)
are within \(O(z+w)\) of the respective representatives.
An endpoint accounts for constantly many cuts of a given kind
per center. The center satisfies \(c=s+O(k)\).

For a mark and an opposing representative to contribute, their
offset must therefore be within \(O(z+U+k)\) of \(s\).
For \(z=O(U)\) there are \(O(1+U/d)\) relevant centers across
all origins, by pitch and bounded overlap. This gives the desired
\(O(\lambda(1+U/d))\) per mark and opposing representative.
For larger \(z\) use the following weights on intervals of
candidate run starts. Minimize their sum in each bucket over all
comparisons using it.

\begin{enumerate}
\item For a pattern mark \(x\) and an origin \(s\), use \(x\) on
the literal axis or its image on the transported axis. In the
latter case a mark near the middle lies inside the incident
clean gap, as the middle is \(\Omega(z)\) from both ends.
There are constantly many candidate buckets near this position.
In each, the fraction of run starts putting any part of the
run within \(O(U)\) of it is \(O(U/z)\). Give this interval
weight proportional to
\[
  \lambda(1+\min(k,z)/d)
\]
times the number of text representatives within \(O(k+z)\)
of \(x+s\). Indeed, for each representative the allowed center
interval has length both \(O(k)\) and \(O(z)\).
A fixed representative qualifies at \(O(1+z/k)\) origins.
Its total average contribution is at most
\[
 O\left(\lambda\,\frac Uz(1+z/k)(1+\min(k,z)/d)\right)
       =O\big(\lambda(1+U/d)\big),
\]
using \(d=O(k)\) when \(z>k\).

\item For a text mark \(y\), fix the opposing pattern endpoint
and the origin. There are constantly many possible buckets near
the endpoint or its translate, since the incident clean gap
fixes the translation. After choosing the runs, all possible
physical cuts in one such run have diameter \(O(p)\). Hence
\(O(1+\min(U,k)/d)\) centers can put that cut near \(y\) on
the text. When \(z=O(k+U)\), multiply by \(O(1+U/k)\)
possible origins. This gives the desired bound directly.

For \(z\) larger than a sufficiently large multiple of \(k+U\),
a literal run must come within \(O(k+U)\) of \(y-s\), or an
image run within \(O(k+U)\) of \(y\) in the static coordinates,
by the primary drift. Give these intervals of run starts weight
proportional to \(\lambda(1+\min(U,k)/d)\) times the number of
pattern representatives within \(O(k+z)\) of \(y-s\).
For one representative the average over the candidate positions
summed over the origins is at most
\[
 O\left(\lambda\,\frac{k+U}{z}(1+z/k)(1+\min(U,k)/d)\right)
        =O\big(\lambda(1+U/d)\big).
\]
\end{enumerate}

Each minimum is at most the corresponding average. Multiplying
by the number of marks proves the aggregate charge. Round
weights up within a constant factor. The counts in the weights
use sorted endpoint lists, so only \(O(t)\) interval updates
per request and scale are needed. Sweep the sorted interval
ends as in \cref{strip:cuts}. The cuts are chosen before the
scores, and the bound holds for every subset of visited centers.

\paragraph{Remaining ordinary costs.}
At \(u\ge k\) the sum of factor counts is \(O(Mk)\) at a
scale by summing \(1+a_i\) for each origin. Listing both packet
lists also fits this bound, since for fixed \(s\) the translated
intervals have bounded overlap. Thus the listing, weight updates
and length costs are \(\softO((R+k/R)Mk)=\softO(T_*)\).
Below \(k\) there are constantly many origins per pair. The
linear counts times \(R\) fit \cref{wide:primary-product},
and the length charge is \(O((u/R)(m/u)k)=O(T_*)\).
These are the length bounds of \cref{loc:centers} with span
\(O(\min(u,k))\) per request. In particular at \(q>tR\)
even dense strips at pitch \(q\) fit that charge. For the
sparse outcome the \(O(t)\) strips over the whole comparison
cost \(\softO(t^2\mu)\) apart from the separate charges.

\subsection{Seams on a Repeated Grid}\label{wide:primary-seams}

It remains to justify the local cases \(C_0\mu<q\le G\).
Use the canonical guides of \cref{seam:canonical} and the
ordinary strip for \(r\ge G\mu/q\), as in \cref{loc:periods}.
When \(q^2\ge c_*t\), use \cref{loc:isolated,unpaired:transfer}.
The exclusions, short-length exit and kernel preparations apply
once to the common physical comparison. The exterior search
uses the submitted weights, and the restricted strips use the
shared cuts just proved.

Now take \(q^2<c_*t\), and set
\[
 L=1+G\mu/q,\qquad Z=C_Z(R+t),\qquad
 E=C_E\mu(R+Gq).
\]
Choose the constants in the order of \cref{seam:section},
and finally take \(c_*\) sufficiently small. The length here
is only \(u\gtrsim R^2\). This suffices because
\[
 (t+\mu)q=O(R^{3/2}),\qquad
 E=O(R\mu)+O(c_* R^2/C_0).
\]
Thus the required multiple of \(E\) fits at both ends.
Use \cref{loc:select} separately on its constantly many ranges
of centers with a common interior point. Its end exclusions cost
\(O(E(1+t/q)\mu)=O(R^2\mu^2)\). The failure count, remaining
exclusions and discards there use only the room for these
reserves and \(u\gg H+t\). Generate the opposing mark pairs once
on the two physical guides by their offset differences. Each
pair contributes to constantly many centers. Use ordered searches
to find the origins at those centers, of bounded multiplicity.
In particular \(\sum b_*=O(Lt)\) and \(\sum w_*=O(t^2)\)
in \cref{port:pair-counts} hold across the origins.

\paragraph{Available cuts.}
Transport the fixed cheaper primary side. Use the same physical
interval and its primary script over all the requests in this
comparison. For transported text use the viable span with the
additional pure margins from \cref{seam:selection}. Before adding
\(\tau\) or \(-\tau\), split the transported axis at its
\(O(\mu)\) primary edits and ends. In particular a run extends
unchanged across any number of static neighborhoods.

Use separate grids by scale, sign, transported axis and dyadic
classes of \(\mu,q\). Partition a length \(b_0\) on the image
axis into cells of comparable length \(Z\) and repeat it.
For every use of a cell require clean coverage with the margins
of \cref{seam:selection}. Test the three unsuitability conditions
there, including all wrong-direction edits. Their total length
on the two axes is
\[
 O(t+Lq^2+t\mu q+tq)=O(R\mu q)
\]
by \cref{seam:bad-length}. A use passes if nine tenths of the
middle third is suitable. Collect passing uses \emph{modulo}
\(b_0\). Two such uses have a common suitable position after
translation. Their primary reference letters coincide throughout
the cell, since \(q_0\mid b_0\). The avoidance of nearby edits
provides a common exact run of twice the larger local period,
so the normalized local words agree by primitivity. Choose one
passing use, round a suitable point forward to phase zero as
in \cref{seam:selection}, and repeat this cut on every turn.

Use the repeated cut in every cleanly covered copy for the
same normalized word, even if its own fraction test failed.
The light guard of the chosen use has fewer than \(q/100\)
edits. Apply \cref{seam:canonical} on the common physical
letters, trimming \(10q^2\) at either end. The remaining
guard is still wider than the joining and heavy-block tests
by the choice of constants. It has no wrong-direction edit,
is unmarked at the cut, and has \(O(1+q/\mu)\) marks within
\(10q^2\). This proves the guard and separation from joined
intervals even with different local block boundaries.

We may list all intersected cells on the unshifted runs.
Summing \(1+u/R\) per comparison costs at most
\(O(k^2+(m/u)ku/R)=O(T_*)\) per scale, using \(O(m/u)\)
text cells and \(O(k)\) pattern nodes. The \(O(t+\mu)\)
additional edit and run records per comparison fit
\cref{wide:primary-product}. Sort the normalized words,
cell residues and suitability intervals as in \cref{seam:selection}.
There is at most one chosen cut per cell in the class, so all
words together need \(O(1+k/Z)\) repeated cuts per neighborhood.

\paragraph{Run extremes and exclusions.}
In each clean run use the interval between the extreme available
cuts, if it has positive length. These extremes are fixed physically
independently of the translation. A missing interior cell must
have failed its fraction test. Cover it and its margin by the
physical bins containing a constant fraction of unsuitable
positions in their enlargements, with neighboring bins as in
Step~3 of \cref{seam:selection}. The total covered length is
\(O(R\mu q)\) by bounded overlap. The remaining missing pieces,
including isolated cuts in discarded runs, lie within \(O(Z)\)
of the \(O(\mu)\) primary edits and ends or the covered bins.
Take a guard at each pattern end as in Step~4 there.
There is room since \(\mu Z+R\mu q=O(E)\), with the reserve
constant chosen last among these lengths.

For pattern transport choose these guards from the repeated
cuts and truncate the retained intervals there before decomposing
them. For text transport choose the exterior seams on the literal
pattern alone, using the upper bound of the dyadic class of
\(\mu\). This choice is common for the pattern interval, sign
and classes. Indeed, the pattern guide depends only on the
normalized word, and two candidate words agree by a common
exact run since \(tq=o(u)\). Include the literal pattern ends
and both exterior seams among opposing marks for text transport.

Exclude centers bringing any opposing mark near the covered bins,
primary edits, run ends or fixed extremes, with the margins of
\cref{seam:selection}. Make this test once in physical coordinates
using the local guides. Each tested interval of length \(v\ge t\)
rules out \(O(v/t)\) centers per mark by pitch and drift.
There are \(O(t)\) marks. The total base charge is
\[
 \softO\big((R\mu q+\mu Z)(1+t/q)\mu\big)
       =\softO(R^2\mu^2).
\]
The remaining gaps therefore face a pure opposite throughout
the required width. These tests also put the literal pattern
seam windows strictly inside retained text intervals. If a
word has no available cut, the same covering accounts for
the entire affected portion. The reserve argument supplies
the necessary pattern guards, and the test for the literal
seams excludes a center missing its required text interval.

\paragraph{A common dyadic grid on the image axis.}
For each static presentation, parameter class and normalized word,
use the repeated cut list of that word for all comparisons in the class.
Use one shifted dyadic grid in the image coordinates. Decompose each
translated interval between its extreme cuts into maximal grid intervals.
For transported text decompose the entire viable span with its margins
before clipping at the two literal pattern seams.

Move each grid boundary to the greatest repeated cut at or before it.
We use the resulting intervals as nodes and discard empty ones. The
extremes are already repeated cuts, so the nodes still partition the
same interval. Every moved boundary stays between those extremes and
has its clean margin there. At each grid level the nodes have disjoint
interiors across the whole presentation, since the predecessor map is
nondecreasing. All uses of a grid interval obtain the same node. The
periodic cut list can be continued beyond the physical axes for counting
and predecessor queries, but only nodes inside the translated clean
intervals are used. If the list is nonempty, its gaps are at most \(b_0\).

Exclude centers that bring an opposing mark within a sufficiently large
multiple of \(Z\) of a node boundary. For a fixed mark the image of such
a boundary must lie in a fixed interval \(J\) of length \(O(k)\), by the
primary drift and the nominal window. A grid interval of length \(h\) in
the decomposition has both boundaries within \(O(h)\) of some translated
extreme because its parent is not contained in the interval. Its moved
boundaries are thus within \(O(h+b_0)\) of that extreme. For a fixed
unshifted extreme, there are \(O(1+h/b_0)\) candidate origins at this level,
since the translation has pitch \(b_0\). For \(h\le b_0\) this already gives
a constant bound. For \(h>b_0\) a grid boundary must hit the interval
obtained by extending \(J\) by \(b_0\) to the right. A uniform shift hits
this interval with probability \(O(b_0/h)\). The expected number of tests
is therefore constant per mark, extreme and level. Each test excludes
\(O(1+Z/t)\) centers, so the total expected charge over comparisons is
the sum of
\[
 \softO\big(t\mu(1+Z/t)(1+t/q)\mu\big)
     =\softO(R^2\mu^2).
\]

Choose the shared shift deterministically. At each level \(h>b_0\),
record the shifts modulo \(h\) that hit the extended \(J\), using
the whole residue range if that interval has at least \(h\) positions.
Weight the record by a bound for all \(O(1+h/b_0)\) candidate origins
and their tests.
There are \(\softO(t\mu)\) such records per comparison. Use levels up to
a power of two greater than the finite image span. Sum the records of
all comparisons using the same grid, then fix the low bits of the shift
successively. At each bit choose the value with smaller weighted
conditional expectation. Count consistent residues by division, splitting
a wrapping interval in two. All probabilities use powers of two as
denominators, so the comparison uses exact integers.

For this shift, list the maximal grid intervals and use predecessor
queries modulo \(b_0\) to obtain the nodes. This costs \(\softO(\mu)\)
per request. Search the opposing mark lists in the \(O(k)\) neighborhoods
of their boundaries, then test actual proximity in the local reference
coordinates. The same weights bound the number of hits enumerated.

For transported text the exterior windows now fall inside single
nodes with room on both sides. Use the required suffix or prefix
of a node, or the portion between both windows in one node.
No new text seam is introduced. All seams of an origin are
fixed before its scores arrive. They are \(\softO(\mu)\)
in number, separated by \(\Omega(Z)\) on both axes with the
required slack. The exclusions separate potential encounters
from seams and give the pure opposite margins. This proves
the geometry of \cref{port:geometry} for the surviving centers.

\subsection{Fixed Portal Ends and Shared Distances}\label{wide:primary-distances}

A seam can truncate a free piece differently in different
requests. The cuts at the ends of the joined intervals must
nevertheless be fixed on their own axes. We first specify these
cuts and then describe the two kinds of distance queries.

\paragraph{Portal lines.}
Use the free buffers and the allowed end intervals of
\cref{loc:select,seam:lines}, with all end motions included
in the preceding tests. On a literal axis place the bins of
length \(\Theta(q^2)\) absolutely. On a transported axis repeat
them modulo \(b_0\), partitioning a turn into nearly equal
lengths. This is possible with the required constants since
\(q^2<c_*t\) and \(b_0\ge k\). In the unshifted coordinates
of each end take a complete bin in its prescribed buffer with
the clean primary margin of a sufficiently large multiple of
\(q^2\). Choose its leftmost unmarked phase-zero point in the
middle third. The lightness and exact-run argument of
\cref{seam:lines} gives such a point. Any two uses of the same
bin and normalized word agree on that middle third by
\cref{seam:canonical}, applied on the common physical letters
with the extra margins. For the image, the common letters
follow from periodicity modulo \(b_0\). Thus the chosen physical
end is independent of the translation and each bin with its
word gives only one static line. If no clean choice is available,
use an admissible local end in the buffer. A short joined interval
with this obstruction is within \(O(t)\) of a primary edit or run
end. An encounter there would violate its opposing-mark exclusion.
The long-interval exclusion already forbids the other case.
Such an end therefore needs no static portal line.

To count the required lines, use tiles of length \(cR^2\)
for a sufficiently small fixed \(c\). Each guide extends across
at least four tiles in the stored coordinates. On the literal
axis use the local guide. On the image compose it with the
primary script of the entire transported interval, including
the edits between requests. The cost is \(O(t+\mu)\), since
each primary packet is one edit. The image loses at most
\(O(\mu)\) letters. The text span used here contains a viable
comparison of length \(u-O(t)\), and a range with no such
comparison needs no portal calculation.

For each tile group the uses by a neighboring tile covered
on the left or on the right. Within a group the common neighbor
contains a common exact run of twice the larger period for
any two guides, because \((t+\mu)q=o(R^2)\). The normalized
words therefore agree. Take a representative extending farthest
into the tile from that neighbor. Every required portal cut
is within \(O(q^2)\) of a representative edit, a representative
endpoint or a tile end. Otherwise an exact representative run
would cover the clean primary preimage of a sufficiently long
neighborhood. By \cref{seam:canonical} the actual local guide
would be exact past the mark required within \(O(q^2)\) of
the end, a contradiction. This uses only the exact part of the
representative, which need not itself be canonical. As in
\cref{seam:coordinates}, each listed position accounts for
constantly many bins. The bound per \(O(k)\) neighborhood is
\[
 O\big((1+k/R^2)(1+t+\mu)\big)=O(k/R).
\]
The repeated seams and the \(O(1+k/u)\) literal pattern
exterior seams fit the same count. List the used ends by
translating their unshifted lists, then sort by word and
coordinate. There are \(O(t+\mu)\) records per request before
the dyadic decompositions, since selected blocks contain or
neighbor marks with bounded multiplicity. These listings fit
the bounds of \cref{wide:primary-strips}.

\paragraph{Pure comparisons and kernel ranges.}
The gaps between retained runs, the two pattern exteriors,
and the kernel intervals inside joined intervals are now
fixed on their physical axes, before subdividing into nodes. For each gap and exterior the entire opposite portion
is pure for every center using it. Recover the local reference
coordinates of the moving endpoints by predecessor queries on
the guide edits. Translate the pure word by the local center,
a whole number of periods of \(Q\), with the sign appropriate
to its axis. The endpoints then differ by \(O(t)\) from the
nominal reference endpoints of the fixed piece. The raw entry
is exactly the entry of \cref{seam:pure} with \(W=t\),
including off-phase endpoints. Restore the adjustment in
physical coordinates. This step uses the local period, even
when the primary translation is not divisible by \(q\).

Choose the kernel ends inside the fixed free buffers as in
\cref{port:portal-lists}. Each kernel is used whole or omitted,
since a seam avoids joined intervals, and each moving exterior
window lies in a pure portion of the opposite axis. Prepare
the allowed whole-period durations within \(O(t)\) letters of
nominal by \cref{seam:pure}. The duration bound in
\cref{port:sweep} and the restricted sweep following it
preserves a minimum on these domains. The \(O(L)\) kernels
have total length \(O(Lq^2)\). Gaps and exteriors have total
length \(O(R\mu q+\mu Z+E)\), and all these pieces together
have \(O(t)\) guide edits by bounded overlap. The pure tables
and the following prefix data therefore cost once per comparison
\[
 \softO\big(t^2+Lt+\mu Z+E+Lq^2+L(t/q+q)\big)
      =\softO(R^2\mu^2).
\]

Keep the kernels in physical order on each axis. The prefix sums of
intercepts in \cref{dur:fixed} take \(\softO(q)\) time per kernel once
its entries are available. For any contiguous sublist on each axis
they give one common-duration entry in polylogarithmic time or a full
envelope transfer in \(\softO(q)\) time.

The first and last kernels used on either axis are found by
ordered searches at the actual ends. Partial free pieces change
only the nominal translation, obtained from the two reference
coordinates. In particular clipping a text node at a literal
pattern seam never entails rebuilding its list. In a restricted
sweep enumerate the kernels of the active regions only and
use one range convolution per intervening gap. In the case
without pairs use single entries for the entire middle,
without scanning the seams in the good case.

\paragraph{Queries from incoming seams.}
On short nodes use the two crops of \cref{lem:static-seams}.
With the incoming cut on the transported axis, a prescribed
parallel line belongs to at most two nonempty nodes per word and
grid level, including endpoint ties. Prepare its prefix against
the full opposite window for \(\softO(k)\). For a perpendicular
line in a node whose actual length is \(h=O(k)\), crop against a
suffix of length \(O(h)\) ending at that line. It covers the actual
sites because \(h=\Omega(Z)\) and the offset variation is
\(O(t)\). For one line and word the lengths of such nodes
meeting its \(O(k)\) neighborhood sum to \(O(k)\) per level
by disjoint interiors. With long nodes, only constantly many
of length \(\Omega(k)\) can meet this neighborhood per level.
Use \cref{wide:windows,wide:layers} at \(\softO(k)\) per
incoming cut and prescribed line, including outgoing seams.

For an incoming literal pattern seam inside a text node,
use Step~2 of \cref{lem:static-seams} when \(u\le k\).
For \(u>k\) prepare both sweeps to the prescribed lines within
\(O(u)\) of that pattern cut. Include the terminal pattern
seam when both are inside one node. The pattern intervals
at a scale have bounded overlap after constant enlargement,
and each has just one initial literal seam in the class.
Each line again costs \(\softO(k)\) in total. Sorted lists by
word and coordinate enumerate the required incidences.
The line count gives \(\softO(k^2/R)\) per neighborhood and
\(\softO(T_*)\) in all.

For clarity, these queries must preserve the exact scores at
the actual targets of the level searches as well as the portals.
Both endpoints lie in one local strip of width \(O(t)\).
For ordered endpoints the two restricted guides followed by
phase and length corrections of \(O(t)\) give a path of cost
\(O(t)\), since each guide costs \(O(t)\) and \(q\le t\).
A shortest path stays within the checkpoint margins by drift.
Incomparable pairs have Manhattan distance \(O(t)\) and use
the initial local crop, skipping a first checkpoint too close
to the incoming window. The perpendicular lines are strictly
beyond the sites by the seam separation. Thus the complete
layers of \cref{wide:layers} justify the weighted searches,
including deletions, and the actual answers are exact.
On a partially used clean node the unrestricted static
distance for ordered endpoints uses only the letters between
them, so the extra crop margins preserve safety.

\rswideprimary*

\begin{proof}[Proof of \cref{wide:primary-result}]
At centers without an opposing pair use \cref{unpaired:transfer}
with the cuts of \cref{wide:primary-strips}. At the remaining
centers use \cref{port:local} with the geometry and queries just
constructed. There are \(\softO(\mu)\) factors per request and
\(O(1+q/\mu)\) marks near each seam, giving the original
\(\softO(1+r)\) search cost per call beyond sites and probes. The
paired sweeps over all origins of a comparison cost
\[
 \softO\big(\mu qLt+t^2\big)=\softO(R^2\mu^2)
\]
by \cref{port:pair-counts} and the bounded visits to each
center. Together with the ordinary, isolated and short-period
cases this supplies the guarantee of \cref{loc:request}.
All shared and repeated weighted preparations fit
\cref{wide:primary-product} or the separate mark, pair,
leaf and static bounds above.

Use the crossing induction of \cref{grid:section} in the
common leaf order. Every required witness is covered by a
translation, and every candidate is safe by the guarded
row update and the actual physical endpoints. Taking the
minimum over translations and reversing the endpoints gives
the stated capped scores. The logarithmically many lengths,
classes and search depths leave the time \(\softO(T_*)\).
\end{proof}

\section{Completing the Algorithm}
\label{sec:completion}

\Cref{wide:sparse,wide:primary} give the two verification algorithms. We now assemble the windows.

\rsthmupperlarge*

\begin{proof}
With bounded \(R\) use the ordinary edit recurrence as in \cref{outer:windows}. Otherwise, partition the text into
start intervals of length \(\Theta(m)\). Include \(m+k\) following letters at the right of each assigned
interval, stopping at the end of the text. Every witness of cost at most \(k\) for an assigned start lies in the
resulting window. These \(O(n/m)\) windows have length \(O(m)\).

\emph{Thresholds close to \(m^{2/5}\).} \Cref{wide:common,wide:sparse,wide:primary} assume \(k>CR^2\), that is,
\(k^{5/3}>Cm^{2/3}\). Let \(C'\) be a constant with \(C'^{5/3}>C\), and run the algorithm below at the threshold
\(k'=\max(k,\lceil C'm^{2/5}\rceil)\) instead of \(k\); if \(k'>m\), then \(m\) is bounded and the ordinary edit
recurrence takes \(O(nm)=O(n)\) time. With \(R'=(m/k')^{1/3}\), we have \(k'^{5/3}\ge C'^{5/3}m^{2/3}>Cm^{2/3}\),
so \(k'>CR'^2\). The algorithm returns the scores capped at \(k'+1\), and taking their minimum with \(k+1\) gives
the scores capped at \(k+1\), since both caps are applied to the same exact minima. Since \(k\ge m^{2/5}\), we
have \(k'=O(k)\), so the bound \(T_*\) at threshold \(k'\) is \(O(T_*)\) at threshold \(k\). From now on, assume
\(k>CR^2\).

Write \(T_*=k^2R^2=mk/R\) for the target time per window.

\emph{One window.} If \(k\ge\sqrt m\), give all \(O(1+m/k)=O(k)\) bins in the window to \cref{wide:bins}. In the
remaining case use \cref{pre:structure}, and apply \cref{wide:bins} on the supplied bins or
\cref{wide:primary-result} on the periodic crops. The proof of \cref{pre:structure} in \cref{app:routine} gives the
guide costs that \cref{wide:primary-result} requires: below \(8k\) for the pattern, and at most \(26k\) for each
crop, from the crop defect of at most \(24k\) and the extension by at most \(2k\) letters. The crop extension in \cref{pre:structure} preserves all
witness ends of cost at most \(k\). Reverse the words in each verification and restore the coordinates of the
reported endpoints. Guarding and removing fresh padding as in \cref{outer:windows} gives sound costs at real
positions, including those next to the window boundaries. Taking the minimum over witnesses returned for each
assigned start and \(k+1\) therefore gives the exact capped score.

\emph{The total.} Each window costs \(\softO(T_*)\). Including the input and output scans gives
\(\softO(n+(n/m)T_*)=\softO(n+nk/R)=\softO(nk^{4/3}/m^{1/3})\), since \(k\ge m^{2/5}\). All constants and the
powers of the logarithms are fixed throughout this range. The starts with capped score at most \(k\) form
\(\Occ_k(P,T)\), and at each of them the capped score is the minimum edit distance between \(P\) and a fragment
of \(T\) starting there.
\end{proof}

\part{The Lower Bound}\label{part:lower}
\section{The Reduction from Four-List Orthogonal Vectors}\label{lb:sec:lower}

This part proves \cref{thm:lower} and \cref{rem:variants}. We prove the lower bounds
for the decision version, which asks whether \(T\) contains an occurrence of \(P\), and for binary strings; a
reporting algorithm answers the decision version, so the bounds also apply to reporting.

\subsection{Conventions for This Part}\label{lb:sec:prelims}

In this part, all strings are over the binary alphabet \(\{\la,\lb\}\). A string \(X\) is a \emph{subsequence} of
a string \(Y\), written \(X\subseq Y\), if \(X\) can be obtained from \(Y\) by deleting letters. By the cost
identity of \cref{sec:prelims}, \(X\subseq Y\) if and only if some alignment of \(X\) and \(Y\) has cost
\(|Y|-|X|\). In an alignment, a letter is \emph{matched} if it is aligned with an equal letter, and a fragment is
\emph{fully matched} if all its letters are. Vectors \(y_1,\dots,y_h\in\{0,1\}^d\) are \emph{orthogonal} if no
coordinate \(z\in\fragmentco{0}{d}\) satisfies \(y_1[z]=\dots=y_h[z]=1\).

\subsection{Overview of the Reduction}\label{lb:sec:outline}

Our reduction takes two \emph{long} lists \(a_0,\dots,a_{R-1}\) and \(b_0,\dots,b_{R-1}\) and two \emph{short}
lists \(c_0,\dots,c_{D-1}\) and \(e_0,\dots,e_{D-1}\) of vectors in \(\{0,1\}^d\), where \(D^3\le R\). It
produces a binary pattern \(P\), a text \(T\) with \(|T|=2|P|\) and a threshold \(k\) such that \(T\) contains an
occurrence of \(P\) if and only if some quadruple \((a_i,b_\nu,c_u,e_v)\) is orthogonal. Both strings consist of
\emph{rows} of length about \(\tau=\softO(D^3\poly(d))\); see \cref{lb:lem:reduction} for the precise statement.
To derive \cref{thm:lower} for \(\kappa=1/2\), we set \(D\approx R^{1/3}\), split each short list of a balanced \(4\)-OV instance
into \(R/D\) batches, and build one instance per pair of batches, padded to length \(m\approx k^2\approx R^2\).
An algorithm with running time \(O(k^{8/3-\eps})\) then solves all \((R/D)^2=R^{4/3}\) instances in time
\(\softO(R^{4/3}\cdot R^{8/3-\eps})=\softO(R^{4-\eps})\).

\subsubsection{Binary Tokens}

Every row is a sequence of \emph{tokens}, binary strings of the form \(\lb^{2L+1}\,U\,V\,\la\), where
\(U=\la^{L+1}(\la\lb)^L\) is fixed and the \emph{payload} \(V\) is short. The run \(\lb^{2L+1}\) is longer than
the total number of letters \(\lb\) in the rest of any token. Hence, whenever an alignment matches a whole token
of one string, the next fully matched token is matched into a strictly later token of the other string, so fully
matched tokens project onto tokens monotonically (\cref{lb:lem:counting}). A token always fits into two consecutive
tokens, and it fits into a single token if and only if its payload is a subsequence of that token's payload
(\cref{lb:lem:onetwo}). For subsequence embeddings, this makes a greedy rule optimal: embed each pattern token into
the next text token if possible, and into the next two otherwise (\cref{lb:cor:greedy}). \emph{Ordinary} tokens
have the empty payload and fit into every token, \emph{heavy} tokens fit into no text token, and \emph{rich}
tokens carry payloads chosen so that a rich token fits into a different rich token only for designated pairs.

\subsubsection{One Change of Offset}

All rows are derived from a common \emph{template} of \(q\) slots. A \emph{text row} omits \(d+1\) ordinary slots
and has \(Q=q-d-1\) tokens. An \emph{inactive} pattern row omits one ordinary slot, and an \emph{active} pattern
row keeps all slots and makes \(d+2\) of them heavy. A pattern row can be aligned with a text row by deleting the
surplus tokens and heavy payloads, at a cost called its \emph{baseline}, provided the omitted slots are
compatible. Every row ends with the same \(F\) \emph{fillers}, which are distinct rich tokens. In a cheap
alignment, most filler blocks contain an \emph{anchor}, a point where a pattern filler and the same text filler
end together, and the difference of the row indices at an anchor is the \emph{offset}.

The threshold is the sum of all baselines plus \(\tau-2J\beta_*\), where \(\beta_*\) is the baseline of an active
row and \(J\) is a parameter. Changing the offset by \(\mu\) costs about \(|\mu|\tau\), so the offset changes at
most once, by \(\pm1\). Inactive pattern rows and text rows carry a \emph{guard} that decides which of two slots
they omit; the guards force offset \(0\bmod 3\) at the beginning of the pattern and \(1\bmod 3\) at its end, so
the offset changes exactly once, by \(+1\). During this \emph{change}, \(r\) consecutive pattern rows are aligned
with \(r+1\) text rows, which costs at least the length difference \(\tau-S\), where \(S\) is the sum of the
baselines of these rows. The threshold allows an excess of at most \(2(S-J\beta_*)\) for substitutions and
deletions. Hence \(r\ge J\), and if \(r=J\), then the \(J\) rows are active and the alignment uses only
insertions during the change: the pattern part is a subsequence of the text part (\cref{lb:fig:change}(a)). A
longer change leaves a small positive excess, so the threshold alone does not exclude it. We show that every
row of the change advances the alignment by about \(K\) text tokens, whereas the text part has only about \(JK\)
tokens; the main tool is a potential function on the token displacement (\cref{lb:sec:length}). This yields
\cref{lb:prop:offset}: every occurrence contains a subsequence embedding of \(J\) consecutive active pattern rows
into \(J+1\) text rows, between corresponding fillers.

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize, line join=round, line cap=round,
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  guide/.style={black!35, densely dashed, line width=.35pt},
  axis/.style={-{Stealth[length=2mm]}, black!70}]
\begin{scope}
\draw[axis] (0,0) -- (7.4,0) node[below left] {pattern rows};
\draw[axis] (0,0) -- (0,5.2) node[above right] {text rows};
\fill[lbmain!12] (1.6,0) rectangle (5.6,.16);
\node[above, text=lbmain!80!black] at (3.6,.16) {active rows};
\node[below, black!70, align=center] at (0.8,0) {guards\\ \(\gamma(i)\)};
\node[below, black!70, align=center] at (6.5,0) {guards\\ \(\gamma(i{+}1)\)};
\draw[lbrecall!85!black, line width=1pt] (.3,.9) -- (2.4,3.0);
\draw[lbaccent, line width=1.4pt] (2.4,3.0) -- (4.4,4.4);
\draw[lbrecall!85!black, line width=1pt] (4.4,4.4) -- (5.0,5.0);
\draw[lbrecall!85!black, line width=1pt, dotted] (5.0,5.0) -- (5.25,5.25);
\fill[black] (2.4,3.0) circle (1.6pt) (4.4,4.4) circle (1.6pt);
\draw[guide] (2.4,0) node[below=4pt, text=black] {\(s-1\)} -- (2.4,3.0) -- (0,3.0) node[left, text=black] {\(s-1+\Delta\)};
\draw[guide] (4.4,0) node[below=4pt, text=black] {\(s+J-1\)} -- (4.4,4.4) -- (0,4.4) node[left, text=black] {\(s+J+\Delta\)};
\node[anchor=north west, text=lbrecall!85!black] at (.75,1.25) {offset \(\Delta\equiv0\)};
\node[anchor=north west, text=lbrecall!85!black, align=left] at (4.9,4.6) {offset\\ \(\Delta+1\equiv1\)};
\node[anchor=north west, text=lbaccent, align=left] at (3.35,3.45) {change: \(J\) rows,\\ zero excess};
\node[font=\small\bfseries] at (-.6,5.4) {(a)};
\end{scope}
\begin{scope}[xshift=9.2cm, yshift=.4cm]
\draw[axis] (0,3.6) -- (6.9,3.6) node[above left] {row \(j\) of the change};
\draw[axis] (0,.2) -- (0,4.3) node[above right] {\(\wbar_j-jK\)};
\fill[lbstd!10] (2.0,.2) rectangle (4.2,3.6);
\node[text=lbstd!80!black] at (3.1,3.85) {\(D^2\) test rows};
\draw[black!70] (2.0,3.6) -- (2.0,3.68) node[above] {\(j_0\)};
\draw[black!70] (4.2,3.6) -- (4.2,3.68) node[above, xshift=4pt] {\(j_0{+}D^2\)};
\draw[black!70] (6.2,3.6) -- (6.2,3.68) node[above] {\(J\)};
\draw[black!70] (0,3.6) -- (-.08,3.6) node[left] {\(0\)};
\draw[black!70] (0,1.4) -- (-.08,1.4) node[left] {\(-(d-1)D^2\)};
\draw[lbrecall!85!black, line width=1pt] (0,3.6) -- (2.0,3.6) -- (4.2,1.4) -- (6.2,1.4);
\draw[lbaccent, line width=1.3pt, dash pattern=on 4pt off 2pt]
  (2.9,2.7) -- (3.0,2.32) -- (4.2,1.12) -- (6.2,1.12);
\fill[lbaccent] (2.95,2.51) circle (1.5pt);
\node[anchor=north east, text=lbaccent, align=right] at (2.85,2.5) {first orthogonal\\ test saves 1};
\draw[black!55, line width=.5pt] (5.9,1.12) -- (6.5,1.12);
\node[anchor=west, text=black!70, align=left] at (6.5,1.12) {fits};
\node[anchor=west, text=black!70, align=left] at (6.5,1.75) {one too\\ far};
\node[font=\small\bfseries] at (-.9,5.0) {(b)};
\end{scope}
\end{tikzpicture}}
\caption{(a)~The shape of every cheap alignment, schematically. Before the active block the guards force an
offset \(\Delta\equiv0\pmod 3\), after it \(\Delta+1\equiv1\pmod3\). The offset changes once, across exactly \(J\)
active rows, and there the pattern is a subsequence of the text (Proposition~\ref{lb:prop:offset}).
(b)~Bookkeeping of a greedy embedding across the change, not to scale. Each row adds \(K\) to the
displacement, except that a test row adds only \(g=K-(d-1)\). The no-instance displacement (blue) reaches the
last filler block one token too far. An orthogonal test saves one more token (orange), and then the last
filler block fits exactly (Proposition~\ref{lb:prop:test}).}
\label{lb:fig:change}
\end{figure}

\subsubsection{The Row Test}

The \emph{displacement} is the number of text tokens consumed beyond one per pattern slot, measured from the
start of the text row aligned with the current pattern row. Ordinary tokens leave it unchanged, while heavy and
rich tokens raise it by one, except at designated pairs, so every row raises the displacement by
\(K=F+N+2d+3\), where \(N\) is the number of rich tokens other than fillers.

The template contains, for every coordinate \(z\), two \emph{layers}, each with \emph{sources}
\(\sigma_{\ell,u}\) indexed by \(u\in\fragmentco{0}{D}\) and \emph{targets} \(\theta_{\ell,v,h}\) indexed by
\(v\in\fragmentco{0}{D}\) and a small shift \(h\), placed so that
\[
  \theta_{\ell,v,h}-\sigma_{\ell,u}=\rho_{uD+v}+O(dD),\qquad\text{where }\rho_t\coloneqq j_0K+t(K-d+1).
\]
In row \(j_0+t\) of the change, for \(t\in\fragmentco{0}{D^2}\), the nominal displacement is exactly
\(\rho_t\). At this displacement, the source \(\sigma_{\ell,u}\) with \(u=\lfloor t/D\rfloor\) \emph{faces} a
target \(\theta_{\ell,v,h}\) with \(v=t\bmod D\): this target is the next unused text token when the greedy
embedding reaches the source, and no other source faces a target of its layer. A source that fits into the target
it faces is a \emph{hit} and saves one token. The payloads make every source fit into every target of its layer,
except that in the \emph{main layer} of coordinate \(z\), the source \(\sigma_{2z,u}\) does not fit into
\(\theta_{2z,v,2}\) if \(c_u[z]=e_v[z]=1\).

The pattern row carries \(a_i\) and the text row carries \(b_\nu\). For each coordinate \(z\), the pattern row
places one heavy slot before or after the sources of the main layer according to \(a[z]\), and the text row omits
one slot before or after its targets according to \(b[z]\). Each choice shifts the target that a source faces by
one, so the main source of coordinate \(z\) faces the target with \(h=a[z]+b[z]+\delta_z\), where \(\delta_z\)
records the misses so far. It misses exactly if \(h=2\) and \(c_u[z]=e_v[z]=1\), and then \(\delta\) grows by
one. A \emph{reset layer} after each main layer hits exactly when \(\delta\) has reached \(2\), and returns it to
\(1\). Starting from \(\delta_0=0\), the row scores \(d\) hits if \((a_i,b_\nu,c_u,e_v)\) is orthogonal and \(d-1\)
hits otherwise (\cref{lb:lem:automaton}). The text row length \(Q\) is chosen so that, without any extra hit, the
greedy embedding reaches the last filler block of the change one token too late, whereas a single extra hit makes
it fit exactly (\cref{lb:fig:change}(b)). The \(D^2\) test rows read the pairs \((c_u,e_v)\) in order, which yields
\cref{lb:prop:test}. The text rows carry the vectors \(b_\nu\) cyclically with period \(R\), so the starting
offset of the change chooses the pairing of pattern rows with text rows.

\subsubsection{Excluding Longer Changes}

In a change of \(r>J\) rows, the alignment has a few edits to spend, and it might use them to stay close to the
test displacements \(\rho_t\) and collect hits in many rows. Since a test row raises the displacement by only
\(K-(d-1)\), the displacement alone does not certify progress. We therefore measure progress with a potential
\(\Phi\) of the displacement that is constant around each \(\rho_t\) and rises by \(K\) between consecutive values
\(\rho_t\) and \(\rho_{t+1}\) (\cref{lb:fig:potential}). Every row of the change raises \(\Phi\) by about \(K\),
whereas \(\Phi\) can rise by only about \(JK-F\) over the change, which leaves no room for a row beyond \(J\)
(\cref{lb:lem:length}).

\subsubsection{Where the Exponent Comes From}\label{lb:sec:exponent}

The rows have length \(\tau=\Theta(QL)\), where \(Q\approx JK\). A change must contain one test row for each of
the \(D^2\) pairs \((u,v)\), so \(J\gtrsim D^2\), and every row must advance by \(K\gtrsim F\gtrsim dD\) tokens,
because the fillers must outweigh the \(N=\Theta(dD)\) other rich tokens, whose single-token embeddings the
potential argument can only bound row by row. Hence \(\tau=\softO(D^3)\) up to factors polynomial in \(d\). If
the rows had length \(D^c\), then \(D\approx R^{1/c}\) would give \((R/D)^2\) instances with \(k\approx R\) and
\(m\approx R^2\), and the exponent \(2+2/c\) in \(k\). For \(c=3\), this is \(8/3\).

\subsection{The Reduction and Its Consequences}\label{lb:sec:reduction}

All lower bounds follow from a single reduction with two long and two short lists.

\begin{restatable}{lemma}{rslblemreduction}\label{lb:lem:reduction}
Let \(R\) and \(D\) be powers of two with \(2\le D\) and \(D^3\le R\), and let \(2\le d\le R\). Given vectors
\(a_i,b_\nu\in\{0,1\}^d\) for \(i,\nu\in\fragmentco{0}{R}\) and \(c_u,e_v\in\{0,1\}^d\) for
\(u,v\in\fragmentco{0}{D}\), one can compute a positive integer \(\tau=\softO(D^3d^{O(1)})\). Given furthermore
integers \(Z,p\ge0\), one can compute an integer \(k\), which does not depend on \(p\), and binary strings \(P\)
and \(T\) with \(|T|=2|P|\), such that the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{lb:red:correct} \(T\) contains an occurrence of \(P\) with threshold \(k\) if and only if there exist
\(i,\nu\in\fragmentco{0}{R}\) and \(u,v\in\fragmentco{0}{D}\) such that \(a_i,b_\nu,c_u,e_v\) are orthogonal.
\item\label{lb:red:k} \(\max(R,Z,200\tau)\le k\le\softO\bigl((R+\tau+Z)d^{O(1)}\bigr)\).
\item\label{lb:red:m} \(p\tau\le|P|<(2k+1)\tau+p\tau\).
\item\label{lb:red:time} The construction takes \(\softO(|P|+Rd)\) time.
\end{enumerate}
\end{restatable}

\Cref{lb:sec:tokens,lb:sec:construction,lb:sec:correctness,lb:sec:test,lb:sec:offset} prove
\cref{lb:lem:reduction}. The integer \(\tau\) is the length of a text row, the parameter \(Z\) adds rows to the
pattern so that \(k\) can be made large compared with \(\tau\), and the parameter \(p\) adds padding rows so that
\(|P|\) can be made large compared with \(k\). We first derive the lower bounds from \cref{lb:lem:reduction}.

\rsthmlower*

\begin{proof}[Proof of \cref{thm:lower}]
Fix \(\kappa\) and \(\eps\), and suppose that an algorithm decides the problem in time \(O(m^{b(\kappa)-\eps})\) on binary
instances with \(n=2m\) and \(k=\Theta(m^\kappa)\), with error probability at most \(1/3\). Let
\[
  \alpha\coloneqq\min\Bigl(\frac13,\frac{1-\kappa}{3\kappa}\Bigr),\quad\text{so that}\quad 0<\alpha\le\frac13,\quad
  1+3\alpha\le\frac1\kappa,\quad\text{and}\quad b(\kappa)=\kappa(2+2\alpha).
\]
Consider a \(4\)-OV instance with \(R\) vectors per list in dimension \(d\). Duplicate vectors so that \(R\) is a
power of two, and append a zero coordinate if \(d=1\). If \(R\) is below a suitable constant or \(d>R\), then
testing all quadruples takes \(O(R^4d)\le O(R^3d^2)\) time. Otherwise, set \(D\coloneqq2^{\lfloor\alpha\lg
R\rfloor}\), so that \(D\ge2\), \(D^3\le R\) and \(D=\Theta(R^\alpha)\). Split the third and the fourth list into
\(R/D\) batches of \(D\) vectors each. For each of the \((R/D)^2\) pairs of batches, apply \cref{lb:lem:reduction}
to the two long lists and the pair of batches, with
\[
  Z\coloneqq\bigl\lceil\tau^{1/(3\alpha)}\bigr\rceil\qquad\text{and}\qquad p\coloneqq\Bigl\lceil\frac{k^{1/\kappa}}{2\tau}\Bigr\rceil.
\]
Since \(\kappa\) is rational, these roundings can be computed with integer arithmetic.

\emph{Sizes.} By \cref{lb:lem:reduction}, \(\tau=\softO(R^{3\alpha}d^{O(1)})\), hence \(Z=\softO(Rd^{O(1)})\) and
\(R\le k=\softO(Rd^{O(1)})\), where the exponents of \(d\) depend on \(\kappa\). Moreover, \(\tau\le Z^{3\alpha}\le
k^{3\alpha}\). By \cref{lb:lem:reduction}\ref{lb:red:m}, the pattern length \(m=|P|\) satisfies \(m\ge p\tau\ge
k^{1/\kappa}/2\) and \(m<(2k+1)\tau+p\tau<(2k+2)\tau+k^{1/\kappa}/2=O(k^{1+3\alpha})+k^{1/\kappa}/2=O(k^{1/\kappa})\). Therefore,
\(n=2m\), \(k=\Theta(m^\kappa)\), and \(m=\softO(R^{1/\kappa}d^{O(1)})\).

\emph{Correctness.} By \cref{lb:lem:reduction}\ref{lb:red:correct}, some produced instance contains an occurrence
if and only if the \(4\)-OV instance contains an orthogonal quadruple.

\emph{Time.} Run the assumed algorithm \(O(\lg R)\) times on each instance and take the majority answer, so that
each instance is answered incorrectly with probability at most \(1/(10R^2)\). By the union bound over the at most
\(R^2\) instances, the total error probability is at most \(1/10\). By \cref{lb:lem:reduction}\ref{lb:red:time},
the construction takes total time \(\softO(R^{2-2\alpha}\cdot R^{1/\kappa}d^{O(1)})\), and the calls take total time
\[
  \softO\bigl(R^{2-2\alpha}\cdot m^{b(\kappa)-\eps}\bigr)=\softO\bigl(R^{2-2\alpha+(b(\kappa)-\eps)/\kappa}d^{O(1)}\bigr)
  =\softO\bigl(R^{4-\eps/\kappa}d^{O(1)}\bigr).
\]
The exponent \(2-2\alpha+1/\kappa\) equals \(4/3+1/\kappa<4\) for \(\kappa\le1/2\), because \(\kappa>3/8\), and
\(2+(1+2\kappa)/(3\kappa)<4\) for \(\kappa\ge1/2\), because \(\kappa>1/4\). Hence the total running time is
\(\softO(R^{4-\eta}d^{c})=O(R^{4-\eta/2}d^c)\) for constants \(\eta>0\) and \(c\) that depend only on \(\kappa\) and
\(\eps\), which contradicts the \(4\)-OV Hypothesis.
\end{proof}

\rsremvariants*

\begin{proof}[Proof of \cref{rem:variants}]
The reduction is deterministic. Hence, if the assumed algorithm is deterministic, the proofs above need no
repetitions and yield a deterministic algorithm for \(4\)-OV. An algorithm that reports all starting positions of
occurrences decides whether one exists. For the trade-off, the proof of \cref{thm:lower} with \(\kappa=1/2\) produces \(O(R^{4/3})\)
instances, each built in time \(\softO(R^2)\cdot d^{O(1)}\) and decided by \(O(\lg R)\) calls (one call if the
algorithm is deterministic) of time \(O(k^\gamma)=\softO(R^\gamma)\cdot d^{O(1)}\), and the base cases take
\(O(R^3d^2)\) time.
\end{proof}

\section{Binary Tokens}\label{lb:sec:tokens}

An alignment may edit letters anywhere, so we need a robust way to say which text token a pattern token is
matched into. Over a binary alphabet, a long run of \(\lb\) at the start of every token serves as a delimiter,
provided that no token contains another run of comparable length.

\begin{definition}\label{lb:def:tokens}
Fix an integer \(L\ge2\) and let \(U\coloneqq\la^{L+1}(\la\lb)^L\). A \emph{token} is a string
\(\lb^{2L+1}\,U\,V\,\la\), where \(\lb^{2L+1}\) is the \emph{delimiter}, \(UV\la\) is the \emph{body}, and the
\emph{payload} \(V\) is of one of the following three kinds.
\begin{enumerate}[label=(T\arabic*)]
\item An \emph{ordinary} token has the empty payload. Its length is \(W\coloneqq5L+3\).
\item A \emph{heavy} token has the payload \(\la^{L+1}\), so its length is \(W+G\) with \(G\coloneqq L+1\).
\item A \emph{rich} token has a payload of length at most \(L\) that starts with \(\lb\) and contains no run of
more than two letters \(\lb\).
\end{enumerate}
\end{definition}

The text will consist of ordinary and rich tokens only, whereas the pattern also contains heavy tokens. A body
contains at most \(2L\) letters \(\lb\), namely \(L\) in \(U\) and at most \(L\) in a rich payload. Every body
starts and ends with \(\la\).

\begin{lemma}\label{lb:lem:onetwo}
Let \(X\) be a token, and let \(Y\) and \(Y'\) be ordinary or rich tokens. Denote the payloads of \(X\) and \(Y\)
by \(V_X\) and \(V_Y\).
\begin{enumerate}[label=(\alph*)]
\item\label{lb:ot:two} \(X\subseq YY'\).
\item\label{lb:ot:one} \(X\subseq Y\) if and only if \(V_X\subseq V_Y\). In particular, an ordinary token is a
subsequence of every token, a heavy token is not a subsequence of any ordinary or rich token, and a rich token is
not a subsequence of an ordinary token.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{lb:ot:two} Embed the delimiter and \(U\) of \(X\) into the delimiter and \(U\) of \(Y\). The payload \(V_X\) is
either \(\la^{L+1}\) or a string of length at most \(L\), so it is a subsequence of the copy of
\(U=\la^{L+1}(\la\lb)^L\) in \(Y'\). Embed it there, and embed the final \(\la\) of \(X\) into the final \(\la\)
of \(Y'\).

\ref{lb:ot:one} Write \(C\coloneqq\lb^{2L+1}U\), so that \(X=CV_X\la\) and \(Y=CV_Y\la\). If \(V_X\subseq V_Y\),
then \(X\subseq Y\). Conversely, if \(X\subseq Y\), then the leftmost embedding of the prefix \(C\) of \(X\)
into \(Y\) uses exactly the prefix \(C\) of \(Y\), so \(V_X\la\subseq V_Y\la\). The letters of \(V_X\) are
embedded before the image of the final \(\la\), hence into \(V_Y\). For the particular cases, note that the
empty payload is a subsequence of every payload, that \(\la^{L+1}\) is longer than the payload of every ordinary
or rich token, and that a rich payload is not empty.
\end{proof}

The delimiters let us count tokens through any alignment.

\begin{lemma}\label{lb:lem:counting}
Let \(X\) and \(Y\) be concatenations of tokens, and consider an alignment of \(X\) with \(Y\). Let
\(u_1,\dots,u_r\) be fully matched tokens of \(X\), listed from left to right but not necessarily consecutive.
For \(j\in\fragmentcc{1}{r}\), let \(\iota_j\) be the one-based index of the token of \(Y\) that
contains the letter matched with the last letter of \(u_j\), and set \(\iota_0\coloneqq0\). Then
\(\iota_j\ge\iota_{j-1}+1\) for every \(j\in\fragmentcc{1}{r}\). Moreover, if
\(\iota_j=\iota_{j-1}+1\), then the alignment matches the body of \(u_j\) into the body of token
\(\iota_j\) of \(Y\), and in particular \(u_j\) is a subsequence of that token. The same holds with
the roles of \(X\) and \(Y\) exchanged.
\end{lemma}
\begin{proof}
For \(j\ge2\), the last letter of \(u_{j-1}\) is matched with a letter \(\la\), which lies in the body
of token \(\iota_{j-1}\) of \(Y\). After this letter, that token contains at most \(2L\) letters \(\lb\).
The delimiter of \(u_j\) consists of \(2L+1\) letters \(\lb\), all matched after this letter, so at least
one of them is matched in a later token, and \(\iota_j\ge\iota_{j-1}+1\). For \(j=1\), the claim
is trivial.

Suppose now that \(\iota_j=\iota_{j-1}+1\). If \(j\ge2\), the previous paragraph shows that the
last letter of the delimiter of \(u_j\) is matched in token \(\iota_j\); if \(j=1\), this holds
because no letter of \(u_1\) is matched after token \(\iota_1\). Hence every later letter of \(u_j\) is also
matched in token \(\iota_j\). The body of \(u_j\) starts with \(\la\), and the delimiter of token
\(\iota_j\) contains no \(\la\), so the body of \(u_j\) is matched into the body of token
\(\iota_j\). Since all delimiters are equal, \(u_j\) is a subsequence of token \(\iota_j\). The
argument is symmetric in \(X\) and \(Y\).
\end{proof}

For subsequence embeddings, \cref{lb:lem:counting} shows that one may decide token by token whether to spend one
or two text tokens.

\begin{corollary}\label{lb:cor:greedy}
Let \(X=X_1\cdots X_r\) be a concatenation of tokens and \(Y=Y_1Y_2\cdots\) a finite or infinite concatenation
of ordinary and rich tokens. Set \(\gamma_0\coloneqq0\) and, for \(j\in\fragmentcc{1}{r}\),
\(\gamma_j\coloneqq\gamma_{j-1}+1\) if \(X_j\subseq Y_{\gamma_{j-1}+1}\) and
\(\gamma_j\coloneqq\gamma_{j-1}+2\) otherwise. Then, for every \(\iota\ge0\), we have
\(X\subseq Y_1\cdots Y_\iota\) if and only if \(\gamma_r\le\iota\).
\end{corollary}
\begin{proof}
If \(\gamma_r\le\iota\), then \cref{lb:lem:onetwo} embeds each \(X_j\) into
\(Y_{\gamma_{j-1}+1}\cdots Y_{\gamma_j}\). Conversely, consider an embedding of \(X\) into
\(Y_1\cdots Y_\iota\), viewed as an alignment in which every letter of \(X\) is matched, and let
\(\iota_j\) be as in \cref{lb:lem:counting} for \(u_j\coloneqq X_j\). We show
\(\iota_j\ge\gamma_j\) by induction on \(j\). If \(\iota_{j-1}\ge\gamma_{j-1}+1\), then
\(\iota_j\ge\iota_{j-1}+1\ge\gamma_{j-1}+2\ge\gamma_j\). If
\(\iota_{j-1}=\gamma_{j-1}\) and \(\iota_j=\iota_{j-1}+1\), then
\(X_j\subseq Y_{\gamma_{j-1}+1}\) by \cref{lb:lem:counting}, so
\(\gamma_j=\gamma_{j-1}+1=\iota_j\). Otherwise, \(\iota_j\ge\gamma_{j-1}+2\ge
\gamma_j\). Hence \(\gamma_r\le\iota_r\le\iota\).
\end{proof}

Finally, exact matches of two consecutive tokens force an exact match of whole tokens. A set of strings is
\emph{prefix-free} if none of its elements is a proper prefix of another.

\begin{lemma}\label{lb:lem:exactpair}
Let \(X\) be a concatenation of tokens and \(Y\) a concatenation of ordinary and rich tokens whose bodies form a
prefix-free set. Consider an alignment of \(X\) with a fragment of \(Y\) and two consecutive tokens
\(X_{j-1}X_j\) of \(X\) such that the body of \(X_j\) is the body of some token of \(Y\). If the
alignment matches all letters of \(X_{j-1}X_j\) and makes no insertion between two of them, then it
aligns the end of \(X_j\) with the end of a token of \(Y\) whose body equals the body of \(X_j\).
\end{lemma}
\begin{proof}
In \(X_{j-1}X_j\), the delimiter of \(X_j\) is a run \(\lb^{2L+1}\) with a letter \(\la\) on
either side, and the alignment maps \(\la\lb^{2L+1}\la\) onto a fragment of \(Y\) letter by letter. Inside a
body of \(Y\), every run of \(\lb\) has length at most \(3<2L+1\): the runs in \(U\) have length \(1\), the last
of them may continue into a rich payload, and the runs of a rich payload have length at most \(2\). Since bodies
start and end with \(\la\), the image of \(\lb^{2L+1}\) is the delimiter of some token \(Y_\iota\). Hence the
body of \(X_j\) is matched letter by letter with the fragment of \(Y\) that starts with the body of
\(Y_\iota\). If the body of \(X_j\) were longer than the body of \(Y_\iota\), the latter would be a proper
prefix of the former; if it were shorter, it would be a proper prefix of the body of \(Y_\iota\). Both are bodies
of tokens of \(Y\), so they are equal and end together.
\end{proof}

\section{The Hard Instances}\label{lb:sec:construction}

This section defines the strings of \cref{lb:lem:reduction}. Throughout, \(R\), \(D\), \(d\) and the vectors are as
in \cref{lb:lem:reduction}, and the integers \(Z,p\ge0\) are given. The constants below only separate scales and are
far from optimal.

\subsection{Parameters}

\begin{definition}\label{lb:def:parameters}
We set
\[
\begin{aligned}
 L&\coloneqq10^4\lceil\lg(2D(d+2))\rceil, & W&\coloneqq5L+3, & G&\coloneqq L+1,\\
 F&\coloneqq10^{10}D(d+2)^4, & N&\coloneqq d+2+8dD, & B&\coloneqq10^3D(d+2),\\
 K&\coloneqq F+N+2d+3, & g&\coloneqq K-d+1, & j_0&\coloneqq100(d+1)D^2,\\
 J&\coloneqq2j_0, & Q&\coloneqq JK-D^2(d-1)-F-1, & q&\coloneqq Q+d+1,
\end{aligned}
\]
and \(\rho_t\coloneqq j_0K+tg\) for every integer \(t\).
\end{definition}

A template row will have \(q\) slots and a text row \(Q\) tokens. Every row ends with \(F\) fillers and has
\(N\) other rich slots. A greedy embedding will advance by \(K\) tokens per row, or by \(g\) in a test row, and
it will reach the displacement \(\rho_t\) in test row \(t\). The margin \(B\) bounds all small corrections to these
displacements. Note that \(\rho_0+tK-\rho_t=t(d-1)\).

\begin{lemma}\label{lb:lem:margins}
The parameters satisfy the following inequalities.
\begin{enumerate}[label=(M\arabic*)]
\item\label{lb:m:small} \(K-F=N+2d+3<B/50\) and \(g-F<B/50\).
\item\label{lb:m:BF} \(10^4B<F\) and \(4N\le F-d-1\).
\item\label{lb:m:Q} \(0.99JK<Q<JK\).
\item\label{lb:m:rho} \(0.4Q<\rho_0<\rho_{D^2}<0.6Q\).
\item\label{lb:m:slope} \(K\le2(g-2B)\).
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{lb:m:small} We have \(N+2d+3=8dD+3d+5\le8dD+3dD+5D<20D(d+2)=B/50\), and \(g\le K\).
\ref{lb:m:BF} We have \(10^4B=10^7D(d+2)<F\), and \(N\) is much smaller than \(B\).
\ref{lb:m:Q} We have \(JK-Q=D^2(d-1)+F+1\), where \(D^2(d-1)<J/200\), \(F<K\) and \(J\ge2400\), so
\(JK-Q<JK/100\).
\ref{lb:m:rho} We have \(\rho_0=j_0K=JK/2>Q/2\) and \(\rho_{D^2}\le j_0K+D^2K=JK\bigl(\frac12+\frac{1}{200(d+1)}\bigr)
<0.51JK<0.6Q\) by~\ref{lb:m:Q}.
\ref{lb:m:slope} We have \(2(g-2B)-K=K-2d+2-4B>0\) because \(K>F>10^4B\).
\end{proof}

\subsection{The Template}

\begin{definition}\label{lb:def:template}
The \emph{template} has slots \(\fragmentco{0}{q}\). The following slots are \emph{rich}, and all others are
\emph{ordinary}.
\begin{enumerate}[label=(S\arabic*)]
\item \emph{Pins}: slot \(2\) and slots \(4,\dots,4+d\). Slots \(1\) and \(3\) are the \emph{guard slots}.
\item \emph{Layers}: for each coordinate \(z\in\fragmentco{0}{d}\), there is a \emph{main layer} \(\ell=2z\) and a
\emph{reset layer} \(\ell=2z+1\). With \(M_\ell\coloneqq10(\ell+1)D^2K\) and
\(H_\ell\coloneqq d+3+(\ell+1)D+\lceil\ell/2\rceil\), layer \(\ell\) has \emph{source} slots and \emph{target}
slots
\[
  \sigma_{\ell,u}\coloneqq M_\ell-uDg+u\qquad\text{and}\qquad
  \theta_{\ell,v,h}\coloneqq M_\ell+j_0K+vg+H_\ell+h\qquad(u,v\in\fragmentco{0}{D}),
\]
where \(h\in\fragmentcc{-1}{3}\) in a main layer and \(h=2\) in a reset layer.
\item \emph{Fillers}: slot \(q-F+f\) is \emph{filler} \(f\), for \(f\in\fragmentco{0}{F}\). The ordinary slot
\(q-F-1\) is reserved.
\end{enumerate}
A \emph{cross} is a pair \((\sigma_{\ell,u},\theta_{\ell,v,h})\) of a source and a target of the same layer,
except for the pairs with \(\ell=2z\), \(h=2\) and \(c_u[z]=e_v[z]=1\).
\end{definition}

There are \(d+2\) pins, \(2dD\) sources and \(6dD\) targets, so \(N\) rich slots precede the fillers. The key
identity of the template is
\begin{equation}\label{lb:eq:cross}
  \theta_{\ell,v,h}-\sigma_{\ell,u}=\rho_{uD+v}+H_\ell+h-u.
\end{equation}
Thus, the distance from source \(u\) to target \(v\) is the test displacement \(\rho_t\) for the unique
\(t=uD+v\), up to a small shift. The shift is calibrated in \cref{lb:sec:test} so that the target that a greedy
embedding faces depends only on four bits.

\begin{lemma}\label{lb:lem:payloads}
One can assign to every rich slot \(y\) a payload \(V_y\) of length at most \(L\) that starts with \(\lb\) and
contains no run of more than two letters \(\lb\), so that the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{lb:pay:rel} For distinct rich slots \(y\ne y'\), we have \(V_y\subseq V_{y'}\) if and only if
\((y,y')\) is a cross.
\item\label{lb:pay:pf} The bodies \(UV_y\la\) of all rich slots \(y\), together with the ordinary body \(U\la\),
form a prefix-free set.
\end{enumerate}
The payloads depend only on the template and on the vectors \(c_u\) and \(e_v\).
\end{lemma}
\begin{proof}
Every payload has the form \(\lb^{r_1}\la\lb^{r_2}\la\cdots\la\lb^{r_t}\) with \(r_1,\dots,r_t\in\{1,2\}\), with
the same number \(t\) of runs for all rich slots. For two such strings \(V\) and \(V'\), we have \(V\subseq V'\) if
and only if \(r_i\le r'_i\) for all \(i\), because the \(t-1\) letters \(\la\) of \(V\) must be embedded onto the
\(t-1\) letters \(\la\) of \(V'\). The \emph{antichain code} of an integer with \(\beta\) bits replaces each
bit by the two runs \((1,2)\) if it is \(1\) and \((2,1)\) if it is \(0\). Codes of distinct integers are
incomparable. The runs of \(V_y\) are the concatenation of the following four fields.
\begin{enumerate}
\item The antichain code of the \emph{group} of \(y\): each pin and each filler forms a group of its own, and so
does each layer. There are \(F+3d+2\) groups.
\item On a source \(\sigma_{\ell,u}\), the antichain code of \(u\); on a target, only runs of length \(2\); on all
other rich slots, only runs of length \(1\).
\item On a target \(\theta_{\ell,v,h}\), the antichain code of \(5v+h+1\in\fragmentco{0}{5D}\); on all other rich
slots, only runs of length \(1\).
\item A single run, of length \(1+c_u[z]\) on a main source \(\sigma_{2z,u}\), of length \(1\) on a target
\(\theta_{2z,v,2}\) with \(e_v[z]=1\), of length \(2\) on every other target, and of length \(1\) on reset sources,
pins and fillers.
\end{enumerate}
\ref{lb:pay:rel} Distinct groups have incomparable first fields, so \(V_y\subseq V_{y'}\) requires \(y\) and \(y'\)
to be in the same layer. Two distinct sources, or two distinct targets, have incomparable second or third fields.
A target is not below a source in the second field, because \(D\ge2\) makes the code of \(u\) contain a run of
length \(1\). For a source and a target of the same layer, the first three fields are comparable in the right
direction, and the fourth field fails exactly when \(c_u[z]=1\) and the target is \(\theta_{2z,v,2}\) with
\(e_v[z]=1\).

\ref{lb:pay:pf} The ordinary body has \(\la\) right after \(U\), whereas every rich payload starts with \(\lb\). All
rich bodies end with \(\la\) and contain equally many letters \(\la\), so none of them is a proper prefix of
another.

\emph{Length.} With \(\lambda_0\coloneqq\lceil\lg(2D(d+2))\rceil\ge3\), there are
\(t\le2\lceil\lg(F+3d+2)\rceil+2\lceil\lg D\rceil+2\lceil\lg(5D)\rceil+1\le79+12\lambda_0\le39\lambda_0\) runs,
so \(|V_y|<3t\le117\lambda_0<L\).
\end{proof}

\subsection{Rows}

\begin{definition}\label{lb:def:rows}
Every row is obtained from the template by omitting some ordinary slots and making some ordinary slots heavy.
Ordinary slots hold ordinary tokens, heavy slots hold heavy tokens, and every rich slot \(y\) holds the rich token
with payload \(V_y\) of \cref{lb:lem:payloads}.
\begin{enumerate}[label=(R\arabic*)]
\item The \emph{active pattern row} carrying \(a\in\{0,1\}^d\) keeps all slots. Slots \(0\) and \(q-F-1\) are
heavy, and so is, for each \(z\in\fragmentco{0}{d}\), slot \(M_{2z}-2D^2K\) if \(a[z]=1\) and slot
\(M_{2z}+2D^2K\) if \(a[z]=0\).
\item The \emph{inactive pattern row} with \emph{guard} \(\gamma\in\{0,1\}\) omits slot \(1+2\gamma\).
\item The \emph{text row} with guard \(\gamma\in\{0,1\}\) carrying \(b\in\{0,1\}^d\) omits slot \(1+2\gamma\)
and, for each \(z\in\fragmentco{0}{d}\), slot \(M_{2z}+j_0K-2D^2K\) if \(b[z]=1\) and slot
\(M_{2z}+j_0K+2D^2K\) if \(b[z]=0\).
\end{enumerate}
\end{definition}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize, line join=round,
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}},
  row/.style={draw=black!50, line width=.5pt, fill=black!3},
  src/.style={draw=lbrecall!85!black, fill=lbrecall!18, line width=.5pt},
  tgt/.style={draw=lbstd!85!black, fill=lbstd!18, line width=.5pt},
  filler/.style={draw=black!60, fill=black!14, line width=.5pt},
  heavy/.style={draw=lbmain!85!black, fill=lbmain!55, line width=.5pt},
  omit/.style={draw=black!70, line width=.7pt},
  brace/.style={decorate, decoration={brace, amplitude=4pt}, black!60, line width=.4pt}]
\foreach \y/\name in {1.6/{active pattern row}, 0/{text row}} {
  \draw[row] (0,\y) rectangle (16,\y+.45);
  \node[anchor=east] at (-.15,\y+.22) {\name};}
\foreach \y in {1.6,0} {\draw[black!40] (.9,\y) -- (.9,\y+.45);}
\node[font=\scriptsize, align=center] at (.45,2.55) {slots \(0\)--\(4{+}d\):\\ guards, pins};
\foreach \y in {1.6,0} {
  \draw[src] (2.0,\y) rectangle (2.8,\y+.45);
  \draw[src] (3.6,\y) rectangle (4.4,\y+.45);
  \node at (5.0,\y+.22) {\(\cdots\)};
  \draw[src] (5.6,\y) rectangle (6.4,\y+.45);
  \draw[tgt] (7.6,\y) rectangle (8.6,\y+.45);
  \draw[tgt] (9.2,\y) rectangle (9.8,\y+.45);
  \node at (10.4,\y+.22) {\(\cdots\)};
  \draw[tgt] (11.0,\y) rectangle (11.6,\y+.45);
  \draw[filler] (12.6,\y) rectangle (16,\y+.45);}
\node[font=\scriptsize] at (14.3,1.82) {fillers \(0,\dots,F-1\)};
\node[font=\scriptsize] at (14.3,.22) {fillers \(0,\dots,F-1\)};
\fill[heavy] (.05,1.6) rectangle (.2,2.05);
\fill[heavy] (12.4,1.6) rectangle (12.55,2.05);
\fill[heavy] (1.75,1.6) rectangle (1.9,2.05);
\draw[heavy, fill=white, densely dashed] (2.9,1.6) rectangle (3.05,2.05);
\foreach \x in {.35, 7.35} {\draw[omit] (\x,0) -- (\x+.15,.45) (\x+.15,0) -- (\x,.45);}
\draw[omit, densely dashed] (8.7,0) -- (8.85,.45) (8.85,0) -- (8.7,.45);
\node[font=\scriptsize, text=lbmain!85!black, align=center] at (1.6,2.98) {heavy if\\ \(a[0]=1\)};
\node[font=\scriptsize, text=lbmain!85!black, align=center] at (3.15,2.98) {else\\ here};
\node[font=\scriptsize, text=lbmain!85!black] at (12.45,2.3) {heavy};
\draw[brace] (2.0,2.1) -- (2.8,2.1) node[midway, above=4pt, font=\scriptsize, text=lbrecall!85!black] {layer \(0\)};
\draw[brace] (3.6,2.1) -- (4.4,2.1) node[midway, above=4pt, font=\scriptsize, text=lbrecall!85!black] {layer \(1\)};
\draw[brace] (5.6,2.1) -- (6.4,2.1) node[midway, above=4pt, font=\scriptsize, text=lbrecall!85!black] {layer \(2d{-}1\)};
\node[font=\scriptsize, text=lbrecall!85!black] at (5.0,3.55) {sources \(\sigma_{\ell,u}\), around \(M_\ell\)};
\draw[brace] (8.6,-.05) -- (7.6,-.05) node[midway, below=4pt, font=\scriptsize, text=lbstd!85!black] {layer \(0\)};
\draw[brace] (11.6,-.05) -- (11.0,-.05) node[midway, below=4pt, font=\scriptsize, text=lbstd!85!black] {layer \(2d{-}1\)};
\node[font=\scriptsize, text=lbstd!85!black] at (9.6,-.95) {targets \(\theta_{\ell,v,h}\), around \(M_\ell+j_0K\)};
\node[font=\scriptsize, align=center] at (.43,-.62) {guard\\ omitted};
\node[font=\scriptsize, align=center] at (7.6,-1.45) {omitted if \(b[0]=1\), else after layer \(0\) (dashed)};
\draw[-{Stealth[length=2mm]}, lbaccent, line width=1pt] (2.4,1.6) .. controls (3.4,.9) and (7.0,1.1) .. (8.1,.45);
\node[text=lbaccent, fill=white, inner sep=1pt] at (5.4,1.05)
  {cross: \(\theta_{0,v,h}-\sigma_{0,u}=\rho_{uD+v}+H_0+h-u\)};
\end{tikzpicture}}
\caption{Anatomy of a row, not to scale. Both strings use the same rich slots: pins, sources (blue), targets
(green) and fillers (grey). An active pattern row makes slots \(0\), \(q-F-1\) and one slot per coordinate
heavy (purple); the slot for coordinate \(z\) lies before layer \(2z\) if \(a[z]=1\) and after it otherwise. A
text row omits its guard slot and one slot per coordinate (crosses), before the targets of layer \(2z\) if
\(b[z]=1\) and after them otherwise. The only single-token embeddings between different rich slots are crosses
from a source to a target of the same layer (orange).}
\label{lb:fig:template}
\end{figure}

\begin{lemma}\label{lb:lem:layout}
The rows satisfy the following properties.
\begin{enumerate}[label=(\alph*)]
\item\label{lb:lay:distinct} The slots named in \cref{lb:def:template,lb:def:rows} are pairwise distinct, every heavy or
omitted slot is ordinary, and all named slots except the fillers lie in \(\fragmentco{0}{q-F}\).
\item\label{lb:lay:order} Along a row, slot \(0\), the guard slots and the pins come first, all sources come before
all targets, and all targets come before slot \(q-F-1\). The sources of a layer appear in decreasing order of
\(u\). For each \(z\), the heavy slot of coordinate \(z\) lies after the sources of layer \(2z-1\), and it lies
before the sources of layer \(2z\) if \(a[z]=1\) and between the sources of layers \(2z\) and \(2z+1\) if
\(a[z]=0\). The same holds for the omitted text slot of coordinate \(z\) and the targets, with \(b[z]\) in place
of \(a[z]\). In particular:
\begin{itemize}
\item before \(\sigma_{\ell,u}\), an active pattern row has \(d+1+(\ell+1)D-u\) rich slots, and it has
\(1+z+a[z]\) heavy slots if \(\ell=2z\) and \(2+z\) heavy slots if \(\ell=2z+1\);
\item before \(\theta_{\ell,v,h}\), a text row omits \(1+z+b[z]\) slots if \(\ell=2z\) and \(2+z\) slots if
\(\ell=2z+1\);
\item before a pin in slots \(4,\dots,4+d\), an inactive pattern row and a text row omit exactly their guard
slot;
\item before a rich slot that is not a filler, an active pattern row has at most \(N-1\) rich slots and at most
\(d+1\) heavy slots, and a text row omits at most \(d+1\) slots.
\end{itemize}
\item\label{lb:lay:len} All text rows have \(Q\) tokens and the same length \(\tau\), where \(QW\le\tau\le Q(W+L)\).
An active pattern row has \(q\) tokens and length \(\tau+\beta_*\), and an inactive pattern row has \(q-1\) tokens
and length \(\tau+\beta_0\), where
\[
  \beta_*\coloneqq(d+1)W+(d+2)G\qquad\text{and}\qquad\beta_0\coloneqq dW.
\]
Moreover, \(\beta_0<\beta_*<F/10^4\) and \(2J\beta_*<\tau/100\).
\item\label{lb:lay:base} An active pattern row and any text row, as well as an inactive pattern row and a text row
with the same guard, are at edit distance equal to their difference in length, called the \emph{baseline}
\(\beta_*\) or \(\beta_0\), respectively. An optimal alignment deletes the pattern tokens in the slots that the
text row omits, deletes the payload of every heavy token, and matches every other token with the token in the
same slot.
\item\label{lb:lay:cross} For every source \(\sigma_{\ell,u}\), every target \(\theta_{\ell,v,h}\) and every
\(o\in\fragmentcc{0}{d+1}\), we have \(0<H_\ell+h-u-o<B/10\).
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{lb:lay:distinct}, \ref{lb:lay:order} Slot \(0\), the guard slots and the pins lie below \(5+d<8D^2K\). The sources
of layer \(\ell\) lie in \(\fragmentcc{M_\ell-D^2K}{M_\ell}\), since \(uDg-u\le D^2K\), and they decrease with
\(u\). The targets of layer \(\ell\) lie in \(\fragmentcc{M_\ell+j_0K}{M_\ell+j_0K+D^2K}\), since
\(vg+H_\ell+h\le Dg\). Consecutive values \(M_\ell\) are \(10D^2K\) apart, so the heavy choices
\(M_{2z}\pm2D^2K\) lie strictly between the sources of layer \(2z-1\) and those of layer \(2z+1\), on the stated
sides of layer \(2z\); the same holds for the omitted text slots and the targets. All sources and heavy choices
lie below \(M_{2d-1}+2D^2K=(20d+2)D^2K\), and all targets and omitted vector slots lie in
\(\fragmentcc{(100d+108)D^2K}{(120d+102)D^2K}\) because \(j_0K=100(d+1)D^2K\). By~\ref{lb:m:Q}, the reserved slot
\(q-F-1=Q+d-F>0.99\cdot200(d+1)D^2K-K\) exceeds all of them. The counts follow: before \(\sigma_{\ell,u}\) lie
the \(d+2\) pins, the \(\ell D\) sources of earlier layers and the \(D-1-u\) sources of layer \(\ell\) with a
larger index; the heavy slots before it are slot \(0\) and those of coordinates \(0,\dots,z-1\), plus that of
coordinate \(z\) if \(a[z]=1\) or \(\ell\) is odd. The omitted text slots are counted in the same way, starting
with the guard slot.

\ref{lb:lay:len} The rich slots are the same in all rows, and the omitted or heavy slots are ordinary. A text row
keeps \(q-d-1=Q\) slots, each holding a token of length between \(W\) and \(W+L\). Compared with a text row, the
active pattern row has \(d+1\) more ordinary slots and \(d+2\) heavy ones, each \(G\) letters longer than an
ordinary token, and the inactive one has \(d\) more ordinary slots. Next,
\(\beta_*\le10(d+2)L\le2\cdot10^5D(d+2)^2<F/10^4\), using \(\lceil\lg y\rceil\le y\) for
\(y=2D(d+2)\). Finally, \(\tau\ge QW>0.99JKW\ge0.99JFW\) by~\ref{lb:m:Q}, so
\(2J\beta_*<2JF/10^4<\tau/100\).

\ref{lb:lay:base} The described alignment costs exactly the length difference: when the guards agree, the text row
omits a subset of the slots of the pattern row. Every alignment costs at least the length difference.

\ref{lb:lay:cross} We have \(H_\ell+h-u-o\ge d+3+D-1-(D-1)-(d+1)=2\) and
\(H_\ell+h-u-o\le d+3+2dD+d+3<100D(d+2)=B/10\).
\end{proof}

\subsection{The Strings and the Threshold}

\begin{definition}\label{lb:def:strings}
Let \(\gamma(i)\coloneqq\iv{3\mid i}\) and \(n_c\coloneqq200\tau+2J+5R+4+Z\).
\begin{enumerate}[label=(P\arabic*)]
\item The \emph{core} \(\core\) consists of row \(-1\), which consists of the \(F\) fillers of a template row,
followed by the full rows \(i\in\fragmentco{0}{n_c}\):
\begin{itemize}
\item for \(i\in\fragmentco{0}{100\tau}\), the inactive pattern row with guard \(\gamma(i)\);
\item for \(i\in\fragmentco{100\tau}{100\tau+2J+R}\), the active pattern row carrying \(a(i)\), where
\(a(100\tau+J+i')\coloneqq a_{i'}\) for \(i'\in\fragmentco{0}{R}\) and \(a(i)\coloneqq a_0\) otherwise;
\item for \(i\in\fragmentco{100\tau+2J+R}{n_c}\), the inactive pattern row with guard \(\gamma(i+1)\).
\end{itemize}
\item The \emph{threshold} is \(k\coloneqq\sum_{i=0}^{n_c-1}\beta_i+\tau-2J\beta_*\), where \(\beta_i\) is the
baseline of core row \(i\).
\item The \emph{pattern} \(P\) consists of the core followed by \(p\) \emph{padding} rows
\(i\in\fragmentco{n_c}{n_c+p}\), where padding row \(i\) is the text row with guard \(\gamma(i+1)\) carrying
\(b_0\).
\item The \emph{text stream} \(\Tinf\) consists of the rows \(i'\ge0\), where row \(i'\) is the text row with
guard \(\gamma(i')\) carrying \(b(i')\coloneqq b_{i'\bmod R}\) if \(i'\in\fragmentco{100\tau}{100\tau+2J+5R+4}\)
and \(b(i')\coloneqq b_0\) otherwise. The \emph{text} is \(T\coloneqq\Tinf\fragmentco{0}{2|P|}\).
\end{enumerate}
For a pattern row \(i\ge-1\), a text row \(i'\ge0\) and a filler \(f\in\fragmentco{0}{F}\), we denote by
\(\pos{i}{f}_P\) and \(\pos{i'}{f}_T\) the positions just after filler \(f\) of the respective rows.
\end{definition}

Pattern rows are numbered from \(-1\) and text rows from \(0\). In an alignment, the \emph{offset} of a pair of
rows is the text row index minus the pattern row index. The text rows with variable vectors end before row
\(n_c\).

\section{Correctness and Size of the Reduction}\label{lb:sec:correctness}

This section proves \cref{lb:lem:reduction}. Its correctness rests on two propositions, which split the analysis at
the change of offset. The first one turns an arbitrary occurrence into a subsequence embedding of a prescribed
shape, and the second one decides exactly when such an embedding exists. Recall that \(j_0+D^2\le J\).

\subsection{Two Propositions}

\begin{restatable}{proposition}{rslbpropoffset}\label{lb:prop:offset}
Suppose that \(T\) contains an occurrence of \(P\) with threshold \(k\). Then there exist integers \(s\) and
\(\Delta\) with \(s-1+\Delta\ge0\) and fillers \(f,f'\in\fragmentco{0}{F}\) such that the pattern rows
\(s,\dots,s+J-1\) are active and
\[
  P\fragmentco{\pos{s-1}{f}_P}{\pos{s+J-1}{f'}_P}\ \subseq\
  \Tinf\fragmentco{\pos{s-1+\Delta}{f}_T}{\pos{s+J+\Delta}{f'}_T}.
\]
\end{restatable}

\begin{restatable}{proposition}{rslbproptest}\label{lb:prop:test}
Let \(s\) and \(\Delta\) be integers with \(s-1+\Delta\ge0\) such that the pattern rows \(s,\dots,s+J-1\) are
active, and let \(f,f'\in\fragmentco{0}{F}\). Then
\[
  P\fragmentco{\pos{s-1}{f}_P}{\pos{s+J-1}{f'}_P}\ \subseq\
  \Tinf\fragmentco{\pos{s-1+\Delta}{f}_T}{\pos{s+J+\Delta}{f'}_T}
\]
holds if and only if there exist \(u,v\in\fragmentco{0}{D}\) such that the vectors \(a(s+j)\), \(b(s+j+\Delta)\),
\(c_u\) and \(e_v\) are orthogonal, where \(j\coloneqq j_0+uD+v\).
\end{restatable}

\Cref{lb:sec:offset} proves \cref{lb:prop:offset}, using the threshold, the guards and the fillers, and from the row
tests only the location of single-token embeddings (\cref{lb:lem:layout}\ref{lb:lay:cross}). \Cref{lb:sec:test} proves
\cref{lb:prop:test}, which does not involve the threshold at all. For the converse direction of
\cref{lb:lem:reduction}\ref{lb:red:correct}, we assemble an alignment.

\begin{lemma}\label{lb:lem:completeness}
If \(a_i,b_\nu,c_u,e_v\) are orthogonal for some \(i,\nu\in\fragmentco{0}{R}\) and \(u,v\in\fragmentco{0}{D}\),
then \(T\) contains an occurrence of \(P\) with threshold \(k\).
\end{lemma}
\begin{proof}
\emph{Choosing the change.} Let \(j\coloneqq j_0+uD+v\) and \(s\coloneqq100\tau+J+i-j\). Since
\(0\le j<j_0+D^2\le J\), the rows \(s,\dots,s+J-1\) lie in \(\fragmentco{100\tau}{100\tau+2J+R}\), so they are
active, and \(a(s+j)=a_i\). Since \(R\) is a power of two, \(3\) is invertible modulo \(R\), so some
\(\Delta\in\{3,6,\dots,3R\}\) satisfies \(s+j+\Delta\equiv\nu\pmod R\). The text row
\(s+j+\Delta=100\tau+J+i+\Delta\) lies in \(\fragmentco{100\tau}{100\tau+2J+5R+4}\), so it carries
\(b(s+j+\Delta)=b_\nu\).

\emph{The alignment.} We align the following pieces of \(P\), in order, with consecutive pieces of \(\Tinf\).
\begin{enumerate}
\item Row \(-1\) of \(P\) with the fillers of text row \(\Delta-1\), exactly.
\item Each row \(i'\in\fragmentco{0}{s}\) with text row \(i'+\Delta\), by the baseline alignment of
\cref{lb:lem:layout}\ref{lb:lay:base}. For inactive rows, the guards agree because \(3\mid\Delta\) implies
\(\gamma(i')=\gamma(i'+\Delta)\).
\item The rows \(s,\dots,s+J-1\) with the text rows \(s+\Delta,\dots,s+J+\Delta\), by the embedding of
\cref{lb:prop:test} with \(f=f'=F-1\), which exists because the quadruple of row \(s+j\) is orthogonal. This costs
\((J+1)\tau-J(\tau+\beta_*)=\tau-J\beta_*\) insertions.
\item Each row \(i'\in\fragmentco{s+J}{n_c}\) with text row \(i'+\Delta+1\), again by baseline alignments; for
inactive rows, \(\gamma(i'+1)=\gamma(i'+\Delta+1)\).
\item Each padding row \(i'\in\fragmentco{n_c}{n_c+p}\) with text row \(i'+\Delta+1\). Both are the text row
with guard \(\gamma(i'+1)\) carrying \(b_0\), because \(i'+\Delta+1\ge n_c\) lies beyond the rows with variable
vectors. These rows match exactly.
\end{enumerate}
Since the rows \(s,\dots,s+J-1\) are active, the total cost is
\(\sum_{i'\notin\fragmentco{s}{s+J}}\beta_{i'}+\tau-J\beta_*=k\).

\emph{The alignment stays inside \(T\).} It ends at the end of text row \(n_c+p+\Delta\), that is, at position
\((n_c+p+\Delta+1)\tau\) of \(\Tinf\). Every full row of \(P\) has at least \(\tau\) letters, so
\(|P|\ge(n_c+p)\tau\), and \(\Delta+1\le3R+1<n_c\). Hence the alignment ends before position \(2|P|\), within
\(T=\Tinf\fragmentco{0}{2|P|}\).
\end{proof}

\rslblemreduction*

\begin{proof}[Proof of \cref{lb:lem:reduction}\ref{lb:red:correct}]
Suppose that \(T\) contains an occurrence of \(P\) with threshold \(k\). \Cref{lb:prop:offset} yields \(s\),
\(\Delta\), \(f\) and \(f'\) with an embedding as displayed, and \cref{lb:prop:test} turns it into orthogonal
vectors \(a(s+j),b(s+j+\Delta),c_u,e_v\), the first two of which belong to the long lists by
\cref{lb:def:strings}. The converse is \cref{lb:lem:completeness}.
\end{proof}

\subsection{Sizes and Running Time}

\begin{proof}[Proof of \cref{lb:lem:reduction}\ref{lb:red:k}--\ref{lb:red:time}]
\emph{Row length.} By \cref{lb:lem:layout}\ref{lb:lay:len}, \(\tau\le Q(W+L)=O(QL)\). Since \(F=\Theta(Dd^4)\) and
\(N=O(dD)\), we have \(K=\Theta(Dd^4)\), and \(J=\Theta(D^2d)\). Hence \(Q<JK=O(D^3d^5)\) and
\(\tau=\softO(D^3d^{O(1)})\). The template depends neither on \(Z\) nor on \(p\), so \(\tau\) can be computed first,
by adding up the token lengths of one text row.

\emph{Threshold.} Every core row has baseline at least \(\beta_0=dW\ge1\), and \(\tau-2J\beta_*>0\) by
\cref{lb:lem:layout}\ref{lb:lay:len}. Hence \(k\ge n_c\ge\max(R,Z,200\tau)\). Conversely, \(k\le n_c\beta_*+\tau\),
where \(n_c=O(\tau+R+Z)\) because \(J\le\tau\), and \(\beta_*=O(dL)\). This gives
\(k=\softO((R+\tau+Z)d^{O(1)})\). The threshold depends only on \(\tau\), \(J\), \(R\), \(Z\) and the baselines,
not on \(p\).

\emph{Pattern length.} Row \(-1\) has fewer than \(\tau\) letters, and every full core row has at most
\(\tau+\beta_*\le2\tau\) letters, so the core has fewer than \((2n_c+1)\tau\le(2k+1)\tau\) letters. The padding
rows add exactly \(p\tau\) letters, so \(p\tau\le|P|<(2k+1)\tau+p\tau\).

\emph{Time.} After reading the vectors in \(O(Rd)\) time, each payload can be computed in \(O(L)\) time from its
slot and the bits of \(c_u\) and \(e_v\). Each row of either string is generated by scanning the template and
applying its guard and vector changes, in time linear in its length. The strings have total length \(3|P|\), and
all arithmetic on the parameters takes polylogarithmic time.
\end{proof}

\section{The Row Test}\label{lb:sec:test}

This section proves \cref{lb:prop:test}. The statement concerns subsequence embeddings only, so by
\cref{lb:cor:greedy} it suffices to follow the greedy embedding and count the text tokens that it consumes. We first
isolate the three-state automaton that a test row implements, then locate all places where a pattern token can
fit into a single text token, and finally follow the greedy embedding row by row.

\subsection{The Automaton of a Test Row}

\begin{lemma}\label{lb:lem:automaton}
Let \(a,b,c,e\in\{0,1\}^d\) and \(\delta_0\in\{-1,0\}\). For \(z\in\fragmentco{0}{d}\), define
\[
\begin{aligned}
 h_z&\coloneqq\delta_z+a[z]+b[z], & \mathrm{miss}_z&\coloneqq\iv{h_z=2\text{ and }c[z]e[z]=1}, &
 \delta'_z&\coloneqq\delta_z+\mathrm{miss}_z,\\
 && \mathrm{reset}_z&\coloneqq\iv{\delta'_z=2}, & \delta_{z+1}&\coloneqq\delta'_z-\mathrm{reset}_z.
\end{aligned}
\]
Then \(\delta_z\in\{-1,0,1\}\) for all \(z\in\fragmentcc{0}{d}\), and the number of \emph{hits},
\(\sum_{z<d}(1-\mathrm{miss}_z+\mathrm{reset}_z)\), equals \(d+\delta_0-\delta_d\). Moreover:
\begin{enumerate}[label=(\alph*)]
\item if \(\delta_0=-1\), then \(\delta_d=-1\);
\item if \(\delta_0=0\), then \(\delta_d=0\) if \(a,b,c,e\) are orthogonal, and \(\delta_d=1\) otherwise.
\end{enumerate}
\end{lemma}
\begin{proof}
The following table lists the transitions from each state \(\delta_z\in\{-1,0,1\}\); they keep the state in
\(\{-1,0,1\}\).
\begin{center}\small
\begin{tabular}{@{}cccc@{}}
\toprule
\(\delta_z\) & \(\mathrm{miss}_z=1\) exactly when & \(\delta_{z+1}\) after no miss & \(\delta_{z+1}\) after a miss\\
\midrule
\(-1\) & never, as \(h_z\le1\) & \(-1\) & ---\\
\(0\) & \(a[z]=b[z]=c[z]=e[z]=1\) & \(0\) & \(1\)\\
\(1\) & \(a[z]+b[z]=1\) and \(c[z]e[z]=1\) & \(1\) & \(1\), via \(\delta'_z=2\) and a reset\\
\bottomrule
\end{tabular}
\end{center}
A reset occurs only if \(\delta'_z=2\), that is, after a miss in state \(1\). Hence, starting from \(-1\), the state
stays \(-1\), and starting from \(0\), it moves to \(1\) at the first coordinate where all four vectors have a
\(1\) and stays there. Finally, \(\delta_{z+1}-\delta_z=\mathrm{miss}_z-\mathrm{reset}_z\) telescopes to
\(\delta_d-\delta_0=\sum_z\mathrm{miss}_z-\sum_z\mathrm{reset}_z\), which gives the number of hits.
\end{proof}

In other words, starting from state \(0\), a test row scores \(d\) hits on an orthogonal quadruple and \(d-1\)
hits otherwise; starting from state \(-1\), it always scores \(d\) hits. The main layer of coordinate \(z\) will
realize the miss, and the reset layer will realize the reset.

\subsection{Displacement}

For the rest of this section, fix \(s\), \(\Delta\), \(f\) and \(f'\) as in \cref{lb:prop:test}. We number the tokens
of \(\Tinf\) from \(0\), so that text row \(i'\) consists of the tokens \(\fragmentco{i'Q}{(i'+1)Q}\). If slot
\(y'\) of text row \(i'\) is present, it is token \(i'Q+y'-o\), where \(o\) is the number of slots omitted in
that row before \(y'\).

\begin{definition}\label{lb:def:displacement}
Consider a subsequence embedding that processes the pattern rows \(s,s+1,\dots\) token by token. When it is about
to process slot \(y\) of pattern row \(s+j\) and the next unused text token is token \(\pi\), its
\emph{displacement} is \(w\coloneqq\pi-(s+j+\Delta)Q-y\). We write \(w_j\) for the displacement at the start of
row \(s+j\). The \emph{nominal} displacement is
\[
  \wbar_j\coloneqq jK-(d-1)\min(\max(j-j_0,0),D^2)\qquad(j\in\fragmentco{0}{J}).
\]
Row \(s+j\) is a \emph{test row} if \(j=j_0+t\) with \(t\in\fragmentco{0}{D^2}\); then \(\wbar_j=\rho_t\).
\end{definition}

A pattern token that consumes one text token leaves the displacement unchanged, whereas one that consumes two
text tokens raises it by one. Passing from the end of row \(s+j\) (slot \(q\)) to the start of row \(s+j+1\)
raises the displacement by \(q-Q=d+1\). Consecutive nominal displacements differ by \(K\), or by \(g\) if \(j\)
is a test row. Since \(J-1\ge j_0+D^2\), we have
\begin{equation}\label{lb:eq:wlast}
  \wbar_{J-1}=(J-1)K-(d-1)D^2=Q+F+1-K.
\end{equation}

\subsection{Single-Token Embeddings}

By \cref{lb:lem:onetwo,lb:lem:payloads}, an ordinary pattern token always fits into a single text token, a heavy one
never does, and a rich one fits into a single text token only if that token is the identical rich token (an
\emph{identity}) or the pair forms a cross. The next lemma excludes identities and pins down crosses.

\begin{lemma}\label{lb:lem:single}
Let \(j\in\fragmentco{0}{J}\), and suppose that the displacement at the start of row \(s+j\) is
\(w_j\in\{\wbar_j-1,\wbar_j\}\), with \(w_j=\wbar_j\) if \(j\le j_0\). Apply the greedy rule of
\cref{lb:cor:greedy} to row \(s+j\), up to its last slot if \(j\le J-2\) and up to its filler block if \(j=J-1\).
\begin{enumerate}[label=(\alph*)]
\item\label{lb:single:id} No rich token fits into the identical text token.
\item\label{lb:single:cross} If a source \(\sigma_{\ell,u}\) fits into a single text token, then \(j=j_0+t\) is a test
row, \(u=\lfloor t/D\rfloor\), and that token is a target \(\theta_{\ell,v,h}\) of text row \(s+j+\Delta\) with
\(v=t\bmod D\).
\end{enumerate}
\end{lemma}
\begin{proof}
Within the row, the displacement never decreases, and it grows by at most one per rich or heavy slot. Slot \(0\)
is heavy, and \(w_j\ge0\) (for \(j=0\) since \(w_0=\wbar_0=0\), and for \(j\ge1\) since \(\wbar_j\ge g\)), so
the displacement \(w\) before any rich slot \(y\) satisfies \(w\ge1\). The next text token is then token
\((s+j+\Delta)Q+y+w\).

\ref{lb:single:id} Slot \(y\) of text row \(i'\) is token \(i'Q+y-o\) with \(o\in\fragmentcc{0}{d+1}\). An identity
requires \((i'-s-j-\Delta)Q=w+o\ge1\), and hence \(w+o\ge Q\). If \(y\) is not a filler, the counts of
\cref{lb:lem:layout}\ref{lb:lay:order} give \(w+o\le\wbar_j+(N-1)+(d+1)+(d+1)=\wbar_j+K-F-2\). If \(y\) is a filler and
\(j\le J-2\), then \(w+o\le\wbar_j+(N+F-1)+(d+2)+(d+1)=\wbar_j+K-1\). As \(\wbar\) is increasing and row
\(s+J-2\) is not a test row, \(\wbar_j+K\le\wbar_{J-2}+K=\wbar_{J-1}\) for \(j\le J-2\). By~\eqref{lb:eq:wlast}, the
first bound gives \(w+o\le Q-1\) for every \(j\), and the second one gives \(w+o\le Q+F-K<Q\). Both contradict
\(w+o\ge Q\).

\ref{lb:single:cross} By~\ref{lb:single:id} and \cref{lb:lem:payloads}, the text token is a target
\(\theta_{\ell,v',h}\) of some text row \(i'\), and by~\eqref{lb:eq:cross},
\[
  (i'-s-j-\Delta)Q=w-(\theta_{\ell,v',h}-\sigma_{\ell,u})+o=w-\rho_{uD+v'}-(H_\ell+h-u-o).
\]
Here, \(0<H_\ell+h-u-o<B/10\) by \cref{lb:lem:layout}\ref{lb:lay:cross}, \(0.4Q<\rho_{uD+v'}<0.6Q\) by~\ref{lb:m:rho}, and
\(0\le w\le\wbar_{J-1}+N+d+2<Q\). Thus the left-hand side lies strictly between \(-Q\) and \(Q\), so
\(i'=s+j+\Delta\) and \(|w-\rho_{uD+v'}|<B/10\). Moreover, \(|w-\wbar_j|\le N+d+3\). Since
\(\rho_{uD+v'}=\wbar_{j_0+uD+v'}\) and distinct nominal displacements differ by at least \(g>B/10+N+d+3\), we
conclude that \(j=j_0+uD+v'\).
\end{proof}

\subsection{One Row of the Greedy Embedding}

\begin{lemma}\label{lb:lem:rowread}
Let \(j\in\fragmentco{0}{J}\), and suppose that the displacement at the start of row \(s+j\) is
\(w_j=\wbar_j-\eps_j\) with \(\eps_j\in\{0,1\}\), where \(\eps_j=0\) if \(j\le j_0\). Apply the greedy rule to
row \(s+j\).
\begin{enumerate}[label=(\alph*)]
\item\label{lb:rr:plain} If \(j\le J-2\) and \(s+j\) is not a test row, then the displacement at the start of row
\(s+j+1\) is \(\wbar_{j+1}-\eps_j\).
\item\label{lb:rr:test} If \(j=j_0+uD+v\) is a test row, then the displacement at the start of row \(s+j+1\) is
\(\wbar_{j+1}-2\) if \(\eps_j=1\), and \(\wbar_{j+1}-\Omega\) if \(\eps_j=0\), where \(\Omega\coloneqq1\) if
\(a(s+j),b(s+j+\Delta),c_u,e_v\) are orthogonal and \(\Omega\coloneqq0\) otherwise.
\item\label{lb:rr:last} If \(j=J-1\), then, when the greedy rule reaches the filler block of row \(s+J-1\), the next
text token is filler \(1-\eps_j\) of text row \(s+J+\Delta\).
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{lb:rr:plain} By \cref{lb:lem:single}, every rich and every heavy token takes two text tokens, and every ordinary
token takes one. The row has \(F+N\) rich and \(d+2\) heavy tokens, and the row boundary adds \(d+1\), so the
displacement grows by \(K=\wbar_{j+1}-\wbar_j\).

\ref{lb:rr:test} Now \(\wbar_j=\rho_t\) for \(t=uD+v\), and \(j\le j_0+D^2-1\le J-2\). By \cref{lb:lem:single}, the only
tokens that may fit into a single text token are the sources \(\sigma_{\ell,u}\) with \(\ell\in\fragmentco{0}{2d}\),
each into a target \(\theta_{\ell,v,h}\) of text row \(s+j+\Delta\). We call such a source a \emph{hit}. Every hit
saves one token relative to~\ref{lb:rr:plain}, so the displacement at the start of row \(s+j+1\) is
\(w_j+K-\#\text{hits}\).

Write \(a\coloneqq a(s+j)\) and \(b\coloneqq b(s+j+\Delta)\), and let \(H_{<\ell}\) be the number of hits among
the sources of the layers below \(\ell\). Just before \(\sigma_{\ell,u}\), the displacement equals \(w_j\) plus
the number of earlier rich and heavy slots, minus \(H_{<\ell}\). The next text token is \(\theta_{\ell,v,h}\)
exactly when this displacement equals \(\theta_{\ell,v,h}-\sigma_{\ell,u}-o\), where \(o\) is the number of
slots omitted before \(\theta_{\ell,v,h}\). Substituting~\eqref{lb:eq:cross}, the counts of
\cref{lb:lem:layout}\ref{lb:lay:order} and \(H_\ell=d+3+(\ell+1)D+\lceil\ell/2\rceil\), and writing
\(\delta_z\coloneqq w_j-\wbar_j+z-H_{<2z}\), we obtain the following:
\begin{itemize}
\item for the main layer \(\ell=2z\), the next token is \(\theta_{2z,v,h}\) with \(h=\delta_z+a[z]+b[z]\);
\item for the reset layer \(\ell=2z+1\), the next token is \(\theta_{2z+1,v,h}\) with
\(h=w_j-\wbar_j+z+1-H_{<2z+1}\), which equals \(\delta_z+1\) if the main source of coordinate \(z\) is not a
hit, and \(\delta_z\) otherwise.
\end{itemize}
For instance, for the main layer, the equation reads
\(w_j+(d+1+(2z+1)D-u)+(1+z+a[z])-H_{<2z}=\rho_t+(d+3+(2z+1)D+z)+h-u-(1+z+b[z])\), and \(\wbar_j=\rho_t\).
As long as \(\delta_z\in\{-1,0,1\}\), the target \(\theta_{2z,v,h}\) exists, and the main source is a hit unless
the pair is not a cross, that is, unless \(h=2\) and \(c_u[z]e_v[z]=1\). This is \(\mathrm{miss}_z\) of
\cref{lb:lem:automaton} with \(c=c_u\) and \(e=e_v\). Since \(H_{<2z+1}=H_{<2z}+1-\mathrm{miss}_z\), the reset
source faces the target with \(h=\delta_z+\mathrm{miss}_z=\delta'_z\). A reset layer has targets only for \(h=2\), and all of them form crosses,
so the reset source is a hit exactly when \(\delta'_z=2\), that is, when \(\mathrm{reset}_z=1\). Then
\(\delta_{z+1}=\delta'_z-\mathrm{reset}_z\), so the values \(\delta_z\) follow the automaton with
\(\delta_0=-\eps_j\). By \cref{lb:lem:automaton}, the number of hits is \(d-1+\Omega\) if \(\eps_j=0\) and \(d\) if
\(\eps_j=1\). Since \(w_j+K-(d-1)=\wbar_j+g-\eps_j=\wbar_{j+1}-\eps_j\), the claim follows.

\ref{lb:rr:last} Row \(s+J-1\) is not a test row, so the displacement grows by \(N+d+2\) before its filler block.
Hence, by~\eqref{lb:eq:wlast} and \(K=F+N+2d+3\), the next text token is token
\[
 (s+J-1+\Delta)Q+(q-F)+\wbar_{J-1}-\eps_j+N+d+2=(s+J+\Delta)Q+(Q-F)+1-\eps_j.
\]
The filler block of text row \(s+J+\Delta\) starts at token \((s+J+\Delta)Q+(Q-F)\).
\end{proof}

\subsection{Proof of the Row Test}

\rslbproptest*

\begin{proof}[Proof of \cref{lb:prop:test}]
Let \(X\) be the pattern fragment and \(Y\) the text stream starting at \(\pos{s-1+\Delta}{f}_T\), and let
\(\iota\) be the number of tokens of \(Y\) up to and including filler \(f'\) of text row \(s+J+\Delta\). By
\cref{lb:cor:greedy}, \(X\) is a subsequence of the first \(\iota\) tokens of \(Y\) if and only if the greedy rule
consumes at most \(\iota\) tokens. The greedy rule first matches the fillers \(f+1,\dots,F-1\) of pattern row
\(s-1\) with the identical fillers of text row \(s-1+\Delta\), one token each, so it enters row \(s\) with
displacement \(0=\wbar_0\).

\emph{No orthogonal test.} By induction with \cref{lb:lem:rowread}\ref{lb:rr:plain} and~\ref{lb:rr:test}, the greedy rule
enters every row \(s+j\) with displacement \(\wbar_j\). By \cref{lb:lem:rowread}\ref{lb:rr:last}, it reaches the filler
block of row \(s+J-1\) with filler \(1\) of text row \(s+J+\Delta\) as the next text token. Each of the fillers
\(0,\dots,f'\) still to be embedded takes at least one token, so the greedy rule consumes more than \(\iota\)
tokens, and \(X\) is not a subsequence of the first \(\iota\) tokens of \(Y\).

\emph{An orthogonal test.} Let \(s+j^*\) be the first test row whose quadruple is orthogonal. Consider the
embedding that applies the greedy rule within each row but, whenever it would enter a row \(s+j+1\) with
displacement \(\wbar_{j+1}-2\), first skips one text token. By \cref{lb:lem:rowread}, it enters row \(s+j\) with
displacement \(\wbar_j\) for \(j\le j^*\) and \(\wbar_j-1\) for \(j>j^*\). By \cref{lb:lem:rowread}\ref{lb:rr:last}, it
reaches the filler block of row \(s+J-1\) with filler \(0\) of text row \(s+J+\Delta\) as the next text token,
and the fillers \(0,\dots,f'\) then match the identical fillers. Hence \(X\) is a subsequence of the first
\(\iota\) tokens of \(Y\).
\end{proof}

\section{The Offset Change}\label{lb:sec:offset}

This section proves \cref{lb:prop:offset}: every cheap alignment, with free endpoints and arbitrary edits, contains
the subsequence embedding analysed in \cref{lb:sec:test}. Exact matches of fillers cut the alignment into parts
whose offsets are well defined (\cref{lb:sec:anchors}). Counting the surplus over the baselines shows that the
offset changes at most once, and the guards show that it changes exactly once, by \(+1\)
(\cref{lb:sec:guards}). The threshold then leaves no excess to the change if it spans exactly \(J\) rows, and a
potential function shows that it cannot span more (\cref{lb:sec:length}).

Throughout this section, we fix an alignment of \(P\) with a fragment of \(T\) of cost at most \(k\). The core
\(\core\) is a prefix of \(P\), so the alignment restricts to an alignment \(\mathcal A\) of \(\core\) with a
fragment of \(T\) of cost at most \(k\). We regard this fragment as a fragment of \(\Tinf\).

\subsection{Anchors and Surplus}\label{lb:sec:anchors}

\begin{definition}\label{lb:def:anchors}
An \emph{anchor} is a vertex of \(\mathcal A\) of the form \((\pos{i}{f}_P,\pos{i'}{f}_T)\), with the same filler
\(f\) on both sides; its \emph{offset} is \(i'-i\). Cutting \(\mathcal A\) at all anchors yields the \emph{prefix}
before the first anchor, the \emph{suffix} after the last anchor, and the \emph{interior segments} between
consecutive anchors. Each full core row is \emph{assigned} to one of these parts:
\begin{itemize}
\item an interior segment between anchors in pattern rows \(i\) and \(i+r\) is assigned the rows
\(i+1,\dots,i+r\), where \(r\ge0\);
\item the prefix is assigned the rows up to the row of the first anchor, and the suffix is assigned the rows after
the row of the last anchor.
\end{itemize}
For each part, \(r\) denotes the number of assigned rows and \(S\) the sum of their baselines. The
\emph{surplus} of a part is \(X\coloneqq\mathrm{cost}-S\). For an interior segment, \(\mu\) denotes the offset
of its right anchor minus that of its left anchor, and its \emph{excess} \(E\) is its cost minus the difference
between the lengths of its text part and its pattern part, that is, the number of substitutions plus twice the
number of deletions.
\end{definition}

\begin{lemma}\label{lb:lem:unanchored}
If no anchor lies just after a filler of pattern row \(i\ge-1\), then \(\mathcal A\) makes at least \(F/3\)
edits on the letters of the filler block of row \(i\), including insertions between two of its letters. In
particular, \(\mathcal A\) has an anchor.
\end{lemma}
\begin{proof}
Split the \(F\) fillers into \(F/2\) disjoint pairs of consecutive fillers. If \(\mathcal A\) makes no edit on a
pair, then \cref{lb:lem:exactpair} applies, since the text bodies form a prefix-free set by
\cref{lb:lem:payloads}\ref{lb:pay:pf} and the filler body occurs in the text. So the second filler of the pair ends
together with a text token with the same body, which is the same filler of some text row, and this vertex is an
anchor. Hence every pair carries an edit, and distinct pairs carry distinct edits. If there were no anchor at all,
the \(n_c+1\) filler blocks of \(\core\) would cost at least \((n_c+1)F/3>n_c\beta_*+\tau\ge k\), because
\(n_c\ge200\tau\) and \(\beta_*<F/10^4\).
\end{proof}

\begin{lemma}\label{lb:lem:surplus}
The parts of \(\mathcal A\) satisfy the following.
\begin{enumerate}[label=(\alph*)]
\item\label{lb:sur:ends} The prefix and the suffix have \(X\ge rF/4\).
\item\label{lb:sur:int} An interior segment has \(X\ge(r-1)F/4\) if \(r\ge2\), \(X\ge0\) if \(\mu=0\), and
\(X\ge0.9|\mu|\tau\) if \(\mu\ne0\).
\item\label{lb:sur:sum} The surpluses are nonnegative integers with sum at most \(\tau-2J\beta_*<\tau\).
\end{enumerate}
Consequently, at most one interior segment has \(\mu\ne0\); it has \(|\mu|=1\) and \(r\ge1\). Moreover, at most
\(4\tau/F\) filler blocks of \(\core\) contain no anchor, and at most \(\tau\) parts have positive surplus.
\end{lemma}
\begin{proof}
\ref{lb:sur:ends} The prefix assigned the rows \(0,\dots,i\) contains the anchor-free filler blocks of the rows
\(-1,\dots,i-1\), one per assigned row, and the suffix contains the anchor-free blocks of all its assigned rows.
By \cref{lb:lem:unanchored}, each such block costs at least \(F/3\ge\beta_*+F/4\).

\ref{lb:sur:int} If \(r\ge2\), then the blocks of the rows \(i+1,\dots,i+r-1\) contain no anchor, so the cost is at
least \((r-1)F/3\ge S+(r-1)F/4\), as \(S\le r\beta_*\le2(r-1)\beta_*\). For the length bounds, let the anchors
lie after filler \(f\) in rows \(i\) and \(i+\Delta\) and after filler \(f'\) in rows \(i+r\) and
\(i+r+\Delta+\mu\). All rows end with the same fillers, so the text part is longer than the pattern part by
\((r+\mu)\tau-\sum_{i''}(\tau+\beta_{i''})=\mu\tau-S\), where the sum ranges over the assigned rows. The cost is
at least the absolute value of this difference, so \(X\ge|\mu\tau-S|-S\). This is nonnegative if \(\mu=0\), and
at least \(|\mu|\tau-2r\beta_*\) in general. If \(r\le1\), this is at least \(0.9|\mu|\tau\) because
\(2\beta_*<\tau/100\). If \(r\ge2\), substituting \(r\le1+4X/F\) gives \((1+8\beta_*/F)X\ge|\mu|\tau-2\beta_*\),
and again \(X\ge0.9|\mu|\tau\).

\ref{lb:sur:sum} The parts partition \(\mathcal A\), and the assigned rows partition the full rows, so the surpluses
sum to \(\mathrm{cost}(\mathcal A)-\sum_i\beta_i\le k-\sum_i\beta_i=\tau-2J\beta_*\). Costs and baselines are
integers.

For the consequences, note that two segments with \(\mu\ne0\), or one with \(|\mu|\ge2\), would need a total
surplus of at least \(1.8\tau\), and a segment with \(\mu\ne0\) and \(r=0\) would have \(X\ge|\mu|\tau\ge\tau\).
Each anchor-free block of a full row lies in a part whose surplus pays \(F/4\) for it, and the block of row
\(-1\) lies in the prefix, so there are at most \(4\tau/F\) such blocks. Finally, positive integer surpluses are
at least \(1\).
\end{proof}

\subsection{Guards Force One Forward Change}\label{lb:sec:guards}

\begin{lemma}\label{lb:lem:guards}
Exactly one interior segment has \(\mu\ne0\), and it has \(\mu=+1\).
\end{lemma}
\begin{proof}
\emph{Claim: in a zero-surplus row, the guards agree.} Consider an interior segment with \(r=1\), \(\mu=0\) and
\(X=0\) whose assigned row \(i\) is inactive, and let \(\Delta\) be its offset. Its cost equals the length
difference \(\beta_0\) of its pattern and text parts, so it makes only deletions, and every letter of its text
part is matched. Both parts start just after filler \(f\), at token boundaries. The text part has \(d\) fewer
tokens than the pattern part: it consists of the fillers after \(f\), the \(Q-F\) other tokens of text row
\(i+\Delta\), and the fillers \(0,\dots,f'\), whereas the pattern row has \(q-1-F=Q-F+d\) other tokens. We apply
\cref{lb:lem:counting} to all tokens of the text part, with the roles of the pattern and the text exchanged. The
indices \(\iota_j\) of the matching pattern tokens increase by at least one per text token and end at most
at the number of pattern tokens, so at most \(d\) increments exceed one. Hence one of the \(d+1\) pins in slots
\(4,\dots,4+d\) of the text row has increment one and is a subsequence of a single pattern token. By
\cref{lb:lem:onetwo,lb:lem:payloads}, that token is neither ordinary nor a different rich token, and inactive rows
have no heavy tokens, so it is the same pin of pattern row \(i\). By \cref{lb:lem:layout}\ref{lb:lay:order}, both rows
omit exactly one slot before this pin, so the pin has the same index on both sides. Since every increment is at
least one, all earlier increments equal one, and each earlier text token is a subsequence of the pattern token of
the same index. If the guards differed, the pin in slot \(2\) of the text row would have the index of slot \(1\) or
slot \(3\) of the pattern row, which are ordinary. This is impossible, so the guards agree.

\emph{The two guard regions.} The pattern rows \(\fragmentco{0}{100\tau}\) are inactive with guards
\(\gamma(i)\). Call a pair \((i-1,i)\) of adjacent rows in this range \emph{good} if both filler blocks contain
anchors and the interior segment between the last anchor of the first block and the first anchor of the second
block has \(\mu=0\) and \(X=0\); this segment has \(r=1\). By \cref{lb:lem:surplus}, at most \(8\tau/F\) pairs
touch an anchor-free block, and at most \(\tau\) pairs have positive surplus, which includes a segment with
\(\mu\ne0\). Fewer than \(2\tau\) of the \(100\tau-1\) pairs are bad, so some three consecutive pairs are good.
Between their anchors, the offset is constant, because a segment inside one block has \(r=0\) and hence
\(\mu=0\); call this offset \(\Delta_L\). By the claim, \(\gamma(i)=\gamma(i+\Delta_L)\) for three consecutive
rows \(i\), one of which is divisible by \(3\), so \(\Delta_L\equiv0\pmod3\). The last \(100\tau+4R+4+Z\) core rows
are inactive with guards \(\gamma(i+1)\), and the same argument yields an offset \(\Delta_R\equiv1\pmod3\) there.
Hence the offset changes between the two regions. By \cref{lb:lem:surplus}, it changes exactly once, by \(\pm1\),
and \(\Delta_R-\Delta_L\equiv1\pmod3\) forces \(+1\).
\end{proof}

From now on, the \emph{change} is the interior segment with \(\mu=1\). Its left anchor lies after filler \(f\) of
pattern row \(s-1\) and text row \(s-1+\Delta\), and its right anchor lies after filler \(f'\) of pattern row
\(s+r-1\) and text row \(s+r+\Delta\). It is assigned the rows \(s,\dots,s+r-1\), of which \(r_0\) are inactive.

\begin{lemma}\label{lb:lem:excess}
The excess of the change satisfies \(0\le E/2\le(r-J)\beta_*-r_0(\beta_*-\beta_0)\). In particular,
\(r\ge J\). If \(r=J\), then the rows \(s,\dots,s+J-1\) are active and \(E=0\), so the pattern part of the change
is a subsequence of its text part.
\end{lemma}
\begin{proof}
By the length computation in the proof of \cref{lb:lem:surplus}, the text part is longer than the pattern part by
\(\tau-S\), so \(X=E+\tau-2S\). All other surpluses are nonnegative, so \(X\le\tau-2J\beta_*\), that is,
\(E\le2S-2J\beta_*=2(r-J)\beta_*-2r_0(\beta_*-\beta_0)\). If \(r=J\), this forces \(r_0=0\) and \(E=0\), and a
segment without substitutions and deletions embeds its pattern part into its text part.
\end{proof}

\subsection{The Change Has Exactly \texorpdfstring{\(J\)}{J} Rows}\label{lb:sec:length}

It remains to exclude \(r>J\). A longer change has a small positive excess, which it might use to collect hits in
many rows. The potential \(\Phi\) of \cref{lb:fig:potential} charges every row of the change about \(K\) tokens,
including test rows. Since the change has only about \(JK\) text tokens available, it cannot have more than
\(J\) rows.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.15cm, y=.42cm, font=\footnotesize, line join=round, line cap=round,
  every node/.append style={execute at begin node={\thickmuskip=5mu\relax\medmuskip=4mu\relax}}]
\draw[-{Stealth[length=2mm]}, black!70] (0,-.5) -- (11.4,-.5) node[below left] {displacement \(z\)};
\draw[-{Stealth[length=2mm]}, black!70] (0,-.5) -- (0,13.2) node[above right] {\(\Phi(z)\)};
\draw[black!45, dashed, line width=.5pt] (0,-.5) -- (11,10.5);
\draw[black!45, dashed, line width=.5pt] (0,1.7) -- (11,12.7);
\node[anchor=north west, black!60] at (9.2,8.3) {\(z-2B\)};
\node[anchor=south east, black!60] at (2.2,4.0) {\(z+D^2(d-1)+2B\)};
\fill[lbstd!8] (2.75,-.5) rectangle (8.05,12.7);
\node[text=lbstd!80!black, anchor=north] at (5.4,12.6) {test window \(t\in\fragmentcc{0}{D^2}\)};
\draw[lbaccent, line width=1.3pt]
 (0.000,-0.500) -- (0.723,0.223) -- (1.150,1.000) -- (1.500,1.000) -- (1.833,1.333) -- (2.750,3.000)
 -- (3.250,3.000) -- (4.350,5.000) -- (4.850,5.000) -- (5.950,7.000) -- (6.450,7.000) -- (7.550,9.000)
 -- (8.050,9.000) -- (8.968,10.668) -- (9.300,11.000) -- (9.650,11.000) -- (10.078,11.778) -- (11.000,12.700);
\foreach \r/\v/\l in {3.0/3/\rho_0, 4.6/5/\rho_1, 6.2/7/\rho_2, 7.8/9/\rho_{D^2}} {
  \draw[lbstd!85!black, line width=2.2pt] (\r-.25,\v) -- (\r+.25,\v);
  \draw[black!35, densely dotted] (\r,-.5) -- (\r,\v);
  \draw[black!70] (\r,-.5) -- (\r,-.75) node[below] {\(\l\)};}
\draw[{Stealth[length=1.6mm]}-{Stealth[length=1.6mm]}, black!75] (4.6,4.2) -- (6.2,4.2)
  node[midway, below] {\(g\)};
\draw[{Stealth[length=1.6mm]}-{Stealth[length=1.6mm]}, black!75] (6.75,5) -- (6.75,7)
  node[midway, right] {\(K\)};
\draw[black!35, densely dotted] (4.85,5) -- (6.75,5);
\end{tikzpicture}
\caption{The potential \(\Phi\) of Lemma~\ref{lb:lem:length}, drawn with \(D^2=3\) and exaggerated
\(d-1\) and \(B\). Inside the test window, \(\Phi\) is constant near each test displacement \(\rho_t\) (green)
and rises by \(K\) from one step to the next, although consecutive steps are only \(g=K-(d-1)\) apart. Outside
the window, \(\Phi\) follows one of the two dashed lines, which are \(D^2(d-1)+4B\) apart. A row of the
change therefore raises \(\Phi\) by about \(K\), whether or not it performs a test; this is what bounds the
number of rows.}
\label{lb:fig:potential}
\end{figure}

\begin{lemma}\label{lb:lem:length}
The change is assigned exactly \(J\) rows.
\end{lemma}
\begin{proof}
Suppose that \(r\ge J+1\). The proof has four steps.

\emph{Losses and displacement.} A pattern token of the change is \emph{good} if it is fully matched and
\emph{bad} otherwise. Every bad token contributes at least one to \(E\). Let \(\lambda\) be the number of bad
tokens plus the number \(r_0\) of slots omitted in the assigned rows, and let \(\lambda_j\) be the same count within
row \(s+j\). \Cref{lb:lem:excess} gives \(E\le2(r-J)\beta_*\) and, as \(\beta_*-\beta_0\ge d+2\),
\((d+2)r_0\le(r-J)\beta_*\); hence \(\lambda\le3(r-J)\beta_*\).

We number the tokens of \(\Tinf\) from \(0\). Let \(\pi\) initially be the number of text tokens up to the left
anchor, and, at each good token, set \(\pi\) to one plus the number of the text token that contains the match of
its last letter. When the alignment is about to process slot \(y\) of pattern row \(s+j\), the
\emph{displacement} is \(w\coloneqq\pi-(s+j+\Delta)Q-y\), where \(y\) counts omitted slots as well; this extends
\cref{lb:def:displacement} to arbitrary alignments. By \cref{lb:lem:counting}, a good token raises \(w\) by its
increment minus one, which is nonnegative and zero only if the token is a subsequence of the single next text
token. A bad token or an omitted slot lowers \(w\) by one, and a row boundary raises it by \(d+1\). At the left
anchor, \(w=Q-q=-(d+1)\), and at the right anchor, \(w\le2Q-q=Q-d-1\), because \(\pi\) never exceeds the number of
text tokens up to the right anchor. The total decrease is at most \(\lambda\), so
\begin{equation}\label{lb:eq:wrange}
  -(d+1)-\lambda\le w\le Q+\lambda\quad\text{throughout the change.}
\end{equation}
Let \(w_j\) be the displacement at the start of row \(s+j\); then \(w_0\ge-\lambda\) and \(w_{r-1}\le Q+\lambda\).

\emph{The change has fewer than \(2J\) rows.} The filler blocks of the rows \(s,\dots,s+r-2\) lie inside the
change and contain no anchor. If a good filler had increment one, then \cref{lb:lem:counting} would match its body
into the body of the next text token, which by \cref{lb:lem:payloads} is the same filler of some text row. The two
bodies have equal lengths, so they would be matched letter by letter, and the two fillers would end together,
yielding an anchor. Hence each good filler of these blocks raises \(w\) by at least one, and
\(w_{j+1}-w_j\ge F-2\lambda_j\) for \(j\le r-2\). Summing up, we obtain \((r-1)F-2\lambda\le w_{r-1}-w_0\le
Q+2\lambda\), so
\[
  (r-1)F\le Q+4\lambda\le JK+12(r-J)\beta_*.
\]
For \(r=2J\), this fails because \((J-1)F>J(K-F+12\beta_*)\) by~\ref{lb:m:small}, \ref{lb:m:BF} and
\cref{lb:lem:layout}\ref{lb:lay:len}, and increasing \(r\) adds \(F\) on the left and only \(12\beta_*\) on the right.
Therefore, \(r<2J\) and \(\lambda<3J\beta_*<3JF/10^4<Q/100\) by~\ref{lb:m:Q}.

\emph{Identities.} An \emph{identity} is a good rich token that is a subsequence of the identical next text token.
By the previous step, no identity in the rows \(s,\dots,s+r-2\) is a filler. After an identity in slot \(y\)
matched into text row \(i'\), we have \(w=(i'-s-j-\Delta)Q-o\) with \(o\in\fragmentcc{0}{d+1}\), so
\(w\in\fragmentcc{aQ-d-1}{aQ}\) for an integer \(a\), and~\eqref{lb:eq:wrange} with \(\lambda<Q/100\) yields
\(a\in\{0,1\}\). Once \(a=1\) occurs, \(w\ge Q-d-1-\lambda>0\) for the rest of the change, so \(a=0\) does not
occur again. Select one identity in each row among \(s,\dots,s+r-2\) that contains one. Between two consecutive
selected identities with the same \(a\) lies the whole filler block of the earlier row, so \(w\) rises by at least
\(F-2\lambda'\) there, where \(\lambda'\) is the loss between them, and by at most \(d+1\) in total. These
stretches are disjoint, and at most one pair of consecutive selected identities has different values of \(a\).
Hence
\[
  \bigl|\{j\le r-2:\ \text{row } s+j \text{ contains an identity}\}\bigr|\le2+\frac{2\lambda}{F-d-1}.
\]

\emph{The potential.} Let \(\Phi_0\) be the nondecreasing function that equals \(\rho_0+tK\) on
\(\fragmentcc{\rho_t-B}{\rho_t+B}\) for every integer \(t\) and is linear in between, and let
\[
  \Phi(z)\coloneqq\min\bigl(z+D^2(d-1)+2B,\ \max(z-2B,\Phi_0(z))\bigr).
\]
Since \(\rho_{t+1}-\rho_t=g\), the slope of \(\Phi_0\) is at most \(K/(g-2B)\le2\) by~\ref{lb:m:slope}, and
\(\Phi_0(z+g)=\Phi_0(z)+K\). The three functions in the definition of \(\Phi\) are nondecreasing and
\(2\)-Lipschitz, and they increase by at least \(K\) when the argument increases by \(K\) (for \(\Phi_0\) because
\(K\ge g\)); hence so does \(\Phi\). Consequently, \(z'\ge z+K-x\) with \(x\ge0\) implies
\(\Phi(z')\ge\Phi(z)+K-2x\). Moreover, \(z-2B\le\Phi(z)\le z+D^2(d-1)+2B\), and \(\Phi=\rho_0+tK\) on
\(\fragmentcc{\rho_t-B}{\rho_t+B}\) for \(t\in\fragmentcc{0}{D^2}\), because \(\rho_0+tK-\rho_t=t(d-1)\le
D^2(d-1)\).

We claim that, for every \(j\le r-2\),
\begin{equation}\label{lb:eq:rowphi}
  \Phi(w_{j+1})-\Phi(w_j)\ge K-6\lambda_j-2(d+2)\iv{s+j\text{ is inactive}}-2N\iv{s+j\text{ contains an
  identity}}.
\end{equation}
We call a good source with increment one a \emph{cross}; by \cref{lb:lem:payloads}, its next text token is a target
of its layer.
\begin{itemize}
\item If row \(s+j\) contains no cross, then every good rich or heavy token has increment at least two, except for
at most \(N\) identities. An active row has \(F+N\) rich and \(d+2\) heavy tokens, a bad token loses at most two
relative to this count, an inactive row lacks the heavy tokens, and the row boundary adds \(d+1\). Hence
\(w_{j+1}-w_j\ge K-2\lambda_j-(d+2)\iv{s+j\text{ is inactive}}-N\iv{s+j\text{ contains an identity}}\),
and~\eqref{lb:eq:rowphi} follows.
\item If row \(s+j\) contains a cross from \(\sigma_{\ell,u}\) to \(\theta_{\ell,v,h}\) of text row \(i'\), then,
after the cross, \(w=(i'-s-j-\Delta)Q+\rho_t+(H_\ell+h-u-o)\) by~\eqref{lb:eq:cross}, where
\(t\coloneqq uD+v\in\fragmentco{0}{D^2}\). By \cref{lb:lem:layout}\ref{lb:lay:cross}, \ref{lb:m:rho} and~\eqref{lb:eq:wrange},
the multiple of \(Q\) is zero and \(|w-\rho_t|<B/10\). Before the cross, the row loses at most \(\lambda_j\), so
\(w_j\le\rho_t+B+\lambda_j\). After the cross, the row still contains its whole filler block, so
\(w_{j+1}\ge w+F-2\lambda_j\ge\rho_{t+1}-B-2\lambda_j\), using \(g-F<B/50\). Since \(\Phi\) is constant on the
two intervals around \(\rho_t\) and \(\rho_{t+1}\) and \(2\)-Lipschitz, we obtain
\(\Phi(w_{j+1})-\Phi(w_j)\ge K-6\lambda_j\).
\end{itemize}

\emph{Conclusion.} Summing~\eqref{lb:eq:rowphi} over \(j\le r-2\) and using the bound on the number of rows with
identities, we obtain
\[
\begin{aligned}
  \Phi(w_{r-1})-\Phi(w_0)&\ge(r-1)K-6\lambda-2(d+2)r_0-4N-\frac{4N\lambda}{F-d-1},\\
  \Phi(w_{r-1})-\Phi(w_0)&\le Q+2\lambda+D^2(d-1)+4B=JK-F-1+2\lambda+4B.
\end{aligned}
\]
With \(4N\le F-d-1\), \(\lambda\le3(r-J)\beta_*\) and \((d+2)r_0\le(r-J)\beta_*\), this gives
\[
  (r-J)K\le K-F-1+4B+4N+9\lambda+2(d+2)r_0\le K-F+4B+4N+29(r-J)\beta_*.
\]
Since \(r-J\ge1\) and \(K>29\beta_*\), we get \(K-29\beta_*\le(r-J)(K-29\beta_*)\le K-F+4B+4N\), and hence
\(F\le29\beta_*+4B+4N\). This contradicts \(\beta_*<F/10^4\), \(B<F/10^4\) and \(N<B\).
\end{proof}

\rslbpropoffset*

\begin{proof}[Proof of \cref{lb:prop:offset}]
By \cref{lb:lem:guards,lb:lem:length,lb:lem:excess}, the change is assigned the active rows \(s,\dots,s+J-1\), its anchors
are \((\pos{s-1}{f}_P,\pos{s-1+\Delta}{f}_T)\) and \((\pos{s+J-1}{f'}_P,\pos{s+J+\Delta}{f'}_T)\), and its
pattern part is a subsequence of its text part. Text rows are numbered from \(0\), so \(s-1+\Delta\ge0\).
\end{proof}

\section{Conclusions and Open Problems}\label{sec:conclusion}

We showed that, under the \(4\)-OV Hypothesis, no algorithm saves a factor \((m/k)^{1/3+\eps}\) over the
\(O(nk)\) algorithm of Landau and Vishkin for \(k\ge\sqrt m\), even for deciding the existence of an occurrence
over a binary alphabet (\cref{thm:lower}), and that a saving of \((m/k)^{1/3}\), up to polylogarithmic
factors, is possible for all \(m^{2/5}\le k\le m\) (\cref{thm:upper-large}). For \(n=\Theta(m)\) and
\(k=\Theta(m^\kappa)\) with rational \(1/2\le\kappa<1\), the exponent of \(m\) is therefore \((2+4\kappa)/3\). We conclude
with open problems.

\begin{itemize}
\item \emph{Thresholds \(k<\sqrt m\).} For \(m^{3/8}<k<\sqrt m\), the bounds do not match: \cite{K26} and \cref{thm:upper-large} give
the exponent \(3\kappa\) for \(\kappa\le2/5\) and \((2+4\kappa)/3\) for \(\kappa\ge2/5\), and \cref{thm:lower} gives
\(8\kappa/3\). The gap is largest at \(\kappa=2/5\), where it is \(2/15\). Which of the two bounds can be improved in
this range? Below \(m^{2/5}\), the saving \((m/k)^{1/3}\) over \(O(nk)\) no longer beats the cubic algorithm
of~\cite{K26}.
\item \emph{Simpler algorithms.} The treatment of interacting edits in
\cref{port:transfer,seam:section} is the most intricate part of the algorithm. Is there a simpler way of
transferring scores through approximately periodic comparisons with interacting edits, perhaps via a
different decomposition of the small-cost paths?
\item \emph{More lists.} The reduction of \cref{part:lower} reads two short lists in each change of offset.
Could it read more of them, for example through a third family of layers, and would this shorten the rows
relative to the number of tests? Rows of length about \(D^c\) in a reduction of the same shape would give
the exponent \(2+2/c\) for \(k=\Theta(\sqrt m)\) (\cref{lb:sec:exponent}). By \cref{thm:upper-large}, the rows
of length about \(D^3\) used here are therefore optimal for such reductions unless the \(4\)-OV Hypothesis
fails, but thresholds \(k<\sqrt m\) might still benefit.
\end{itemize}

\bibliographystyle{alphaurl}
\bibliography{refs}

\appendix
\crefalias{section}{appendix}
\crefalias{subsection}{appendix}
\clearpage
\appendix
\section{Guide to the Parameters}\label{app:notation}

All time bounds for one window allow logarithmic factors in \(m+2\).
The threshold is \(k\), the pattern length \(m\), and the text
length \(n\ge m\). The range \(m^{2/5}\le k\le m\) gives
\(R^2\le k\). When \(k\le CR^2\), the algorithm runs at the larger threshold \(k'\) of \cref{sec:completion}.

\subsection*{Windows and Comparisons}

\begin{tabular}{@{}p{.285\linewidth}@{\hspace{1em}}p{.67\linewidth}@{}}
\toprule
Parameter & Meaning and use\\
\midrule
\(R=(m/k)^{1/3}\), \(\ell=R^2\) &
Saving factor and direct verification cutoff
(\cref{outer:windows,outer:filtering}).\\[3pt]
\(T_*=k^2R^2=mk/R\) &
Time allowance for a window, up to logarithmic factors
(\cref{sec:completion}).\\[3pt]
\(N,\ G\asymp N/\ell\) &
Bins in one filter round and packet length. We use \(G\le R\) and
run the filter only for \(N>C\ell\) with fixed \(C\)
(\cref{outer:parameters}).\\[3pt]
\(M=m/k,\ U=\max(k,M),\ \Lambda=U/k\) &
Bin count scale, slab scale and slab scale divided by bin width
(\cref{outer:parameters,outer:presentation}).\\[3pt]
\(S=U/N,\ H=k/N\) &
Packet allowances for selecting anchors on the slab and \(k\)-block
grids (\cref{wide:anchors}).\\[3pt]
\(u,\ P_i,\ T_j,\ \mu\) &
Pattern length in a comparison, bounds on the two packet counts
including interfaces, and the smaller bound rounded up to a power of
two (\cref{outer:grids,grid:clockproduct}).\\[3pt]
\(D,\ D^2\mu^2\) &
Use \(D=R\) in a small cell and \(D=G\) in groups and long cells.
The product in \cref{grid:clockcharge} pays this one-time cost
and the repeated weighted preparations.\\
\bottomrule
\end{tabular}

\subsection*{Scores and Periodic Comparisons}

\begin{tabular}{@{}p{.285\linewidth}@{\hspace{1em}}p{.67\linewidth}@{}}
\toprule
Parameter & Meaning and use\\
\midrule
\(v,\ F_i(v),\ A_i(v), B_i(v)\) &
Diagonal at cut \(i\), true score capped at \(k+1\), and that
score minus or plus \(v\), respectively (\cref{grid:entries}).\\[3pt]
\(\beta_i(L),\ \alpha_i(L)\) &
Least \(B\) for \(A\le L\), and the symmetric minimum.
Their advances pay for the crossing lists and reads at implicit
cuts (\cref{grid:crossings,grid:reading}).\\[3pt]
\(\sigma,\ b,\ r,\ K\) &
Sign of the potential, lower bound on adjusted input weights,
local allowance and adjusted cap \(K=b+r+1\)
(\cref{loc:request}).\\[3pt]
\(t=G,\ q=|Q|\) &
Raw threshold for all calls in a round and primitive period length
in the periodic case (\cref{pre:structure,loc:centers}).\\[3pt]
\(\lambda=1+t/q\) &
Base size of a strip profile at width \(t\), before contributions
of nearby marks (\cref{strip:ordinary}).\\[3pt]
\(L=1+G\mu/q,\ E\) &
Bound up to constants on the number of selected exceptions and
the length reserved near the ends in the portal case
(\cref{loc:select}).\\[3pt]
\(b_*,w_*\) &
Numbers of nearby exception--mark and mark--mark pairs for one
center (\cref{port:pair-counts}).\\
\bottomrule
\end{tabular}

\section{Deferred Proofs}\label{app:routine}

This appendix contains proofs that adapt standard techniques or results from the literature. The statements appear in the main text where they are used and are repeated here before their proofs.

\subsection{Proofs for \texorpdfstring{\cref{sec:pre}}{the alignment tools}}

\rsprecompare*

\begin{proof}[Proof of \cref{pre:compare}]
Use the furthest reachable row on each diagonal for each edit budget,
as in Landau and Vishkin \cite{LV89}. On each diagonal the reachable
rows form a prefix of the legal rows. To see this, step one row back
on the diagonal. If the aligned text fragment is nonempty, we can
remove the final letter on each axis at no extra cost.
Remove the final edge if it is diagonal. Otherwise, remove the final
insertion or deletion and trim the other fragment by one letter at
cost at most one. If the text fragment was empty at position \(y\),
the earlier text position \(y-1\) is itself an allowed start and the
smaller pattern prefix can still be deleted within budget.

At budget zero, extend the match from every allowed start by one
longest common extension query. At a positive budget, take the furthest row from the
previous budget on the same diagonal, or arrive by one edit from the
same or a neighboring diagonal. For each edit type, clip its
predecessor to the largest row where the edge is legal. The prefix property
makes that predecessor reachable if its diagonal has any reachable
row in the legal range. From the largest resulting row on the new
diagonal, take a longest common extension. Starting from a larger row
either passes an earlier exact run or extends through its remaining
part. This justifies retaining only the largest row after the edits.
At budget \(b\), only diagonals in \(\fragmentcc{-b}{a+b}\)
are possible. Each diagonal that meets the bottom row specifies one
endpoint. Report its distance at the earliest budget that reaches it. Back pointers recover an attaining alignment in the same bound.
To use the routine at a single start, take the suffix from that
start and use \(a=0\).
\end{proof}

\rsprehierarchy*

\begin{proof}[Proof of \cref{pre:hierarchy}]
Use the exact unit-weight cases of
\cite[Observation~5.7, Lemma~5.8, Definition~5.9 and Theorem~5.10]{GK25}.
They give the structure and the join in its own boundary-distance
convention. One may also implement persistence by storing the
modifications of one version in a persistent search tree of memory
addresses, at polylogarithmic overhead. For a queried entry of the
augmented graph in \cref{pre:graphs}, take a forward-comparable entry
unchanged by \cite[Lemma~5.2]{GK25}, and use the explicit formula of
\cref{pre:monge} otherwise. We keep the original convention for joins.
An empty axis needs only the length formula and can be omitted from
a join. For two very unequal dimensions \(a,b\ge1\) direct
initialization of the matrix costs \(\softO(ab)\), by cutting the
longer side into pieces of length at most the shorter, initializing,
and joining in a balanced tree.

On each axis bisect by the number of elementary intervals. On each
level, the sum of lengths is \(O(k)\) and the number of nodes is
\(O(k/R)\). First crop the first axis down its tree, keeping the
entire second word. Then for each resulting version crop the second
axis down its tree. At a fixed pair of levels, a crop costs the sum
of the parent dimensions up to logarithms. Summing over the other
nodes multiplies each length by \(O(k/R)\), since each parent has
at most two children. This gives the asserted total even for a cluster
of prescribed cuts close together. Retain the structures at all nodes.
For a rectangle with arbitrary endpoints cover each axis by the
canonical intervals between grid points inside it and parts of up
to two more elementary intervals. All these intervals have length
\(O(h)\) before cropping. Crop the end pieces separately in each
relevant pair, then join the matrices. No join has to produce
another hierarchical structure.
\end{proof}

\rspreproduct*

\begin{proof}[Proof of \cref{pre:product}]
For the two entries on the right of a Monge inequality choose
minimizing inner indices. If they are ordered use the inequality
in the second matrix, and if reversed use it in the first. Keeping
the same inner index as one outer index moves by one proves the
difference bounds. For each adjacent pair of rows the vertical
difference is monotone across the columns, so its \(O(1)\) changes
can be found by binary search. Together with the first row and first
column these changes form the condensed representation of
\cite[Theorem~1.2]{GGK25}. Its multiplication algorithm takes
\(\softO(h)\) time because each input has \(O(h)\) changes.
An entry follows from two boundary values and a two-dimensional
prefix sum over the changes. A range tree gives the stated query
bound.
\end{proof}

\rsprebracket*

\begin{proof}[Proof of \cref{pre:bracket}]
Lipschitz continuity gives \(0\le C(h)-F(a+h)\le
\min(2h,2(q-h))\le q\), settling the estimate for \(e\ge q\).
For \(e<q\), replace both words before the bracket by their
guide images. Move each source to its guide lift, keeping its
weight. Restricting the guides at these lifts changes an ordered
distance by at most \(e\). An incomparable source is on the
top within the unchanged bracket. Its Manhattan distance
changes only with the fixed length, by at most \(e\).
The profile and its smaller cone each change by at most \(e\).

In the pure rectangle, consider a single source. At a row with
\(l\) fixed letters remaining the matching diagonals to the
bracket ends have columns \(a-l\) and \(a+q-l\). For ordered
endpoints, take an attaining forward path. If it meets either
diagonal, follow it to the bracket end and correct along the
bottom. The length-difference bound pays for the correction.

A path to an interior target that misses both diagonals stays
between them. From the top it has at least \(q^2\) fixed
advances. From the left its column is at most \(a-q^2\), so
being between the diagonals also gives at least \(q^2\) fixed
advances. The last \(q^2\) fixed advances cost at least \(q\).
Each group of \(q\) advances must contain an edit among or
between them, since \(q\) matches would equate distinct rotations.
If its offset above the lower diagonal at the start of this
suffix is \(j\), delete \(j\) fixed letters to reach the lower
diagonal, or insert \(q-j\) moving letters to reach the upper
one. Match to the corresponding end and correct along the
bottom. The costs \(j+h\) and \(2q-j-h\) have minimum at
most \(q\). An incomparable source at column \(a+j\) on the top
has \(j>h\). Delete \(L-(q-j)\) fixed letters, match \(q-j\) to
the upper end and correct by \(q-h\). This costs \(L+j-h\),
the augmented distance. Thus going through an endpoint is
optimal in the pure rectangle, also after minimizing over
sources. The perturbation bound proves the estimate.

On either side of the cone peak, the integer deficit \(C-F\)
is monotone by Lipschitz continuity. A step differing from the
cone slope changes the deficit by at least one, apart from a
possible edge across the peak. Split at these steps. To recover
the pieces, bisect until the endpoints force unit slope or the
interval has length one. Each continuing interval contains one
of the splits or exceptional edges. Thus each of the
\(O(\log(q+1))\) depths needs \(O(1+e)\) queries.
\end{proof}

\rsprestructure*

\begin{proof}[Proof of \cref{pre:structure}]
We use the PILLAR operations of \cite[Sections~2 and~7]{CKW20}. These
include taking fragments and lengths, accessing letters, longest
common extensions in either direction, and finding exact occurrences
of one fragment in a fragment less than twice as long, represented
as an arithmetic progression. The deterministic implementation for
explicit strings gives polylogarithmic cost per operation after
near-linear preprocessing. Repeating the operations on a periodic
word specified by its root uses the routines of \cite[Section~6]{CKW20}.
For \(u=O(t)\) the first outcome is immediate by listing bins, so
assume \(u\) is larger than a sufficiently large multiple of \(t\).
Assign starts in pieces of length at most \(u/4\) and include
\(u+t\) letters after the last assigned start, stopping at the end of
the text. Then each window has length less than \(3u/2+t\).

Use \cite[Lemma~6.4]{CKW20} on \(X,t\). If it gives a single period,
we have \(d_Q(X)<8t\) and \(q\le u/(128t)\).
Apply \cite[Lemma~6.8]{CKW20} with distance bound \(8t\). This gives
a crop of defect at most \(24t\) and the desired residue interval.
The algorithm preserves the number of occurrence starts.
Every start in the crop is also an original start after translation,
so it preserves the entire set of starts. A single witness end per
start suffices at this step. Extend the crop on the right by up
to \(2t\) available letters and append these as edits to its guide.
All lengths of witnesses at one start lie in
\(\fragmentcc{u-t}{u+t}\), so this recovers every end. The periodic
witness and traceback routines \cite[Lemmas~6.1 and~6.5]{CKW20}
supply the lists of edits within the bound. A crop too short for
a match can be discarded. If the analysis gives \(2t\) disjoint
breaks, use the marking stage of \cite[Lemma~6.12]{CKW20}. Its
\(\softO(t^2)\) work before verification gives \(O(t)\) bins.

It remains to justify the first outcome for repetitive regions.
Here the analysis supplies disjoint regions of lengths \(l\ge u/(8t)\)
and total length \(M'\ge3u/8\). A region \(Z\) has a primitive
root \(Q'\), of length \(p\le u/(128t)\), with
\[
 d=d_{Q'}(Z)=\lceil8tl/u\rceil,\qquad
 h=\lfloor4tl/u\rfloor,\qquad
 2h\le d,\qquad p\le l/(8d).
\]
Use \(O(u/l)\) text windows of length less than \(3l/2+h\), covering
all possible fragments matching this region within \(h\) edits.
In one such window \cite[Lemma~6.8]{CKW20} with bound \(d\) yields
a crop with \(O(d)\) edits to the periodic word and a residue interval
\(I\) of length \(O(d)\) for local starts. For this test we need only
one witness per start. By \cite[Lemma~6.9]{CKW20} with prefix budget
zero, we also have \(O(d)\) disjoint fragments \(L\) of \(Z\) of total
length \(O(pd)\) with \(\sum_L d_{Q'}(L)=d\). The two computations
take \(\softO(d^2)\) time.

Restrict a witness to the fragments \(L\), then the text guide to
their images. The two scripts for each \(L\) together bound its
defect. The witness contributes at most \(h\) edits in total, so
at least \(d-h\) distinct text guide edits occur in the images.
For a text edit at \(v\) and \(L=Z\fragmentco{a}{b}\), mark the
width-\(d\) bins meeting
\[
       \fragmentcc{v-b-h}{v-a+h}\ \cap\ (I+p\mathbb Z).
\]
The bound on prefix drift proves that the true bin receives at
least \(d-h\) marks. If \(p\le d\), enumerate the bins of the first
interval. Otherwise enumerate the translates of \(I\) meeting that
interval. The cost in bins per pair is \(O(1+|L|/\max(d,p))\).
Summing gives \(O(d^2)\) marks, leaving \(O(d)\) bins.

After all the windows for \(Z\), translate the surviving bins back
by its starting coordinate in \(X\), enlarge by \(t\) in each
direction and give each resulting width-\(t\) bin weight \(l\) once
for the region. There are \(O((u/l)d)=O(t)\) such bins per region.
The total work is
\(\softO(\sum_Z (u/l)d^2)=\softO(t^2)\).
In a global witness the regions using more than their respective
\(h\)'s have total length at most \(u/4\). Its bin therefore has
weight at least \(M'-u/4\ge M'/3\). The sum of all weights is
\(O(tM')\), as required.
\end{proof}

\subsection{Proofs for \texorpdfstring{\cref{outer:windows}}{the window reduction}}

\rsouterfilter*

\begin{proof}[Proof of \cref{outer:filter}]
Partition $\mathcal D$ into groups of $G$ consecutive diagonals, truncating
the rightmost group. In round zero a group stores the largest row reached
by an exact extension from row zero on one of its diagonals. In each of
$k$ further rounds, take the largest row of this group and its neighbors
from the previous round, advance it by one (up to row $m$), and extend
from there on the best diagonal of the group. Stop if a group reaches row
$m$. Both the neighbor choice and the successful exact run are recorded.

An extension tests a pattern suffix against suffixes starting at positions
in one interval of the window. In the sorted suffix order, only the
predecessor and successor of the pattern suffix among the allowed text
suffixes need to be tested. The suffixes sharing any fixed prefix form an
interval in this order. A segment tree over text positions, with sorted
suffix ranks at every node, finds the two candidates in polylogarithmic
time. The two longest common extension queries then suffice. This uses
$\softO(m)$ preprocessing once in the window and $O(1+k/G)$ group
updates per round.

Suppose a path with at most $k$ edits ends in the bin. Its initial exact
run lies on a diagonal in $\mathcal D$. At each edit its diagonal stays
in its group or moves to a neighboring group. Its pattern row increases
by at most one. By induction the stored row before the update is at least
the row before that edit. If the seed of the update lies inside the
following exact run, extension on the path's diagonal reaches the end
of the run. If it lies past the run, the seed already suffices. The path
therefore forces the filter to reach row $m$.

Read a successful trace in path order. Consecutive exact runs are
separated by at most one pattern row and their diagonals differ by
$O(G)$. In text coordinates relative to $s$, connect them by a vertical
move and horizontal moves in either direction. Include $O(k)$ horizontal
moves at the two ends to connect $(0,0)$ and $(m,m)$. There are $O(kG)$
axis moves in this walk. For each column $y\in\fragmentco{0}{m}$, keep
its earliest crossing to $y+1$ if that crossing is an exact diagonal
edge. The crossings occur in column order. The kept edges match increasing
pattern and text positions, and all but $O(kG)$ text positions have a kept
edge, since the remaining crossings are horizontal moves. The kept edges
are still a list of $O(k)$ runs. They can be found from the trace without
expanding it by maintaining the largest column seen and retaining each
run's suffix of new columns, restricted to $\fragmentco{0}{m}$.

Fill each gap between kept runs by pairing as many positions as possible
and then inserting or deleting the remaining letters. The diagonal is
monotone in each gap and both endpoints have deviation $O(k)$ from $s$.
Divide the filler into portions of at most $G$ alignment columns. There
are $O(k)$ portions since the total filler length is $O(kG)$ and there
are $O(k)$ gaps. The exact runs and explicit portions can be stored in
time proportional to the trace length and the total size of the filler,
or the filler letters can be left as references to input fragments.
Even explicit storage fits $\softO(k^2/G)$ since $G^2\le O(R^2)\le O(k)$.
\end{proof}

\rsouterhierarchy*

\begin{proof}[Proof of \cref{outer:hierarchy}]
\emph{A short self-translation of the pattern.}
For this construction alone, thin the survivors to spacing greater than
a sufficiently large multiple of $k$, losing only a constant factor
in their number. The closest two have gap $d=O(m/N)$ and $d\gg k$,
where the constant in $\gg$ can be chosen arbitrarily large. Compose
their two scripts on their common text interval. This gives an
alignment between a prefix $X_0\fragmentco{0}{e}$ and a suffix
$X_0\fragmentco{f}{m}$, with $f=d+O(k)$ and $e=m-d+O(k)$.
Its cost is $K=O(kG)$ and every vertex has displacement $d+O(k)$.
To see this directly, restrict both scripts to their overlapping
text positions and intersect their exact matches there. The matched
positions in the pattern differ by $d+O(k)$. The discarded pattern
positions inside the overlap are charged to the filler of one of
the scripts. Choose endpoint lifts at the beginning of the later
script and the end of the earlier script. Filling the resulting gaps
preserves the displacement bound. We use the alignment only for the
static preparation.

\emph{Transporting neighborhoods.}
Let $F$ be the monotone cut map of the self-translation. Starting
at $x_0=0$, take
$x_{i+1}=F(x_i)$ while $x_i\le e$. Every successive interval
has length $d+O(k)$. If the last cut is before $m$, the remaining
tail has length at most $m-e=O(d)$. By thinning, every required
$O(k)$ neighborhood lies in the union of two consecutive intervals,
including the last interval and the tail.

Store the exact self-comparison hierarchy of each such pair.
Build the first directly in $\softO(d^2)$ time. A pair of
full intervals maps to the next pair whenever that pair also consists
of full intervals. Apply the corresponding restricted edits to both
axes at $\softO(d)$ per edit by \cref{pre:hierarchy}. The source pairs
overlap at most twice, so this costs $\softO(dK)$ in total.
Build a final pair containing a tail directly in $\softO(d^2)$ time.
The cuts and script restrictions can be found from the edit list by
ordered searches.

Crop the $O(1+m/k)$ required self-comparisons on the $k$-grid,
using a constant number of interval removals from the corresponding
persistent hierarchies. Each crop costs $\softO(d)$.
The total is $\softO(d^2+dK+(1+m/k)d)$. Since
$d=O(m/N)$, $N\gtrsim R^2G$, $K=O(kG)$ and $k\ge R^2$,
we have $d^2=O(k^2R^2)$, $dK=O(k^2R)$ and
$(1+m/k)d=O(kR^4)=O(T_*)$.

For an anchor, apply its script to the second axis only in each
cropped hierarchy. The physical text positions are within $O(k)$
of the anchor translation. Each edit is needed in only constantly
many enlarged neighborhoods. This costs $\softO(m+k^2G)$
per anchor, including the $O(k)$ end extensions initialized directly.

\emph{Adding the meshes.}
Include the prescribed literal and image positions, using the
literal mesh for a movable slab cut. Apply the two interval trees
of \cref{pre:hierarchy} in each enlarged neighborhood. Its count
allows $\softO(k/R)$ additional points with a polylogarithmic
factor. The preparation over all neighborhoods per anchor costs
$\softO(mk/R)$. The same lemma gives the stated crop cost.
\end{proof}

\rsouterinstall*

\begin{proof}[Proof of \cref{outer:install}]
Suppose the pattern is transported. A patch of $X$ against a
trimmed exact end on $Y$ can use a crop of $(X,Y')$. More
generally, against any explicit $O(R)$-length piece of $Y$
split the patch into its exact runs and true packets before
putting their matrices together. Each exact run is a crop of
$(X',Y)$ of dimensions $O(R^2)$, with arbitrary endpoints
allowed by \cref{outer:hierarchy}. Two actual pieces of lengths
$O(R)$ can be initialized directly in $\softO(R^2)$ time. The
number of parts over all patches is $O(1+a)$, and joining in
each patch costs $\softO(R^2)$ per part. Transposition proves
the alternative orientation. Only pairs that can actually meet
a strip need to be prepared, although the product bound permits
preparing all pairs.

For a full matrix choose the orientation with
$\mu\asymp 1+\min(a,b)$ patches and runs. A clean run against the
whole opposite fragment is a crop of side lengths $O(u)$.
For each patch, compare against the consecutive exact runs and
explicit pieces of the opposite fragment. A clean run there of
length $v$ gives a crop costing $\softO(v+R^2)$. The explicit
pieces use the paired-patch matrices. The sum of clean lengths
is $O(u)$. Join first along each strip and then across the
strips, using balanced trees and the joins of \cref{pre:hierarchy}.
This gives cost
\[
 \softO\bigl(u\mu+R^2(1+a)(1+b)\bigr)
  =\softO\bigl(R^2(1+a)(1+b)\bigr),
\]
as $\mu^2=O((1+a)(1+b))$. The length cutoff uses the actual
smaller count for this test. Installing a matrix leaves the pattern tree unchanged.

If the text is clean, the pattern ends are fixed literal cuts
in the presentation $(X,Y')$. Use a matrix for the literal
pattern interval against its whole neighboring static text
interval, allowing all possible image columns. A comparable
entry only uses the columns of the comparison between its two
endpoints, and the augmented entries at incomparable endpoints
are Manhattan distances. To store these matrices costs
$\softO(k^2/u)$ per $O(k)$ neighborhood at nominal scale $u$, since
there are $O(k/u)$ untrimmed literal pattern intervals and cropping each
costs $\softO(k)$. For trimmed pieces use the mesh count of
\cref{grid:leafmatrices}. This is absorbed by the neighborhood budget
of \cref{outer:hierarchy}. If a sweep needs vertical sides
of a disjoint clean text cell, use the canonical intervals of
its image and at most $O(R)$ singleton slices at the two ends.
Singleton entries use an occurrence test for the letter in
the opposite fragment, with sorted position lists.
\end{proof}

\subsection{Proofs for \texorpdfstring{\cref{sec:duration}}{the envelopes}}

\rslemenvelope*

\begin{proof}[Proof of \cref{lem:envelope}]
We describe the updates in terms of the intercept columns.
Column $s$ stores $I_{f_j}(s)$ in row order. We then give
the tree representation and account for bulk operations.

\paragraph{Convolution and elementary changes.}
For interval domains $U,V$, full convolution by a kernel $K$
maps $F$ to
\[
 (F\star K)(x)
  =\min_{u\in U,\ x-u\in V}\bigl(F(u)+K(x-u)\bigr)
  \qquad \text{for }x\in U+V .
\]
It distributes over the pointwise minimum of rows. Convolution
of two convex rows is convex. Start at the two left endpoints
and allocate each next unit to the smallest available forward
difference of the two rows. The smallest differences form
prefixes of the two difference lists, so their sum gives
the optimum at that position. The intercept of the product
at slope $s$ is the sum of the two intercepts, since the
minimum separates over its two arguments. Thus a convolution
adds one common constant $I_K(s)$ to each column $s$ and
translates every breakpoint at slope $s$ by $p_K(s)$.
The row order is unchanged. The intercepts of the kernel
follow by a single scan of its slope counts, or by binary
search on its differences using its entry oracle.

Translating the domain by $u$ and the values by $v$ adds
$v-su$ to column $s$. Reflection $x\mapsto u-x$ reverses
the rows and replaces column $s$ by column $-s$, translated
by $-su$. Indeed $f(u-x)-sx=f(y)+sy-su$
with $y=u-x$. Its breakpoints are reflected and the row
order is restored by the reversal. A single affine row is
prepared by taking, at each slope, the smaller intercept of
its two endpoints.

\paragraph{Clipping, splitting, and joining.}
Clipping the right endpoint to $b'$ clamps every breakpoint
from above at $b'$. Retain column $\alpha$ and proceed in
increasing slope order. For row $j$, the new intercept at
$s$ is
\[
 \max\bigl(I_{f_j}^{\rm old}(s),
                 I_{f_j}^{\rm new}(s-1)-b'\bigr).
\]
Until an old breakpoint exceeds $b'$, the intercepts remain
unchanged. Once one exceeds $b'$, all subsequent old
breakpoints in the row also exceed it, so each later
breakpoint is clamped. The affected rows at a fixed slope
are therefore a suffix found by binary search. Copy the
corresponding part of the preceding, already updated,
column and shift it by $-b'$. This keeps the values on
the retained interval and gives the new right ray.
To clip the left side to $a'$, proceed backward from
column $\beta$ and replace an initial part of column
$s-1$ with column $s$ shifted by $a'$. Equivalently
clamp each old breakpoint from below by $a'$. Clamping
preserves the two breakpoint orders.

To split between $x$ and $x+1$, find the smallest minimizing
row indices $i,j$ at those two positions. They satisfy
$i\le j$. Keep all rows through $i$ on the left and all
rows from $j$ on the right, and clip their domains.
The minimizing-row order shows that the retained rows
suffice. At most one row is duplicated by a split. Restrict
to an arbitrary interval by two such operations.

To join two adjacent envelopes, stack the left list before
the right list, extending the domain of every row by its
extreme rays. The breakpoints from the left interval precede
those from the right. On the right interval the minimum of
the left rays is the final left value plus $\beta$ times
the distance to it. This cannot improve the right values
by their slope bound, including the join. On the left
interval use the same argument with the initial right value
and slope $\alpha$. This proves that stacking gives exactly
the desired join.

\paragraph{Column trees and point queries.}
Use a persistent balanced sequence tree for each column.
Each node stores the number of logical rows, the minimum
intercept with its first and last attaining rows, and lazy
offset and reversal tags. An indexed lookup, range minimum,
split, or join takes polylogarithmic time. In a split one
descends along a path by subtree sizes and joins the
off-path subtrees in order. A join copies and rebalances
only the paths at the common boundary. Tags for a common
shift or reversal are pushed only at copied nodes. In
particular copying a suffix from the neighboring column
shares its subtrees. Each preceding update uses
$\softO(B)$ such operations. Row labels may be stored
in a separate sequence tree making the same row-order
changes. Copying an intercept from the neighboring column
preserves its row index and therefore its label.

For a point query at $x$ find, at each slope after $\alpha$,
the prefix of rows where $p_{f_j}(s)\le x$. Their lengths
are nonincreasing with $s$. The consecutive differences of
these prefixes partition the rows into groups according to
their largest maximizing slope. In the group of slope $s$,
query the minimum in column $s$ and add $sx$. Taking the
minimum of these answers gives the required value and
row. An individual row can instead be evaluated by binary
searching for its largest maximizing slope, using
\cref{dur:row}.

\paragraph{Installation from rows or from samples.}
Suppose entry queries are supplied for an ordered list of
$l$ convex rows. The intercept $I_{f_j}(s)$ is available in
polylogarithmic time by binary search on the differences of
$f_j$ to find the point minimizing $f_j(x)-sx$.
The intercept matrix on rows and slopes is Monge because
$I_{f_j}(s)-I_{f_j}(s-1)=-p_{f_j}(s)$ is nonincreasing
down the rows.
Prepare one static balanced tree on the rows of this
matrix for range-minimum queries at any slope. At an
internal node let $A(s),C(s)$ be the minimum values of
its left and right children. Then $C(s)-A(s)$ is
nonincreasing. In detail, at slopes $s<s'$ take an
attaining left row at $s'$ and right row at $s$.
Uncrossing their two entries uses Monge to bound the sum
of the opposite two minima. This gives
$A(s)+C(s')\le A(s')+C(s)$. Store the first slope
where the right child beats the left, and the first
where it ties or beats it. Find these thresholds by
binary search using queries in the two completed child
trees. A group minimum at any slope now descends through
one path, with either tie rule. An arbitrary row range
is a union of logarithmically many such groups. Building
this tree bottom up costs $\softO(l)$.

For explicit samples of $F$, use one row for each sample
$j$, of the form
\[
 f_j(x)=F(j)+\max\bigl(\alpha(x-j),\beta(x-j)\bigr).
\]
The slope bound implies $f_j(x)\ge F(x)$ and equality
holds for $x=j$. The intercepts of this row are
$F(j)-sj$ and its breakpoints are all $j$, so the same
static tree applies directly. In either installation,
a leaf of a column tree may stand for the entries of a
whole interval of the static tree. It stores a reference
to the interval, orientation, original slope and common
offset. Its minimum and attaining row come from the
static queries. Splitting such a leaf only makes two
interval references. A copied leaf retains its original
slope parameter. Thus $B$ implicit leaves suffice for
installation even when $l$ is large, and balancing is by
the number of leaves while indexed lookup uses their logical
row counts.

\paragraph{Bulk operations and labels.}
Split out the requested interval. If its envelope has
$h$ rows, list the values and attaining indices by monotone
matrix search in $\softO(h+l)$ time. Query the middle
column by scanning the current row range, then recurse on
the two subranges separated by its minimizing row. The
total scanned row counts at a depth are $O(h+l)$ by the
minimizer order. Each matrix entry uses one row evaluation.
Discard these $h$ rows, then either initialize from the
new samples or reinstall the same values and rejoin the
neighbors. If requested, give each reinstalled sample the
label of its attaining row. Thus its new ray row knows the
label of the value at its cone vertex.

Charge a discarded row to its creation. Initialization
and replacement create at most one row per introduced
sample or supplied convex row. An affine interval creates
one. A split creates at most one additional row, and
the other updates preserve or reduce the total number of
logical rows in the live arrays. The read-only versions
for row retrieval share the trees and do not participate
in destructive updates. This accounts for all bulk
reads and proves the amortized costs. When the slope
interval is a singleton, the same formulas use one column
and no breakpoint tests.
\end{proof}

\subsection{Proofs for \texorpdfstring{\cref{seam:section}}{the seams}}

\rsseamcanonical*

\begin{proof}[Proof of \cref{seam:canonical}]
Use vertices $(x,\phi)$, where $x$ counts physical letters read and
$\phi\in\fragmentco{0}{q}$ is the reference phase.  A repeated vertex
would give a positive-cost cycle.  Replacing a subpath between two
vertices preserves the phases of the suffix, since the total
reference length may change by whole periods.  Hence, between two
common vertices in the same order the canonical guides coincide.
Otherwise the cheaper subpath, or the lexicographically earlier one
in a tie, improves the other guide.  Neither sequence of steps can
be a proper prefix of the other, by the cycle observation.

On the common fragment the second guide uses fewer than
$2q+q/100$ edits.  Indeed, copy the first guide there and insert
fewer than $q$ reference letters at each end to reach the required
phases.  This argument allows the ordered lifts of the endpoints
used by the second guide.  Each margin of $10q^2$ letters contains
a run of $q$ consecutive letters matched exactly by both guides.
To see this, delete the physical letters on nonmatching steps and break
at all edits, including those of zero physical width.  With $e$ edits
in the two guides, at most $e$ letters disappear and at most $e+1$
runs remain.  Here $e<3q$.  On a common run of length $q$ the
phases must agree by primitivity.  Choosing a common vertex in each
margin proves the agreement.  For overlapping margins there is
nothing to prove.

\emph{Computing the guide.}
For each budget $j$ and residue $d=(\phi-x)\bmod q$, store the
leftmost $x$ from which the physical suffix can be read with cost
at most $j$ and arbitrary final phase.  Denote this threshold by
$F_j(d)$.  Every larger $x$ on this residue is feasible.  Removing a
letter at the start of each of two nonempty strings cannot increase
their edit distance.  Indeed, clip an alignment at the earliest vertex
where both coordinates have advanced and reach that vertex from
$(1,1)$ along one axis at no greater cost.  For an empty reference
one may just delete the shorter physical suffix.

At budget zero, extend backwards by matches from the physical end
on each residue.  For budget $j+1$, start at
\[
  \max\bigl(0,\min\bigl(F_j(d),F_j(d-1)-1,
                      F_j(d+1),F_j(d)-1\bigr)\bigr)
\]
and again extend backwards by matches.  Residue arguments are taken
modulo $q$.  The four terms allow the old budget, a physical deletion,
a reference insertion and a diagonal step.  They give the threshold
before the initial run of matches, by feasibility of all suffixes
past a threshold.  In the first budget reaching $x=0$, take the
smallest feasible starting phase.  Trace forwards, testing successive
steps in the prescribed order against the remaining suffix budgets.
A match is always feasible when the next letters agree, by common
prefix cancellation.  If an optimum used an empty reference instead,
replace its initial deletion by a match.

Skip entire runs of matches in either direction by longest common
extension queries.  One can test an initial period against $QQ$,
then test equality on the physical string at distance $q$.  The
reverse direction uses the reversed words.  Computing the least
rotation and preparing $QQ$ takes $\softO(q)$ time, for instance by
sorting suffixes.  The table has $O(q(t+1))$ entries and the forward
trace takes $O(t+1)$ queries.
\end{proof}

\rsseampure*

\begin{proof}[Proof of \cref{seam:pure}]
Translate all reference positions by a common multiple of $q$
whenever needed.  Start with two copies of a fragment of
$Q^\infty$ of length a sufficiently large multiple of $W$.  It
contains any required phase with room for an interval of length
$O(W)$, with the constants fixed in advance.  Build the persistent
hierarchy of \cite[Theorem~5.10]{GK25} for these two copies.

On a physical interval of length $O(W)$ with $e'$ guide edits,
crop one copy to its reference and the other to the desired pure
comparison interval.  Install the $e'$ edits on the former copy.
The crop and updates cost $\softO(W(1+e'))$.  If the reference of
the physical interval is empty, the interval has length at most
$e'$ and can instead be installed by substitutions and insertions
starting with one letter.  In general one can keep an extra terminal
letter throughout the edits and remove it at the end.  Empty physical
strings and empty opposite intervals have direct distance formulas.
This construction supplies the top-to-bottom entries with the physical
interval on the row axis.  Use Manhattan distance for incomparable
endpoints.  It proves the lemma when $h=O(W)$.

For longer $F$, bound the cost of any queried ordered pair by
$e+|z-a|+|z'-(a+\ell)|=O(W)$, using the guide and the two changes
of endpoints.  Along a forward shortest path from $(0,z)$, the
column at physical row $x$ therefore differs from $a+x$ by at
most $C_2 W$ for a fixed $C_2$.  Partition $F$ into intervals of
length between $10C_2W$ and $20C_2W$, merging a short tail or
using the short construction if necessary.  At each cut $x$ take
the whole window of radius $C_2W$ about $a+x$, including the two
end windows.  Increase $C_2$ in advance to cover the prescribed
endpoint ranges.  Adjacent windows are ordered and disjoint.

For each interval obtain its matrix between the two windows by
the short construction.  Multiply these matrices in order by
\cref{pre:product}.  The product gives the exact answer because a
shortest path visits the windows, and every concatenation is feasible.
Every partial product is Monge and remains 1-Lipschitz in the two
outside indices, by taking a minimum of the translated rows or
columns at a join.  Hence, each product costs $\softO(W)$.
Ordered lifts at the cuts partition the edits, even when several
edits occur at one cut.  Summing over $O(1+h/W)$ intervals gives
the stated time.
\end{proof}

\rslemboundarysites*

\begin{proof}[Proof of \cref{lem:boundary-sites}]
Use two sweeps.  One visits the requested rows from top to bottom,
ordering each row from left to right.  The other visits the
requested columns from left to right, ordering each column from
bottom to top.  We call the successive complete lines of either
sweep its layers.  Sort the sites from left to right and fix one
priority order for ties.  At a duplicate position keep only the
best site under this rule.  An empty list requires no search.

\emph{Step 1. Two properties of either sweep.}
For any subset of the sites, their winning positions on a layer
occur in site order.  Indeed, let $v_i,v_j$ be two sites with
$i<j$ and let $z,z'$ occur in this order on the layer.  Then
\[
 d_+(v_i,z)+d_+(v_j,z')
       \le d_+(v_i,z')+d_+(v_j,z).
\]
For a row, choose shortest paths on the right-hand side staying
above or on the row.  Use forward paths for ordered endpoints.
If the target lies to the left of the site, move left on the top
row before descending, attaining Manhattan distance.  The paths
intersect by the order on the boundary of this smaller rectangle.
For a column, the endpoints are ordered and we use forward paths
staying to its left or on it.  The same boundary order holds
precisely because the column is read from bottom to top.  Swap the
two suffixes at an intersection to obtain the inequality.  On the
top row itself use the ordinary distances on a line.  Adding the
site weights preserves the inequality.  The earlier of any two
sites therefore wins a prefix against the later one, with ties
settled consistently.

Also, a site winning nowhere on a layer wins nowhere on a later
layer.  Every path from that site to the later layer meets the
earlier one, since a step changes each coordinate by at most one.
At this crossing on a shortest path a better site, including one
winning by priority, could follow the same suffix.  Both properties
apply to any fixed pair or triple of sites.

\emph{Step 2. Scheduling deletions.}
Keep the remaining sites in a balanced search tree.  For neighbors
$i,j$ and layer $a$, let $b_{ij}(a)$ be the number of vertices
where $i$ beats $j$.  Find this prefix length by binary search.
For a site $j$ with current neighbors $i,k'$, the vertices where
it beats both neighbors have zero-based ranks in
\[
               \fragmentco{b_{ij}(a)}{b_{jk'}(a)} .
\]
Use zero for a missing lower bound and the layer size for a
missing upper bound.  Take the interval to be empty if the lower
bound is at least the upper bound.  By the second property applied
to these sites alone, emptiness persists as long as we test the
same neighbors.  Binary search the sorted list of requested
layers for the earliest empty interval at or after the current
layer.  Schedule a deletion there if it exists.

Keep the scheduled deletions in a priority queue.  When one is
due, remove that site and recompute the schedules of its surviving
neighbors, including the current layer in both searches.  Finish
all deletions at a layer before answering any queries there.
Each removal is safe since the site loses even against its
neighbors alone.  After the removals, consecutive prefix bounds
increase strictly from zero to the layer size.  Each interval is
the true winning interval of its site.  Indeed, at a vertex of the
interval all consecutive comparisons on the left prefer the right
member, and those on the right prefer the left member.  Transitivity
gives the claim.

There are at most $p$ distinct target layers to process.
There are at most $s$ deletions and $3s$ schedule computations.
For a query, binary search the current sites using the adjacent
prefix bounds, recomputing a bound when needed.  Each search uses
polylogarithmically many distance queries.  This gives the stated
time even with a separate initialization for each sweep.
\end{proof}

\end{document}